\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[margin=24.5mm,top=26mm,bottom=22mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools,bm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tabularx,array,graphicx,xcolor,tikz,enumitem,fancyhdr}
\usepackage{needspace,etoolbox}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{titlesec}
\usepackage{cite}
\definecolor{refblue}{HTML}{174C70}
\definecolor{ink}{HTML}{174969}
\usepackage[colorlinks=true,citecolor=refblue,linkcolor=refblue,urlcolor=refblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Julius A. Zeiss and Mario Berta},bookmarksdepth=3,bookmarksopen=true,bookmarksopenlevel=1}
\hypersetup{pdftitle={The Power of PPT in Quantum de Finetti Theorems},
pdfkeywords={quantum de Finetti theorem, separability, symmetric extensions, positive partial transpose}}
\makeatletter
\renewcommand*\l@section{\vspace{1.7pt}\@dottedtocline{1}{0em}{2.2em}}
\let\paperaddtocontents\addtocontents
\makeatother
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt,leftmargin=1.8em}
\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\theoremstyle{remark}

\newtheoremstyle{announce}{8pt}{6pt}{\itshape}{}{\bfseries}{.}{.6em}
{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\bfseries(#3)}}
\theoremstyle{announce}
\newtheorem{anntheorem}{Theorem}
\newtheorem{annproposition}{Proposition}
\newtheorem{anncorollary}{Corollary}
\BeforeBeginEnvironment{anntheorem}{\begin{samepage}}
\AfterEndEnvironment{anntheorem}{\end{samepage}\addpenalty{-51}}
\BeforeBeginEnvironment{annproposition}{\begin{samepage}}
\AfterEndEnvironment{annproposition}{\end{samepage}\addpenalty{-51}}
\BeforeBeginEnvironment{anncorollary}{\begin{samepage}}
\AfterEndEnvironment{anncorollary}{\end{samepage}\addpenalty{-51}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\calA}{\mathcal A}
\newcommand{\calE}{\mathcal E}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Bose}{\mathrm{Bose}}
\newcommand{\Perm}{\mathrm{perm}}
\newcommand{\all}{\mathrm{all}}
\newcommand{\bal}{\mathrm{bal}}
\newcommand{\none}{\mathrm{none}}
\newcommand{\party}{\mathrm{party}}
\newcommand{\db}[2]{\Delta_{\Bose}^{#1}(#2)}
\newcommand{\dppt}[2]{\Delta_{\Perm}^{#1}(#2)}
\newcommand{\leanrepo}{https://github.com/JuliusAZeiss/ppt-bose-extensions}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\tbl}{\normalfont\normalsize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.5}}
\newcommand{\mathTable}{\setlength{\arraycolsep}{1.75em}\renewcommand{\arraystretch}{1.55}}
\usetikzlibrary{positioning,fit,backgrounds,decorations.pathreplacing,arrows.meta,calc}
\definecolor{transfill}{HTML}{FBE9E7}
\definecolor{transedge}{HTML}{C62828}
\definecolor{untransfill}{HTML}{E8F1FA}
\definecolor{untransedge}{HTML}{1565C0}
\definecolor{symbox}{HTML}{F5F6F8}
\definecolor{symedge}{HTML}{90A4AE}
\definecolor{tracefill}{HTML}{FAFAFA}
\definecolor{traceedge}{HTML}{B0BEC5}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sep}{Sep}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}

\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\ketbra}[2]{\lvert #1 \rangle\langle #2 \rvert}
\newcommand{\proj}[1]{\lvert #1 \rangle\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\abs}[1]{\lvert #1 \rvert}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\T}{\mathsf T}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\ran}{\operatorname{ran}}

\newcommand{\cR}{\mathcal R}
\newcommand{\wt}{\mathcal E}

\newcommand{\fr}[1]{\norm{#1}_{\HS}}
\newcommand{\de}{\mathrm{d}}

\newcommand{\papertitle}{The Power of PPT in Quantum de Finetti Theorems}
\newcommand{\full}[2]{\hyperref[#1]{#2}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\D}{\mathcal D}
\newcommand{\mix}{\int \sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)}
\newcommand{\err}{\left\|\rho_{AB}-\mix\right\|_1}
\newcommand{\ppt}{\mathrm{PPT}}

\newcommand{\Pdim}{\mathsf P}
\DeclareMathOperator{\Ext}{EXT}
\DeclareMathOperator{\BExt}{BEXT}

\newcommand{\titlemark}{\papertitle}
\begin{document}
\renewcommand{\addtocontents}[2]{}
\renewcommand{\theHsection}{ann.\arabic{section}}
\renewcommand{\theHtable}{ann.\arabic{table}}
\fancyhead[L]{\small\itshape\papertitle}
\fancyhead[R]{\small J.\,A. Zeiss and M. Berta\hspace{1.6em}\thepage}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{12pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt}{5pt}
\renewcommand{\lead}[1]{\par\addvspace{.4\baselineskip}\noindent\textit{#1.}\enspace}
\renewcommand{\Sep}{\operatorname{SEP}}
\captionsetup{skip=6pt,hypcap=false}
\hypersetup{citecolor=ink,linkcolor=ink,urlcolor=ink}
\pdfbookmark[0]{Announcement}{part-announcement}%
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{empty}
{\centering
{\fontsize{19.4}{22}\selectfont\bfseries \papertitle\par}
\vspace{6pt}
{\large\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
Julius A. Zeiss\footnote[1]{Corresponding author.\enspace \href{mailto:jzeiss@physik.rwth-aachen.de}{jzeiss@physik.rwth-aachen.de}.}\quad and\quad Mario Berta\par}
\vspace{4pt}
{\small Institute for Quantum Information, RWTH Aachen University, Germany\par}
\vspace{5pt}
{\small 15 December 2026\par}
}
\vspace{9pt}
\noindent{\small\textbf{Abstract.} We determine the optimal convergence rates of symmetric extension tests for bipartite quantum separability with and without positive partial transpose (PPT) constraints by establishing sharp finite quantum de Finetti bounds. We first extend one subsystem to $n$ copies. Without PPT, the worst-case trace-norm distance to separability is of order $1/n$ at fixed local dimensions $d_A,d_B\ge2$. Under permutation invariance, imposing PPT leaves this rate unchanged in sufficiently large dimensions. Under Bose symmetry, PPT improves the rate to $1/n^2$ whenever PPT entanglement is possible, establishing the optimality of a bound by Navascu\'es et al.~\hyperlink{cite.ann-NOP}{[Phys. Rev. A~\textbf{80}, 052306 (2009)]}. We then extend both subsystems, to $n_a$ copies of $A$ and $n_b$ copies of $B$. Without PPT, the rate is $1/\max\{n_a,n_b\}$, so only the larger extension matters. With PPT, the optimal rate is $1/(n_an_b)^2$ under Bose symmetry and, in sufficiently large dimensions, $1/(n_an_b)$ under permutation invariance, so the one-sided rates multiply. Our classification of permutation-invariant PPT extensions in all local dimensions shows that, for $n_a=n_b=n$, the latter rate of $1/n^2$ is attained already in $3\times5$ and improves to $1/n^3$ in $3\times4$ and $1/n^4$ in $3\times3$, three low-dimensional settings where PPT constraints can be particularly effective numerically. A single PPT constraint, on half of the copies of each subsystem, suffices to attain these rates. For Bose-symmetric extensions, we derive upper bounds by adapting polynomial localization and sum-of-squares techniques of Zhao and Gan~\hyperlink{cite.ann-ZG}{[arXiv:2610.26976v2 (2026)]} and matching lower bounds using locally filtered entanglement witnesses. For permutation-invariant extensions, we establish the upper bounds by combining local measurements, invariance under partial transposition and a decomposition of the partial trace based on Schur--Weyl duality. Matching lower bounds follow by augmenting our Bose-symmetric construction with orthogonal flags, adapting an idea of Strelchuk and Oppenheim~\hyperlink{cite.ann-SO}{[Phys. Rev. A~\textbf{86}, 022328 (2012)]}.\par}
\medskip
\begingroup\small
\noindent\textbf{Statement.} Over the past year, we made extensive use of generative AI in developing these results. Some arose from our own reasoning, others from prompting different models. Most grew out of a combination of the two. We sketch the proof ideas of the main theorems here. The full manuscript with all analytical proofs~\cite{ann-full} follows on page~\pageref{part:paper}. We will publish the Lean code and certificates on GitHub~\cite{ann-LeanCode}. Inspired by Blomenhofer et al.~\cite{ann-Blom}, we are revising the exposition of the proofs to help readers understand the underlying mathematics and to give an accurate account of prior work. We invite others working on these or related problems to reach out and join us in this endeavor. We are especially grateful to Aabhas Gulati for drawing our attention to relevant work in polynomial optimization.\par
\endgroup

\section{Introduction}\label{ann-sec:intro}
\subsection{The separability problem}
The bipartite separability problem asks whether a given quantum state is a convex combination of product states. Let $A$ and $B$ be complex Hilbert spaces of dimensions $d_A$ and $d_B$. Write $\D(A)$ for the density operators on $A$, and similarly for $B$. The set of separable states is
\[
 \Sep(A:B)=\operatorname{conv}\{\sigma_A\otimes\tau_B:
             \sigma_A\in\D(A),\ \tau_B\in\D(B)\}.
\]
When the local dimensions vary, the weak membership problem for this convex set is NP-hard even at inverse-polynomial precision~\cite{ann-Gurvits,ann-Gharibian}. Maximizing a linear functional over $\Sep(A:B)$ amounts to a nonconvex optimization over unit product vectors. A state has \emph{positive partial transpose} (PPT) if it remains positive semidefinite after transposition on one of the two subsystems. Every separable state is PPT~\cite{ann-Peres}, and PPT entangled states exist precisely when $d_A,d_B\ge2$ and $d_Ad_B>6$~\cite{ann-HHH,ann-Hor}. In these dimensions, $\Sep(A:B)$ has no finite semidefinite representation~\cite{ann-Fawzi}.

Doherty, Parrilo and Spedalieri (DPS) introduced a complete hierarchy of separability tests based on symmetric extensions~\cite{ann-DPS02,ann-DPS04}. Each level is a semidefinite program (SDP). Every separable state passes every test, and every entangled state fails at some finite level. At a finite level, failure thus certifies entanglement. Passing the test leaves a quantitative question open. \emph{If a state passes level $n$, how far can it be from the set of separable states?} Finite quantum de Finetti theorems~\cite{ann-CKMR} give upper bounds on this distance. A common way to strengthen the test is to require the extension to be PPT across specified bipartitions. We determine how much this improves the rate of convergence and how the improvement depends on the symmetry of the extension and on which subsystems we extend.

\subsection{Symmetric extensions and PPT constraints}\label{ann-sec:setup}
Suppose $\rho_{AB}=\sum_i p_i\,\proj{u_i}\otimes\proj{v_i}$ is separable, with unit vectors $u_i,v_i$ and probabilities $p_i$. For every $n\ge1$ it admits the extensions
\[
 X_{AB^n}=\sum_i p_i\,\proj{u_i}\otimes\proj{v_i}^{\otimes n},
 \qquad
 X_{A^nB^n}=\sum_i p_i\,\proj{u_i}^{\otimes n}\otimes\proj{v_i}^{\otimes n}.
\]
Here $B^n=B^{\otimes n}$, and similarly for $A$. The one-sided test asks whether $\rho_{AB}$ is \emph{$n$-extendible} on $B$, i.e., the $AB_1$ marginal of a state invariant under permutations of the $B$ copies. In the two-sided test we ask for a single extension with marginal $\rho_{A_1B_1}=\rho_{AB}$, invariant under permutations of the $A$ copies and, independently, of the $B$ copies. \emph{Permutation invariance} means that $U_\pi XU_\pi^\dagger=X$ for every such permutation, with $U_\pi$ its unitary representation. \emph{Bose symmetry} requires the extension to be supported on $A\otimes\Sym^n(B)$ in the one-sided case or $\Sym^n(A)\otimes\Sym^n(B)$ in the two-sided case. Both displayed extensions have this stronger symmetry. Here $\Sym^n(B)$ consists of vectors fixed by every permutation of the $n$ copies. On two qubits, for example, the singlet projector is permutation invariant, although its support is antisymmetric.

For a subset $S$ of the individual systems, write $T_S$ for transposition on those factors in fixed local bases. We call $X$ a \emph{PPT extension} if $X^{T_S}\succeq0$ for every $S$, i.e., if $X$ is PPT across every bipartition. This includes bipartitions that separate copies of the same subsystem. Both extensions above satisfy this condition. When we impose fewer PPT constraints, we specify the bipartitions. More generally, the two subsystems can have different numbers of copies. Fix local dimensions $d_A,d_B\ge2$ and integers $n_a,n_b\ge1$. For a state $X$ on $A^{n_a}\otimes B^{n_b}$, write $\rho_{AB}=X_{A_1B_1}$. Let $\Ext_{n_a,n_b}$ and $\BExt_{n_a,n_b}$ denote the sets of such marginals of permutation-invariant and Bose-symmetric extensions, respectively. A superscript $\ppt$ imposes PPT across every bipartition. Thus
\[
 \Sep\subseteq\BExt_{n_a,n_b}^{\ppt}\subseteq\Ext_{n_a,n_b}^{\ppt}\subseteq\Ext_{n_a,n_b}.
\]
The one-sided test on $B$ and the two-sided test above are the cases $(n_a,n_b)=(1,n)$ and $(n,n)$, and $(n,1)$ extends only $A$.

At fixed local dimensions, symmetry allows SDP formulations of polynomial size in the numbers of copies. For Bose symmetry one uses $\dim\Sym^n(\C^d)=\binom{n+d-1}{d-1}$~\cite{ann-DPS04}. For permutation invariance, Schur--Weyl duality gives a block decomposition. After partial transposition one can still permute the transposed and untransposed copies of each subsystem separately.

\subsection{Finite quantum de Finetti bounds}
A finite quantum de Finetti theorem bounds the distance from the marginal $\rho_{AB}$ of a symmetric extension to the mixtures $\mix$ of product states, that is, to $\Sep=\Sep(A:B)$~\cite{ann-CKMR}. Here $\mu$ is a probability measure on $\D(A)\times\D(B)$. For a compact convex outer approximation $K$ of $\Sep$, define
\begin{equation}\label{ann-eq:gap}
 \Delta(K)=\max_{\rho\in K}\min_{\omega\in\Sep}\norm{\rho-\omega}_1
 =\max_{\substack{H=H^\dagger\\ \norm H_{\op}\le 1}}
       \bigl(h_K(H)-h_{\Sep}(H)\bigr),
 \qquad h_K(H)=\max_{\rho\in K}\Tr(H\rho).
\end{equation}
We use the trace norm $\norm Z_1=\Tr\sqrt{Z^\dagger Z}$, without the factor $1/2$ of the trace distance, and write $\dist_1(\rho,\Sep)=\min_{\omega\in\Sep}\norm{\rho-\omega}_1$. The second equality follows from trace-norm duality and the minimax theorem. When $K$ is one of the sets of marginals in Section~\ref{ann-sec:setup}, $\Delta(K)$ is the worst-case de Finetti error when we retain one copy of each subsystem. It also equals the largest additive error $h_K(H)-h_{\Sep}(H)$ of the SDP relaxation of $h_{\Sep}(H)$, over all Hermitian contractions $H$.

\subsection{Overview of the results}
How much does PPT improve the approximation? How much does extending the second subsystem help? Table~\ref{ann-tab:rates} gives the optimal convergence rates when both local dimensions are at least four.
\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Worst-case trace-norm distance to separability with $n$ copies of each extended subsystem and fixed $d_A,d_B\ge4$. All upper and lower bounds without PPT follow from earlier work~\cite{ann-CKMR,ann-JV,ann-JWX,ann-JSZ} with only minor additional arguments. Navascu\'es, Owari and Plenio~\cite{ann-NOP} proved the $O(n^{-2})$ upper bound for one-sided Bose-symmetric PPT extensions, and the $\Omega(n^{-1})$ lower bound for one-sided permutation-invariant PPT extensions adapts a construction of Strelchuk and Oppenheim~\cite{ann-SO}. Table~\ref{ann-tab:comparison} in Section~\ref{ann-sec:prior} compares earlier bounds with our results. All upper bounds hold for arbitrary fixed local dimensions. Section~\ref{ann-sec:dimension} gives the optimal rates in low dimensions.}\label{ann-tab:rates}
\centering\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Extension & Symmetry & Without PPT & With PPT\\
\midrule
One-sided & Permutation invariance & $\Theta(n^{-1})$ & $\Theta(n^{-1})$\\
 & Bose symmetry & $\Theta(n^{-1})$ & $\Theta(n^{-2})$\\
\addlinespace[.25em]
Two-sided & Permutation invariance & $\Theta(n^{-1})$ & $\Theta(n^{-2})$\\
 & Bose symmetry & $\Theta(n^{-1})$ & $\Theta(n^{-4})$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
Without PPT, the rate is $1/n$ in all four cases: neither Bose symmetry nor extending the second subsystem helps. With PPT, Bose symmetry improves the one-sided rate to $1/n^2$, whereas under permutation invariance it stays $1/n$. In both cases the two-sided error scales as the square of the one-sided error. To guarantee additive error at most $\varepsilon$ for every Hermitian contraction in~\eqref{ann-eq:gap}, the two-sided test with PPT thus needs a level of order $\varepsilon^{-1/4}$ under Bose symmetry and $\varepsilon^{-1/2}$ under permutation invariance, compared with $\varepsilon^{-1}$ without PPT. Comparing computational costs also requires the sizes of the SDPs at each level.

Section~\ref{ann-sec:main} states the main results. Theorems~\ref{ann-thm:bose}--\ref{ann-thm:dim} allow unequal extension sizes, and Theorem~\ref{ann-thm:dim} determines how the optimal rate under permutation invariance depends on the local dimensions. Section~\ref{ann-sec:prior} relates these results to previous work and restates Theorem~\ref{ann-thm:bose} in terms of sum-of-squares certificates (Corollary~\ref{ann-cor:sos}). Section~\ref{ann-sec:sketch} sketches the proofs. Section~\ref{ann-sec:extensions} treats individual PPT constraints, larger marginals, multipartite states and constrained de Finetti theorems.

\Needspace{5\baselineskip}\section{Main results}\label{ann-sec:main}
Throughout, $X$ is an extension on $A^{n_a}\otimes B^{n_b}$ with marginal $\rho_{AB}=X_{A_1B_1}$, as in Section~\ref{ann-sec:setup}, and the extension sizes $n_a,n_b\ge1$ are arbitrary. In the bounds below, $\mu$ is a probability measure on $\D(A)\times\D(B)$ that may depend on $X$ and need not be a product measure. Unless stated otherwise, the positive constants $c=c_{d_A,d_B}$ and $C=C_{d_A,d_B}$ may depend only on the local dimensions $d_A,d_B$. They may vary from one bound to another and are independent of $n_a,n_b$. We write $f\asymp g$ if $c\,g\le f\le C\,g$. A bound of order $r(n_a,n_b)$ is \emph{optimal} if for every $n_a,n_b$ some extension in the stated class has $\dist_1(\rho_{AB},\Sep)\ge c_{d_A,d_B}\,r(n_a,n_b)$. Together with the bound itself, this means $\Delta(K)\asymp r(n_a,n_b)$ for the set $K$ of marginals of that class, in the notation of~\eqref{ann-eq:gap}. In Proposition~\ref{ann-prop:baseline} and Theorems~\ref{ann-thm:bose} and~\ref{ann-thm:perm}, one can choose $c$ independently of $d_A,d_B$.

\begin{annproposition}[Symmetric extensions without PPT constraints]\label{ann-prop:baseline}
For every permutation-invariant extension $X$ there exists a probability measure $\mu$ such that
\begin{equation}\label{ann-eq:no}
 \err\le\frac{C_{d_A,d_B}}{\max\{n_a,n_b\}}.
\end{equation}
This order is optimal even for Bose-symmetric extensions.
\end{annproposition}
For $\min\{d_A,d_B\}=2$ and $n_a=n_b=n$, the worst-case error is \mbox{$\Delta(\Ext_{n,n})=\Delta(\BExt_{n,n})=\frac1n$.} See \full{prop:bose-only}{Proposition~\ref*{prop:bose-only}} of~\cite{ann-full}. Section~\ref{ann-sec:prior} relates these bounds to earlier work.

\subsection{Bose-symmetric extensions}
Navascu\'es, Owari and Plenio~\cite{ann-NOP} proved a one-sided $O(n^{-2})$ bound under PPT and asked whether such bounds are optimal~\cite[Section~III]{ann-NOP}. We show that the exponent is optimal whenever PPT entanglement is possible. In $2\times2$ and $2\times3$, up to exchange of the parties, every PPT marginal is separable. Theorem~\ref{ann-thm:bose} also extends the bound to two-sided extensions, where the two one-sided rates multiply.

\begin{anntheorem}[Bose-symmetric PPT extensions]\label{ann-thm:bose}
For every Bose-symmetric PPT extension $X$ there exists a probability measure $\mu$ such that
\begin{equation}\label{ann-eq:bose}
 \err\le\frac{C_{d_A,d_B}}{n_a^2n_b^2}.
\end{equation}
This order is optimal whenever $A\otimes B$ admits PPT entanglement.
\end{anntheorem}
In this case the worst-case error decreases from order $n^{-2}$ for $(1,n)$ to $n^{-4}$ for $(n,n)$. The bound is uniform in $n_a/n_b$, and one may take $C_{d_A,d_B}=O((d_A+d_B)d_A^2d_B^2)$. See \full{thm:main}{Theorem~\ref*{thm:main}} and Sections~\full{sec:bose-upper}{\ref*{sec:bose-upper}} and~\full{sec:lower}{\ref*{sec:lower}} of~\cite{ann-full}.

\Needspace{5\baselineskip}\subsection{Permutation-invariant extensions}
A permutation-invariant state can have support outside the symmetric subspace. This can increase the error even when every partial transpose of the extension is positive.

\begin{anntheorem}[Permutation-invariant PPT extensions]\label{ann-thm:perm}
For every permutation-invariant PPT extension $X$ there exists a probability measure $\mu$ such that
\begin{equation}\label{ann-eq:perm}
 \err\le\frac{C_{d_A,d_B}}{n_an_b}.
\end{equation}
This order is optimal whenever $d_A,d_B\ge4$.
\end{anntheorem}

For $n_a=1$ the one-sided error can still be of order $1/n_b$. For $n_a=n_b=n$, the upper bound improves from $O(n^{-1})$ to $O(n^{-2})$. In fact, \eqref{ann-eq:perm} requires only the PPT constraint on $\lfloor n_a/2\rfloor$ copies of $A$. See \full{thm:perm-multi}{Theorem~\ref*{thm:perm-multi}} and \full{sec:flags}{Section~\ref*{sec:flags}} of~\cite{ann-full}.

\subsection{Permutation-invariant extensions in low dimensions}\label{ann-sec:dimension}
Under Bose symmetry, the bound of order $1/(n_a^2n_b^2)$ in Theorem~\ref{ann-thm:bose} is optimal whenever PPT entanglement is possible. Under permutation invariance, the bound of order $1/(n_an_b)$ in Theorem~\ref{ann-thm:perm} is optimal in sufficiently large dimensions. What happens in low dimensions? A central contribution of this work is a complete characterization of how the optimal rate depends on the local dimensions. With $n$ copies of each subsystem, the worst-case error changes from order $n^{-2}$ in $3\times5$ to $n^{-3}$ in $3\times4$ and $n^{-4}$ in $3\times3$. For two qutrits, permutation-invariant and Bose-symmetric PPT extensions thus achieve the same optimal rate. Proving the matching upper bounds in low dimensions is the most technically demanding part of this work.

For an entangled state $\tau_{AB}$, an \emph{orthogonal flag} on $A$ is a pure state supported on $\ker\tau_A$, and similarly for $B$. Which parties can reserve one dimension for a flag while retaining PPT entanglement? Write $\Pdim(s,t)$ if $\C^s\otimes\C^t$ admits PPT entanglement, equivalently $\min\{s,t\}\ge2$ and $st>6$. When $\Pdim(d_A,d_B)$ holds, define
\[
 \mathcal F_{d_A,d_B}=\{(i,j)\in\{0,1\}^2:\Pdim(d_A-i,d_B-j)\},
 \qquad f=\max_{(i,j)\in\mathcal F_{d_A,d_B}}(i+j).
\]
Here $i=1$ means Alice reserves a flag and $j=1$ means Bob does. Thus $f$ is the maximum number of parties that can reserve a flag simultaneously while retaining PPT entanglement.

\begin{anntheorem}[Dimension dependence of permutation-invariant PPT extensions]\label{ann-thm:dim}
Suppose that $A\otimes B$ admits PPT entanglement. For every permutation-invariant PPT extension $X$ to $n_a$ copies of $A$ and $n_b$ copies of $B$, there exists a probability measure $\mu$ such that
\begin{equation}\label{ann-eq:flags}
 \err\le \frac{C_{d_A,d_B}}{n_a^2n_b^2}\max_{(i,j)\in\mathcal F_{d_A,d_B}} n_a^i n_b^j.
\end{equation}
In particular, for $n_a=n_b=n$,
\[
 \err\le \frac{C_{d_A,d_B}}{n^{4-f}}.
\]
Both bounds are optimal. They hold already under the single balanced PPT constraint of Corollary~\ref{ann-cor:balanced}.
\end{anntheorem}
Equivalently, the worst-case trace-norm distance to separability for $n$ copies of each subsystem satisfies
\[
 \Delta(\Ext^{\ppt}_{n,n})=\Theta\bigl(n^{-(4-f)}\bigr).
\]
The factor $1/(n_a^2n_b^2)$ in~\eqref{ann-eq:flags} is the Bose-symmetric rate of Theorem~\ref{ann-thm:bose}. A flag on Alice's side multiplies this rate by $n_a$, and a flag on Bob's side multiplies it by $n_b$. Maximizing over the admissible choices of flags gives the optimal convergence rate for permutation-invariant PPT extensions. Table~\ref{ann-tab:dim} lists the rates for all local dimensions admitting PPT entanglement.
\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Worst-case trace-norm distance to separability for permutation-invariant PPT extensions at fixed local dimensions. Exchanging the parties exchanges the two one-sided columns. The $O(n^{-1})$ upper bounds for one-sided extensions hold already without PPT~\cite{ann-CKMR}; the matching lower bounds adapt the flag construction of~\cite{ann-SO}.}\label{ann-tab:dim}
\centering\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Local dimensions & Extend $A$ only & Extend $B$ only & Extend both\\
$(d_A,d_B)$ & $(n,1)$ & $(1,n)$ & $(n,n)$\\
\midrule
$2\times4$ & $\Theta(n^{-2})$ & $\Theta(n^{-2})$ & $\Theta(n^{-4})$\\
$3\times3$ & $\Theta(n^{-2})$ & $\Theta(n^{-2})$ & $\Theta(n^{-4})$\\
$2\times d_B$, $d_B\ge5$ & $\Theta(n^{-2})$ & $\Theta(n^{-1})$ & $\Theta(n^{-3})$\\
$3\times4$ & $\Theta(n^{-1})$ & $\Theta(n^{-1})$ & $\Theta(n^{-3})$\\
$3\times d_B$, $d_B\ge5$ & $\Theta(n^{-1})$ & $\Theta(n^{-1})$ & $\Theta(n^{-2})$\\
$d_A,d_B\ge4$ & $\Theta(n^{-1})$ & $\Theta(n^{-1})$ & $\Theta(n^{-2})$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\Needspace{3\baselineskip}In $3\times4$, Alice can reserve a flag and leave a $2\times4$ system, or Bob can reserve one and leave a $3\times3$ system. Reserving both flags leaves $2\times3$, where every PPT state is separable. Thus each one-sided error is of order $1/n$, yet the two-sided error decays as $1/n^3$, strictly faster than the product of the one-sided errors. For $n_a\le n_b$, the optimal rate is $1/(n_a^2n_b)$. Section~\ref{ann-sec:dimsketch} explains why the flag construction gives the optimal rate. See also \full{thm:classification}{Theorem~\ref*{thm:classification}} of~\cite{ann-full}.

\lead{A reference system of arbitrary dimension}
For a permutation-invariant extension to $n$ copies of $B$, suppose $\Pdim(d_A,d_B-1)$ fails. Under the balanced PPT constraint the error is at most $C_{d_B}/n^2$, where the constant is independent of the dimension of the reference system $A$. In particular, this holds for a qubit $B$ and arbitrary $A$. See \full{thm:qudit-perm}{Theorem~\ref*{thm:qudit-perm}} of~\cite{ann-full}. Without PPT constraints, Li et al.~\cite{ann-Li} showed that a state with a qubit $B$ has a permutation-invariant extension to $n$ copies of $B$ if and only if it has a Bose-symmetric one.

\subsection{Unequal extension sizes}
Suppose $n_a\le n_b$. Without PPT, the rate in~\eqref{ann-eq:no} depends only on $n_b$. With PPT, the dependence on the smaller extension size is linear in $1/n_a$ under permutation invariance and quadratic in $1/n_a$ under Bose symmetry, for $d_A,d_B\ge4$. For example, take $n_a=\lfloor n^\alpha\rfloor$ and $n_b=n$ with $0\le\alpha\le1$. Then
\begin{equation}\label{ann-eq:interpolate}
\begin{aligned}
 \Delta(\Ext_{n_a,n_b})&=\Theta(n^{-1}), & \Delta(\BExt_{n_a,n_b})&=\Theta(n^{-1}),\\
 \Delta(\Ext^{\ppt}_{n_a,n_b})&=\Theta(n^{-(1+\alpha)}), & \Delta(\BExt^{\ppt}_{n_a,n_b})&=\Theta(n^{-(2+2\alpha)}).
\end{aligned}
\end{equation}
In particular, $\lfloor\sqrt n\rfloor$ copies of $A$ and $n$ copies of $B$ give errors of order $n^{-3/2}$ and $n^{-3}$ in the two PPT tests. These intermediate rates do not follow from the bounds for one-sided extensions and for $n_a=n_b$.

\subsection{A single balanced PPT constraint}
For a permutation-invariant extension, positivity of $X^{T_S}$ depends only on how many copies of each subsystem lie in $S$, and $S$ can be replaced by its complement. This leaves about $(n_a+1)(n_b+1)/2$ distinct PPT constraints. A single one suffices for all three theorems.

\begin{anncorollary}[Balanced PPT constraint]\label{ann-cor:balanced}
The upper bounds in Theorems~\ref{ann-thm:bose}--\ref{ann-thm:dim} hold, up to dimension-dependent constants, under the single constraint
\begin{equation}\label{ann-eq:balanced}
 X^{T_S}\succeq0,\qquad
 S=\{A_1,\ldots,A_{\lfloor n_a/2\rfloor}\}
 \cup\{B_1,\ldots,B_{\lfloor n_b/2\rfloor}\}.
\end{equation}
The matching lower bounds hold even with PPT across all bipartitions.
\end{anncorollary}
For $n_a=1$ the set $S$ contains $\lfloor n_b/2\rfloor$ copies of $B$. For one-sided Bose-symmetric extensions, the bound of~\cite{ann-NOP} already uses only this constraint. Equality of the rates does not imply equality of the sets of marginals at a fixed level. See \full{prop:reduction}{Proposition~\ref*{prop:reduction}} of~\cite{ann-full} for the reduction to a smaller extension used in the proof.

\section{Relation to previous work}\label{ann-sec:prior}
This section separates what was known, what follows from earlier work with additional arguments, and what is new. Table~\ref{ann-tab:comparison} summarizes the comparison for $d_A,d_B\ge4$. A finite de Finetti theorem often gives an explicit separable approximation. Its trace-norm error is an upper bound on the distance to separability. To prove optimality one must exhibit, at each level, an extension whose marginal is at least the claimed distance from \emph{every} separable state.

\subsection{Symmetric extensions without PPT constraints}
Christandl, K\"onig, Mitchison and Renner~\cite[Theorem~II.7$'$]{ann-CKMR} proved a finite quantum de Finetti theorem with a reference system. For $\Ext_{1,n}$ it bounds the trace-norm error by $4d_B^2/n$. For $\BExt_{1,n}$, Navascu\'es, Owari and Plenio~\cite[Corollary~5, Eq.~(16)]{ann-NOP} give the bound $2(d_B-1)/(n+d_B-1)$. For $n_a\le n_b$, apply the one-sided bound on $B$ with $A_1$ as reference. Exchanging the parties for $n_a>n_b$ gives the upper bound in Proposition~\ref{ann-prop:baseline}. Jeronimo, Wu and Xu~\cite[Theorem~1.4 and Corollary~1.5]{ann-JWX} directly treat two-sided extensions. With $d=\min\{d_A,d_B\}$, their upper bounds in our normalization are
\[
 \Delta(\BExt_{n_a,n_b})\le\sqrt{\frac{d-1}{n_an_b}},
 \qquad
 \Delta(\Ext_{n_a,n_b})\le\sqrt{\frac{d^2-1}{n_an_b}}.
\]
For $n_a=n_b$ and $d_A=d_B$, Jeronimo, Wu and Xu~\cite[p.~6]{ann-JWX} also note that the Bose-symmetric bound is optimal up to constants. For $n_a\ll n_b$ at fixed dimensions the one-sided bound on $B$ is stronger. When $d=2$, combining the Bose-symmetric bound with the qubit extension theorem of Li et al.~\cite[Theorem~2]{ann-Li} and the random purification channel~\cite{ann-TWZ,ann-GML} applied to the other subsystem gives $1/\sqrt{n_an_b}$ under permutation invariance~\cite[Proposition~2.2]{ann-full}. For $n_a=n_b=n$ this is the upper bound in the exact value $1/n$ stated after Proposition~\ref{ann-prop:baseline}.

Johnson and Viola~\cite[Theorem~III.8]{ann-JV} determined the one-sided extendibility threshold for isotropic states. Jakab, Solymos and Zimbor\'as~\cite[Eqs.~(17)--(18)]{ann-JSZ} obtained the two-sided threshold. Evaluating the overlap with a maximally entangled state in their Bose-symmetric construction gives the lower bound in Proposition~\ref{ann-prop:baseline}. Navascu\'es, Owari and Plenio~\cite[Eqs.~(30)--(31)]{ann-NOP} already showed, with a Dicke state, that the $1/n$ scaling of their bound on the robustness of entanglement cannot be improved. The same state gives the correct order in trace norm after regrouping the qubits and testing the two-qubit marginal.

\subsection{Symmetric extensions with PPT constraints}
DPS~\cite{ann-DPS02,ann-DPS04} already considered PPT constraints and support on the symmetric subspace. For one-sided Bose-symmetric extensions with PPT constraints, Navascu\'es, Owari and Plenio proved the following trace-norm estimate for $n\ge2$
\[
 \dist_1(\rho_{AB},\Sep)\le g_n,
 \qquad g_n\sim \frac{2j_{d_B-2,1}^2}{n^2},
\]
where $j_{\nu,1}$ is the first positive zero of the Bessel function $J_\nu$~\cite[Corollary~5, Eqs.~(11) and~(19)]{ann-NOP}. Their result uses only the balanced PPT constraint. In their qubit state-estimation example, the upper bounds from the PPT hierarchy are exact from the second level~\cite[Sec.~V.A, Fig.~1]{ann-NOP}.

For block-positive observables, Fang and Fawzi~\cite[Theorem~15]{ann-FF} bound the support function of the one-sided Bose-symmetric PPT hierarchy multiplicatively. Shifting a Hermitian contraction $H$ to $I+H$ and using~\eqref{ann-eq:gap} gives an additive error bound of $O(d_B^2/n^2)$ for $n\ge C'd_B$. Their lower bound~\cite[Theorem~10]{ann-FF} concerns a parameter of the approximation kernel. It leaves open the trace-norm distance to separability. Fawzi's nonrepresentability theorem~\cite{ann-Fawzi} rules out exactness at a finite level whenever PPT entanglement exists. Harrow, Natarajan and Wu~\cite{ann-HNW} gave the first quantitative limits on the convergence of the hierarchy with PPT constraints: constant accuracy requires a number of levels that grows at least like $\log d$, up to lower-order factors, in the local dimension $d$. Gharibian, Hecht and Rudolph~\cite{ann-GHR} strengthened the corresponding lower bounds on the size of general semidefinite programs. At fixed local dimensions, a quantitative lower bound is needed to determine how fast the error tends to zero.

Under permutation invariance, the orthogonal flag construction of Strelchuk and Oppenheim~\cite{ann-SO} gives lower bounds. They place one subsystem of a PPT entangled pair uniformly among the copies~\cite[Eqs.~(2) and~(4)]{ann-SO}. For a related family they give a trace-norm lower bound of order $1/n$ for PPT states with an $n$-fold permutation-invariant extension~\cite[Lemmas~2 and~3]{ann-SO}. Sections~\ref{ann-sec:flags} and~\ref{ann-sec:dimsketch} explain how to use flags on one or both sides so that the extension itself is PPT across all bipartitions.

\subsection{Polynomial optimization and unequal extension sizes}\label{ann-sec:sos}
DPS~\cite{ann-DPS04} related PPT extensions to sums of squares. Fang and Fawzi~\cite[Theorem~12]{ann-FF} established this duality for one-sided extensions. Gribling, Laurent and Steenkamp~\cite[Section~5.4]{ann-GLS} proved the one-sided moment characterization and noted that it extends to two-sided extensions with unequal numbers of copies. Doherty and Wehner~\cite{ann-DW} obtained a convergence rate $1/\ell$ for sums of squares of degree $\ell$ on the sphere from a real de Finetti theorem, which Fang and Fawzi~\cite{ann-FF} improved to $1/\ell^2$. On a product of two spheres, Magron~\cite[Theorem~3]{ann-Magron} proved a rate $1/t^2$ in a single total order $t$. We determine the optimal uniform additive error with separate degree bounds.

Zhao and Gan~\cite[Theorems~10.9 and~10.10]{ann-ZG} proved that trigonometric sum-of-squares certificates on the full torus require degree of order $\delta^{-1/4}$ at positivity margin $\delta$, and that this order is sharp. Our proof of Theorem~\ref{ann-thm:bose} adapts both parts of their argument to separate degree bounds on a product of spheres (Section~\ref{ann-sec:bsketch}). We also improve the constant in their Lemma~10.6 from $6000N^6$ to $48N+1$ for $N$ real variables. All constants in our upper bound are explicit and polynomial in the local dimensions, with $C_{d_A,d_B}=O((d_A+d_B)d_A^2d_B^2)$ in Theorem~\ref{ann-thm:bose}; the constant in their Theorem~10.9 is not made explicit.

For a Hermitian observable $H$, the support function $h_{\Sep}(H)$ is the maximum of $p_H(u,v)=\langle u\otimes v,H(u\otimes v)\rangle$ over unit vectors $u,v$. On this product of unit spheres, let $\Sigma_{n_a,n_b}$ consist of sums of squares of real polynomials in the real and imaginary coordinates of $u,v$. Before squaring, each polynomial is homogeneous of degree $n_a$ in the coordinates of $u$ and degree $n_b$ in those of $v$.

\begin{anncorollary}[Optimal additive error for sums of squares]\label{ann-cor:sos}
For every Hermitian $H$,
\[
 h_{\BExt^{\ppt}_{n_a,n_b}}(H)=\min\{t:t-p_H\in\Sigma_{n_a,n_b}\}.
\]
The least $\varepsilon\ge0$ for which $h_{\Sep}(H)+\varepsilon-p_H\in\Sigma_{n_a,n_b}$ for every Hermitian contraction $H$ equals $\Delta(\BExt^{\ppt}_{n_a,n_b})$. It has order $(n_an_b)^{-2}$ whenever PPT entanglement is possible and is zero otherwise.
\end{anncorollary}

The identity uses PPT across all bipartitions. See \full{cor:sos}{Corollary~\ref*{cor:sos}} of~\cite{ann-full}. Blomenhofer et al.~\cite[Theorems~2.10 and~2.17]{ann-Blom} give bounds on the hypercube in terms of \emph{total} degree. Their Theorem~2.19 extends the rate $k^{-4}$, with constants depending on the polynomial, to Archimedean sets satisfying a constraint qualification, including the unit sphere. Such constants do not bound the trace-norm distance, which requires uniformity over all Hermitian contractions. Restricting the hypercube certificate to the spheres, embedding the Choi--Lam quartic~\cite{ann-CL} in an entanglement witness and using the one-sided estimate~\cite{ann-NOP} give, for $n_a\le n_b$ and $d_A,d_B\ge4$,
\begin{equation}\label{ann-eq:cube}
 \frac{c_{d_A,d_B}}{n_b^4}\ \le\ \Delta(\BExt^{\ppt}_{n_a,n_b})\ \le\
 C_{d_A,d_B}\min\left\{\frac1{n_a^4},\frac1{n_b^2}\right\}.
\end{equation}
For comparable $n_a,n_b$ the bounds in~\eqref{ann-eq:cube} agree up to constants. For $n_a=\lfloor\sqrt{n_b}\rfloor$ they leave a gap between $n_b^{-4}$ and $n_b^{-2}$, while Theorem~\ref{ann-thm:bose} gives order $n_b^{-3}$. An additional Chebyshev rescaling gives the sharp lower bound $c_{d_A,d_B}/(n_an_b)^2$ in these dimensions (\full{app:restrict}{Appendices~\ref*{app:restrict}--\ref*{app:weighted}} of~\cite{ann-full}). Theorem~\ref{ann-thm:bose} gives both bounds, including in $3\times3$ and $2\times4$. Thus, for $d_A,d_B\ge4$, the lower bound and the rate for comparable extension sizes follow from earlier work with additional arguments. The new content of Theorem~\ref{ann-thm:bose} is the upper bound for unequal extension sizes and both bounds in the remaining dimensions, including $3\times3$ and $2\times4$.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Bounds stated in earlier work and the additional arguments in~\cite{ann-full} for $d_A,d_B\ge4$, $n_a\le n_b$. All rows except the first impose PPT across every bipartition.}\label{ann-tab:comparison}
\small\renewcommand{\arraystretch}{1.30}\setlength{\tabcolsep}{6.5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.167\linewidth}YY>{\raggedright\arraybackslash}p{.157\linewidth}@{}}
\toprule
Setting & Previously known bounds & Additional arguments & Optimal rate\\
\midrule
No PPT, either symmetry
& $O(n^{-1})$ for $(1,n)$~\cite{ann-CKMR,ann-NOP}. For Bose symmetry, $\Theta(n^{-1})$ at $(n,n)$ if $d_A=d_B$~\cite{ann-JWX}.
& Apply the one-sided bound on $B$ and use the isotropic states of~\cite{ann-JSZ}.
& $\Theta(n_b^{-1})$ \newline Prop.~\ref{ann-prop:baseline}\\
\addlinespace[.8em]
Bose symmetry \newline $(1,n)$
& $O(n^{-2})$ in trace norm~\cite{ann-NOP}
& Chebyshev rescaling in \full{app:weighted}{App.~\ref*{app:weighted}} of~\cite{ann-full} gives $\Omega(n^{-2})$.
& $\Theta(n^{-2})$ \newline Thm.~\ref{ann-thm:bose}\\
\addlinespace[.8em]
Bose symmetry \newline $(n,n)$
& $O(n^{-4})$ and $\Omega(n^{-4})$ on the hypercube~\cite{ann-Blom} and on the torus~\cite{ann-ZG}
& Restrict to spheres and embed the quartic in an entanglement witness.
& $\Theta(n^{-4})$ \newline Thm.~\ref{ann-thm:bose}\\
\addlinespace[.8em]
Bose symmetry \newline $(n_a,n_b)$
& One-sided and total-degree bounds~\cite{ann-NOP,ann-Blom}
& Rescaling gives the lower bound. Localization gives the upper bound.
& $\Theta((n_an_b)^{-2})$ \newline Thm.~\ref{ann-thm:bose}\\
\addlinespace[.8em]
Permutation invariance \newline $(1,n)$
& $O(n^{-1})$ without PPT~\cite{ann-CKMR}. $\Omega(n^{-1})$ for PPT states with $n$-fold extensions~\cite{ann-SO}.
& Adapting the flag construction of~\cite{ann-SO} keeps the extension PPT across all bipartitions.
& $\Theta(n^{-1})$ \newline Thm.~\ref{ann-thm:perm}\\
\addlinespace[.8em]
Permutation invariance \newline $(n_a,n_b)$
& $O(n_b^{-1})$~\cite{ann-CKMR} and $O((n_an_b)^{-1/2})$~\cite{ann-JWX} without PPT
& The upper bound is new (Section~\ref{ann-sec:flags}). Flags on both sides give $\Omega((n_an_b)^{-1})$.
& $\Theta((n_an_b)^{-1})$ \newline Thm.~\ref{ann-thm:perm}\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}
Table~\ref{ann-tab:comparison} is restricted to $d_A,d_B\ge4$. For the low-dimensional rates of Theorem~\ref{ann-thm:dim} we know of no earlier bounds beyond those above.

\section{Proof sketches}\label{ann-sec:sketch}
By~\eqref{ann-eq:gap}, to bound the de Finetti error by $\varepsilon$ it suffices to show that $\Tr(W\rho_{AB})\ge-\varepsilon$ for every $W=h_{\Sep}(H)I-H$ with $H$ a Hermitian contraction. Each such $W$ is \emph{block positive}, meaning that
\[
 p_W(u,v)=\langle u\otimes v,W(u\otimes v)\rangle\ge0
 \qquad(u\in A,\ v\in B).
\]
All three upper bounds expand $p_W$ around a product vector. The expansion has degree at most four. Nonnegativity on product vectors relates the cubic terms, which can have either sign, to the quadratic and quartic terms. The PPT constraints allow us to exploit these relations when evaluating the expansion on an extended quantum state.

The symmetry determines how accurately we can localize around a product vector. Under Bose symmetry, PPT allows us to localize each vector to an angle of order $1/n$, leading to an error of order $1/(n_a^2n_b^2)$ (Section~\ref{ann-sec:bsketch}). Under permutation invariance, we select reference vectors such that a retained copy lies outside its reference direction with probability $O(1/n)$ on average. This gives an upper bound of order $1/(n_an_b)$ (Section~\ref{ann-sec:flags}). In low dimensions the two parties cannot always realize their worst one-sided rates simultaneously. Determining which combinations are possible leads to Theorem~\ref{ann-thm:dim} (Section~\ref{ann-sec:dimsketch}). Throughout the sketches we assume PPT across every bipartition. \full{prop:reduction}{Proposition~\ref*{prop:reduction}} of~\cite{ann-full} reduces the balanced constraint to this case up to constant factors in the extension sizes.

\subsection{Bose-symmetric PPT extensions}\label{ann-sec:bsketch}
\lead{Moments and positivity on squares}
If $X$ is a mixture of projectors onto $u^{\otimes n_a}\otimes v^{\otimes n_b}$, the entries of its marginals are moments of the coordinates of $u,v$ and their complex conjugates. For a general Bose-symmetric $X$, we can still use these entries to define a linear functional $L_X$ on polynomials in the same commuting variables, adapting the moment construction of Gribling, Laurent and Steenkamp~\cite[Section~5.4]{ann-GLS}. For example,
\[
 L_X(u_i\bar u_j v_k\bar v_l)=\bra{ik}\rho_{AB}\ket{jl},
 \qquad L_X(p_W)=\Tr(W\rho_{AB}).
\]
We set a moment to zero if, for either party, the degrees in the coordinates and their conjugates differ. Partial traces impose the unit sphere constraints $\norm u^2=\norm v^2=1$ on the moments. A probability measure representing all these moments need not exist. What the PPT extension does provide is positivity on squares,
\[
 L_X(|q|^2)\ge0\qquad(\deg_u q\le n_a,\ \deg_v q\le n_b),
\]
where each degree counts coordinates and their conjugates together.

For a holomorphic polynomial $q$ homogeneous in each party's coordinates, $L_X(|q|^2)$ is a quadratic form in a marginal of $X$. Conjugating some of the tensor factors amounts to transposing the corresponding copies of that marginal. For general $q$, group the monomials by the difference between their degrees in the coordinates and their conjugates for each party. Cross terms between groups vanish. Within a group, multiplication by powers of $\norm u^2$ and $\norm v^2$ equalizes the degrees without changing the moments. Each group thus gives a quadratic form in a positive partial transpose. The difficulty is that $p_W$, although nonnegative on all product vectors, need not be a sum of such squares. We overcome this difficulty by localizing around product vectors.

\lead{Localization}
We adapt the localization argument of Zhao and Gan~\cite[Section~10.4]{ann-ZG} to a product of two unit spheres. For $n\ge2$ choose a kernel $K_n(u,x)=g_n(\operatorname{Re}\langle x,u\rangle)^2$, where $g_n$ is a real polynomial of degree at most $n-2$. For each unit vector $u$, integration over the centers $x$ with respect to the uniform probability measure gives
\[
 \int K_n(u,x)\,\de x=1,\qquad
 \int K_n(u,x)\norm{u-x}^4\,\de x=O_d(n^{-4}).
\]
The coherent-state kernels $|\langle x,u\rangle|^{2n}$ of standard de Finetti theorems~\cite{ann-CKMR} are squared moduli of holomorphic polynomials and have angular width of order $1/\sqrt n$ in projective space. Positivity on squares involving both coordinates and their conjugates allows us to use the narrower kernels above. Suppose $2\le n_a\le n_b$. For fixed centers $x,y$ define the localized functional
\[
 L_{x,y}(f)=L_X\bigl(K_{n_a}(u,x)K_{n_b}(v,y)f(u,v)\bigr).
\]
The choice of degrees leaves room to multiply the kernel factors $g_{n_a}g_{n_b}$ by a quadratic polynomial $q$ before squaring. Thus $L_{x,y}(|q|^2)\ge0$.

For $0<\lambda\le1$ write $t=(t_A,t_B)=(\lambda(u-x),v-y)$ and expand about $(\lambda x,y)$,
\[
 \lambda^2 p_W(u,v)=p_W(\lambda u,v)=J(t)+p_W(t_A,t_B),
\]
where $J$ contains the terms through degree three. Block positivity and $\norm W_{\op}\le2$ give $J(t)\ge-p_W(t_A,t_B)\ge-\tfrac12\norm t^4$. A sharper form of~\cite[Lemma~10.6]{ann-ZG} shows that $J(t)+C\norm t^4$ is a sum of squares of quadratic polynomials. We must also control the quartic remainder under $L_{x,y}$. Its pointwise nonnegativity alone is insufficient. Since $W+2I\succeq0$,
\[
 p_W(t_A,t_B)+\tfrac12\norm t^4
 =p_{W+2I}(t_A,t_B)+\tfrac12\bigl(\norm{t_A}^2-\norm{t_B}^2\bigr)^2
\]
is again a sum of squares. Together these two certificates give $L_{x,y}(\lambda^2p_W)\ge-C' L_{x,y}(\norm t^4)$.

\lead{Why the one-sided rates multiply}
By normalization of the kernels and the sphere constraints, averaging $L_{x,y}$ over the centers recovers $L_X$ on the polynomials under consideration. The fourth moments give the key estimate
\begin{equation}\label{ann-eq:scale}
 \lambda^2\Tr(W\rho_{AB})\ \ge\
 -C_{d_A,d_B}\left(\frac{\lambda^4}{n_a^4}+\frac1{n_b^4}\right).
\end{equation}
At $\lambda=1$ this gives only $O(n_a^{-4})$ for $n_a\le n_b$. Choosing $\lambda=n_a/n_b$ makes both terms on the right of order $n_b^{-4}$. Dividing by $\lambda^2$ introduces a factor of $(n_b/n_a)^2$, giving the bound $O(1/(n_a^2n_b^2))$. The case $n_a=1$, $n_b\ge2$ is the one-sided bound~\cite[Eq.~(19)]{ann-NOP}, and for $n_a=n_b=1$ the bound is trivial. See \full{sec:bose-upper}{Section~\ref*{sec:bose-upper}} of~\cite{ann-full}.

\lead{Matching lower bounds}
The lower bound exploits the converse relationship between PPT extensions and sums of squares. Suppose $V$ is block positive and $p_V+\delta\notin\Sigma_{n_a,n_b}$ for some $\delta>0$, with $\Sigma_{n_a,n_b}$ as in Section~\ref{ann-sec:sos}. Applying Corollary~\ref{ann-cor:sos} to $-V$ gives a Bose-symmetric PPT extension whose marginal satisfies $\Tr(V\rho_{AB})<-\delta$. Since $\Tr(V\sigma)\ge0$ for every separable state $\sigma$, trace-norm duality gives
\[
 \dist_1(\rho_{AB},\Sep)\ge\frac{\delta}{\norm V_{\op}} .
\]
We therefore seek operators $V$ of norm $O(n_a^2n_b^2)$ for which a fixed $\delta>0$ works.

The starting points are the Choi witness in $3\times3$ and the Ha--Kye witness in $4\times2$~\cite{ann-Choi,ann-HaKye,ann-Fawzi}. Up to exchanging the parties, every bipartite space admitting PPT entanglement contains one of these two spaces. For either witness $W$, choose suitable unit vectors $e_A,e_B$ and consider
\[
 f(x,y)=p_W(e_A+x,e_B+y),
 \qquad x\perp e_A,\quad y\perp e_B .
\]
By Fawzi's analysis~\cite{ann-Fawzi}, $f$ cannot be written as a sum of squares of real polynomials that are affine in each variable separately.

How can this obstruction exclude certificates of arbitrarily high degrees? We magnify a neighborhood on which the polynomial factors of a hypothetical certificate admit accurate affine approximations. With $P_A=\proj{e_A}$ and $P_B=\proj{e_B}$, define
\[
 D_A=P_A+\frac{n_a}{\eta}(I-P_A),\qquad
 D_B=P_B+\frac{n_b}{\eta}(I-P_B)
\]
for a small fixed $\eta>0$, and set $V=(D_A\otimes D_B)W(D_A\otimes D_B)$. The filters magnify neighborhoods of radii $\eta/n_a$ and $\eta/n_b$ to constant size. For instance, $D_A(e_A+(\eta/n_a)x)=e_A+x$.

Suppose $p_V+\delta=\sum_h q_h^2$ is a certificate on the product of spheres, with $0<\delta\le1$. The certificate itself bounds the vector $q=(q_h)_h$ of polynomial factors,
\[
 \norm{q(u,v)}\le(\norm W_{\op}+1)^{1/2}\norm{D_Au}\norm{D_Bv}.
\]
Restrict each variable to circles through its reference vector. A Bernstein estimate using this bound controls the error of the first-order approximation in each variable. On rescaling the two neighborhoods and accounting for normalization, the resulting approximation to $q$ is affine in each variable separately. Its error on a fixed finite set of interpolation points is $O(\eta)$, uniformly in the extension sizes and the number of squares. Squaring and summing would therefore approximate $f$ on this set with error $O(\eta+\delta)$. We choose the points to determine every polynomial of degree at most two in each variable. Agreement on these points would then imply a polynomial identity, which Fawzi's obstruction excludes. Since the cone of sums of squares of separately affine polynomials on this set is closed, its distance from $f$ is strictly positive. Choosing $\eta$ and $\delta$ sufficiently small gives a contradiction. Finally, $\norm V_{\op}\le\norm{D_A}_{\op}^2\norm{D_B}_{\op}^2\norm W_{\op}=O(n_a^2n_b^2)$, giving the desired lower bound.

This adapts the localization argument of Zhao and Gan~\cite[Theorem~10.10]{ann-ZG} to separate degree bounds. The choice of filters draws on the rescaling arguments in~\cite{ann-Reznick,ann-DPS04}. See \full{prop:grid}{Proposition~\ref*{prop:grid}} and \full{app:lower-filter}{Section~\ref*{app:lower-filter}} of~\cite{ann-full}. Explicit alternative constructions appear in \full{sup:interpolation}{Sections~\ref*{sup:interpolation}--\ref*{sup:explicit}}.

\Needspace{12\baselineskip}\subsection{Permutation-invariant PPT extensions}\label{ann-sec:flags}
\lead{The lower bound from orthogonal flags}
Fix a PPT entangled state $\tau$ on $\C^3\otimes\C^3$. For $d_A,d_B\ge4$, each party can reserve a unit vector orthogonal to its qutrit subspace as a flag. Adapting Strelchuk and Oppenheim~\cite[Eqs.~(2) and~(16)]{ann-SO}, choose $i,j$ uniformly and independently, put $\tau$ on $A_iB_j$ and prepare the other copies in their flag states. The mixture is permutation invariant and PPT across every bipartition. It generally has support outside the symmetric subspaces. The probability that $\tau$ occupies $A_1B_1$ is $1/(n_an_b)$. Since each party can distinguish the flag from the qutrit subspace, the identity in \full{sec:flags}{Section~\ref*{sec:flags}} of~\cite{ann-full} gives
\[
 \dist_1(\rho_{AB},\Sep)=\frac{1}{n_an_b}\,\dist_1(\tau,\Sep).
\]

\lead{The idea of the upper bound}
For a general extension we use local measurements to select reference vectors $e_A,e_B$ that play the role of flags. We call a copy \emph{excited} if it is found in the orthogonal complement of its reference vector. As above, the probability that both retained copies are excited will be small. The difficulty lies in the coherences between the reference vectors and the excitations. For example, the two-qutrit extension in \full{sec:two-qutrit-lower}{Section~\ref*{sec:two-qutrit-lower}} of~\cite{ann-full} is PPT across the Alice--Bob bipartition and has at most one excitation per party. With $n$ copies each, the joint excitation probability is $O(n^{-2})$, yet the marginal has distance of order $1/n$ from separability. We use the additional PPT constraints within Alice's copies to control the coherences.

\lead{From PPT to transposition invariance}
Following Huber et al.~\cite{ann-Huber}, apply to each copy of $A$ the map
\[
 \mathcal R(Z)=\tfrac12\bigl(J_+ZJ_+^\dagger+J_-Z^{\T}J_-^\dagger\bigr),
 \qquad J_\pm u=(1,\pm i)^{\T}\otimes u/\sqrt2 .
\]
Transposition exchanges the two terms and hence fixes their sum. Although $\mathcal R$ is not completely positive, applying it to all $n_a$ copies gives a mixture of isometric images of partial transposes of $X$, all positive by PPT. This makes the state invariant under transposition on each of Alice's copies at the cost of doubling her local dimension. Projecting one retained copy onto the range of $J_+$ recovers the original marginal with probability $1/2$.

Purification is a familiar route from permutation invariance to Bose symmetry~\cite{ann-CKMR}. Each party applies the random purification channel~\cite{ann-TWZ,ann-GML} to obtain Bose symmetry on enlarged copies. The purified state can lose PPT across bipartitions separating copies of the same party, so Theorem~\ref{ann-thm:bose} does not apply directly. Each party performs a covariant measurement on about half of its enlarged copies. Bob uses the outcome vector as his reference. On Alice's side the conditional one-copy marginal after discarding the purifying system is real. We choose a real purification of this marginal as her reference vector. Uhlmann's theorem allows us to align the outcome vector with it by a unitary on the purifying system, controlling the loss in overlap. Averaging Alice's instrument with its complex conjugate then ensures invariance under transposition of all her remaining copies together.

\lead{Bounding the number of excitations}
Let $m_A=\lceil n_a/2\rceil$ and $m_B=\lceil n_b/2\rceil$ be the numbers of remaining copies and let $N_A=\sum_{i=1}^{m_A}(I-\proj{e_A})_i$ count Alice's excitations. Define $N_B$ analogously. When $r$ copies of a Bose-symmetric state of local dimension $d$ are measured and $m$ copies retained, the covariant measurement outcome $u$ satisfies
\[
 \E\av{N_u}=m\frac{d-1}{r+d},\qquad
 \E\av{N_u(N_u-1)}=m(m-1)\frac{(d-1)d}{(r+d)(r+d+1)}.
\]
Measuring half the copies therefore keeps the second moment bounded. The modification of Alice's reference vector preserves this bound up to a constant. Writing $\omega$ for the joint outcome and brackets for expectation in the conditional state, we obtain $\E_\omega\av{N_A^2+N_B^2}_\omega\le C_{d_A,d_B}$. By symmetry, the individual and joint excitation probabilities of the retained copies are
\[
 \alpha_A=\frac{\av{N_A}_\omega}{m_A},\qquad
 \alpha_B=\frac{\av{N_B}_\omega}{m_B},\qquad
 \gamma=\frac{\av{N_AN_B}_\omega}{m_A m_B}.
\]

\Needspace{7\baselineskip}\lead{A local estimate for the distance to separability}
If the conditional marginal $\rho_\omega$ on $A_1B_1$ were block diagonal in the four local excitation sectors, only the doubly excited block could be entangled. In every other block one party occupies a fixed pure state. Even with coherences we obtain the same order of error. For the conditional states above and $M=m_A m_B$,
\begin{equation}\label{ann-eq:local}
 M\,\dist_1(\rho_\omega,\Sep)\le C_{d_A,d_B}D,\qquad
 D=1+m_A^2\alpha_A^2+m_B^2\alpha_B^2+M\gamma .
\end{equation}
To see why this suffices, observe that $m_i^2\alpha_i^2\le\av{N_i^2}_\omega$ for $i=A,B$ and $M\gamma\le\tfrac12\av{N_A^2+N_B^2}_\omega$, so $\E D=O(1)$. Averaging~\eqref{ann-eq:local}, tracing out the purifying systems and undoing the local embedding gives the desired $O(1/(n_an_b))$ bound. We sketch the proof of~\eqref{ann-eq:local} because the same estimate, with different scale parameters $m_A,m_B$, also yields the improved rates in low dimensions.

\lead{Controlling the coherences}
Choose unit vectors $u,v$ maximizing $\kappa=\langle u\otimes v,\rho_\omega(u\otimes v)\rangle$. Alice can choose $u$ real by transposition invariance. Averaging over a product basis bounds $\kappa$ below by the reciprocal of the enlarged joint dimension. By maximality, Alice's marginal dominates $\kappa\proj u$, so $1-|\langle e_A,u\rangle|^2\le\alpha_A/\kappa$, and similarly for Bob. Changing reference vectors thus increases $D$ by at most a dimension-dependent factor. Stationarity makes the matrix elements of $\rho_\omega$ between $u\otimes v$ and single excitations vanish, eliminating their contribution to the witness expectation.

For $W$ as above on the enlarged systems and $x\perp u$, $y\perp v$ with $x$ real, expand
\[
 M p_W\left(u+\frac{x}{\sqrt{m_A}},v+\frac{y}{\sqrt{m_B}}\right)
 =w+L_1+H_2+C_3+Q_4,
\]
in homogeneous terms of increasing degree. Using $|Q_4|\le2\norm x^2\norm y^2$ and nonnegativity along lines through the origin, we find that the corrected quadratic form $H_+=H_2+C\sqrt w(\norm x^2+\norm y^2)$ is positive semidefinite and that
\[
 |C_3(x,y)|\le C\,\norm x\norm y\sqrt{H_+(x,y)} .
\]
A factorization argument turns this bound into a pairing of linear and bilinear forms,
\[
 H_+=\sum_h|\ell_h|^2,\qquad
 C_3=2\operatorname{Re}\sum_h\overline{\ell_h}\,q_h,
\]
where the $\ell_h$ are linear forms and the $q_h$ are bilinear forms in the real coordinates with bounded coefficients.

For $m$ remaining copies, take a basis with the reference vector first and let $\Pi_{\rm sym}$ project onto the symmetric subspace. Represent the coordinates by lowering operators on the full tensor power,
\[
 a_i=\sqrt m\,(\ket0\bra i)_1\Pi_{\rm sym},\qquad
 a_i^\dagger a_j=\sum_{s=1}^m(\ket i\bra j)_s\Pi_{\rm sym}\qquad(i,j>0).
\]
Here $a_i$ encodes coherences with the reference vector. The second identity follows by permutation averaging and recovers matrix elements within the excitation subspace. The order of the operators matters. Transposition invariance allows us to replace a single Alice factor $a_i^\dagger$ by $a_i$ under the expectation, even in the presence of an operator on Bob's side. Products of two Alice factors already occur in the required order $a_i^\dagger a_j$. On Bob's side we represent $y$ by lowering operators and $\bar y$ by their adjoints, choosing the $\ell_h$ to involve $y$ but no $\bar y$. For the resulting operator representatives $L_h,Q_h$ of $\ell_h,q_h$, the quadratic and cubic pairings become expectations of $L_h^\dagger L_h$ and $L_h^\dagger Q_h$ in the same positive state.

Write $F=\sum_h\av{L_h^\dagger L_h}_\omega\ge0$. Since each term in $Q_h$ uses one factor from each party, the excitation bounds give $\sum_h\av{Q_h^\dagger Q_h}_\omega\le CD$. Cauchy--Schwarz bounds the cubic contribution by $C\sqrt{FD}$ in absolute value. The cost of correcting the quadratic part is $O(\sqrt{wD})$. The quartic term and the error in replacing the other party's reference projector by the identity in the local quadratic terms are both supported on double excitations, at cost $O(M\gamma)$. Altogether,
\[
 M\Tr(W\rho_\omega)\ge\kappa w+F-C\bigl(\sqrt{wD}+\sqrt{FD}+D\bigr)\ge-C'D.
\]
The last step absorbs the square-root terms into $\kappa w$ and $F$ using the lower bound on $\kappa$. This proves~\eqref{ann-eq:local}. See \full{eq:padded}{Eq.~(\ref*{eq:padded})}, \full{sec:cubic-factorization}{Section~\ref*{sec:cubic-factorization}} and Lemmas~\full{lem:bank}{\ref*{lem:bank}} and~\full{lem:two-local}{\ref*{lem:two-local}} of~\cite{ann-full}.

\Needspace{5\baselineskip}\subsection{Permutation-invariant PPT extensions in low dimensions}\label{ann-sec:dimsketch}
\lead{The lower bound}
Consider $3\times4$. Reserving a flag for Bob leaves $3\times3$, while reserving a flag for Alice leaves $2\times4$. Both admit PPT entanglement. Reserving flags for both parties leaves only $2\times3$, where every PPT state is separable. Take a $3\times3$ Bose-symmetric PPT extension on $A^{n_a}B$ attaining the lower bound of order $n_a^{-2}$ in Theorem~\ref{ann-thm:bose}. Place $B$ uniformly among Bob's $n_b$ copies and use orthogonal flags elsewhere. As in Section~\ref{ann-sec:flags}, this divides the error by $n_b$, giving order $1/(n_a^2n_b)$. A flag for Alice instead gives order $1/(n_an_b^2)$. In general, each admissible pair $(i,j)\in\mathcal F_{d_A,d_B}$ gives a lower bound of order $n_a^{i-2}n_b^{j-2}$. Maximizing over the admissible pairs gives the lower bound in~\eqref{ann-eq:flags}.

\lead{The upper bound}
The flag constructions suggest that a slower rate on one party requires the entanglement to fit into one fewer local dimension on that party. A decomposition of the partial trace $\mathcal T$ from $n$ copies of a $d$-dimensional system to one copy makes this intuition precise. For sufficiently large $n$ we write $\mathcal T=L+R$. The map $L$ gives the same one-sided approximation rate as for Bose-symmetric extensions. For a permutation-invariant PPT state $X$, possibly with a reference system, $L(X)$ is within $O_d(n^{-2})$ in trace norm of a separable positive operator of the same trace. The remainder $R$ is completely positive, vanishes on Bose-symmetric inputs and admits a Kraus representation in which each operator has rank at most $d-1$. Each Kraus term therefore leaves at most $d-1$ local dimensions, precisely the number left after reserving a flag.

The construction of $L$ uses two groups of copies to select a reference direction and four further groups to supply four conditional output copies concentrated around that direction. PPT ensures positivity of these conditional outputs. A Schur--Weyl analysis allows us to choose the weights of the different symmetry sectors so that subtracting $L$ from the partial trace leaves a completely positive remainder with the required rank bound. See \full{lem:group-general}{Lemma~\ref*{lem:group-general}} and \full{app:four}{Appendix~\ref*{app:four}} of~\cite{ann-full}.

\lead{Four terms}
Applying the decomposition on both sides gives
\[
 \mathcal T_A\mathcal T_B=L_A L_B+R_A L_B+L_A R_B+R_A R_B .
\]
Write $\chi_{ij}=1$ if $(i,j)\in\mathcal F_{d_A,d_B}$ and $\chi_{ij}=0$ otherwise. When $\chi_{11}=1$, Theorem~\ref{ann-thm:perm} already gives the optimal rate. Suppose therefore that $\chi_{11}=0$. Up to constants, the four terms admit separable approximations of the same trace with the following trace-norm errors.
\[
 \begin{array}{@{\hspace{.8em}}c@{\hspace{2em}}c@{\hspace{2em}}c@{\hspace{.8em}}}
 \toprule
     & L_B & R_B\\
 \midrule
 L_A & 1/(n_a^2n_b^2) & \chi_{01}/(n_a^2n_b)\\[2pt]
 R_A & \chi_{10}/(n_an_b^2) & 0\\
 \bottomrule
 \end{array}
\]
A zero entry means that the term is separable. Each Kraus contribution to $R_AR_B$ is PPT across $A:B$ and has local dimensions at most $d_A-1$ and $d_B-1$, where PPT implies separability because $\chi_{11}=0$. The same argument applies to a mixed term whose $\chi_{ij}$ vanishes, since applying $L$ on the other side preserves positivity under transposition of the reference system. In $3\times3$ and $2\times4$ all three terms involving $R$ are separable. In $3\times4$ both mixed terms remain, and in $2\times d_B$ with $d_B\ge5$ only $L_AR_B$ does.

\lead{The term $L_AL_B$}
To see why the one-sided rates multiply, we return to~\eqref{ann-eq:local}. In Section~\ref{ann-sec:flags}, $m_A,m_B$ counted the remaining copies. Here we retain just two of the four conditional output copies of $L$ on each side. The joint state is invariant under the swap of either pair and positive under simultaneous transposition of the second copy of each party. In this positive partial transpose, represent $x_i$ by $\sqrt{m_A}(\ket0\bra i)_1$ and $\bar x_i$ by $\sqrt{m_A}(\ket0\bra i)_2$, and similarly for Bob. Transposing back turns the second operator into an adjoint, and swap invariance identifies the one-copy marginals. This permits the same Cauchy--Schwarz argument with arbitrary scale parameters $m_A,m_B\ge1$.

For the reference directions selected by $L$, integration weighted by the output traces gives
\[
 \E\alpha_A^2=O(n_a^{-4}),\qquad \E\alpha_B^2=O(n_b^{-4}),\qquad
 \E\gamma=O(n_a^{-2}n_b^{-2}).
\]
The outcomes may be correlated. To bound $\E\gamma$, condition first on Bob's outcome and on an excitation of his retained copy. The joint PPT constraints ensure that Alice's input remains PPT. For an input of trace $s$, her contribution is $O(s/n_a^2)$ by Cauchy--Schwarz. The traces integrate to Bob's excitation weight, which is $O(n_b^{-2})$. We can therefore take $m_A=n_a^2$ and $m_B=n_b^2$ in~\eqref{ann-eq:local}. Again $\E D=O(1)$, giving an error of order $1/(n_a^2n_b^2)$. See Lemmas~\full{lem:two-local}{\ref*{lem:two-local}} and~\full{lem:localized-product}{\ref*{lem:localized-product}} of~\cite{ann-full}.

\lead{The mixed terms}
Suppose $\chi_{10}=1$, as in $3\times4$, where reducing Alice's dimension leaves $2\times4$. The rank bound alone no longer guarantees separability of $R_AL_B(X)$. We need a factor $1/n_a$ in addition to the factor $1/n_b^2$ supplied by Bob. A second representation of $R_A$ provides this factor. Within each Schur--Weyl sector, group the columns of the Young diagram by height. A group of $q$ columns of height $j$ gives a Bose-symmetric extension supported on $\Sym^q(\wedge^j A)$ and carries weight $O_{d_A}(q/n_a)$. We cannot assume PPT within this extension on Alice's side. We can, however, perform the covariant measurement of Section~\ref{ann-sec:flags} on Alice's columns and use the conditional outputs of $L_B$ on Bob's side. Positivity under transposition of Bob's second copy suffices for this mixed version of~\eqref{ann-eq:local}. The scales are $m_A=\lceil q/2\rceil$ and $m_B=n_b^2$. Tracing out all but one copy of $A$ in a retained column cannot increase the error. Multiplying by the weight gives
\[
 O\left(\frac q{n_a}\right)O\left(\frac1{q\,n_b^2}\right)
 =O\left(\frac1{n_an_b^2}\right).
\]
The dependence on the number of columns cancels. There are at most $d_A$ different column heights, and averaging over the Schur--Weyl sectors preserves the bound. The remaining contribution has trace $O(1/n_a)$, so Bob's one-sided estimate suffices for it.

Exchanging the parties gives $O(1/(n_a^2n_b))$ for $L_AR_B$. Summing the four bounds gives, up to constants, the largest product permitted by the flag constructions in~\eqref{ann-eq:flags}. For bounded extension size on one side, the corresponding one-sided bounds suffice. See \full{sec:combine-local}{Section~\ref*{sec:combine-local}} of~\cite{ann-full}.

\Needspace{5\baselineskip}\section{Further results and extensions}\label{ann-sec:extensions}
This section collects further results. They determine which PPT constraints are responsible for the improved rates (Section~\ref{ann-sec:cut}), treat marginals on several copies (Sections~\ref{ann-sec:larger} and~\ref{ann-sec:pair}) and more than two parties (Section~\ref{ann-sec:multi}), and extend the bounds to constrained de Finetti theorems (Section~\ref{ann-sec:constrained}).

\Needspace{5\baselineskip}\subsection{Which PPT constraints improve the convergence rate?}\label{ann-sec:cut}
For two qutrits with $n$ copies each and $n$ even, consider two PPT constraints, each involving $n$ transposed systems. Imposing PPT across $A^n:B^n$ gives a worst-case error of order $1/n$. Imposing PPT across a bipartition that separates half of each party's copies from the other half gives a worst-case error of order $1/n^4$. Both statements hold under either symmetry assumption.

For Bose-symmetric extensions we determine the optimal rate for every nontrivial bipartition. Impose a single PPT constraint on $s$ copies of $A$ and $t$ copies of $B$. Write $h_m(r)=\max\{1,\min\{r,m-r\}\}$, $h_A=h_{n_a}(s)$ and $h_B=h_{n_b}(t)$. Thus $h_A$ counts the copies of $A$ on the side of the bipartition containing fewer of them, with zero replaced by one, and similarly for $h_B$. Let $K_{s,t}$ be the set of $A_1B_1$ marginals of Bose-symmetric extensions satisfying this PPT constraint. If $\Pdim(d_A,d_B)$ fails, every nontrivial bipartition gives zero error. Suppose now that $\Pdim(d_A,d_B)$ holds. If the bipartition separates copies of at least one subsystem ($0<s<n_a$ or $0<t<n_b$), then
\begin{equation}\label{ann-eq:cut}
 \Delta(K_{s,t})=\Theta\left(\frac1{n_a\,h_A\,n_b\,h_B}\right).
\end{equation}
The constants are independent of $s,t$. For $n_a=n_b=n$, transposing $\lfloor n^\alpha\rfloor$ copies of each subsystem gives the rate $n^{-(2+2\alpha)}$ for each fixed $0\le\alpha<1$. The same lower bound holds even if one extension must satisfy \emph{all} PPT constraints $(s',t')$ with $h_{n_a}(s')\le h_A$ and $h_{n_b}(t')\le h_B$. For the bipartition $A^{n_a}:B^{n_b}$, the optimal rate under either symmetry assumption is $1/(n_an_b)$ if either party is a qubit and $1/\max\{n_a,n_b\}$ otherwise. See \full{thm:cut}{Theorem~\ref*{thm:cut}}, \full{thm:party}{Theorem~\ref*{thm:party}}, \full{prop:cut-lower}{Proposition~\ref*{prop:cut-lower}} and \full{thm:cut-family}{Theorem~\ref*{thm:cut-family}} of~\cite{ann-full}.
\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Two qutrits with $n$ copies each and Bose symmetry. Only the indicated PPT constraint is imposed. The first row gives the error without PPT.}\label{ann-tab:cuts}
\centering\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Transposed systems & $(s,t)$ & Worst-case error\\
\midrule
None & $(0,0)$ & $\Theta(n^{-1})$\\
All of Alice's copies & $(n,0)$ & $\Theta(n^{-1})$\\
One copy of each subsystem & $(1,1)$ & $\Theta(n^{-2})$\\
Half of Alice's copies & $(\lfloor n/2\rfloor,0)$ & $\Theta(n^{-3})$\\
Half of each party's copies & $(\lfloor n/2\rfloor,\lfloor n/2\rfloor)$ & $\Theta(n^{-4})$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
\lead{PPT constraints on copies of one subsystem}
Consider two tests that impose PPT constraints on Alice's copies alone. The first requires positivity under partial transposition on $\lfloor n_a/2\rfloor$ copies of $A$. The second requires it on every subset of Alice's copies, including the full set. Suppose $\Pdim(d_A,d_B)$ holds. For either test, let $K_A$ be the set of admissible $A_1B_1$ marginals under the indicated symmetry. Then
\begin{equation}\label{ann-eq:one-party}
 \Delta(K_A)\asymp
 \begin{cases}
  1/(n_a^2n_b) & \text{under Bose symmetry},\\
  1/(n_an_b) & \text{under permutation invariance if }\Pdim(d_A-1,d_B),\\
  1/(n_a^2n_b) & \text{under permutation invariance otherwise}.
 \end{cases}
\end{equation}
Under permutation invariance, the rate depends only on whether Alice can reserve a flag. For two qutrits and $n_a=n_b=n$, both tests give a worst-case error of order $n^{-3}$ under both symmetry assumptions. In $5\times4$ the optimal rate is $n^{-3}$ under Bose symmetry and $n^{-2}$ under permutation invariance. See \full{cor:asymmetric}{Corollary~\ref*{cor:asymmetric}} of~\cite{ann-full}.

\Needspace{3\baselineskip}\lead{PPT constraints on a bounded number of copies}
What if we impose PPT on every subset of at most $h$ of Alice's copies, with $h$ fixed as the extension sizes grow? Under Bose symmetry, the PPT constraint on a single copy gives a worst-case error of order $1/(n_an_b)$ by~\eqref{ann-eq:cut} when $n_a\ge2$ and $\Pdim(d_A,d_B)$ holds. Under permutation invariance, imposing all these constraints can leave the convergence rate unchanged.

\begin{annproposition}[PPT constraints on at most $h$ copies of one subsystem]\label{ann-prop:bounded}
For each fixed integer $h\ge1$ there are local dimensions $d_A,d_B=O(h^2)$ with the following property. Let $K_{\le h}$ be the set of $A_1B_1$ marginals of permutation-invariant extensions $X$ on $A^{n_a}\otimes B^{n_b}$ satisfying
\[
 X^{T_S}\succeq0\qquad\text{for every }S\subseteq\{A_1,\ldots,A_{n_a}\}
 \text{ with }|S|\le h .
\]
Then $\Delta(K_{\le h})=\Theta_h(1/\max\{n_a,n_b\})$ uniformly in $n_a,n_b\ge1$.
\end{annproposition}

For $h=1$, dimensions $5\times4$ suffice. Under permutation invariance with $n$ copies per party, imposing PPT on one copy of $A$ gives a worst-case error of order $1/n$. Imposing PPT on $\lfloor n/2\rfloor$ copies of $A$ improves the rate to $1/n^2$ by~\eqref{ann-eq:one-party}. For $h=\Omega(n_a)$, retaining $\min(n_a,2h)$ copies of $A$ and applying~\eqref{ann-eq:one-party} gives the same rate as imposing PPT on every subset of Alice's copies. At fixed dimensions the optimal rate remains open in general for $h\to\infty$ with $h=o(n_a)$. For two qutrits with $n_a=n_b=n$ and $h=\lfloor\sqrt n\rfloor$, for example, the lower bound is of order $n^{-5/2}$, while retaining $2h$ copies of $A$ and applying~\eqref{ann-eq:one-party} gives only $O(n^{-2})$. See \full{thm:fixed}{Theorem~\ref*{thm:fixed}}~of~\cite{ann-full}.

\Needspace{5\baselineskip}\subsection{Retaining more than one copy of a subsystem}\label{ann-sec:larger}
Retaining just one more copy changes the approximation problem. For example, on $A_1A_2B_1$ we approximate the marginal by a mixture of states $\sigma_A^{\otimes 2}\otimes\tau_B$. Each term uses the \emph{same} state on the two copies of $A$. A fully separable state need not have this form. Let $X$ be an extension on $A^{n_a}\otimes B^{n_b}$. For $1\le k\le n_a$ and $1\le\ell\le n_b$, write $X_{k,\ell}$ for the marginal on the first $k$ copies of $A$ and the first $\ell$ copies of $B$. Define
\begin{equation}\label{ann-eq:larger}
 E_{k,\ell}(X)=\min_\mu
 \left\|X_{k,\ell}-\int\sigma_A^{\otimes k}\otimes\tau_B^{\otimes\ell}
               \,\de\mu(\sigma,\tau)\right\|_1 .
\end{equation}
The probability measure $\mu$ need not be a product measure. For $k=\ell=1$, the de Finetti error $E_{1,1}(X)$ equals the trace-norm distance to $\Sep(A:B)$. For a Bose-symmetric extension, $E_{k,\ell}(X)$ equals the trace-norm distance to the fully separable states on the $k+\ell$ individual systems. Moreover, $\mu$ may be supported on pairs of pure states. This equality follows from trace-norm duality and a product-vector maximization result of H\"ubener et al.~\cite{ann-Hubener}. See \full{lem:powers}{Lemma~\ref*{lem:powers}} of~\cite{ann-full}.

\begin{anntheorem}[A fixed number of retained copies]\label{ann-thm:large}
Suppose $\Pdim(d_A,d_B)$ and fix $k,\ell\ge1$ with $k+\ell\ge3$. For $n_a=n_b=n\ge\max\{k,\ell\}$, the worst-case error in~\eqref{ann-eq:larger} satisfies
\[
 \max_X E_{k,\ell}(X)=
 \begin{cases}
  \Theta(n^{-4}) & \text{for Bose-symmetric PPT extensions},\\
  \Theta(n^{-1}) & \text{for permutation-invariant PPT extensions}.
 \end{cases}
\]
The same orders hold with the balanced PPT constraint alone. Without PPT constraints the order is $\Theta(n^{-1})$ for either symmetry. Constants may depend on $k,\ell$ and the local dimensions.
\end{anntheorem}

Under Bose symmetry, the $O(n^{-4})$ upper bound also follows from the hypercube bound of Blomenhofer et al.~\cite[Theorem~2.10]{ann-Blom} by the restriction argument of Section~\ref{ann-sec:sos} (\full{app:restrict}{Appendix~\ref*{app:restrict}} of~\cite{ann-full}). For two qutrits, the worst-case error on $A_1B_1$ is of order $1/n^4$ under both symmetry assumptions with PPT. On $A_1A_2B_1$ it stays of order $1/n^4$ under Bose symmetry but increases to order $1/n$ under permutation invariance. A classical example explains the $1/n$ lower bound under permutation invariance. For even $n$, let Alice's state be the uniform mixture of all bit strings with $n/2$ zeros and $n/2$ ones in the computational basis. Give Bob $n$ copies of a fixed basis state, independent of Alice. Every partial transpose leaves this state unchanged, so all PPT constraints hold. Its error on $A_1B_1$ vanishes, $E_{1,1}(X)=0$, yet $E_{2,1}(X)=1/(n-1)$. Two draws without replacement have negative covariance, whereas mixtures of independent, identically distributed draws have nonnegative covariance~\cite{ann-DF,ann-CKMR}. See \full{thm:retained}{Theorem~\ref*{thm:retained}} and the example on \full{par:two-copy-example}{p.~\pageref*{par:two-copy-example}} of~\cite{ann-full}.

\Needspace{3\baselineskip}\lead{A growing number of retained copies}
How many copies can we retain while still guaranteeing that the de Finetti error tends to zero? Under permutation invariance the answer is the same for every choice of PPT constraints.

\begin{annproposition}[Bounds uniform in $k$ and $\ell$]\label{ann-prop:growing}
Let $1\le k\le n_a$, $1\le\ell\le n_b$ and $k+\ell\ge3$. For permutation-invariant extensions subject to any family of PPT constraints, including the empty family,
\begin{equation}\label{ann-eq:growing}
 \max_X E_{k,\ell}(X)\asymp
 \frac{k-1}{n_a}+\frac{\ell-1}{n_b}.
\end{equation}
The constants depend only on $d_A,d_B$. The same estimate holds under Bose symmetry without PPT constraints or with PPT imposed only across $A^{n_a}:B^{n_b}$.
\end{annproposition}
For $n_a=n_b=n$ the worst-case error in~\eqref{ann-eq:growing} tends to zero precisely when $k+\ell=o(n)$. This criterion applies even if a permutation-invariant extension must be PPT across every bipartition. For one-sided extensions without PPT constraints, Christandl et al.~\cite[Theorems~II.7$'$ and~II.10]{ann-CKMR} proved an upper bound of order $k/n$ and, for qubits, a lower bound of the same order. See \full{prop:retained-perm}{Proposition~\ref*{prop:retained-perm}}~of~\cite{ann-full}.

\lead{Unequal extension sizes under Bose symmetry}
For fixed $k,\ell$, the convergence rate with PPT can depend on whether we retain a second copy of $A$ or of $B$. Write $\mathbf 1_{\{k\ge2\}}$ for the indicator of $k\ge2$.

\begin{annproposition}[Bose-symmetric PPT extensions of unequal sizes]\label{ann-prop:unequal}
Fix $k,\ell\ge1$. For Bose-symmetric extensions with $n_a\ge k$ and $n_b\ge\ell$ copies, impose the balanced PPT constraint or PPT across all bipartitions. Then
\begin{equation}\label{ann-eq:unequal}
 \max_X E_{k,\ell}(X)\le
 C_{k,\ell,d_A,d_B}\max\left\{\frac1{n_a^2n_b^2},
             \frac{\mathbf 1_{\{k\ge2\}}}{n_a^4},
             \frac{\mathbf 1_{\{\ell\ge2\}}}{n_b^4}\right\},
\end{equation}
where the constant depends only on $k,\ell,d_A,d_B$. The order is optimal if $\Pdim(d_A,d_B)$ holds and every subsystem retained at least twice has dimension at least three.
\end{annproposition}
The extra dimension condition concerns the matching lower bound for arbitrary $n_a,n_b$. Theorem~\ref{ann-thm:large} has no such restriction when $n_a=n_b$. See \full{prop:retained-bose}{Proposition~\ref*{prop:retained-bose}} and \full{cor:retained-unequal}{Corollary~\ref*{cor:retained-unequal}} of~\cite{ann-full}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Worst-case de Finetti error for two qutrits with Bose symmetry and PPT. The extension has $n_a$ copies of $A$ and $n_b$ copies of $B$.}\label{ann-tab:unequal}
\centering\renewcommand{\arraystretch}{1.34}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Retained marginal & $2\le n_a\le n_b$ & $n_b=n_a^2$\\
\midrule
$A_1B_1$ & $\Theta(1/(n_a^2n_b^2))$ & $\Theta(n_a^{-6})$\\
$A_1A_2B_1$ & $\Theta(n_a^{-4})$ & $\Theta(n_a^{-4})$\\
$A_1B_1B_2$ & $\Theta(1/(n_a^2n_b^2))$ & $\Theta(n_a^{-6})$\\
$A_1A_2B_1B_2$ & $\Theta(n_a^{-4})$ & $\Theta(n_a^{-4})$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
When $n_b=n_a^2$, retaining a second copy of $B$ leaves the convergence rate unchanged. Retaining a second copy of $A$ increases the worst-case error from order $n_a^{-6}$ to order $n_a^{-4}$. The latter error can already occur on $A_1A_2$ alone (Corollary~\ref{ann-cor:pair}). For PPT across all bipartitions, Proposition~\ref{ann-prop:multi} below explains the three terms in~\eqref{ann-eq:unequal}. Divide Alice's copies into $k$ groups of nearly equal size and Bob's into $\ell$ such groups. Retain one copy per group. The two smallest groups can come from different parties, both from Alice or both from Bob.

\Needspace{5\baselineskip}\subsection{Multipartite quantum de Finetti theorems}\label{ann-sec:multi}
Consider $m\ge2$ parties $A_i$ of dimensions $d_i$ with $1\le n_1\le\cdots\le n_m$ copies. For $n$ copies per party, Brand\~ao and Christandl~\cite[Corollary~2]{ann-BC} give an $O(n^{-2})$ bound under Bose symmetry and PPT across all bipartitions.

\begin{annproposition}[Multipartite Bose-symmetric extensions]\label{ann-prop:multi}
Let $X$ be a state supported on $\bigotimes_{i=1}^m\Sym^{n_i}(A_i)$. Suppose $X^{T_S}\succeq0$ for one set $S$ containing exactly $\lfloor n_i/2\rfloor$ copies of each $A_i$. For the marginal $\rho$ on one copy of each party, there exists a probability measure $\mu$ on tuples of local states such that
\begin{equation}\label{ann-eq:multi}
 \left\|\rho-\int \sigma_1\otimes\cdots\otimes\sigma_m\,
                 \de\mu(\sigma_1,\ldots,\sigma_m)\right\|_1
 \le \frac{C_{d_1,\ldots,d_m}}{n_1^2n_2^2}.
\end{equation}
\end{annproposition}
Only the two smallest extension sizes enter. For $n$ copies per party the bound is $O(n^{-4})$, compared with $O(n^{-2})$ in~\cite{ann-BC}. If $\Pdim(d_1,d_2)$ holds, Theorem~\ref{ann-thm:bose} gives a matching lower bound in~\eqref{ann-eq:multi} even with PPT across all bipartitions. See \full{prop:all-cuts-upper}{Proposition~\ref*{prop:all-cuts-upper}} of~\cite{ann-full} for the dependence on the local dimensions.

\subsection{Two-copy marginals of Bose-symmetric states}\label{ann-sec:pair}
The terms $n_a^{-4}$ and $n_b^{-4}$ in~\eqref{ann-eq:unequal} arise already for two copies of a single system.

\begin{anncorollary}[Two retained copies]\label{ann-cor:pair}
For $n\ge2$, let $Y$ range over states supported on $\Sym^n(\C^d)$ that are PPT across every bipartition. Write $Y_2$ for the two-copy marginal. For fixed $d\ge2$,
\[
 \max_Y\min_\nu\left\|Y_2-\int \sigma^{\otimes2}\,\de\nu(\sigma)\right\|_1
 =
 \begin{cases}
  0 & d=2,\\
  \Theta(n^{-4}) & d\ge3,
 \end{cases}
\]
where $\nu$ ranges over probability measures on $\D(\C^d)$.
\end{anncorollary}
T\'oth and G\"uhne~\cite{ann-TG} exhibited a Bose-symmetric PPT entangled pair of qutrits. For $d\ge5$ and each $n$, Gulati, Nechita and Park~\cite[Theorem~8.16]{ann-GNP} found entangled pairs admitting such extensions. Corollary~\ref{ann-cor:pair} gives a quantitative lower bound for every $d\ge3$. Britz and Laurent~\cite[Eq.~(31), Theorem~4.1]{ann-Britz} characterized the dual cone at level $t=n-1$ by sums of squares. Combined with the hypercube bound of Blomenhofer et al.~\cite[Theorem~2.10]{ann-Blom}, their characterization also gives the $O(n^{-4})$ upper bound (\full{app:restrict}{Appendix~\ref*{app:restrict}} of the revised full paper). For real density matrices invariant under all permutations of their $2n$ indices, Blomenhofer and Laurent~\cite[Theorem~3.1]{ann-BL} proved an $O(n^{-2})$ bound for fixed marginals using mixtures of real pure tensor powers. Corollary~\ref{ann-cor:pair} allows complex Bose-symmetric PPT states, and the approximating states may also be complex. See Propositions~\full{prop:retained-bose}{\ref*{prop:retained-bose}} and \full{prop:quartic}{\ref*{prop:quartic}} and the discussion on \full{par:quartic-discussion}{p.~\pageref*{par:quartic-discussion}} of~\cite{ann-full}.

\Needspace{5\baselineskip}\subsection{Constrained quantum de Finetti theorems}\label{ann-sec:constrained}
Constrained de Finetti theorems impose local conditions on each product in the mixture. Applications include bilinear optimization~\cite{ann-BBFS}, two-player free games with entanglement of fixed dimension~\cite{ann-ZKFB}, polynomial optimization over convex bodies~\cite{ann-ZKSP} and fixed points of quantum channels~\cite{ann-KZ}. In approximate quantum error correction, these conditions ensure that each term describes a physically realizable encoder and decoder~\cite{ann-BBFS,ann-KZ}. For $Z=A,B$, write $Z=Z_{\rm in}\otimes Z_{\rm out}$ and let $\pi_{Z_{\rm in}}$ be the maximally mixed input state. The normalized Choi states of channels from $Z_{\rm in}$ to $Z_{\rm out}$ form the set $\mathcal J_Z=\{x\in\D(Z):\Tr_{Z_{\rm out}}x=\pi_{Z_{\rm in}}\}$.

\begin{anncorollary}[Quantum channels]\label{ann-cor:channels}
Let $X$ be a Bose-symmetric extension with $n\ge2$ copies of each subsystem satisfying the balanced PPT constraint. Suppose that for $Z=A,B$ and $1\le i\le n$,
\[
 \Tr_{Z_{i,{\rm out}}}X=\pi_{Z_{i,{\rm in}}}\otimes\Tr_{Z_i}X
\]
up to reordering the tensor factors. Then there is a probability measure $\mu$ on $\mathcal J_A\times\mathcal J_B$ such that
\[
 \err\le \frac{C_{d_A,d_B}}{n^4}.
\]
\end{anncorollary}
The proof retains two copies per side. Proposition~\ref{ann-prop:unequal} approximates $X_{2,2}$ within $O(n^{-4})$ by mixtures of $\sigma^{\otimes2}\otimes\tau^{\otimes2}$. A linear map on two copies per side sends each such term to a multiple of a product of normalized Choi states and, by the constraints on $X$, sends $X_{2,2}$ to $\rho_{AB}$.
\Needspace{3\baselineskip}\lead{Approximate quantum error correction}
For a fixed noisy channel and a fixed logical dimension, let $F_{\rm opt}$ be the highest channel fidelity achievable by an encoder and a decoder. The two-sided Bose-symmetric hierarchy of Ko{\ss}mann and Zeiss~\cite[Eq.~(249)]{ann-KZ} gives SDP upper bounds on $F_{\rm opt}$. At level $n$, the extension has $n$ encoder blocks and $n$ decoder blocks. Each block contains the input and output registers of the corresponding Choi state and an auxiliary register used to purify it. This auxiliary register is part of $Z_{\rm out}$ in Corollary~\ref{ann-cor:channels} and is traced out when evaluating the fidelity. We strengthen the SDP by requiring $X$ to remain positive semidefinite after jointly transposing $\lfloor n/2\rfloor$ encoder blocks and $\lfloor n/2\rfloor$ decoder blocks, including all registers in each selected block. At fixed dimensions, Corollary~\ref{ann-cor:channels} bounds the gap between the resulting SDP value $F_n^{\ppt}$ and the optimal fidelity by
\[
 0\le F_n^{\ppt}-F_{\rm opt}\le \frac{C}{n^4}.
\]

\lead{Local fixed points}
Suppose $\rho_{AB}$ is fixed separately by $\Phi_A\otimes\mathrm{id}$ and $\mathrm{id}\otimes\Phi_B$ for quantum channels $\Phi_A,\Phi_B$. Its trace-norm distance to $\Sep$ is unchanged if one requires $\Phi_A(\sigma_A)=\sigma_A$ and $\Phi_B(\tau_B)=\tau_B$ in every term of the mixture. Indeed, the Ces\`aro means of the powers of $\Phi_Z$ converge to a channel $P_Z$ that projects onto its fixed points~\cite[Proposition~A.1]{ann-KZ}. Applying $P_A\otimes P_B$ to a closest separable state gives a mixture of products of fixed points. It leaves $\rho_{AB}$ unchanged and cannot increase the trace-norm distance. Hence every upper bound on $\dist_1(\rho_{AB},\Sep)$ above, in particular those of Theorems~\ref{ann-thm:bose}--\ref{ann-thm:dim}, carries over unchanged to local fixed-point constraints~\cite{ann-KZ}. See Section~10.4 of the revised full paper for both proofs.

\medskip
\noindent{\small\textit{Acknowledgements.} We thank the \href{https://leanprover-community.github.io/}{Lean community} and the contributors to \href{https://github.com/leanprover-community/mathlib4}{Mathlib} and \href{https://taucetiproject.org}{Tau Ceti} for developing and maintaining open-source tools and libraries for formalizing mathematics.\par}
\smallskip
\noindent{\small\textit{AI statement.} Generative AI assisted in the preparation of this document.\par}
\smallskip
\noindent{\small\textit{Funding.} Both authors acknowledge support from the European Research Council (ERC) and the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation). Funding for this work includes ERC Grant Agreement No.~948139 and DFG support under Germany's Excellence Strategy -- \mbox{EXC~2004/2 -- 390534769 (ML4Q-2)}.\par}
\begingroup
\newcommand{\art}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\journal}[4]{\emph{#1} \textbf{#2}, #3 (#4)}
\renewcommand{\refname}{References}
\linespread{1}\fontsize{9.25}{10.6}\selectfont

\endgroup

\newgeometry{margin=23mm,top=24mm,bottom=24mm,headheight=16pt,headsep=6mm,footskip=11mm}
\setlength{\headwidth}{\textwidth}
\normalsize
\makeatletter
\let\addtocontents\paperaddtocontents
\widowpenalty=9000 \clubpenalty=9000 \@clubpenalty=9000 \displaywidowpenalty=50
\makeatother
\setlength{\parskip}{0pt plus .6pt}
\setlength{\emergencystretch}{1.4em}
\allowdisplaybreaks[2]
\setcounter{section}{0}\setcounter{equation}{0}\setcounter{table}{0}\setcounter{footnote}{0}
\numberwithin{equation}{section}
\renewcommand{\theHsection}{\arabic{section}}
\renewcommand{\theHtable}{\arabic{table}}
\fancyhead[L]{\small\itshape\titlemark}
\fancyhead[R]{\small J.\,A. Zeiss and M. Berta\qquad\thepage}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.7em}{}
\titleformat{\subsubsection}{\normalfont\normalsize\itshape}{\thesubsubsection}{.7em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\titlespacing*{\paragraph}{0pt}{8pt plus 2pt minus 2pt}{.55em}
\renewcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\renewcommand{\Sep}{\operatorname{Sep}}
\captionsetup{skip=10pt,hypcap=true}
\hypersetup{citecolor=refblue,linkcolor=refblue,urlcolor=refblue}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\thispagestyle{empty}
\phantomsection\label{part:paper}%
\pdfbookmark[0]{Full paper}{part-paper}%
\noindent{\small\itshape Hexagon v3\hfill 15 December 2026\par}
\vspace{16pt}
{\raggedright\fontsize{19.5}{22}\selectfont\bfseries \papertitle\par}
\vspace{11pt}
\noindent{\large\bfseries Julius A. Zeiss and Mario Berta}\par
\vspace{3pt}
\noindent{\small Institute for Quantum Information, RWTH Aachen University, Otto-Blumenthal-Stra{\ss}e 20,\\
52074 Aachen, Germany\quad J.\,A. Zeiss, \href{https://orcid.org/0009-0002-9106-8010}{ORCID 0009-0002-9106-8010}\\
Correspondence to Julius A. Zeiss, \href{mailto:jzeiss@physik.rwth-aachen.de}{jzeiss@physik.rwth-aachen.de}\par}
\vspace{16pt}
\noindent{\small\textbf{Abstract.} We determine the optimal convergence rates in finite quantum de Finetti theorems with and without positive partial transpose (PPT) constraints. Given a state on $a$ copies of $A$ and $b$ copies of $B$, invariant under independent permutations of the copies of each subsystem, we ask how accurately its marginal on $k$ copies of $A$ and $\ell$ copies of $B$ can be approximated in trace norm by mixtures of products of tensor powers $\sigma_A^{\otimes k}\otimes\tau_B^{\otimes\ell}$. For fixed local dimensions and one retained copy of each subsystem, the worst-case error without PPT constraints is of order $1/\max(a,b)$ under both permutation invariance and Bose symmetry. In dimensions admitting PPT entanglement, requiring PPT across all bipartitions improves the Bose-symmetric rate to $1/(a^2b^2)$. Under permutation invariance the improvement depends on the local dimensions. For $a=b=n$, the rates in $3\times3$, $3\times4$ and $3\times5$ are $n^{-4}$, $n^{-3}$ and $n^{-2}$, respectively. Retaining even one more copy changes all three rates to $n^{-1}$ under permutation invariance. Under Bose symmetry the rate remains $n^{-4}$ for any fixed positive number of retained copies of each subsystem. A single balanced PPT constraint suffices for these rates. We also determine how the Bose-symmetric rate for one retained copy per subsystem depends on the choice of bipartition.\par}
\vspace{10pt}

\begingroup
\small
\hypersetup{linkcolor=black}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup
\newpage

\section{Introduction}\label{sec:intro}
\addtocontents{toc}{\protect\setcounter{tocdepth}{3}}

By the quantum de Finetti theorem, finite marginals of an infinite exchangeable state are mixtures of tensor powers~\cite{Stormer1969,Hudson1976}. For a finite number of copies, how accurately can such a mixture approximate the marginal? How much does positivity under partial transposition improve the approximation?

\subsection{The finite de Finetti problem}

First consider a state $X$ on $A\otimes B^{\otimes n}$ invariant under permutations of the copies of $B$. For each $1\le\ell\le n$, the finite de Finetti theorem with reference system $A$~\cite[Theorem~II.7$'$]{Christandl2007} gives a probability measure $\mu$ on pairs of density operators such that
\[
 \left\|X_{AB_1\cdots B_\ell}-
 \int \sigma_A\otimes\tau_B^{\otimes\ell}\,\de\mu(\sigma,\tau)\right\|_1
 \le \frac{4d_B^2\ell}{n},
 \qquad d_B=\dim B .
\]
We use the full trace norm $\norm{Y}_1=\Tr\sqrt{Y^* Y}$. Even for $\ell=1$ the approximation is nontrivial, since $A$ and $B_1$ can be entangled.

\lead{Extending both subsystems.}
What changes if we also extend the reference system? Let $A=\C^{d_A}$ and $B=\C^{d_B}$ with $d_A,d_B\ge2$. Given a state $X$ on $A^{\otimes a}\otimes B^{\otimes b}$, retain the first $k$ copies of $A$ and the first $\ell$ copies of $B$. For $1\le k\le a$ and $1\le\ell\le b$, write $X_{k,\ell}$ for this marginal and define
\begin{equation}\label{eq:df-approx}
 E_{k,\ell}(X)=\min_\mu
 \left\|X_{k,\ell}-
 \int \sigma_A^{\otimes k}\otimes\tau_B^{\otimes\ell}\,\de\mu(\sigma,\tau)\right\|_1 .
\end{equation}
The minimum is over probability measures on $\mathcal D(A)\times\mathcal D(B)$, where $\mathcal D(H)$ denotes the density operators on $H$. The measure $\mu$ may depend on $X$ and may correlate $\sigma$ and $\tau$. We call the integral in~\eqref{eq:df-approx} a \emph{de Finetti mixture}. Each term is a product of tensor powers, with the same local state on every copy of a given subsystem.

For $k=\ell=1$, a de Finetti mixture is simply a mixture of product states $\omega_\mu=\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)$. These mixtures are precisely the separable states. Thus
\begin{equation}\label{eq:df-distance}
 E_{1,1}(X)=\min_\mu\norm{X_{A_1B_1}-\omega_\mu}_1
 =\min_{\sigma\in\Sep(A:B)}\norm{X_{A_1B_1}-\sigma}_1 .
\end{equation}

\lead{Two symmetry assumptions.}
A state $X$ is \emph{permutation invariant} if independent permutations of the copies of $A$ and of $B$ leave it unchanged. Writing $U_\pi^H$ for the unitary that permutes the factors of $H^{\otimes n}$ according to $\pi\in S_n$, this means
\[
 (U_\pi^A\otimes U_\nu^B)X(U_\pi^A\otimes U_\nu^B)^*=X
 \qquad(\pi\in S_a,\ \nu\in S_b).
\]
We call $X$ \emph{Bose-symmetric} if it is supported on $\Sym^a(A)\otimes\Sym^b(B)$, where
\[
 \Sym^n(H)=\{\psi\in H^{\otimes n}: U_\pi^H\psi=\psi\text{ for every }\pi\in S_n\}.
\]
Bose symmetry implies permutation invariance. The converse fails even for two qubits. The swap sends the singlet $(\ket{01}-\ket{10})/\sqrt2$ to its negative, so its projector is permutation invariant although its support is antisymmetric.

\lead{Positive partial transpose.}
For a subset $S$ of the copies, let $T_S$ denote transposition of the factors in $S$ in fixed local bases. The state $X$ has \emph{positive partial transpose} (PPT) across $S:S^c$ if $X^{T_S}\succeq0$. The \emph{balanced PPT constraint} takes $S$ to consist of $\lfloor a/2\rfloor$ copies of $A$ and $\lfloor b/2\rfloor$ copies of $B$. We compare this single constraint with PPT across all bipartitions of the same extension, as in the hierarchy of Doherty, Parrilo and Spedalieri~\cite{Doherty2004}.

We seek the largest error $E_{k,\ell}(X)$ over all states satisfying the given symmetry and PPT constraints. An upper bound must hold for every such $X$. A matching lower bound requires examples for which \emph{every} choice of $\mu$ incurs at least the claimed error.
\newpage

\subsection{Main results}\label{sec:overview}

How much does a single balanced PPT constraint improve the de Finetti approximation?
\begin{table}[!ht]
\caption{Optimal orders of the worst-case trace-norm error~\eqref{eq:df-approx} for $a=b=n$, fixed $k,\ell\ge1$ and fixed local dimensions admitting PPT entanglement. The PPT rates hold both for the balanced constraint alone and for PPT across all bipartitions. Table~\ref{tab:flags} gives the dimension dependence in Theorem~\ref{thm:classification}.}\label{tab:overview}
\centering\tbl
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lw{c}{8.2em}w{c}{10.5em}w{c}{7.3em}@{}}
\toprule
& Without PPT & \multicolumn{2}{c}{With PPT}\\
\cmidrule(lr){2-2}\cmidrule(l){3-4}
Symmetry & All fixed $k,\ell$ & $k=\ell=1$ & $k+\ell\ge3$\\
\midrule
Bose symmetry & $n^{-1}$ & $n^{-4}$ & $n^{-4}$\\
Permutation invariance & $n^{-1}$ & $n^{-4}$, $n^{-3}$ or $n^{-2}$ & $n^{-1}$\\
\bottomrule
\end{tabular*}
\end{table}

Under Bose symmetry, PPT improves the rate from $n^{-1}$ to $n^{-4}$ throughout Table~\ref{tab:overview}. Under permutation invariance, the PPT rates on $A_1B_1$ in $3\times3$, $3\times4$ and $3\times5$ are $n^{-4}$, $n^{-3}$ and $n^{-2}$, respectively. For permutation-invariant extensions, retaining one more copy eliminates this improvement.

\subsubsection[Theorem A. Without PPT constraints]{Extending both subsystems without PPT constraints}\label{sec:one-pair}

In Theorems~\ref{thm:unconstrained}--\ref{thm:cut}, $X$ is a state on $A^{\otimes a}\otimes B^{\otimes b}$ with $a,b\ge1$ and $d_A,d_B\ge2$. The constants $C_{d_A,d_B}$ depend only on the local dimensions, and the constants $c>0$ are absolute.

\begin{mainresult}[Finite de Finetti approximation without PPT constraints]\label{thm:unconstrained}
For every permutation-invariant state $X$ on $A^{\otimes a}\otimes B^{\otimes b}$ there is a probability measure $\mu$ such that
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1
 \le \frac{C_{d_A,d_B}}{\max\{a,b\}}.
\]
Conversely, for every $a,b\ge1$ there is a Bose-symmetric state $X$ such that
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1\ge\frac{1}{\max\{a,b\}}
 \qquad\text{for every probability measure $\mu$.}
\]
\end{mainresult}

Only the larger extension size matters. The upper bound follows from the one-sided de Finetti theorem~\cite[Theorem~II.7$'$]{Christandl2007}. The isotropic states in~\cite[Eqs.~(17)--(18)]{jakabSolymosZimboras} give a matching lower bound after an overlap test. For $a=b=n$ and one party a qubit, the optimal error is $1/n$ (Proposition~\ref{prop:bose-only}).

\subsubsection[Theorem B. Bose symmetry with PPT constraints]{The product of the one-sided rates}

For $(a,b)=(1,n)$, Navascu\'es, Owari and Plenio~\cite[Corollary~5, Eqs.~(11) and~(19)]{Navascues2009PRA} proved an $O(n^{-2})$ trace-norm bound for Bose-symmetric extensions with balanced PPT. Is this rate optimal?

\begin{mainresult}[Bose symmetry with PPT constraints]\label{thm:main}
For every Bose-symmetric state $X$ satisfying the balanced PPT constraint there exists a probability measure $\mu$ such that
\begin{equation}\label{eq:main-upper}
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1
 \le \frac{C_{d_A,d_B}}{a^2b^2}.
\end{equation}
If $A\otimes B$ admits PPT entangled states, then for every $a,b\ge1$ there is a Bose-symmetric state $X$, PPT across all bipartitions, for which
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1\ge\frac{c}{a^2b^2}
 \qquad\text{for every probability measure $\mu$.}
\]
\end{mainresult}

Fix $b=n$. For $a=1,\lfloor\sqrt n\rfloor,n$ the respective PPT rates are $n^{-2}$, $n^{-3}$ and $n^{-4}$ in dimensions admitting PPT entanglement. Without PPT the rate stays at $n^{-1}$.

\newpage
\subsubsection[Theorem C. Permutation invariance with PPT constraints]{The role of the local dimensions}

When does the rate $(ab)^{-2}$ survive under permutation invariance? The answer depends on whether one can reduce one or both local dimensions by one and still have PPT entanglement. Write
\[
 \mathsf P(s,t)\quad\Longleftrightarrow\quad \min\{s,t\}\ge2\ \text{ and }\ st>6 .
\]
This is precisely the condition for $\C^s\otimes\C^t$ to admit a PPT entangled state~\cite{Peres1996,Horodecki1996,Horodecki1997}. For $i,j\in\{0,1\}$, let $\chi_{ij}=\mathbf1_{\mathsf P(d_A-i,d_B-j)}$. Define
\begin{equation}\label{eq:flag-classification}
 R_{d_A,d_B}(a,b)=
 \max\left\{
 \frac{1}{a^2b^2},\
 \frac{\chi_{10}}{ab^2},\
 \frac{\chi_{01}}{a^2b},\
 \frac{\chi_{11}}{ab}
 \right\}.
\end{equation}

\begin{mainresult}[Permutation invariance with PPT constraints]\label{thm:classification}
Assume $\mathsf P(d_A,d_B)$. For every permutation-invariant state $X$ satisfying the balanced PPT constraint there exists a probability measure $\mu$ such that
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1
 \le C_{d_A,d_B}\,R_{d_A,d_B}(a,b).
\]
Conversely, for every $a,b\ge1$ there is a permutation-invariant state $X$, PPT across all bipartitions, for which
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1\ge c\,R_{d_A,d_B}(a,b)
 \qquad\text{for every probability measure $\mu$.}
\]
\end{mainresult}

\begin{corollary}[Optimal exponents for equal numbers of copies]\label{cor:diagonal}
Assume $\mathsf P(d_A,d_B)$ and let $f=\max\{i+j:\chi_{ij}=1\}$. For $a=b=n$, the worst-case error on $A_1B_1$ under the balanced constraint or PPT across all bipartitions is of order $n^{-(4-f)}$ under permutation invariance and $n^{-4}$ under Bose symmetry. Without PPT constraints it is of order $n^{-1}$ under either symmetry.
\end{corollary}
\begin{proof}
At $a=b=n$, each nonzero term in~\eqref{eq:flag-classification} equals $n^{i+j-4}$. The largest is $n^{f-4}$. The remaining claims follow from Theorems~\ref{thm:unconstrained} and~\ref{thm:main}.
\end{proof}

The distinction between $2\times5$ and $3\times4$ illustrates why both extension sizes matter. In each case $a=b=n$ gives order $n^{-3}$. In $2\times5$, extending only $A$ gives $n^{-2}$ and extending only $B$ gives $n^{-1}$. In $3\times4$ either choice gives $n^{-1}$ (Table~\ref{tab:flags}).

\begin{table}[!ht]
\caption{Order of the worst-case error $E_{1,1}$ for permutation-invariant extensions under the balanced PPT constraint or PPT across all bipartitions. Swapping the local dimensions exchanges $a$ and $b$. Under Bose symmetry the rate is $(ab)^{-2}$ in every row.}\label{tab:flags}
\centering\tbl
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
Dimensions & $f$ & $(n,1)$ & $(1,n)$ & $(n,n)$ & $(a,b)$\\
\midrule
$2\times4$, $3\times3$ & $0$ & $n^{-2}$ & $n^{-2}$ & $n^{-4}$ & $1/(a^2b^2)$\\
$2\times d_B$, $d_B\ge5$ & $1$ & $n^{-2}$ & $n^{-1}$ & $n^{-3}$ & $1/(a^2b)$\\
$3\times4$ & $1$ & $n^{-1}$ & $n^{-1}$ & $n^{-3}$ & $1/(ab\min(a,b))$\\
$\mathsf P(d_A-1,d_B-1)$ & $2$ & $n^{-1}$ & $n^{-1}$ & $n^{-2}$ & $1/(ab)$\\
\bottomrule
\end{tabular*}
\end{table}

In dimensions where PPT implies separability, $E_{1,1}(X)=0$ whenever the constraint makes $X_{A_1B_1}$ PPT. This holds for PPT across all bipartitions and for the balanced constraint when $\max(a,b)\ge2$. At $(1,1)$ the balanced constraint is vacuous.

\newpage
\subsubsection[Theorem D. PPT across a prescribed bipartition]{Which copies are transposed?}

For two qutrits with $a=b=n$ and $n$ even, compare two partial transposes, each acting on $n$ copies. Requiring PPT on all of Alice's copies gives order $n^{-1}$ on $A_1B_1$ (Theorem~\ref{thm:party}). Requiring PPT on half of Alice's copies and half of Bob's gives order $n^{-4}$. Both conclusions hold under either symmetry.

Under Bose symmetry we can determine the optimal rate for every bipartition. Let $S$ contain $s$ copies of $A$ and $t$ copies of $B$, where $0\le s\le a$ and $0\le t\le b$. Define
\[
 h_n(j)=\max\{1,\min(j,n-j)\},\qquad h_A=h_a(s),\quad h_B=h_b(t).
\]
Thus $h_A$ counts the copies of $A$ on the side containing fewer of them, with zero replaced by one. The same convention applies to $h_B$.

\begin{mainresult}[Bose symmetry and a prescribed partial transpose]\label{thm:cut}
Suppose $0<s<a$ or $0<t<b$. For every Bose-symmetric state $X$ satisfying $X^{T_S}\succeq0$, there is a probability measure $\mu$ such that
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1
 \le \frac{C_{d_A,d_B}}{a h_A\, b h_B}.
\]
If $\mathsf P(d_A,d_B)$ holds, then for every such $a,b,s,t$ there exists a Bose-symmetric state $X$ satisfying the same PPT constraint for which
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1\ge\frac{c}{a h_A\, b h_B}
 \qquad\text{for every probability measure $\mu$.}
\]
If $\mathsf P(d_A,d_B)$ fails, the approximation is exact.
\end{mainresult}

Take $a=b=n$ in dimensions admitting PPT entanglement. If we transpose $\lfloor n^\alpha\rfloor$ copies of each subsystem simultaneously, Theorem~\ref{thm:cut} gives the sharp asymptotic rate $n^{-2-2\alpha}$ for each fixed $0\le\alpha<1$. One copy on each side gives $n^{-2}$, $\lfloor\sqrt n\rfloor$ copies on each side give $n^{-3}$, and the balanced choice gives $n^{-4}$.

\subsubsection[Theorem E. Larger marginals]{Larger marginals}

If we retain a second copy of either subsystem, even a fully separable marginal can have positive de Finetti error. In each term of the de Finetti mixture all copies of $A$ must have identical factors, and likewise for $B$.

\begin{mainresult}[Finite de Finetti approximation for larger marginals]\label{thm:retained}
Assume $\mathsf P(d_A,d_B)$ and fix $k,\ell\ge1$ with $k+\ell\ge3$. Let $n\ge\max\{k,\ell\}$. For every permutation-invariant state $X$ on $A^{\otimes n}\otimes B^{\otimes n}$ there is a probability measure $\mu$ on pairs of density operators such that
\[
 \left\|X_{k,\ell}-\int \sigma_A^{\otimes k}\otimes\tau_B^{\otimes\ell}\,\de\mu(\sigma,\tau)\right\|_1
 \le
 \begin{cases}
  C/n^4 & \text{if $X$ is Bose-symmetric with balanced PPT},\\[3pt]
  C/n & \text{in general}.
 \end{cases}
\]
Conversely, for each such $n$ and each of the three classes below, there is a state $X$ in that class such that for every probability measure $\mu$,
\[
 \left\|X_{k,\ell}-\int \sigma_A^{\otimes k}\otimes\tau_B^{\otimes\ell}\,\de\mu(\sigma,\tau)\right\|_1
 \ge
 \begin{cases}
  c/n^4 & \text{Bose symmetry, PPT across all cuts},\\[2pt]
  c/n & \text{Bose symmetry, no PPT constraint},\\[2pt]
  c/n & \text{permutation invariance, PPT across all cuts}.
 \end{cases}
\]
Here $c,C>0$ depend only on $d_A,d_B,k,\ell$.

\end{mainresult}

For two qutrits, the PPT rate on $A_1B_1$ is $n^{-4}$ under either symmetry. On $A_1A_2B_1$ it remains $n^{-4}$ under Bose symmetry and changes to $n^{-1}$ under permutation invariance.

\newpage
\subsection{Further results and consequences}\label{sec:further}

For a symmetry assumption $\mathcal S$ and a family $\mathcal C$ of PPT constraints, write
\begin{equation}\label{eq:retained}
 \Delta_{\mathcal S}^{\mathcal C}(a,b;k,\ell)=\max_X E_{k,\ell}(X),
 \qquad
 \Delta_{\mathcal S}^{\mathcal C}(a,b)=\Delta_{\mathcal S}^{\mathcal C}(a,b;1,1),
\end{equation}
where $X$ ranges over all extensions satisfying both requirements.

\lead{Pure states in the de Finetti mixture.}
For $k=\ell=1$, spectral decomposition allows us to take $\mu$ supported on pairs of pure states. For $k=2$ this can fail, since $\sigma^{\otimes2}$ has nonzero weight on the antisymmetric subspace for mixed $\sigma$, whereas every pure tensor square is symmetric. Under Bose symmetry we may still restrict to pairs of pure states without changing the optimal error, by Lemma~\ref{lem:powers}.

\lead{Larger marginals with unequal extension sizes.}
For $k+\ell\ge3$, permutation invariance gives the optimal order $(k-1)/a+(\ell-1)/b$ for any family of PPT constraints, even when $k$ and $\ell$ grow with $a,b$ (Proposition~\ref{prop:retained-perm}). The same holds under Bose symmetry without PPT.

For Bose-symmetric extensions under the balanced constraint or PPT across all bipartitions, suppose that $\mathsf P(d_A,d_B)$ holds and that each subsystem retained at least twice has dimension at least three. For fixed $k,\ell$, Corollary~\ref{cor:retained-unequal} gives the optimal order
\[
 \max\left\{\frac{1}{a^2b^2},\frac{\mathbf1_{k\ge2}}{a^4},\frac{\mathbf1_{\ell\ge2}}{b^4}\right\}.
\]
For two qutrits and $b=a^2$, retaining a second copy of $A$ changes the rate from $a^{-6}$ on $A_1B_1$ to $a^{-4}$ on $A_1A_2B_1$. The obstruction already occurs on $A_1A_2$. Among Bose-symmetric states on $a$ qutrits that are PPT across every bipartition, the largest trace-norm distance of the two-copy marginal to mixtures of tensor squares is of order $a^{-4}$ (Proposition~\ref{prop:quartic}). For qubits this distance vanishes.

\lead{PPT across the Alice--Bob bipartition.}
Theorem~\ref{thm:cut} requires the bipartition to split the copies of at least one party. The remaining nontrivial bipartition separates all of Alice's copies from all of Bob's. If $\mathsf P(d_A,d_B)$ holds, Theorem~\ref{thm:party} gives the optimal order for this constraint under either symmetry. It is $1/(ab)$ when one party is a qubit and $1/\max(a,b)$ when both local dimensions are at least three.

\lead{Partial transposition on a bounded number of copies.}
The Bose-symmetric rate in Theorem~\ref{thm:cut} need not hold under permutation invariance. For $a=b=n$ in $5\times4$, transposing one copy of $A$ gives order $n^{-1}$ on $A_1B_1$, whereas transposing $\lfloor n/2\rfloor$ copies of $A$ gives order $n^{-2}$ (Theorem~\ref{thm:fixed} and Corollary~\ref{cor:asymmetric}). For every fixed $h\ge1$ there are local dimensions, depending on $h$, in which the error remains of order $n^{-1}$ even if a single extension must be PPT on every subset of at most $h$ of Alice's copies.

\lead{Optimization over product states.}
Maximizing a Hermitian contraction over marginals of Bose-symmetric extensions that are PPT across all bipartitions gives an upper bound on its maximum expectation over product states. The largest gap over all Hermitian contractions equals the worst-case error on $A_1B_1$. It is also the smallest uniform additive shift of the product-state maximum that guarantees a sum-of-squares certificate with separate degree bounds $a,b$ (Corollary~\ref{cor:sos}). In dimensions admitting PPT entanglement the shift has order $(ab)^{-2}$.

\subsection{Overview of the proofs}\label{sec:proofs}

Proposition~\ref{prop:bose-only} proves Theorem~\ref{thm:unconstrained}. Sections~\ref{sec:bose-upper} and~\ref{sec:lower} prove Theorem~\ref{thm:main}. Readers interested in larger marginals can then proceed directly to Section~\ref{sec:retained} for Theorem~\ref{thm:retained}. Sections~\ref{sec:party}--\ref{sec:logical} and Appendix~\ref{app:four} give the additional arguments for Theorem~\ref{thm:classification}. Section~\ref{sec:cut} completes the proof of Theorem~\ref{thm:cut}, and Section~\ref{sec:fixed} shows why its conclusion can fail under permutation invariance.

\lead{Bose symmetry and the product of the one-sided rates.}
Theorem~\ref{thm:main} follows from a dual description of the distance in~\eqref{eq:df-distance}. We must control the expectation of each block-positive operator of bounded norm. Such an operator has nonnegative expectation on every product vector. As a function of the two local vectors, this expectation is a polynomial of degree two in each vector.

A Bose-symmetric extension defines a linear functional on polynomials in the local coordinates and their complex conjugates. PPT across every bipartition makes this functional nonnegative on squared moduli of polynomials of prescribed degrees. It can still take negative values on other nonnegative polynomials. The issue is to bound how negative these values can be.

In Section~\ref{sec:bose-upper} we localize the functional near a pair of unit vectors, following Zhao and Gan~\cite[Section~10.4]{Zhao2026}, and expand the polynomial in the two displacements. The terms of total degree at most three become a sum of squares upon adding a suitable multiple of the fourth power of the displacement norm. The remaining terms also admit a bound in terms of fourth moments.

The two displacements have respective scales $1/a$ and $1/b$. For $2\le a\le b$, rescaling the first displacement by $a/b$ brings both scales to $1/b$, so the fourth moments are $O(b^{-4})$. By homogeneity in the first vector, reversing the rescaling multiplies the bound by $(b/a)^2$. The resulting error is
\[
             (b/a)^2\,O(b^{-4})=O(1/(a^2b^2)).
\]
When $a=1$, we keep the conditional state of $A$ and approximate only the state of $B$.

\lead{Why the product rate is optimal.}
Section~\ref{sec:lower} starts from two fixed entanglement witnesses, one in $3\times3$ and one in $4\times2$. In local coordinates near a product vector, their expectations cannot be written as sums of squares of functions affine in each variable separately. We apply local filters that rescale these coordinates by factors of order $a$ and $b$. A sum-of-squares certificate with too small an additive error would yield the excluded representation in the limit.

Separation on a finite set of points then gives an extension that is PPT across all bipartitions. The filtered witness has negative expectation on its marginal and nonnegative expectation on every separable state. This proves the lower bound against all choices of $\mu$. Corollary~\ref{cor:sos} also identifies the worst-case trace-norm error with the largest additive error of the sum-of-squares relaxation over Hermitian contractions.

\lead{Why the dimension changes the exponent.}
For the lower bound in Theorem~\ref{thm:classification} we use the flag construction of Strelchuk and Oppenheim~\cite[Eq.~(2)]{Strelchuk2012}. In $3\times4$, start with the two-qutrit example from Theorem~\ref{thm:main} at $(a,b)=(n,1)$. Its marginal has error of order $n^{-2}$. Embed Bob's qutrit in $\C^4$ and choose a unit vector orthogonal to this subspace as a \emph{flag state}. Put the qutrit at a uniformly random position among $B_1,\ldots,B_n$ and prepare the other $n-1$ copies in the flag state.

This extension is permutation invariant and PPT across every bipartition. Bob can distinguish the flag from the qutrit by a projective measurement. With probability $1/n$ the marginal on $A_1B_1$ contains the original state. Otherwise it contains the flag and is separable. The distance to the separable states is exactly $1/n$ times the original distance (Section~\ref{sec:flags}), giving order $n^{-3}$. In $3\times5$ both parties can use a flag and still share a PPT entangled state in $2\times4$, giving order $n^{-2}$. In $3\times3$ even one flag leaves dimensions in which PPT implies separability.

\lead{Matching upper bounds under permutation invariance.}
Section~\ref{sec:perm-multi} proves the general $O(1/(ab))$ bound for permutation-invariant extensions with a partial transpose on $\lfloor a/2\rfloor$ copies of $A$ alone. From an extension that is PPT on every subset of Alice's copies we construct a state on a larger space that is invariant under transposition on each of her copies. This allows us to use a factorization of the cubic terms in the product-state expectation from Section~\ref{sec:party}. The resulting bound is sharp if $\chi_{11}=1$.

When $\chi_{11}=0$, the flag construction suggests looking for a reduction in local dimension. Section~\ref{sec:logical} achieves this by decomposing the partial trace $T$ from $n$ copies of a $d$-dimensional system to one copy as $T=L+R$ on the relevant inputs. The output of $L$ admits a separable approximation with error $O_d(n^{-2})$ even in the presence of a reference system. The completely positive map $R$ has a representation in which each Kraus operator has rank at most $d-1$. Its individual terms therefore have smaller local support, possibly in different subspaces.

Applying the decomposition to both subsystems gives four terms. Each entry below bounds the trace-norm error in approximating the corresponding term by a separable positive operator of the same trace, up to a dimension-dependent constant.
\[
 \mathTable
 \begin{array}{@{\hspace{.85em}}ccc@{\hspace{.85em}}}
 \toprule
     &L_B&R_B\\\midrule
 L_A & 1/(a^2b^2)&\chi_{01}/(a^2 b)\\
 R_A & \chi_{10}/(a b^2) &0\\
 \bottomrule
 \end{array}
 \qquad(\chi_{11}=0).
\]
Each pair of local Kraus operators in $R_A\otimes R_B$ preserves PPT across the Alice--Bob bipartition. Their ranks bound the local support dimensions of the output by $d_A-1$ and $d_B-1$. Since $\chi_{11}=0$, each output is separable, giving the zero entry. The same argument applies to either mixed term when the corresponding $\chi_{ij}$ vanishes. Otherwise a second representation of $R$ gives the extra factor $1/a$ or $1/b$. For $L_A\otimes L_B$, obtaining the product of the local error bounds requires control of conditional second moments. Appendix~\ref{app:four} proves the decomposition and these moment estimates.

\lead{A prescribed bipartition.}
Transposing $s$ out of $n$ copies, with $1\le s\le n/2$, leads to polynomials of degrees $n-s$ and $s$ in the coordinates and their conjugates. The lower bound in Section~\ref{sec:cut-lower} uses derivative estimates that depend on both degrees. For the upper bound in Section~\ref{sec:cut}, a polynomial kernel gives the factor $1/(ns)$ even when $s/n$ tends to zero. A separate argument covers $s=1$. Section~\ref{sec:fixed} constructs permutation-invariant examples for which these rates fail.

\lead{Larger marginals.}
The $n^{-1}$ lower bound under permutation invariance has a classical explanation. For even $n$ distribute $n/2$ zeros and $n/2$ ones uniformly over Alice's $n$ positions and take an independent tensor power on Bob's side. The error on $A_1B_1$ vanishes. Two draws without replacement are negatively correlated, whereas two draws from a mixture of i.i.d. distributions have nonnegative covariance. This gives an error of exactly $1/(n-1)$ on $A_1A_2B_1$ (Section~\ref{sec:retained}).

For Theorem~\ref{thm:retained} under Bose symmetry, divide the copies into $k+\ell$ groups and retain one copy per group. Proposition~\ref{prop:all-cuts-upper} bounds the distance to full separability. Lemma~\ref{lem:powers} combines the product-vector maximization of H\"ubener et al.~\cite[Corollary~5(i)]{Hubener} with trace-norm duality to show that this distance is unchanged if the pure factors within each party must coincide.

\subsection{Relation to previous work}\label{sec:literature}

\lead{One retained copy per party.}
Jeronimo, Wu and Xu~\cite[Theorem~1.4 and Corollary~1.5]{Jeronimo2026} give two-sided upper bounds without PPT. In our full trace norm they are $\sqrt{(d-1)/(ab)}$ for Bose symmetry and $\sqrt{(d^2-1)/(ab)}$ for permutation invariance, with $d=\min(d_A,d_B)$. They also note that the Bose-symmetric bound is optimal up to constants for $a=b$ and $d_A=d_B$~\cite[p.~6]{Jeronimo2026}. Applying~\cite[Theorem~II.7$'$]{Christandl2007} to the longer block gives $O(1/\max(a,b))$ at fixed dimensions. The isotropic-state thresholds in~\cite[Eqs.~(17)--(18)]{jakabSolymosZimboras} give the matching order after an overlap test. Navascu\'es, Owari and Plenio~\cite[Eqs.~(30)--(31)]{Navascues2009PRA} already showed, with a Dicke state, that the $1/n$ scaling of their bound on the robustness of entanglement cannot be improved. For $a=b=n$ and $d=2$, Proposition~\ref{prop:bose-only} obtains $1/n$ under permutation invariance by combining the Bose bound with qubit extendibility~\cite[Theorem~2]{Li2019} and the local random purification channel~\eqref{eq:party-lift} on the other side~\cite{GirardiMeleLami}.

\lead{One-sided bounds under PPT.}
For Bose-symmetric extensions of $B$, Navascu\'es, Owari and Plenio~\cite[Corollary~5, Eq.~(19)]{Navascues2009PRA} explicitly bound the trace-norm error by $g_n$ under a single balanced PPT constraint. See also~\cite{Navascues2009PRL}. At fixed $d_B$, $g_n\sim 2j_{d_B-2,1}^2/n^2$ by~\cite[Eq.~(11)]{Navascues2009PRA}, where $j_{\nu,1}$ is the first positive zero of the Bessel function $J_\nu$. For $a\le b$ and $b\ge2$, keeping one untransposed copy of $A$ gives the same bound $g_b$. They ask whether such bounds are optimal~\cite[Section~III]{Navascues2009PRA}. Theorem~\ref{thm:main} shows that the exponent is optimal whenever PPT entanglement is possible.

Fang and Fawzi~\cite[Theorem~15]{Fang2021} bound the support function $h_K(T)=\max_{\rho\in K}\Tr(T\rho)$ of the one-sided Bose-symmetric hierarchy with PPT across all cuts. For $n\ge C'd_B$ and block-positive $T$, their bound is $h_K(T)\le(1+Cd_B^2/n^2)h_{\Sep}(T)$. For a Hermitian contraction $H$, take $T=I+H$ and use $h_{\Sep}(T)\le2$. Subtracting the identity contribution and applying trace-norm duality gives an error of $O(d_B^2/n^2)$. Their Theorem~10 bounds the kernel parameter $\rho_2(d,n)$ from below. A lower bound on the de Finetti error requires states far from \emph{every} separable state, as in Theorem~\ref{thm:main}.

When PPT entanglement is possible, Fawzi~\cite[Theorem~1]{Fawzi2021} excludes a finite semidefinite representation of $\Sep$. Each finite extension test has a semidefinite representation and therefore cannot be exact in those dimensions. For $d_A=d_B\ge6$, Gulati, Nechita and Park~\cite[arXiv version, Theorem~8.5]{Gulati} construct fixed witnesses outside every level of the one-sided dual hierarchy of PPT Bose-symmetric extensions. Harrow, Natarajan and Wu~\cite{HNW} gave the first quantitative limits on the convergence of the hierarchy with PPT constraints: constant accuracy requires a number of levels that grows at least like $\log d$, up to lower-order factors, in the local dimension $d$. Gharibian, Hecht and Rudolph~\cite{GHR} strengthened the corresponding lower bounds on the size of general semidefinite programs. At fixed local dimensions, these results leave the rate of convergence open.

Table~\ref{tab:compare} compares the bounds obtained by the arguments below.

\begin{table}[!t]
\begin{minipage}{\linewidth}
\caption{Bounds on the worst-case trace-norm error on $A_1B_1$ for fixed $d_A,d_B\ge4$. Each upper bound holds under the balanced constraint and each lower bound holds even under PPT across all cuts. The last column gives the sharp order for either assumption.}\label{tab:compare}
\centering\tbl\setlength{\tabcolsep}{4pt}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
\multicolumn{5}{@{}l}{\textit{Bose symmetry}}\\
$(a,b)$ & One-sided bound & Hypercube upper bound & Choi--Lam embedding & Theorem~\ref{thm:main}\\
\midrule
$(1,n)$ & $O(n^{-2})$ & --- & $\Omega(n^{-4})$ & $\Theta(n^{-2})$\\
$(\lfloor\sqrt n\rfloor,n)$ & $O(n^{-2})$ & $O(n^{-2})$ & $\Omega(n^{-4})$ & $\Theta(n^{-3})$\\
$(n,n)$ & $O(n^{-2})$ & $O(n^{-4})$ & $\Omega(n^{-4})$ & $\Theta(n^{-4})$\\
\addlinespace[.6em]
\multicolumn{5}{@{}l}{\textit{Permutation invariance}}\\
$(a,b)$ &\multicolumn{2}{c}{Upper bound without using PPT} & Orthogonal flags & Theorem~\ref{thm:classification}\\
\midrule
$(1,n)$ &\multicolumn{2}{c}{$O(n^{-1})$} & $\Omega(n^{-1})$ & $\Theta(n^{-1})$\\
$(\lfloor\sqrt n\rfloor,n)$ &\multicolumn{2}{c}{$O(n^{-1})$} & $\Omega(n^{-3/2})$ & $\Theta(n^{-3/2})$\\
$(n,n)$ &\multicolumn{2}{c}{$O(n^{-1})$} & $\Omega(n^{-2})$ & $\Theta(n^{-2})$\\
\bottomrule
\end{tabular*}
\par\smallskip\raggedright\small
The first one-sided bound is stated in~\cite[Corollary~5]{Navascues2009PRA}. The next two use a partial trace. The two middle columns for Bose symmetry require the arguments in Appendices~\ref{app:restrict} and~\ref{app:embed}, starting from~\cite{Blomenhofer2026}. A dash means no decay from this argument. Appendix~\ref{app:weighted} strengthens the lower bound to $\Omega((ab)^{-2})$. Section~\ref{sec:flags} proves the flag bounds.
\end{minipage}
\end{table}

\lead{Two extension sizes and sums of squares.}
Doherty, Parrilo and Spedalieri~\cite{Doherty2004} connected symmetric extensions to sums of squares. Fang and Fawzi~\cite[Theorem~12]{Fang2021} prove one-sided duality. Gribling, Laurent and Steenkamp~\cite[Section~5.4]{Gribling2022} prove the one-sided moment characterization in Proposition~29 and explicitly note that the argument extends to unequal two-sided extensions. Doherty and Wehner~\cite{DohertyWehner} obtained a convergence rate $1/\ell$ for sums of squares of degree $\ell$ on the sphere from a real de Finetti theorem, which Fang and Fawzi~\cite{Fang2021} improved to $1/\ell^2$. On a product of two spheres, Magron~\cite[Theorem~3]{Magron2025} proved a rate $1/t^2$ in a single total order $t$. Corollary~\ref{cor:sos} gives our formulation in terms of uniform additive error, with a separate degree bound for each local vector.

Blomenhofer et al.~\cite[Theorems~2.10 and~2.17]{Blomenhofer2026} give a uniform upper bound and a matching lower bound for a particular quartic on the hypercube, both in terms of total degree. Their Theorem~2.19 extends the rate $k^{-4}$, with constants depending on the polynomial, to Archimedean sets satisfying a constraint qualification, including the unit sphere. Such constants do not bound the trace-norm distance, which requires uniformity over all Hermitian contractions. We restrict the hypercube certificate of their Theorem~2.10 to two unit spheres and apply Lemma~\ref{lem:moment} and Proposition~\ref{prop:reduction}. For the lower bound we construct a bipartite witness whose expectation on a family of product vectors reproduces the Choi--Lam quartic~\cite{ChoiLam1977}. These arguments give, for $a\le b$ and $d_A,d_B\ge4$,
\[
 b^{-4}\ \lesssim\ \db{\all}{a,b}
 \ \le\ \db{\bal}{a,b}\ \lesssim\ \min\{a^{-4},b^{-2}\},
\]
where the $b^{-2}$ term comes from the one-sided estimate. For comparable counts, including $(a,b)=(n,2n)$, the bounds obtained this way match. For $(a,b)=(\lfloor\sqrt n\rfloor,n)$ they leave a gap between $n^{-4}$ and $n^{-2}$. More generally, the ratio of $\min\{a^{-4},b^{-2}\}$ to $(ab)^{-2}$ is $\min\{a^2,(b/a)^2\}$. This ratio diverges precisely when both $a$ and $b/a$ tend to infinity.

A further substitution using Chebyshev polynomials in Appendix~\ref{app:weighted} improves the witness lower bound to $\Omega(a^{-2}b^{-2})$ for all $a,b$ when $d_A,d_B\ge4$. The proof of Theorem~\ref{thm:main} in Sections~\ref{sec:bose-upper} and~\ref{sec:lower} is independent of the hypercube bounds. It controls the two degrees separately and reaches the minimal dimensions $3\times3$ and $2\times4$. Both parts adapt the sum-of-squares method of Zhao and Gan~\cite[Section~10.4]{Zhao2026} from trigonometric polynomials on the torus to bihomogeneous polynomials on a product of spheres. On the torus they prove that the error decays as the inverse fourth power of the degree and that this order is sharp~\cite[Theorems~10.9 and~10.10]{Zhao2026}. For the upper bound we follow their localization scheme and sharpen their cubic estimate~\cite[Lemma~10.6]{Zhao2026}. For the lower bound we adapt the localization argument in their proof of Theorem~10.10.

\lead{Permutation invariance.}
A fixed PPT entangled pair suffices for the flag column of Table~\ref{tab:compare}. Place it uniformly among the $ab$ pairs of positions and fill the remaining positions with orthogonal flags. This uses the erasure flag of Strelchuk and Oppenheim~\cite[Eq.~(2), Lemma~1]{Strelchuk2012} independently on both sides. For one-sided extensions and a related family of flag states, they give a trace-norm lower bound of order $1/n$ for PPT states with an $n$-fold extension~\cite[Lemmas~2 and~3]{Strelchuk2012}. Section~\ref{sec:flags} proves that the trace-norm distance to the separable states is multiplied by exactly $1/(ab)$. If only one party can accommodate a flag, the mixed terms in~\eqref{eq:flag-classification} also use the one-sided lower bound of Theorem~\ref{thm:main}. The upper bounds in Sections~\ref{sec:perm-multi} and~\ref{sec:logical} show that these dimensional restrictions determine the optimal rate.

\lead{Other bipartitions.}
For $(1,n)$ under Bose symmetry, adapting the Jacobi polynomial argument of~\cite[Section~VI and Appendix~A]{Navascues2009PRA} gives $O(1/(nh_B))$ when the cut splits $B$ (Appendix~\ref{app:jacobicomp}). Here the second Jacobi parameter may grow with $n$, so a uniform estimate on the extreme zero is needed. Theorem~\ref{thm:cut} gives the sharp order $1/(a h_A b h_B)$ in dimensions admitting PPT entanglement whenever at least one party is split. Theorem~\ref{thm:party} treats the cut between parties. Under permutation invariance, imposing PPT on every subset of at most a fixed number of Alice's copies can still leave an error of order $1/n$ at $a=b=n$ in suitable dimensions (Theorem~\ref{thm:fixed}).

\lead{Larger marginals.}
Without PPT, the pure-state bound of Lovitz and Johnston~\cite[Theorem~B.2]{LovitzJohnston}, proved using K\"onig and Mitchison~\cite[Theorem~III.3 and Remark~III.4]{Koenig}, extends by convexity to
\[
 \Delta_{\Bose}^{\none}(n,n;k,\ell)
 \le \frac{4(k+\ell)(\max\{d_A,d_B\}-1)}{n+1}.
\]
For $m$ Bose-symmetric groups with PPT across all cuts, Brand\~ao and Christandl~\cite[arXiv version, Corollary~2]{Brandao2012} bound the distance of the one-copy-per-party marginal to full separability by $O(\sum_{i=1}^{m-1} d_i^2/k_i^2)$, where $k_i$ counts available copies. Proposition~\ref{prop:all-cuts-upper} gives a product bound governed at fixed dimensions by the two smallest copy counts. Lemma~\ref{lem:powers} converts this estimate into a bound on the de Finetti error~\eqref{eq:df-approx}. The hypercube argument also yields $O(n^{-4})$ for fixed $k,\ell$ and $a=b=n$ (Appendix~\ref{app:restrict}).

Under permutation invariance we encode sampling without replacement~\cite{Diaconis1980,Christandl2007} in a diagonal state. Every partial transpose fixes this state. Proposition~\ref{prop:retained-perm} gives matching bounds of order $(k-1)/a+(\ell-1)/b$ when $k+\ell\ge3$, uniformly even when $k$ and $\ell$ grow.

\lead{Version history.} An earlier version by Julius A. Zeiss circulated as \emph{The power of PPT in Bose-symmetric extensions} (\href{https://hexagonmath.org/2612.00375v1}{Hexagon 2612.00375v1}). The present paper supersedes and substantially expands that version.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}\protect\addvspace{3pt}}
\section{Symmetric extensions and the optimal de Finetti error}\label{sec:setup}
In finite dimensions a bipartite state admits symmetric extensions to arbitrarily many copies of one subsystem if and only if it is separable~\cite[Theorem~1]{Doherty2004}. See also the earlier work on symmetric states of composite systems~\cite{Fannes1988,Werner1989}. At each finite level the extension test gives an outer approximation to the separable states. Equation~\eqref{eq:df-distance} identifies its error with the optimal de Finetti error for a marginal on one copy of each subsystem.

\lead{Extensions.}
We need the multipartite setting to prove the bounds for larger marginals in Section~\ref{sec:retained}. For $m\ge2$ let $A_i=\C^{d_i}$ and $\mathbf k=(k_1,\ldots,k_m)$ with $k_i\ge1$. Here $k_i$ counts the \emph{available} copies of $A_i$ and we retain one copy per party. In the bipartite case $\mathbf k=(a,b)$. An extension of a state $\rho$ on $\bigotimes_i A_i$ is a state $X$ on $\bigotimes_i A_i^{\otimes k_i}$ whose marginal on the first copy of each $A_i$ equals $\rho$. The copies may be correlated. We use the following notation for the two symmetry conditions.
\begin{description}[leftmargin=4.8em,style=multiline,font=\normalfont]
\item[$\Perm$] A \emph{permutation-invariant extension} is invariant under conjugation by independent permutations of the $k_i$ copies of each $A_i$.
\item[$\Bose$] A \emph{Bose-symmetric extension} is supported on $\bigotimes_i\Sym^{k_i}(A_i)$, where $\Sym^k(A)$ denotes the symmetric subspace of $A^{\otimes k}$.
\end{description}
Bose symmetry implies permutation invariance. Under either condition we may choose any one copy of each $A_i$ to recover $\rho$.

\lead{PPT constraints.}
Positivity of $X^{T_S}$ is independent of the local bases used to define transposition. By permutation invariance, it depends on $S$ only through the numbers of copies of each $A_i$ belonging to $S$. We write $\mathcal D_{\mathcal S}^{\mathcal C}(\mathbf k)$ for the set of states admitting an extension of symmetry $\mathcal S$ that satisfies every constraint in $\mathcal C$ simultaneously. Our main choices of $\mathcal C$ are as follows.
\begin{description}[leftmargin=4.8em,style=multiline,font=\normalfont]
\item[$\none$] No PPT constraint is imposed.
\item[$\party$] For $m=2$, require PPT across $A^{\otimes a}:B^{\otimes b}$, the Alice--Bob bipartition.
\item[$\bal$] Require $X^{T_S}\succeq0$ for one set $S$ containing exactly $\lfloor k_i/2\rfloor$ copies of each $A_i$.
\item[$\all$] Require $X^{T_S}\succeq0$ for every subset $S$ of the tensor factors.
\end{description}
Sections~\ref{sec:split-one}--\ref{sec:fixed} also consider partial transposes on subsets of specified sizes.

\lead{Worst-case error.}
Let $\Sep$ be the convex hull of pure product states on $\bigotimes_i A_i$. Extending each local pure state by its tensor power gives $\Sep\subseteq\mathcal D$ for every $\mathcal D=\mathcal D_{\mathcal S}^{\mathcal C}(\mathbf k)$ above. Both sets are compact and convex. In the notation of~\eqref{eq:retained}, the multipartite error is
\begin{equation}\label{eq:delta-def}
 \Delta_{\mathcal S}^{\mathcal C}(\mathbf k)=\max_{\rho\in\mathcal D_{\mathcal S}^{\mathcal C}(\mathbf k)}
       \min_{\sigma\in\Sep}\norm{\rho-\sigma}_1,\qquad
 \dist_1(\rho,\Sep)=\min_{\sigma\in\Sep}\norm{\rho-\sigma}_1 .
\end{equation}
We keep the number of parties and the local dimensions fixed unless stated otherwise. We write $\lesssim$ for an upper bound up to a multiplicative constant and $\asymp$ for matching upper and lower bounds. Subscripts indicate which parameters the constants may depend on.

\subsection{Trace-norm duality and entanglement witnesses}
We use two equivalent forms of~\eqref{eq:delta-def}. One asks how far a marginal lies from the separable states. The other asks how much an observable can distinguish that marginal from the entire set of separable states.

For a Hermitian operator $H$ and a tuple $u=(u_1,\ldots,u_m)$, put
\[
 p_H(u)=\bra{\bigotimes_i u_i}H\ket{\bigotimes_i u_i},
 \qquad h_{\mathcal D}(H)=\max_{\rho\in\mathcal D}\Tr(H\rho).
\]
In particular, $h(H)=h_{\Sep}(H)$ is the maximum of $p_H$ over tuples of unit vectors. A Hermitian operator $W$ is \emph{block-positive} if $p_W(u)\ge0$ for every $u$. If it also has a negative eigenvalue, it is an \emph{entanglement witness}.

For fixed $\rho$, trace-norm duality expresses $\norm{\rho-\sigma}_1$ as the maximum of $\Tr(H(\rho-\sigma))$ over Hermitian contractions $H$. The minimax theorem allows us to interchange this maximum with the minimum over $\sigma\in\Sep$, since the objective is bilinear in $H$ and $\rho-\sigma$ and the two sets are compact and convex. Hence
\begin{equation}\label{eq:duality}
 \dist_1(\rho,\Sep)=
 \max_{\substack{H=H^*\\\norm H_{\op}\le1}}\big(\Tr(H\rho)-h(H)\big).
\end{equation}
For the upper bounds we take $W=h(H)I-H$. Then $W$ is block-positive, $\norm W_{\op}\le2$, and the expression being maximized is $-\Tr(W\rho)$. For the lower bounds, any block-positive contraction $W$ gives $\dist_1(\rho,\Sep)\ge-\Tr(W\rho)$ by taking $H=-W$. Maximizing~\eqref{eq:duality} over $\rho\in\mathcal D$ gives
\begin{equation}\label{eq:gap}
 \Delta_{\mathcal S}^{\mathcal C}(\mathbf k)=
 \max_{\substack{H=H^*\\\norm H_{\op}\le1}}\big(h_{\mathcal D}(H)-h(H)\big).
\end{equation}

\subsection{From one PPT constraint to PPT across all bipartitions}\label{sec:reduction}
The following reduction explains why a single balanced partial transpose gives the same rates as PPT across every bipartition. We choose which copies to discard according to the partial transpose that we want to realize on the reduced state.

\begin{proposition}[PPT constraints on reduced states]\label{prop:reduction}
Let $X$ be an extension with symmetry $\mathcal S$ and assume that $k_i=1$ for at most one $i$. Suppose $X^{T_S}\succeq0$, where $S$ contains $s_i$ copies of $A_i$. Set $k_i'=\min(s_i,k_i-s_i)$ for $k_i>1$ and $k_i'=1$ otherwise. If every $k_i'$ is positive, the reduced state on $k_i'$ copies of each $A_i$ has symmetry $\mathcal S$ and is PPT across all bipartitions. In particular, for the balanced partial transpose,
\begin{equation}\label{eq:reduction}
 \mathcal D_{\mathcal S}^{\bal}(\mathbf k)\subseteq
 \mathcal D_{\mathcal S}^{\all}(\mathbf k'),\qquad
 k_i'=\max(1,\lfloor k_i/2\rfloor)\ge k_i/3 .
\end{equation}
\end{proposition}
\begin{proof}
Fix a subset $R$ of the retained copies. We want the marginal to be PPT across $R:R^c$. Since $X^{T_{S^c}}=(X^{T_S})^\T$, replacing $S$ by its complement preserves positivity. The same holds for $R$ and the reduced state. If one party has a single copy, choose the complements independently so that both $S$ and $R$ exclude that copy. This is the only step that uses the restriction on the number of such parties.

For each $i$ with $k_i>1$, let $r_i$ count the copies of $A_i$ in $R$. Retain $r_i$ copies from $S$ and $k_i'-r_i$ from $S^c$. Both choices are possible because each side contains at least $k_i'$ copies of $A_i$. Tracing out the other copies of $X^{T_S}$ realizes precisely the partial transpose on $R$, since a transpose on a discarded copy does not affect the partial trace. Permutation invariance ensures that the underlying marginal is the same for every choice after relabelling. Partial trace also preserves Bose symmetry when present. Figure~\ref{fig:balanced-cut} illustrates the choice of copies.
\end{proof}
\begin{figure}[t]
\centering
\resizebox{.98\linewidth}{!}{\begin{tikzpicture}[
  >=Stealth,
  font=\footnotesize,
  node/.style={rectangle, rounded corners=2.5pt, minimum width=0.76cm, minimum height=0.56cm, inner sep=1pt, line width=0.75pt},
  tnode/.style={node, draw=transedge, fill=transfill, text=black},
  unode/.style={node, draw=untransedge, fill=untransfill, text=black},
  bnode/.style={rectangle, rounded corners=2.5pt, minimum width=0.68cm, minimum height=0.52cm, inner sep=1pt, line width=0.85pt},
  btnode/.style={bnode, draw=transedge, fill=transfill, text=black},
  bunode/.style={bnode, draw=untransedge, fill=untransfill, text=black},
  trnode/.style={bnode, draw=traceedge, fill=tracefill, text=black!45, dashed, line width=0.6pt},
  brace/.style={decorate, decoration={brace, amplitude=4pt}, line width=0.6pt},
  mbrace/.style={decorate, decoration={brace, amplitude=4pt, mirror}, line width=0.6pt}
]

\begin{scope}[xshift=0cm]
  \node[anchor=west, font=\small] at (0.0, 4.02) {\textbf{(a)} Balanced partial transpose $T_S$ on $X$ ($a=4,\,b=6$)};

  \draw[rounded corners=5pt, fill=symbox, draw=symedge, line width=0.6pt]
    (0.0, 1.98) rectangle (7.48, 2.92);
  \draw[rounded corners=5pt, fill=symbox, draw=symedge, line width=0.6pt]
    (0.0, 0.56) rectangle (7.48, 1.50);

  \node[anchor=center, text=black!80] at (0.68, 2.45) {$A^{\otimes a}$};
  \node[anchor=center, text=black!80] at (0.68, 1.03) {$B^{\otimes b}$};

  \draw[rounded corners=4pt, draw=transedge, fill=transfill, fill opacity=0.45, dashed, line width=0.8pt]
    (1.36, 0.42) rectangle (4.22, 3.06);

  \draw[dotted, thick, black!55] (4.35, 0.28) -- (4.35, 3.20);

  \node[tnode] (a1) at (2.79, 2.45) {$A_1^{\mathsf{T}}$};
  \node[tnode] (a2) at (3.73, 2.45) {$A_2^{\mathsf{T}}$};
  \node[unode] (a3) at (4.97, 2.45) {$A_3$};
  \node[unode] (a4) at (5.91, 2.45) {$A_4$};

  \node[tnode] (b1) at (1.85, 1.03) {$B_1^{\mathsf{T}}$};
  \node[tnode] (b2) at (2.79, 1.03) {$B_2^{\mathsf{T}}$};
  \node[tnode] (b3) at (3.73, 1.03) {$B_3^{\mathsf{T}}$};
  \node[unode] (b4) at (4.97, 1.03) {$B_4$};
  \node[unode] (b5) at (5.91, 1.03) {$B_5$};
  \node[unode] (b6) at (6.85, 1.03) {$B_6$};

  \draw[brace, transedge] (2.41, 3.16) -- (4.11, 3.16)
    node[midway, above=4pt, font=\scriptsize, text=transedge] {$\abs{S_A} = \lfloor a/2\rfloor$};
  \draw[brace, untransedge] (4.59, 3.16) -- (6.29, 3.16)
    node[midway, above=4pt, font=\scriptsize, text=untransedge] {$\abs{S_A^c} = \lceil a/2\rceil$};

  \draw[mbrace, transedge] (1.47, 0.34) -- (4.11, 0.34)
    node[midway, below=4pt, font=\scriptsize, text=transedge] {$\abs{S_B} = \lfloor b/2\rfloor$};
  \draw[mbrace, untransedge] (4.59, 0.34) -- (7.23, 0.34)
    node[midway, below=4pt, font=\scriptsize, text=untransedge] {$\abs{S_B^c} = \lceil b/2\rceil$};

  \node[anchor=center, font=\scriptsize, text=transedge] at (2.68, -0.52) {$S = S_A \cup S_B$ (transposed)};
  \node[anchor=center, font=\scriptsize, text=untransedge] at (5.92, -0.52) {$S^c$ (untransposed)};
\end{scope}

\draw[black!18, line width=0.6pt] (7.95, -0.62) -- (7.95, 4.18);

\begin{scope}[xshift=8.32cm]
  \node[anchor=west, font=\small] at (0.0, 4.02) {\textbf{(b)} Partial transpose on $R$ for $(a',b')=(2,3)$ (Prop.~\ref{prop:reduction})};

  \draw[rounded corners=5pt, fill=symbox, draw=symedge, line width=0.6pt]
    (0.0, 1.98) rectangle (5.72, 2.92);
  \draw[rounded corners=5pt, fill=symbox, draw=symedge, line width=0.6pt]
    (0.0, 0.56) rectangle (5.72, 1.50);

  \node[anchor=center, text=black!80, font=\scriptsize] at (0.36, 2.45) {Alice};
  \node[anchor=center, text=black!80, font=\scriptsize] at (0.36, 1.03) {Bob};

  \draw[rounded corners=4pt, draw=transedge!70, fill=transfill, fill opacity=0.35, dashed, line width=0.7pt]
    (0.74, 0.42) rectangle (3.16, 3.06);
  \draw[dotted, thick, black!50] (3.26, 0.28) -- (3.26, 3.20);

  \node[trnode] (ba1) at (1.95, 2.45) {$A_1^{\mathsf{T}}$};
  \node[btnode] (ba2) at (2.77, 2.45) {$A_2^{\mathsf{T}}$};
  \node[bunode] (ba3) at (3.75, 2.45) {$A_3$};
  \node[trnode] (ba4) at (4.57, 2.45) {$A_4$};

  \node[trnode] (bb1) at (1.13, 1.03) {$B_1^{\mathsf{T}}$};
  \node[btnode] (bb2) at (1.95, 1.03) {$B_2^{\mathsf{T}}$};
  \node[btnode] (bb3) at (2.77, 1.03) {$B_3^{\mathsf{T}}$};
  \node[bunode] (bb4) at (3.75, 1.03) {$B_4$};
  \node[trnode] (bb5) at (4.57, 1.03) {$B_5$};
  \node[trnode] (bb6) at (5.39, 1.03) {$B_6$};

  \node[font=\scriptsize, text=black!50] at (1.95, 3.24) {$\Tr$};
  \node[font=\scriptsize, text=black!50] at (4.57, 3.24) {$\Tr$};
  \node[font=\scriptsize, text=black!50] at (1.13, 0.20) {$\Tr$};
  \node[font=\scriptsize, text=black!50] at (4.57, 0.20) {$\Tr$};
  \node[font=\scriptsize, text=black!50] at (5.39, 0.20) {$\Tr$};

  \node[font=\scriptsize, text=black!75] at (4.49, -0.52) {Retain $\abs{R_A}=1$ copy of $A$ and $\abs{R_B}=2$ copies of $B$ from $S$};

  \draw[->, line width=0.9pt, black!75] (5.84, 1.74) -- (6.52, 1.74)
    node[midway, above=2pt, font=\scriptsize] {$\Tr$};

  \draw[rounded corners=5pt, fill=white, draw=black!65, line width=0.8pt]
    (6.62, 0.48) rectangle (8.98, 3.00);
  \node[font=\footnotesize] at (7.80, 2.74) {$Y^{T_R} \succeq 0$};

  \node[btnode, minimum width=0.58cm, minimum height=0.46cm, font=\scriptsize] at (7.42, 2.12) {$A_1^{\mathsf{T}}$};
  \node[bunode, minimum width=0.58cm, minimum height=0.46cm, font=\scriptsize] at (8.18, 2.12) {$A_2$};

  \node[btnode, minimum width=0.58cm, minimum height=0.46cm, font=\scriptsize] at (7.10, 1.24) {$B_1^{\mathsf{T}}$};
  \node[btnode, minimum width=0.58cm, minimum height=0.46cm, font=\scriptsize] at (7.80, 1.24) {$B_2^{\mathsf{T}}$};
  \node[bunode, minimum width=0.58cm, minimum height=0.46cm, font=\scriptsize] at (8.50, 1.24) {$B_3$};

  \node[font=\scriptsize, text=black!70] at (7.80, 0.72) {$(a',b') = (2,3)$};
\end{scope}
\end{tikzpicture}}

\caption{The balanced PPT constraint for $(a,b)=(4,6)$ implies PPT across all bipartitions of the reduced state on $(a',b')=(2,3)$ copies. Red denotes transposed subsystems. In (b) we trace out the subsystems in dashed boxes. The retained set contains one transposed copy of $A$ and two transposed copies of $B$.}\label{fig:balanced-cut}
\end{figure}

If either local dimension is one, every bipartite state is separable. In dimensions $2\times2$, $2\times3$ and $3\times2$, PPT implies separability~\cite{Horodecki1996}. Hence $\mathcal D_{\mathcal S}^{\party}(a,b)=\mathcal D_{\mathcal S}^{\all}(a,b)=\Sep$ for all $a,b$. The balanced PPT constraint also characterizes separability whenever $\max(a,b)\ge2$. For $(a,b)=(1,1)$, the balanced PPT constraint is vacuous and the maximum distance in these three dimensions is one. Indeed, dephasing a pure state in its Schmidt basis gives a separable state at trace-norm distance $2\sqrt{p(1-p)}\le1$, where $p,1-p$ are the squared Schmidt coefficients. Convexity gives the upper bound for mixed states, and the maximally entangled two-qubit state below attains it.

\subsection{Symmetry alone and PPT across the Alice--Bob bipartition}\label{sec:weaker}
We first prove Theorem~\ref{thm:unconstrained}. The upper bound follows by extending only the subsystem with more copies. For the lower bound we construct a two-sided Bose-symmetric extension attaining the same order.

\begin{proposition}[No PPT constraints]\label{prop:bose-only}
Let $1\le a\le b$ and $d=\min(d_A,d_B)\ge2$. Then
\begin{equation}\label{eq:bose-only}
 \frac{2(d-1)}{bd}\le\db{\none}{a,b}\le \frac{2(d_B-1)}{b+d_B-1},
 \qquad \dppt{\none}{a,b}\asymp_{d_A,d_B}\frac1b .
\end{equation}
If $d=2$, then $\dppt{\none}{a,b}\le1/\sqrt{ab}$. In particular,
\[
 \db{\none}{n,n}=\dppt{\none}{n,n}=1/n\qquad (d=2).
\]
\end{proposition}
\begin{proof}
\emph{Upper bounds.} Trace out all but one copy of $A$. For Bose-symmetric extensions the bound follows from Navascu\'es, Owari and Plenio~\cite[Corollary~5, Eq.~(16)]{Navascues2009PRA}. For permutation-invariant extensions it follows from the finite quantum de Finetti theorem with a reference system~\cite{Christandl2007}.

\emph{Lower bound.} The single-row diagrams used in~\cite[Eq.~(17)]{jakabSolymosZimboras} suggest working on two symmetric subspaces of equal size. We construct the extension and derive the trace-norm lower bound explicitly. Choose a $d$-dimensional subspace on each side. Take the maximally entangled vector between two copies of $\Sym^b(\C^d)$. In the normalized occupation number basis, write
\[
 D_b=\binom{b+d-1}{d-1},\qquad
 \ket{\Omega_b}=\frac1{\sqrt{D_b}}\sum_{|\mathbf r|=b}
   \ket{\mathbf r}\otimes\ket{\mathbf r},\qquad
 \ket{\Phi_d}=\frac1{\sqrt d}\sum_{i=1}^d\ket{ii}.
\]
Trace out $b-a$ copies of $A$ from $\proj{\Omega_b}$. Denote the resulting Bose-symmetric extension by $X$. Contracting the original vector with $\bra{\Phi_d}$ on $A_1B_1$ gives
\[
  \bra{\Phi_d}_{A_1B_1}\ket{\Omega_b}
       =\sqrt{\frac{b+d-1}{bd}}\,\ket{\Omega_{b-1}},
\]
where $\Omega_0=1$. Indeed, for a remaining occupation vector $\mathbf s$ with $|\mathbf s|=b-1$, the coefficient of $\ket{\mathbf s}\otimes\ket{\mathbf s}$ is $\sum_i(s_i+1)/(b\sqrt{dD_b})=(b+d-1)/(b\sqrt{dD_b})$. The Hermitian contraction $H=2\proj{\Phi_d}-I$ has $h(H)=2/d-1$, since the largest squared overlap of a product vector with $\Phi_d$ is $1/d$. Thus~\eqref{eq:duality} gives
\[
 \dist_1(X_{A_1B_1},\Sep)
 \ge 2\left(\frac{b+d-1}{bd}-\frac1d\right)=\frac{2(d-1)}{bd}.
\]
This construction also supplies the lower bound for permutation-invariant extensions.

\emph{The qubit case.} For this argument the order of $a,b$ is immaterial, so we may take $A$ to be a qubit. For an extension with Bose support, the bound of Jeronimo, Wu and Xu~\cite[Theorem~1.4]{Jeronimo2026} is $1/\sqrt{ab}$ in the full trace norm. Their Corollary~1.5 for permutation invariance gives $\sqrt{3}/\sqrt{ab}$. We can retain the smaller constant as follows.

For $a\ge2$, apply Li et al.~\cite[Theorem~2]{Li2019} to the marginal on $A_1B^{\otimes b}$, treating $B^{\otimes b}$ as the reference. This gives an extension supported on $\Sym^a(A)$ on Alice's side, which holds automatically for $a=1$. Section~\ref{sec:spin} also proves this replacement directly. Average over Bob's permutations to restore his symmetry without changing the prescribed marginal. Apply the local channel~\eqref{eq:party-lift} on Bob's side. The resulting extension has support on $\Sym^a(A)\otimes\Sym^b(B\otimes B')$, where $B'$ is a copy of $B$. The smaller local dimension is still two. The Bose bound and contractivity under tracing out $B'$ now give $1/\sqrt{ab}$. At $a=b=n$ the lower bound is $1/n$, proving equality.
\end{proof}

Since $2(d-1)/d\ge1$, Proposition~\ref{prop:bose-only} and~\eqref{eq:df-distance} prove Theorem~\ref{thm:unconstrained} for $a\le b$. Exchange $A$ and $B$ for $a>b$.

We now impose PPT across $A^{\otimes a}:B^{\otimes b}$. This makes the marginal PPT but leaves all copies of each party on the same side of the bipartition. The following theorem covers precisely the nontrivial bipartition excluded from Theorem~\ref{thm:cut}.

\begin{thm}[PPT across the Alice--Bob bipartition]\label{thm:party}
For either symmetry $\mathcal S$, if $\mathsf P(d_A,d_B)$ holds, then
\[
 \Delta_{\mathcal S}^{\party}(a,b)\asymp_{d_A,d_B}
 \begin{cases}
  1/\max(a,b) & \min(d_A,d_B)\ge3,\\
  1/(ab) & \min(d_A,d_B)=2 .
 \end{cases}
\]
\end{thm}
Section~\ref{sec:party} proves the theorem. The two cases already differ in the smallest dimensions admitting PPT entangled states. For $a=b=n$, PPT across the Alice--Bob bipartition gives order $n^{-1}$ in $3\times3$ and $n^{-2}$ in $2\times4$. The balanced PPT constraint gives order $n^{-4}$ in both examples under either symmetry assumption.

\section{Upper bound for Bose-symmetric extensions with PPT constraints}\label{sec:bose-upper}

We prove the upper bound in Theorem~\ref{thm:main} for an arbitrary number of parties. We will also use this multipartite version in Section~\ref{sec:retained} when we retain several copies of a subsystem. Let $m\ge2$ and let $X$ be a state supported on $\bigotimes_{i=1}^m\Sym^{k_i}(A_i)$, with $A_i=\C^{d_i}$ and $k_i\ge1$. Write $X_r$ for the marginal on $r_i$ copies of each $A_i$, $0\le r_i\le k_i$. In particular, $X_{(1,\ldots,1)}=\rho$ and $X_{(0,\ldots,0)}=1$.

By~\eqref{eq:duality}, we need to bound how negative $\Tr(W\rho)$ can be for a block-positive operator $W$ of bounded norm. The polynomial $p_W$ is nonnegative on product vectors. If we could write it as a sum of squares of sufficiently low degree, PPT across all bipartitions would imply $\Tr(W\rho)\ge0$. Instead we approximate $p_W$ locally by its cubic Taylor polynomial. Lemma~\ref{lem:cubic} gives a sum-of-squares certificate after a quartic correction. The fourth moments of the localization kernels then control the error. The choice of scale for each party in Proposition~\ref{prop:all-cuts-upper} gives the dependence on the two smallest numbers of copies. The localization scheme follows Zhao and Gan~\cite[Section~10.4]{Zhao2026}, who prove the corresponding bound for trigonometric polynomials on the torus with a squared polynomial kernel of fourth moment $O(N^{-4})$, local cubic models and their quartic sum-of-squares completion.

\subsection{The moment functional}
\label{app:moments}

Suppose first that $X$ is a convex combination of projectors onto vectors of the form $\bigotimes_i u_i^{\otimes k_i}$, with each $u_i$ a unit vector. The matrix entries of $X_r$ are then moments of the coordinates of the local vectors. Averaging independently over the phases of the $u_i$ leaves $X_r$ unchanged and sets to zero each moment with unequal degrees in $u_i$ and $\bar u_i$ for some $i$. We use this prescription for an arbitrary Bose-symmetric extension, adapting the bipartite moment construction of Gribling, Laurent and Steenkamp~\cite[Section~5.4]{Gribling2022} to $m$ parties.

Let $I=(I_1,\ldots,I_m)$, where $I_i$ is an ordered list of basis indices for $A_i$, with repetitions allowed. We call $r=(|I_1|,\ldots,|I_m|)$ the type of $I$ and write $u_I=\prod_i\prod_{\alpha\in I_i}u_{i,\alpha}$. Let $\deg_i$ denote total degree in the coordinates of $u_i$ and $\bar u_i$. For polynomials with $\deg_i\le2k_i$ for all $i$, define $L_X$ by complex linear extension of
\[
 L_X(u_I\bar u_J)=
 \begin{cases}
  \bra I X_r\ket J &\text{if $I,J$ both have type $r$},\\
  0 &\text{otherwise}.
 \end{cases}
\]
Since $X_r$ is supported on the tensor product of the local symmetric subspaces, its matrix entries are invariant under independent permutations of the row and column indices for each party. Thus $L_X$ is well defined. Hermiticity implies that $L_X$ is real on real-valued polynomials.

\begin{lemma}[Moments of a Bose-symmetric extension]\label{lem:moment}
The functional $L_X$ has the following properties.
\begin{enumerate}
\item[(i)] $L_X(1)=1$ and $L_X(\bigotimes_i\proj{u_i})=\rho$ entrywise, hence $L_X(p_W)=\Tr(W\rho)$.
\item[(ii)] $L_X((\norm{u_i}^2-1)g)=0$ whenever $\deg_i g\le2k_i-2$ and $\deg_j g\le2k_j$ for $j\ne i$.
\item[(iii)] If $X$ is PPT across all bipartitions, then $L_X(\abs q^2)\ge0$ whenever $\deg_i q\le k_i$ for all $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) follows from the definition. For (ii), multiplication by $\sum_\alpha u_{i,\alpha}\bar u_{i,\alpha}$ preserves any difference between the types of the two multi-indices. If both have type $r$, the sum over the additional diagonal index takes the partial trace of $X_{r+\mathbf e_i}$ over one copy of $A_i$, giving $X_r$. The degree bound ensures $r_i<k_i$.

For (iii), we reduce each contribution to a quadratic form in a partial transpose of a marginal. Group the monomials of $q$ by the tuple of differences $\delta_i$ between their degrees in $u_i$ and $\bar u_i$. Cross terms between groups vanish under $L_X$. Within one group, we first make the degrees equal. Let $r_i$ be the maximum total degree in $u_i,\bar u_i$. Each monomial has degree $s_i\le r_i$ of the same parity as $r_i$, since both are congruent to $\delta_i$ modulo two. Multiply that monomial by $\prod_i(\norm{u_i}^2)^{(r_i-s_i)/2}$. By part (ii), this leaves the value of $L_X$ on the squared modulus of the group sum unchanged, since the degree in each pair of variables $u_i,\bar u_i$ after squaring is at most $2r_i\le2k_i$.

After expanding these factors, all monomials have degrees $(r_i+\delta_i)/2$ in $u_i$ and $(r_i-\delta_i)/2$ in $\bar u_i$. Each is a coordinate of
\[
 \ket\Psi=\bigotimes_i\big(
 \ket{u_i}^{\otimes(r_i+\delta_i)/2}
 \otimes\ket{\bar u_i}^{\otimes(r_i-\delta_i)/2}\big),
\]
so the modified sum is $\braket{w}{\Psi}$ for some $w$. Applying $L_X$ entrywise to $\proj\Psi$ gives $X_r^{T_S}$, where $S$ indexes the conjugated tensor factors. As $X_r^{T_S}$ is a partial trace of $X^{T_S}$,
\[
 L_X(\abs{\braket{w}{\Psi}}^2)=\bra w X_r^{T_S}\ket w\ge0.
\]
Summing over the groups proves (iii).
\end{proof}

\lead{Moment matrices and the GNS construction.}
Suppose $X$ is PPT across all bipartitions. Let $\mathcal P_{\mathbf k}$ be the space of polynomials in $u,\bar u$ with $\deg_i p\le k_i$ for each $i$. By Lemma~\ref{lem:moment}(iii), the moment matrix
\[
 M_X=\bigl(L_X(\overline{p}\,q)\bigr)_{p,q}
\]
indexed by the monomials in $\mathcal P_{\mathbf k}$ is positive semidefinite. Quotienting $\mathcal P_{\mathbf k}$ by $\{p:L_X(|p|^2)=0\}$ gives a finite-dimensional Hilbert space with inner product
$\langle[p],[q]\rangle_X=L_X(\overline{p}\,q)$.
This is the finite-degree analogue of the first step of the Gelfand--Naimark--Segal (GNS) construction~\cite[Eqs.~(15)--(16)]{Pironio2010}. The Navascu\'es--Pironio--Ac\'in (NPA) hierarchy uses an analogous Gram matrix indexed by words in measurement operators~\cite[Proposition~4, Eq.~(7)]{NPA2008}. Here the variables commute and the degrees are bounded separately for each party. We need only the inner product. A representing measure on the product of spheres would make $\rho$ separable by part~(i), whereas Theorem~\ref{thm:main} supplies entangled examples for two parties.

\subsection{Localization on spheres}\label{app:kernels}
Identify $A_i$ with $\R^{2d_i}$ using $u\cdot c=\Re\braket uc$. The kernels below concentrate around $u=c$ and have fourth moment of order at most $(l+1)^{-4}$ in fixed dimension. We will integrate over the centers $c$ before applying $L_X$ in the variable $u$. Since $L_X$ is defined only up to a prescribed degree, we record the polynomial identities needed to use Lemma~\ref{lem:moment}(ii).

\begin{lemma}[A kernel with a fourth-moment bound]
\label{lem:kernels}
Let $D \ge 2$. For every integer $l \ge 0$, there is a real polynomial $g_l$ of degree at most $l$ in one variable such that $K_l(u, c) = g_l(u\cdot c)^2$ satisfies, for all $u \in S^{D-1}$ and the uniform probability measure $\de c$ on $S^{D-1}$,
\begin{align}
\int_{S^{D-1}} K_l(u, c)\,\de c &= 1, \nonumber \\
\int_{S^{D-1}} K_l(u, c)\norm{u - c}^4\,\de c &= \beta_l \le 1400D^4 (l + 1)^{-4}.
\label{eq:kernel-bounds}
\end{align}
Moreover, there are polynomials $h_{l,0}(u)$ of degree at most $\max(0, 2l - 2)$ (with $h_{0,0} = 0$) and $h_{l,4}(u)$ of degree at most $2l + 2$ such that, for every $u \in \mathbb{R}^D$,
\begin{align}
&\int_{S^{D-1}} K_l(u, c)\,\de c - 1 = (\norm{u}^2 - 1)\,h_{l,0}(u), \nonumber \\
&\int_{S^{D-1}} K_l(u, c)\norm{u - c}^4\,\de c - \beta_l \nonumber \\
&\qquad\qquad\qquad\quad = (\norm{u}^2 - 1)\,h_{l,4}(u).
\label{eq:kernel-poly-id}
\end{align}
\end{lemma}

The proof in Appendix~\ref{app:analytic} uses a power of the Fej\'er kernel, as does the kernel on the circle in~\cite[Lemma~10.7]{Zhao2026}.

\subsection{A sum-of-squares bound for cubic polynomials}\label{sec:wt2}

Our aim is to bound the value of a cubic polynomial under a functional that is nonnegative on squares. The following one-dimensional argument first controls the homogeneous cubic term pointwise. Averaging over two points with mean zero eliminates the linear term.

\begin{lemma}[A pointwise bound on the cubic term]\label{lem:line-cubic}
Let $w+L+H+C+Q$ be a nonnegative real polynomial on $\R^N$, with homogeneous parts of degrees zero through four in the indicated order. Then $w\ge0$, $Q\ge0$ and, pointwise,
\[
 H+2\sqrt{wQ}\ge0,\qquad C^2\le4Q\big(H+2\sqrt{wQ}\big).
\]
\end{lemma}
\begin{proof}
Evaluating at the origin gives $w\ge0$. On any line the coefficient of degree four must be nonnegative, so $Q\ge0$. Fix a vector $v$, a scalar $u\in\R$ and $d>0$. The two roots of $s^2=us+d$ have opposite signs, so we can choose a mean-zero random variable $S$ supported on these roots. The relation $S^2=uS+d$ gives
$\E S^2=d$, $\E S^3=du$ and $\E S^4=d(u^2+d)$. Evaluating the polynomial at $Sv$, taking the expectation and dividing by $d$ gives
\[
 0\le w/d+H(v)+uC(v)+(u^2+d)Q(v).
\]
The infimum of $w/d+dQ(v)$ over $d>0$ is $2\sqrt{wQ(v)}$, also when either factor vanishes. The resulting quadratic in $u$ is nonnegative on the whole line. Its constant term and discriminant give the bounds, with $C(v)=0$ if $Q(v)=0$.
\end{proof}

\begin{lemma}[Closedness of the sum-of-squares cone]\label{lem:closed}
If $E$ is a finite-dimensional real vector space of continuous real-valued functions on a compact metric space, the cone $\Sigma(E)$ of sums of squares of elements of $E$ is closed in the uniform norm.
\end{lemma}
\begin{proof}
If $E=\{0\}$ the claim is immediate. Otherwise choose a probability measure with full support and let $v$ be the column vector of an orthonormal basis of $E$ in $L^2$ of this measure. Each sum of squares has the form $v^\T Gv$ with $G\succeq0$, and its integral is $\Tr G$. Uniform convergence of a sequence of such functions therefore bounds the traces of the Gram matrices. A subsequence of the matrices converges to a positive semidefinite matrix representing the limit function.
\end{proof}

Zhao and Gan~\cite[Lemma~10.6, Eq.~(10.25)]{Zhao2026} prove the next statement with coefficient $6000N^6$. We obtain $48N+1$ by expanding the cubic part in an eigenbasis of a positive semidefinite quadratic form. Section~S4 of the supplement gives a second proof by matching moments through degree three.

\begin{lemma}[Quartic correction of a cubic polynomial]\label{lem:cubic}
Suppose $J$ is a real polynomial of degree at most three in $N\ge1$ variables, and
$J(t)\ge-M\norm{t}^4$ for all $t\in\R^N$, where $M\ge0$. Then $J(t)+(48N+1)M\norm{t}^4$ is a sum of squares of polynomials of degree at most two. In particular, every real linear functional $\Lambda$ on polynomials of degree at most four that is nonnegative on such squares satisfies
\[
 \Lambda(J)\ge-(48N+1)M\,\Lambda(\norm{t}^4).
\]
\end{lemma}
\begin{proof}
We prove the inequality for $\Lambda$ and then use separation to obtain the sum-of-squares representation. The bilinear form $(q,r)\mapsto\Lambda(qr)$ on real polynomials of degree at most two is positive semidefinite. If $\Lambda(1)=0$, Cauchy--Schwarz with the constant polynomial $1$ shows that every moment of degree at most two vanishes. Applying the same inequality to linear and quadratic monomials shows that the cubic moments also vanish.

\emph{Centering.} We may now normalize $\Lambda$ so that $\Lambda(1)=1$ and set $\mu=\Lambda(t)$ and $x=t-\mu$. Write
\[
 A=\Lambda(\norm t^4),\qquad B=\Lambda(\norm x^4),\qquad
 g=\Lambda(\norm x^2),\qquad h=\norm\mu^2 .
\]
Then $(g+h)^2=\Lambda(\norm t^2)^2\le A$. To control the fourth moment after centering, write $\norm x^2-g=(\norm t^2-g-h)-2\mu^\T x$. Squaring and using $(s-t)^2\le2s^2+2t^2$ and $\Lambda((\mu^\T x)^2)\le hg$ gives
\[
 B-g^2\le 2\big(A-(g+h)^2\big)+8hg=2A-2(g-h)^2.
\]
In particular $B\le3A$.

\emph{Decomposing the cubic term.} Expand the nonnegative polynomial
\[
 P(x)=J(\mu+x)+M\norm{\mu+x}^4=w+L(x)+H(x)+C(x)+M\norm x^4
\]
by degree. Lemma~\ref{lem:line-cubic} gives
\[
 H_+(x)=H(x)+2\sqrt{Mw}\,\norm x^2\ge0,\qquad
 |C(x)|\le2\sqrt{M H_+(x)}\,\norm x^2 .
\]
We will write $C(x)=\sum_i x_iq_i(x)$ with each quadratic $q_i$ controlled by a single eigenvalue of $H_+$. Choose an orthonormal eigenbasis with $H_+(x)=\sum_i\lambda_i x_i^2$ and $\lambda_1\ge\cdots\ge\lambda_N\ge0$. Put $y_i=\sum_{j\ge i}x_j e_j$ and $y_{N+1}=0$. The difference $C(y_i)-C(y_{i+1})$ vanishes for $x_i=0$, so it equals $x_i q_i(x)$ for a homogeneous quadratic $q_i$. Summing these differences gives the desired decomposition.

On $\operatorname{span}\{e_i,\ldots,e_N\}$ we have $|C(v)|\le K_i\norm v^3$ with $K_i=2\sqrt{M\lambda_i}$. For a unit vector $v$ in this span,
\[
 \partial_i C(v)=C(v+e_i/2)-C(v-e_i/2)-C(e_i)/4 .
\]
The two shifted vectors have norms at most $3/2$, and the sum of their squared norms is $5/2$. Hence $|\partial_i C(v)|\le ((3/2)(5/2)+1/4)K_i=4K_i$. The segment from $y_{i+1}$ to $y_i$ lies in the ball of radius $\norm x$. Homogeneity and the mean value theorem give $|q_i(x)|\le4K_i\norm x^2$, which also holds for $x_i=0$ by continuity.

\emph{Bounding the cubic moment.} The two positive semidefinite quadratic forms $4K_i\norm x^2\pm q_i(x)$ are sums of squares of linear forms, so their product is a sum of squares of quadratics. Applying $\Lambda$ to the product gives $\Lambda(q_i^2)\le16K_i^2 B=64M\lambda_i B$. Applying Cauchy--Schwarz twice gives
\[
 |\Lambda(C)|\le\sum_i\sqrt{\Lambda(x_i^2)\Lambda(q_i^2)}
 \le8\sqrt{MB}\sum_i\sqrt{\lambda_i\Lambda(x_i^2)}
 \le8\sqrt{NMB\,\Lambda(H_+)} .
\]
Now $\Lambda(L)=0$ and
$w-2\sqrt{Mw}\,g+MB=(\sqrt w-\sqrt M\,g)^2+M(B-g^2)\ge0$.
Completing the square yields
\[
 \Lambda(P)\ge\Lambda(H_+)-8\sqrt{NMB\,\Lambda(H_+)}\ge-16NMB.
\]
Subtracting $MA$ and using $B\le3A$ proves the functional inequality.

Finally, apply Lemma~\ref{lem:closed} to polynomials of degree at most two restricted to the unit ball. An identity on the ball is a polynomial identity, so the sum-of-squares cone is closed in the space of polynomials of degree at most four. If $J+(48N+1)M\norm t^4$ were outside the cone, a separating functional would contradict the inequality just proved.
\end{proof}

\subsection{Rescaling the local variables}\label{app:separate}

For two parties with $2\le a\le b$, the kernels localize the two variables on scales $1/a$ and $1/b$ at fixed dimensions. A bound by the larger of the two fourth moments would give only $O(a^{-4})$. We multiply the first displacement by $a/b$ so that both fourth moments are $O(b^{-4})$. Reversing this rescaling costs just $(b/a)^2$ because $p_W$ is quadratic in the first variable. We apply the same argument to $m$ parties, with $a$ and $b$ the two smallest numbers of copies.

\begin{proposition}[Multipartite bound for Bose-symmetric extensions]\label{prop:all-cuts-upper}
For $m\ge2$ parties with $k_1\le\cdots\le k_m$ and $\mathcal C\in\{\all,\bal\}$,
\begin{equation}\label{eq:multipartite-ppt}
 \db{\mathcal C}{\mathbf k}\le
 C_m\Big(\sum_i d_i\Big)\max_{i<j}\left(\frac{d_i d_j}{k_i k_j}\right)^2
 \lesssim_{\mathbf d}\frac{1}{k_1^2 k_2^2}.
\end{equation}
\end{proposition}
\begin{proof}
First suppose that $X$ is PPT across all bipartitions. We prove a local bound by fourth moments, average over the centers of the kernels, and then choose the scale factors.
Write $a=k_1$, $b=k_2$ and assume for now that $a\ge2$. By \eqref{eq:duality} it suffices to bound $\Tr(W\rho)$ from below for $W=h(H)I-H$ with $H$ a Hermitian contraction. The polynomial $p=p_W$ is nonnegative on all tuples of local vectors, and $\norm W_{\op}\le2$.

\emph{Localization.} Choose unit vectors $c_i$ and scale factors $0<\lambda_i\le1$. Put $\ell_i=k_i-2$ and $t_i=\lambda_i(u_i-c_i)$. Define
\[
 K=\prod_i K_{\ell_i}(u_i,c_i),\qquad L_c(g)=L_X(Kg(t)).
\]
Write $K=G^2$ with $G(u)=\prod_i g_{\ell_i}(u_i\cdot c_i)$ as in Lemma~\ref{lem:kernels}. For $p,q$ of degree at most two in each $t_i$, the choice $\ell_i=k_i-2$ ensures that $G p(t)$ and $G q(t)$ belong to $\mathcal P_{\mathbf k}$. In the Hilbert space of Section~\ref{app:moments} we therefore have
\begin{equation}\label{eq:Lc-pos}
 L_c(\overline p\,q)=\langle [G p(t)],[G q(t)]\rangle_X,
 \qquad L_c(|q|^2)=\norm{[G q(t)]}_X^2\ge0 .
\end{equation}
By homogeneity, with $\lambda_*=\prod_i\lambda_i$,
\[
 \lambda_*^2p(u)=p\big((\lambda_i c_i+t_i)_i\big)=J(t)+T(t),
\]
where $J$ is the Taylor polynomial of total degree at most three at the origin and $T$ is the remainder. Our local estimate is the following inequality, with $N=2\sum_i d_i$,
\begin{equation}\label{eq:local-lower}
 L_c(J+T)\ge-C_m N L_c(\norm t^4),\qquad \norm t^2=\sum_i\norm{t_i}^2 .
\end{equation}

\emph{Local estimate for two parties.} The remainder is $T=p_W(t_1,t_2)$ and satisfies
$0\le T\le 2\norm{t_1}^2\norm{t_2}^2\le\norm t^4/2$ pointwise. Thus $J\ge-\norm t^4/2$ and Lemma~\ref{lem:cubic} gives $L_c(J)\ge-\tfrac{48N+1}{2} L_c(\norm t^4)$. Although $L_c$ need not be positive on every nonnegative polynomial, $T+2\norm{t_1}^2\norm{t_2}^2$ is a sum of squared moduli by $W+2I\succeq0$. The identity
$\norm t^4-4\norm{t_1}^2\norm{t_2}^2=(\norm{t_1}^2-\norm{t_2}^2)^2$
therefore gives $L_c(T)\ge-L_c(\norm t^4)/2$. Together these bounds give \eqref{eq:local-lower} with $C_2=25$.

\emph{Cubic Taylor polynomial for three or more parties.} For a subset $S$ of the parties let $v_S=\bigotimes_{i\in S}t_i$, with $v_\varnothing=1$. Expanding both the bra and the ket in the expectation of $W$ gives terms of the form $v_S^*W_{SU}v_U$. We obtain $W_{SU}$ by contracting the bra and ket with $\lambda_i c_i$ at the indices outside $S$ and $U$, respectively. Thus $\norm{W_{SU}}_{\op}\le2$. There are at most $4^m$ terms, each bounded in modulus by $2\norm t^{|S|+|U|}$. For $\norm t\le1$, summing over $|S|+|U|\ge4$ gives $|T|\le2\cdot4^m\norm t^4$. For $\norm t\ge1$, summing over $|S|+|U|\le3$ gives the same bound for $|J|$. Since $J+T\ge0$, we have $J\ge-2\cdot4^m\norm t^4$ everywhere. Lemma~\ref{lem:cubic} and \eqref{eq:Lc-pos} give the required lower bound for $L_c(J)$.

\emph{Terms of degree at least four.} We must still bound $L_c(T)$. A pointwise bound on the remainder alone does not suffice, since we only know positivity on squares. We apply Cauchy--Schwarz to each term of degree $|S|+|U|\ge4$ using~\eqref{eq:Lc-pos}, with one copy of the Hilbert space for each vector component. For every $|S|\ge2$,
\[
 L_c(\norm{v_S}^2)\le 4^{|S|-2}L_c(\norm t^4).
\]
Indeed, remove extra factors one at a time using
\[
 4-\norm{t_i}^2=4(1-\lambda_i^2)+\norm{t_i+2\lambda_i c_i}^2
                      +2\lambda_i^2(1-\norm{u_i}^2).
\]
After multiplication by the remaining squared norms, the last term vanishes under $L_c$ by Lemma~\ref{lem:moment}(ii). The first two terms contribute nonnegative quantities by~\eqref{eq:Lc-pos}. The final product of two squared norms occurs in the expansion of $\norm t^4$, and all the remaining terms are sums of squares.

If $|S|,|U|\ge2$, Cauchy--Schwarz gives
\[
 |L_c(v_S^*W_{SU}v_U)|
 \le 2 \sqrt{L_c(\norm{v_S}^2)L_c(\norm{v_U}^2)}
 \le C_m L_c(\norm t^4).
\]
Otherwise take the complex conjugate if needed so that $|S|\le1$. We move enough factors from the ket to the bra to apply the same estimate. Choose $F\subseteq U\setminus S$ of size $2-|S|$ and rewrite the scalar as
\[
  (v_S\otimes\overline{v_F})^* M v_{U\setminus F}.
\]
Rearranging the entries of $W_{SU}$ gives the matrix $M$. Since $W_{SU}$ has at most $\max_i d_i$ rows,
$\norm M_{\op}\le\fr M=\fr{W_{SU}}\le2\sqrt{\max_i d_i}$.
Each vector now contains factors from at least two distinct parties. Complex conjugation preserves the norm of each factor, so the preceding Cauchy--Schwarz bound holds with $2$ replaced by $2\sqrt{\max_i d_i}$. This proves $|L_c(T)|\le C_m\sqrt{\max_i d_i}\,L_c(\norm t^4)$ and hence \eqref{eq:local-lower}.

\emph{Averaging over the centers.} Integrate over the unit vectors $c_i$ independently with respect to the uniform probability measures. The kernel identities \eqref{eq:kernel-poly-id} give
\begin{align*}
 \int L_X(Kp)\,\de c&=L_X(p),\\
 \int L_c(\norm{t_i}^4)\,\de c&=\lambda_i^4\beta_{\ell_i}.
\end{align*}
Indeed, the integrands have degree at most $2\ell_i+4=2k_i$ in each pair $u_i,\bar u_i$. Factoring out $\norm{u_i}^2-1$ lowers this degree by two, as required by Lemma~\ref{lem:moment}(ii). Since $m\sum_i\norm{t_i}^4-\norm t^4$ is the sum of $(\norm{t_i}^2-\norm{t_j}^2)^2$ over $i<j$, this gives
\begin{equation}\label{eq:balanced-scales}
 \lambda_*^2\Tr(W\rho)\ge-C_m N\sum_i\lambda_i^4(d_i/k_i)^4 ,
\end{equation}
using $\ell_i+1\ge k_i/2$. 

\emph{Choice of scale factors.} For fixed dimensions the choice $\lambda_1=a/b$ and $\lambda_i=1$ for $i>1$ already gives the order $1/(a^2b^2)$. To make the dimension dependence explicit, order the ratios $x_i=d_i/k_i$ as $x_{(1)}\ge x_{(2)}\ge\cdots$. Set $\lambda_i=\min(1,x_{(2)}/x_i)$. At most one factor $\lambda_i$ is smaller than one, namely the one corresponding to a strict maximum of the $x_i$. Thus $\lambda_*=x_{(2)}/x_{(1)}$ and every $\lambda_i x_i\le x_{(2)}$. After dividing by $\lambda_*^2$, the magnitude of the lower bound is at most $C_m N x_{(1)}^2x_{(2)}^2$.

\emph{At least one unextended party.} When $a=1$, the PPT bound for Bose-symmetric extensions~\cite[arXiv version, Corollary~2]{Brandao2012} gives the required order by placing the unextended party last. We give a self-contained proof using the same kernels as above. Leave the first party unchanged and integrate
\[
 L_X\Big(\proj{u_1}\prod_{i>1}K_{k_i}(u_i,c_i)\Big)
 \otimes\bigotimes_{i>1}\proj{c_i}
\]
over $c_2,\ldots,c_m$. The first factor is positive semidefinite by Lemma~\ref{lem:moment}(iii), since its quadratic form at $v$ is $L_X$ applied to $|\braket v{u_1}|^2\prod_{i>1}K_{k_i}$. The integral is a fully separable state by normalization of the kernels and the sphere constraints.

Fix a party $i>1$ and write $D=2d_i=2d$, $k=k_i$. For a unit vector $u$, let $s=\E (u\cdot c)^2$ under the probability measure $K_k(u,c)\,\de c$. Invariance under orthogonal transformations fixing $u$ gives the real second moment
$\alpha uu^\T+(1-\alpha)I_D/D$ with $\alpha=(Ds-1)/(D-1)$. Applying the real-to-complex coordinate matrix $[I_d\ \ iI_d]$ on the left and its adjoint on the right yields
\[
 \int K_k(u,c)\proj c\,\de c=\alpha\proj u+(1-\alpha)I_d/d.
\]
The identity holds modulo $\norm u^2-1$ with quotient degree at most $2k-2$. Indeed divide the polynomial difference by $\norm u^2-1$ in the last real coordinate. The affine remainder vanishes at both signs of that coordinate over the open unit ball in the other variables, so it vanishes identically.

Consequently, by Lemma~\ref{lem:moment}(ii), the separable state is obtained by applying the local maps $R\mapsto\alpha_i R+(1-\alpha_i)(\Tr R)I_{d_i}/d_i$ to the corresponding subsystems of $\rho$. Since $\sin^2\phi\le\norm{u-c}^2$ for the angle $\phi$ between $u$ and $c$, we have $0\le1-\alpha_i\le2\sqrt{\beta_{k_i}}\lesssim d_i^2/k_i^2$. If all $\alpha_i\ge0$, a telescoping sum for the action of these depolarizing channels bounds the trace-norm error by $2\sum_{i>1}(1-\alpha_i)$. If any $\alpha_i<0$, the same bound follows because the trace-norm distance between states is at most two. Since $d_1/k_1\ge1$, the sum is bounded by the right side of~\eqref{eq:multipartite-ppt} after increasing $C_m$.

\emph{Balanced PPT constraint.} If at most one party has a single copy, Proposition~\ref{prop:reduction} gives the bound under the single balanced PPT constraint with an additional factor of at most $3^4$. If two or more parties have a single copy, the trace-norm bound of two suffices.
\end{proof}

For $m=2$, identity~\eqref{eq:df-distance} now gives the de Finetti measure in Theorem~\ref{thm:main}. In particular one may take $C_{d_A,d_B}=O((d_A+d_B)d_A^2d_B^2)$. The proof does not establish optimality of these dimension factors.

\section{Lower bounds and sum-of-squares certificates}\label{sec:lower}
We now prove the lower bound in Theorem~\ref{thm:main}. The proof reverses the construction in Section~\ref{sec:bose-upper}. There we used PPT to obtain a functional that is nonnegative on squares. Here we separate a polynomial from a cone of sums of squares and use the separating functional to construct a Bose-symmetric extension that is PPT across all bipartitions.

We start with fixed entanglement witnesses in $3\times3$ and $4\times2$, the minimal local dimensions admitting PPT entanglement up to exchange of the parties. Applying a local filter on each subsystem gives a witness whose expectation on the constructed marginal is bounded above by a negative constant independent of $a,b$. The norm of the filtered witness grows at most as $a^2b^2$, which gives the rate after normalization. The filters are motivated by the rescaling argument of Reznick~\cite{Reznick2005} and its use for entanglement witnesses by Doherty, Parrilo and Spedalieri~\cite{Doherty2004}. We adapt the localization argument in the proof of~\cite[Theorem~10.10]{Zhao2026} to control the two degrees separately.

\subsection{Constructing PPT extensions by separation}
For any number of parties, fix a block-positive operator $W$ on $\bigotimes_i H_i$. We rescale the local coordinates for all parties except possibly one.
\begin{itemize}
\item For each party with rescaled coordinates, fix a unit vector $e_i$, write $P_i=\proj{e_i}$, $Q_i=I-P_i$, and take $v_i=e_i+x_i$ with $x_i$ in the unit ball of a real subspace of $e_i^\perp$. This may be the whole complex orthogonal complement viewed as a real vector space. The number of copies is $k_i\ge1$.
\item For one party with $k_i=1$ we may instead use unscaled coordinates and take $v_i=x_i$ on a real unit sphere. In this case we use the identity as the local filter.
\end{itemize}
Write $f(x)=p_W(v(x))$. Let $\calA$ be the space of real polynomials that are affine in each rescaled variable separately and linear and homogeneous in the unscaled variable, if present. We express all complex coordinates in terms of their real and imaginary parts and use $\Sigma(E)$ as in Lemma~\ref{lem:closed}.

\begin{proposition}[PPT extensions from local filters]\label{prop:grid}
Suppose $f\notin\Sigma(\calA)$ on this domain. There exist $0<\eta\le1/64$ and $c>0$, depending only on $W$, the reference vectors and the coordinate spaces, such that for every choice $0<r_i\le\eta/k_i$ for the rescaled variables, with
\[
 D=\bigotimes_i D_i,\qquad D_i=P_i+r_i^{-1}Q_i
 \quad\text{for rescaled variables},\qquad D_i=I\quad\text{otherwise},
\]
there is a state $X$ supported on $\bigotimes_i\Sym^{k_i}(H_i)$ that is PPT across all bipartitions. Its reduced state $\rho$ on one copy of each $H_i$ satisfies
\begin{equation}\label{eq:grid-2}
                  \Tr(DWD\,\rho)<-c .
\end{equation}
Moreover, $X$ is a real linear combination of $O(\prod_i k_i)$ projectors onto vectors of the form $\bigotimes_i u_i^{\otimes k_i}$. If the reference vectors $e_i$ and all admissible $x_i$ have real entries in the chosen bases, then $X$ is invariant under every partial transpose. The reality assumption also applies to the unscaled variable, if present.
\end{proposition}

The filter sends $e_i+r_i x_i$ to $e_i+x_i$. Thus the values of the filtered polynomial near the reference vectors encode $f$ on the whole domain. We use a first-order Taylor approximation near each reference vector. Bounds on a finite set of points on a circle control the approximation error for the polynomials being squared. If the shifted witness polynomial admitted a sum-of-squares representation, applying the approximation to each variable in turn would approximate $f$ arbitrarily closely by sums of squares from $\calA$. We show that this is already impossible on a fixed finite set.

\lead{Interpolation points.} For each rescaled variable choose a real orthonormal basis with vectors $b_j$ and set
\[
 K_i=\{0\}\cup\{\pm b_j/2\}_j\cup\{(b_j+b_l)/2:j<l\}.
\]
A polynomial of degree at most two that vanishes on this set has zero constant term by evaluation at the origin. The points on the coordinate axes then give zero linear and diagonal coefficients, and the remaining points give zero mixed coefficients. For the unscaled variable, take a real orthonormal basis $(b_j)$ and add the unit vectors $(b_j+b_l)/\sqrt2$ for $j<l$. These points determine homogeneous quadratics. Thus $K=\prod_i K_i$ determines every polynomial of degree at most two in each rescaled variable and homogeneous of degree two in the unscaled variable, if present. In particular, if $f$ agreed on $K$ with a sum of squares from $\calA$, that equality would hold on the entire domain.

It follows from $f\notin\Sigma(\calA)$ and Lemma~\ref{lem:closed} that
\begin{equation}\label{eq:grid-3}
 d_0=\dist_{\infty,K}\big(f,\Sigma(\calA|_K)\big)>0 .
\end{equation}

\begin{lemma}[Affine approximation from samples on circles]\label{lem:sample}
Fix one rescaled variable with $n=k_i$, $r=r_i$ and $nr\le 1/64$. Form a finite set $S_i$ of unit vectors by including the reference vector $e=e_i$ and the points
\[
 u(x)=\frac{e+rx}{\sqrt{1+r^2\norm{x}^2}}\quad(x\in K_i).
\]
For each $x\ne0$ in $K_i$ also include the points $e\cos t_j+v\sin t_j$ with $v=x/\norm x$ and $t_j=2\pi(j+1/2)/(8n)$, $0\le j<8n$. For a homogeneous polynomial $q$ of degree $n$ taking values in a real Hilbert space, put
\[
 B=\max_{u\in S_i}\frac{\norm{q(u)}}{\norm{D_i u}},\quad
 (E_iq)(x)=\sqrt{1+r^2\norm{x}^2}\,q(u(x)),\quad
 (A_iq)(x)=q(e)+r\,\dd q(e)[x].
\]
Then $\norm{E_iq}_{\infty,K_i}\le\sqrt2 B$ and $\norm{E_iq-A_iq}_{\infty,K_i}\le 3nrB$.
\end{lemma}
\begin{proof}
Since $D_i(e+rx)=e+x$, we have $\norm{(E_iq)(x)}\le B\norm{e+x}\le\sqrt2 B$. To estimate the error, restrict $q$ to the circle through $e$ and $u(x)$. For $x\ne0$ put $G(t)=q(e\cos t+v\sin t)$, and take $h(t)=1$ for even $n$ and $h(t)=\cos t$ for odd $n$. Then
\[
 U(t)=\frac{G(t)-h(t)G(0)}{\sin t}
\]
is a trigonometric polynomial of degree at most $n-1$, with $U(0)=G'(0)$. Indeed $\cos^n t-h(t)$ is divisible by $\sin^2t$ and every remaining monomial contains $\sin t$. At the nodes $|\sin t_j|\ge1/(4n)$ and $\norm{D_i(e\cos t_j+v\sin t_j)}\le1+|\sin t_j|/r$. Thus
\[
  \norm{U(t_j)}\le \big(r^{-1}+2/|\sin t_j|\big)B\le(r^{-1}+8n)B.
\]
By Bernstein's inequality \cite{bern}, applied to scalar projections, $\norm{U'}_\infty\le n\norm U_\infty$. A maximizer is within $\pi/(8n)$ of a node, giving
\[
 \norm U_\infty\le (1-\pi/8)^{-1}(r^{-1}+8n) B\le 2B/r.
\]
At $\theta=\arctan(r\norm x)$ the difference $(E_iq)(x)-(A_iq)(x)$ is
$(h(\theta)/\cos\theta-1)G(0)+\tan\theta\,[U(\theta)-U(0)]$.
Here $\abs{h(\theta)/\cos\theta-1}\le r^2/2$, while $\theta\le\tan\theta\le r$ and $\norm{U'}_\infty\le 2nB/r$. The error is therefore at most $(r^2/2+2nr)B\le3nrB$. For $x=0$ it vanishes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:grid}]
\emph{Excluding a sum of squares.} Set $S=\prod_i S_i$, using $S_i=K_i$ for the unscaled variable. Let $\calE$ consist of the restrictions to $S$ of real polynomials on the ambient vector spaces that are homogeneous of degree $k_i$ in each $u_i$. Since the same polynomial is used on all the circles, its directional derivatives at $e_i$ depend linearly on the direction. Write $V=DWD$, which is block-positive since $D$ is a tensor product of local operators.

Fix $0<\eta\le1/64$ and $0<c\le1$, to be chosen below. Suppose $p_V+c=\norm q^2$ on $S$ for a finite vector $q$ of such polynomials. Since $\norm{D_i u_i}\ge1$ on unit vectors,
\begin{equation}\label{eq:grid-4}
 \max_{u\in S}\frac{\norm{q(u)}}{\prod_i\norm{D_i u_i}}\le(\norm W_{\op}+1)^{1/2}.
\end{equation}
Apply Lemma~\ref{lem:sample} to each rescaled variable. For the unscaled variable take $E_i=A_i$ to be restriction to its interpolation points. Put $E=\prod_i E_i$ and $A=\prod_i A_i$. Then $Aq$ has entries in $\calA|_K$ and
\begin{equation}\label{eq:grid-5}
  \norm{Eq}_{\infty,K}\le C,\qquad
  \norm{Eq-Aq}_{\infty,K}\le C\eta .
\end{equation}
To see this, apply each estimate with the other variables fixed and divide by the remaining weights in~\eqref{eq:grid-4}. With the weighted supremum norm on the left of~\eqref{eq:grid-4} and the ordinary supremum norm in each variable after evaluation, each $E_i$ has norm at most $\sqrt2$, each $A_i$ at most $2$, and each difference at most $3\eta$. The bounds follow by writing the difference of products as a telescoping sum. Each operation preserves the degrees in the remaining variables, and the estimates are independent of the number of squares.

For $u(x)$ as in Lemma~\ref{lem:sample}, the factors in $E$ cancel the normalization of each $e_i+r_i x_i$. Since $D_i(e_i+r_i x_i)=e_i+x_i$,
\[
 \norm{Eq(x)}^2=f(x)+c\prod_{i\ {\rm scaled}}(1+r_i^2\norm{x_i}^2).
\]
The function $\norm{Aq}^2$ belongs to $\Sigma(\calA|_K)$. The difference of squared norms in \eqref{eq:grid-5} is bounded by $(\norm{Eq}_{\infty,K}+\norm{Aq}_{\infty,K})\norm{Eq-Aq}_{\infty,K}=O(\eta)$. Equations \eqref{eq:grid-3}--\eqref{eq:grid-5} imply $d_0\le C_1\eta+C_2 c$ for constants independent of the numbers of copies and the radii. Choosing first $\eta\le1/64$ and then $c\le1$ sufficiently small contradicts this inequality. Hence $p_V+c\notin\Sigma(\calE)$ on $S$.

\emph{Construction of the extension by separation.}
By Lemma~\ref{lem:closed} and the finite-dimensional separation theorem there is a real linear functional $L(g)=\sum_{u\in S}l_u g(u)$ with $L(q_0^2)\ge0$ for every $q_0\in\calE$ and $L(p_V+c)<0$. Define
\[
 \Psi(u)=\bigotimes_i u_i^{\otimes k_i},\qquad
 Y=\sum_{u\in S}l_u\proj{\Psi(u)} .
\]
For a subset $J$ of the copies, let $\Psi_J$ be obtained from $\Psi$ by complex conjugating the tensor factors indexed by $J$. For every vector $z$,
\[
 \langle z,Y^{T_J}z\rangle=L\big(|\langle z,\Psi_J\rangle|^2\big)\ge0,
\]
because the real and imaginary parts of the inner product belong to $\calE$. The coefficients $l_u$ can have either sign. Nevertheless, taking $J=\varnothing$ gives $Y\succeq0$. For the reduced operator $Y_1$ on one copy of each subsystem, $\Tr(VY_1)+c\Tr Y=L(p_V+c)<0$, so $Y\ne0$. Taking $X=Y/\Tr Y$ proves \eqref{eq:grid-2}. Each $S_i$ has $O(k_i)$ points. If the vectors are real, transposition fixes every local projector, proving the last assertion.
\end{proof}

\subsection{Entanglement witnesses in the minimal local dimensions}\label{app:lower-filter}
To apply Proposition~\ref{prop:grid} we need a nonnegative polynomial that fails the sum-of-squares condition in local coordinates. In each of the dimensions $3\times3$ and $4\times2$ we exhibit a block-positive operator $W$ for which $p_W((1,x),(1,y))$ cannot be written as a sum of squares of real biaffine polynomials, that is, polynomials affine in each of $x$ and $y$ separately.

\lead{The Choi witness in $3\times3$.} With cyclic indices $0,1,2$ and $\ket\Omega=\sum_i\ket{ii}$, take the Choi witness~\cite{Choi1975}
\begin{equation}\label{eq:choi}
 W_3=\sum_{i=0}^2(2\proj{ii}+\proj{i,i+1})-\proj\Omega .
\end{equation}
Set $W=W_3$. To verify block positivity, put $x_j=|u_j|$, $y_j=|v_j|$. Then
\[
\bra{u\otimes v} W \ket{u\otimes v} \ge \sum_{j=0}^2 d_j y_j^2 - \Bigl(\sum_{j=0}^2 x_j y_j\Bigr)^2
\]
with $d_j = 2x_j^2 + x_{j-1}^2$. When every $x_j > 0$, setting $t_j = x_{j-1}^2 / x_j^2$ gives $t_0 t_1 t_2 = 1$, hence $t_0 t_1 + t_1 t_2 + t_2 t_0 \ge 3$ by the arithmetic--geometric mean inequality, which rearranges to
\[
\sum_{j=0}^2 \frac{x_j^2}{d_j} = \sum_{j=0}^2 \frac{1}{2 + t_j} \le 1.
\]
Cauchy--Schwarz on $\sum_j (x_j/\sqrt{d_j})(\sqrt{d_j}\,y_j)$ then yields $(\sum_j x_j y_j)^2 \le \sum_j d_j y_j^2$, and continuity covers vanishing $x_j$.

Moreover, $W$ is the direct sum of $2I_3 - \proj{\Omega}$ on $\mathrm{span}\{\ket{00},\ket{11},\ket{22}\}$ (eigenvalues $-1, 2, 2$), the identity on $\mathrm{span}\{\ket{01},\ket{12},\ket{20}\}$, and zero on $\mathrm{span}\{\ket{10},\ket{21},\ket{02}\}$, so $\norm{W}_{\op} = 2$.

Choose the zeroth basis vector in each local space as the reference vector and restrict the coordinates to be real. A sum of squares of biaffine polynomials would give, by polynomial identity and homogenization, $p_{W_3}(u,v)=\norm{\sum_{i,j}c_{ij}u_i v_j}^2$ for real $u,v$. Comparing coefficients of $u_i^2v_j^2$ gives $\norm{c_{ii}}=1$ and $c_{i+1,i}=0$. For $i\ne j$ at least one of $c_{ij},c_{ji}$ vanishes. Comparing the coefficients of $u_i u_j v_i v_j$ therefore yields $\ip{c_{ii}}{c_{jj}}=-1$. Three unit vectors cannot be pairwise antipodal.

\lead{The Ha--Kye witness in $4\times2$.} Fawzi~\cite[Appendix~A, Proposition~3]{Fawzi2021} proved that the dehomogenized polynomial below is not a sum of squares. We give a short variant of his proof using the zeros of the Ha--Kye form~\cite{Ha2016}. Put $v=(1,z)$ and initially $w=\bar z$. Set $t=zw$, $A=4+3t-2(z+w)$ and $D_0=4+2t$. Take the Hermitian witness determined by
\[
 p_W(u,v)=u^*M(z,w)u,\qquad
 M(z,w)=\begin{pmatrix}
 A&2z-2&0&0\\
 2w-2&2&z&0\\
 0&w&2t&-t-2z\\
 0&0&-t-2w&D_0
 \end{pmatrix}.
\]
Homogenizing $M$ gives a Hermitian matrix of forms of bidegree $(1,1)$ in $v,\bar v$. The leading two-by-two block is positive definite with determinant $D_0$. Its Schur complement is $hh^*/D_0$ with $h=(-t-2z,D_0)^\T$. This proves block positivity by homogeneity and continuity. Direct multiplication gives
\[
 M(z,w)X(z,w)=0,\qquad X=(2z(1-z),\,zA,\,-D_0,\,-w(2+z))^\T .
\]

Suppose $p_W((1,x_2,x_3,x_4),(1,z))$ were a sum of squares of real biaffine polynomials. Equality on the unit balls implies a polynomial identity, so it holds for all complex coordinates. Write each polynomial being squared as
\[
 g=2\Re\left(b_0(z,w)+\sum_{j=2}^4 b_j(z,w)x_j\right)
\]
with complex affine $b_j$ in $z,w$. Comparing the coefficients of $(\Re x_2)^2$ and $(\Im x_2)^2$ shows that $b_2$ is constant for every factor. Indeed their respective sums of squares are both the constant $M_{22}=2$, so each affine coefficient is bounded on the entire complex plane.

For $z\notin\{0,1\}$ substitute $x_j=X_j/X_1$. Since $X$ lies in the kernel of $M$, the sum of squares vanishes at this point. Each $g$ must therefore vanish separately. With $N=\sum_{j=2}^4 b_j X_j$, this says
\[
 b_0+\frac{N(z,w)}{2z(1-z)}
     +b_0^\#+\frac{N^\#(z,w)}{2w(1-w)}=0 ,
\]
where $\#$ conjugates coefficients and exchanges $z,w$. After clearing denominators the identity holds in the two \emph{independent} indeterminates $z,w$, since the change from $\Re z,\Im z$ to $z,\bar z$ is invertible over $\C$. Substitution at $z=0,1$ therefore gives $N(0,w)=N(1,w)=0$. Explicitly,
\begin{align*}
 0&=-4b_3(0,w)-2w b_4(0,w),\\
 0&=(2+w)b_2-(4+2w)b_3(1,w)-3w b_4(1,w).
\end{align*}
Since $b_3,b_4$ are affine, the first identity forces $b_3(0,w)=cw$ and $b_4(0,w)=-2c$. The coefficients of $w$ in $b_3(1,w)$ and $b_4(1,w)$ are therefore $c$ and $0$, respectively. The coefficient of $w^2$ in the second identity is $-2c$, so $c=0$. At $z=w=0$ every factor is then independent of $x_4$, contradicting $M_{44}(0,0)=4$.

\lead{Conclusion of the lower bound.} Apply Proposition~\ref{prop:grid} with $r_A=\eta/a$, $r_B=\eta/b$ and normalize $DWD$ to have operator norm one. Since $\norm{DWD}_{\op}\le\norm W_{\op}/(r_A^2r_B^2)$, \eqref{eq:duality} and \eqref{eq:grid-2} give a Bose-symmetric extension that is PPT across all bipartitions and whose marginal satisfies
\[
 \dist_1(\rho,\Sep)\ge \frac{c\eta^4}{\norm W_{\op}\,a^2b^2}.
\]
Taking the smaller of the two constants gives a universal lower bound. By exchanging the parties if necessary, embedding the local spaces isometrically and extending the witnesses by zero, we obtain the same bound in all dimensions admitting PPT entanglement.

By~\eqref{eq:df-distance}, this lower bound holds for every $\omega_\mu$ and finishes the proof of Theorem~\ref{thm:main}. The separation argument specifies a finite set of projectors and proves the existence of signed weights. Proposition~S2.1 of the supplement gives an alternative construction with explicit weights and constants.

\subsection{Sharp additive errors for biquadratic optimization}\label{sec:sos-value}
We can express the error in Theorem~\ref{thm:main} as the smallest uniform additive shift needed for a sum-of-squares certificate. Let $h_{a,b}^{\all}$ denote the support function of the set of marginals of Bose-symmetric extensions that are PPT across all bipartitions. Let $\Sigma_{a,b}$ be the cone of sums of squares of real polynomials in the real and imaginary coordinates of $u,v$, where each polynomial is homogeneous of degrees $a,b$ in the two sets of variables before squaring. Membership in this cone means equality on the product of the two complex unit spheres.

\begin{corollary}\label{cor:sos}
For any Hermitian $H$ one has
\begin{equation}\label{eq:optimal-sos}
 h_{a,b}^{\all}(H)=\min\{t:t-p_H\in\Sigma_{a,b}\}.
\end{equation}
Consequently the smallest $\varepsilon\ge0$ such that $h(H)+\varepsilon-p_H\in\Sigma_{a,b}$ for every Hermitian contraction $H$ equals $\db{\all}{a,b}$. It has order $(ab)^{-2}$ if $\mathsf P(d_A,d_B)$ holds and is zero otherwise.
\end{corollary}
\begin{proof}
Given a sum-of-squares representation of $t-p_H$, homogenize the left-hand side to obtain
\[
 t\norm u^{2a}\norm v^{2b}-p_H(u,v)\norm u^{2a-2}\norm v^{2b-2}.
\]
The resulting identity holds for all vectors. Applying $L_X$ for an admissible extension and using Lemma~\ref{lem:moment} gives $t\ge\Tr(H\rho)$.

Conversely, put $t=h_{a,b}^{\all}(H)$. The cone $\Sigma_{a,b}$ is closed by Lemma~\ref{lem:closed}. If $t-p_H$ lies outside it, apply the separation argument of Proposition~\ref{prop:grid} on the full product of spheres. The linear functional on the finite-dimensional span of products of the prescribed degrees is a finite real combination of point evaluations, since these evaluations separate functions. The span contains $1$ and $p_H$ by homogenization. For the resulting operator $Y$, the calculation in Proposition~\ref{prop:grid} gives positivity under every partial transpose and
$t\Tr Y-\Tr(HY_1)<0$. Normalizing $Y$ contradicts the choice of $t$. Finally $1\in\Sigma_{a,b}$ by expanding $\norm u^{2a}\norm v^{2b}$, so \eqref{eq:gap} proves the assertion about the uniform shift.
\end{proof}

Equivalently, for a block-positive contraction $W$ the least nonnegative shift with $p_W+\varepsilon\in\Sigma_{a,b}$ equals $\max(0,h_{a,b}^{\all}(-W))$. Its worst case lies between $\db{\all}{a,b}/2$ and $\db{\all}{a,b}$ by testing $W=(h(H)I-H)/2$ for the lower bound and using \eqref{eq:duality} for the upper bound. The identity~\eqref{eq:optimal-sos} concerns Bose-symmetric extensions that are PPT across all bipartitions. Imposing only the balanced PPT constraint gives the same worst-case order in dimensions admitting PPT entanglement.

\subsection{Lower bound for a restricted family of partial transposes}\label{sec:cut-lower}

The lower bound in Theorem~\ref{thm:cut} requires the same extension to satisfy a prescribed PPT constraint. We prove a stronger statement that imposes several such constraints simultaneously. Partial transposition on $s$ of $n$ copies leads to polynomials of bidegree $(n-s,s)$ in $u,\bar u$. Together with $n$, the smaller degree controls the radius on which the affine approximation in Proposition~\ref{prop:grid} is accurate. On a complex line, only three angular frequencies contribute to the second derivative at the origin. Their radial degrees are bounded in terms of the smaller degree alone.

\begin{proposition}[A common extension for several PPT constraints]\label{prop:cut-lower}
Assume $\mathsf P(d_A,d_B)$ and write $n_A=a$, $n_B=b$. Fix integers $1\le h_i\le n_i$ for $i=A,B$. There is a Bose-symmetric extension whose marginal satisfies
\[
 \dist_1(\rho,\Sep)\ge\frac{c}{a h_A b h_B}
\]
for an absolute $c>0$. The same extension has positive partial transpose on every subset containing $s_i$ copies of subsystem $i$ with $\min(s_i,n_i-s_i)\le h_i$ for both $i$. In particular, $s_i=0,n_i$ are always allowed independently for each party. For a prescribed bipartition we may take $h_i=\max(1,\min(s_i,n_i-s_i))$.
\end{proposition}

\begin{proof}
We repeat the separation argument with a smaller space of polynomials. Restricting the bidegrees allows us to increase the radius of the affine approximation from $\eta/n$ to $\eta/\sqrt{nh}$. This reduces the norm of the local filter and improves the lower bound.

\lead{Affine approximation for one party.}
Write $n=n_i$, $h=h_i$ and set
\[
 R=\sqrt{h/n},\qquad r=\eta R/h=\eta/\sqrt{nh},\qquad
 D=P+r^{-1}Q,\qquad 0<\eta\le1,
\]
with $P=\proj e$ the projector onto the reference vector and $Q=I-P$. Let $q$ be a vector of real polynomials homogeneous of degree $n$ whose monomials in $u,\bar u$ have bidegrees $(j,k)$ with $\min(j,k)\le h$. Suppose $\norm{q(u)}\le B\norm{Du}$ on the complex unit sphere. For $x\perp e$, $\norm x\le1$, put
\[
 (Eq)(x)=\sqrt{1+r^2\norm x^2}\,q\left(\frac{e+rx}{\sqrt{1+r^2\norm x^2}}\right),
 \qquad (Aq)(x)=q(e)+r\,\dd q(e)[x].
\]
We claim $\norm{Eq}_\infty\le\sqrt2 B$ and $\norm{Eq-Aq}_\infty\lesssim\eta B$, with absolute constants. The first bound follows from $D(e+rx)=e+x$.

Fix a unit $v\perp e$. By homogeneity, $F(z)=q(e+zv)$ satisfies
\[
 \norm{F(z)}\le B(1+|z|^2)^{(n-1)/2}\sqrt{1+|z|^2/r^2}
 \le B \mathrm{e}^{n|z|^2/2}(1+|z|/r).
\]
We need a bound on the second derivative along the real axis for $0\le y\le r$. To isolate the angular frequencies that contribute to this derivative, define the polynomial
\[
 G(t)=\int_0^{2\pi}(1+2\cos(2\theta))F(y+t\mathrm{e}^{i\theta})\,\frac{\de\theta}{2\pi}.
\]
Each term $z^j\bar z^k$ of $F(y+z)$ still has $\min(j,k)\le h$. The integral selects exactly the terms with $j-k=0,\pm2$, so $\deg G\le2h+2$. In particular, it preserves all terms of degrees zero and two. Thus $G(0)=F(y)$ and $G''(0)=F''(y)$, with derivatives along the real axis.

To compensate for the exponential factor in the bound on $F$, put $H(t)=(1-t^2/R^2)^h G(t)$ and $m=4h+2$. Then $\deg H\le m$ and
\[
 \norm{H(t)}\lesssim B(1+|t|/r)\qquad (|t|\le R),
\]
since $n|y+t\mathrm{e}^{i\theta}|^2/2\le nr^2+nt^2\le1+ht^2/R^2$ and $(1-t^2/R^2)^h\le \mathrm{e}^{-ht^2/R^2}$.

Hence the polynomial $U(t)=(H(t)-H(0))/t$ satisfies
$\norm{U(t)}\lesssim B(r^{-1}+m/R)$ when $R/(4m)\le|t|\le R$. The same bound holds for the supremum on $[-R,R]$. Indeed the trigonometric Bernstein inequality~\cite{bern} applied to scalar projections of $\theta\mapsto U(R\sin\theta)$ gives $\norm{U'(t)}\le(2m/R)\norm U_\infty$ for $|t|\le R/2$. If a maximizer lies in the omitted interval, moving to its nearest endpoint loses at most half the supremum. Since $H''(0)=2U'(0)$, applying the derivative bound at zero gives
\[
 \norm{F''(y)}
 \le 2\norm{U'(0)}+\frac{2h}{R^2}\norm{F(y)}
 \lesssim B\left[\frac mR\left(\frac1r+\frac mR\right)+\frac h{R^2}\right].
\]
As $m\le6h$ and $rh/R=\eta$, this yields $r^2\norm{F''(y)}\lesssim\eta B$. For $x\ne0$ take $v=x/\norm x$ and $t=r\norm x$. Taylor's theorem gives $\norm{F(t)-(Aq)(x)}\lesssim\eta B$. The factor $(1+t^2)^{-(n-1)/2}$ relating $(Eq)(x)$ to $F(t)$ differs from one by at most $nt^2/2\le\eta^2/2$, and $\norm{F(t)}\lesssim B$. At $x=0$ the two maps agree.

\lead{Separation.}
Use either entanglement witness $W$ from Section~\ref{app:lower-filter} in its original dimensions and put $D=D_A\otimes D_B$ with the radii just constructed. Repeat the proof of Proposition~\ref{prop:grid} from~\eqref{eq:grid-4} onward with two changes. Take $S_i$ to be the full complex unit sphere and let $\calE$ consist of the restrictions of real polynomials homogeneous of degree $n_i$ in the coordinates of each party, with the preceding bidegree restriction. Retain the same finite interpolation sets $K_i$, which may lie in real subspaces. The estimate just proved replaces Lemma~\ref{lem:sample}. Evaluation and differentiation in the variables of one party preserve the monomial restrictions for the other. Thus the telescoping sum in~\eqref{eq:grid-5} still gives an $O(\eta)$ error. By~\eqref{eq:grid-3}, $p_{DWD}+c_0$ lies outside $\Sigma(\calE)$ for sufficiently small fixed $\eta,c_0>0$.

Apply the separation theorem in the finite-dimensional span of the cone and $p_{DWD}+c_0$. As in Corollary~\ref{cor:sos}, the separating functional is a finite real combination of point evaluations. For every allowed subset $J$ of copies, the inner product $\braket{z}{\Psi_J(u)}$ has bidegrees $(n_i-s_i,s_i)$ in each local vector and its conjugate, so its real and imaginary parts lie in $\calE$. The construction of $Y$ in Proposition~\ref{prop:grid} therefore gives a single positive semidefinite operator satisfying all the prescribed PPT constraints. Normalization gives $\Tr(DWD\,\rho)<-c_0$. Since $\norm{DWD}_{\op}\le\norm W_{\op}/(r_A^2r_B^2)$ and $r_A^2r_B^2=\eta^4/(a h_A b h_B)$, the result follows from~\eqref{eq:duality} and the same isometric embeddings as in Section~\ref{app:lower-filter}.
\end{proof}

\section{The PPT constraint across the Alice--Bob bipartition}\label{sec:party}
Here we impose PPT only across $A^{\otimes a}:B^{\otimes b}$. Theorem~\ref{thm:party} identifies two regimes. If $d_A,d_B\ge3$, the error remains of order $1/\max(a,b)$. If one party is a qubit and the dimensions admit PPT entanglement, the error is of order $1/(ab)$.

In particular, for two qutrits and even $a=b=n$, transposing all of Alice's copies gives an error larger by a factor of order $n^3$ than transposing half of each party's copies, even though both transposes act on $n$ systems.

Both lower bounds follow by encoding each local system in the subspace with at most one excitation. For the upper bound in the qubit case, we measure some copies and use the measurement outcome to choose a local reference vector. On the qubit side, the orthogonal complement of this vector is one-dimensional. This allows us to choose a partial transpose separately for each square in a quadratic form. We develop the estimates needed for this argument here and prove the common local bound, Lemma~\ref{lem:two-local}, in Section~\ref{sec:real-squares}.

\subsection{Lower bounds from single-excitation states}\label{app:bipartition}
Fix a unit reference vector $e$ in the local Hilbert space and set $P=\proj e$, $Q=I-P$. We call a copy excited when it lies in $e^\perp$. The linear map $K_k$ distributes a single excitation coherently over $k$ copies,
\[
 K_k e=e^{\otimes k},\qquad
 K_k v=\sum_{s=1}^k e^{\otimes(s-1)}\otimes v\otimes e^{\otimes(k-s)}
 \quad(v\perp e).
\]
Its range lies in the symmetric subspace and $K_k^*K_k=P+kQ$. Tracing out all but the first copy gives
\begin{equation}\label{eq:party-single}
 \Tr_{2,\ldots,k}(K_k R K_k^*)=R+(k-1)\Tr(QR)P .
\end{equation}
The terms with every discarded copy in state $e$ reproduce $R$. Each of the other $k-1$ possible excitation positions contributes $\Tr(QR)P$. We use $K_a$ and $K_b$ to construct local filters. They preserve PPT across the Alice--Bob bipartition because partial transposition replaces the filter on the transposed party by its complex conjugate.

\subsubsection{A lower bound in every dimension admitting PPT entanglement}
Fix a PPT entangled state $\tau$ at trace-norm distance $g>0$ from the closed cone of separable positive operators. We construct an extension whose marginal can be filtered back to a small multiple of a state close to $\tau$. The factor lost in filtering will give the rate.

For $k=a,b$, put $t_k=\delta/\sqrt k$ with $0<\delta<1$. Apply $K_k(P+t_kQ)$ on the corresponding party and divide the resulting operator by its trace $Z$. Since the Gram matrix of each local filter is $P+\delta^2 Q$, we have $0<Z\le1$. This gives a Bose-symmetric extension that is PPT across $A^{\otimes a}:B^{\otimes b}$.

Apply the local filters $t_kP+Q$ to the $A_1B_1$ marginal $\rho$. By~\eqref{eq:party-single}, the composition of the initial local filter, the partial trace and the final local filter, before normalization, is
\[
 R\longmapsto t_k^2\big(R+(k-1)t_k^2\Tr(QR)P\big).
\]
On the two parties together, the filtered marginal is $\delta^4(\tau+E)/(abZ)$. Here $E\succeq0$ consists of the two terms in which one factor is replaced by $\Tr(QR)P$ and the term in which both are replaced, with the corresponding coefficients. Since $(k-1)t_k^2\le\delta^2$, we have $\Tr E\le2\delta^2+\delta^4$. Choose $\delta$ so that this bound is at most $g/2$. Then $\tau+E$ is at distance at least $g/2$ from the separable cone. The final filters preserve that cone and contract the trace norm, so
\[
  \dist_1(\rho,\Sep)\ge \frac{\delta^4 g}{2abZ}\ge\frac{\delta^4 g}{2ab}.
\]
This proves the required lower bound when one local dimension is two.

\subsubsection{A stronger lower bound for two qutrits}\label{sec:two-qutrit-lower}
The preceding argument filters the marginal a second time to approximate the input state up to normalization. In dimension three we can instead detect entanglement directly in the marginal. The excitation subspace orthogonal to $\ket0$ now has dimension two. If $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, then $y$ and $J\bar y$ are orthogonal with equal norm for every $y\in\C^2$. This identity lets one witness detect both the coherences between $\ket{i0}$ and $\ket{0j}$ and those between $\ket{00}$ and $\ket{ij}$. Partial transposition interchanges the two families.

For $i,j\in\{1,2\}$ define a witness $W$ and an unnormalized state $X$ by the following entries and their transposes in the computational basis. All other entries vanish.
\[
 \mathTable\setlength{\arraycolsep}{1.08em}
 \begin{array}{@{\hspace{.75em}}cccccc@{\hspace{.75em}}}
 \toprule
     &\multicolumn{3}{c}{\text{Diagonal entries}}&\multicolumn{2}{c}{\text{Off-diagonal entries}}\\
     \cmidrule(lr){2-4}\cmidrule(lr){5-6}
     &00,00&i0,i0\ \text{or}\ 0i,0i&ij,ij&i0,0j&00,ij\\\midrule
 W&0&5&0&3\delta_{ij}&4J_{ij}\\
 X&128&8&1&-8\delta_{ij}&-8J_{ij}\\
 \bottomrule
 \end{array}
\]
The orthogonality identity gives
\begin{equation}\label{eq:tauB-evals}
 p_W((1,x),(1,y))=\tfrac15\norm{5x+3y+4J\bar y}^2 .
\end{equation}
Thus $W$ is block-positive by homogeneity and continuity. Its restriction to the single-excitation subspace has eigenvalues $5\pm3$, and the block coupling $\ket{00}$ to the double-excitation subspace has norm $4\sqrt2$. Hence $\norm W_{\op}=8$.

Under partial transposition on Bob's subsystem the off-diagonal blocks exchange the roles of $I$ and $J$. Since both $I$ and $J$ are signed permutation matrices, the only nonscalar blocks of either $X$ or $X^{T_B}$ are, up to permutations and signs of basis vectors,
\[
 \begin{pmatrix}128&8&8\\8&1&0\\8&0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}8&8\\8&8\end{pmatrix}.
\]
Both matrices are positive semidefinite. For the first matrix the Schur complement of the lower right identity block vanishes. Thus $X/164$ is a PPT state.

Set $n=\max(a,b)$ and $q=1/n$. Apply the isometry $K_n(P+\sqrt q\,Q)$ to each subsystem of $X/164$, then trace out all but $a$ copies of Alice and $b$ copies of Bob. The resulting extension is Bose-symmetric and PPT across the Alice--Bob bipartition. By~\eqref{eq:party-single} the local channel obtained by retaining one copy is
\[
 \Phi_q(R)=(P+\sqrt q\,Q)R(P+\sqrt q\,Q)+(1-q)\Tr(QR)P .
\]
Write $\rho$ for the marginal on $A_1B_1$. In $164\rho=(\Phi_q\otimes\Phi_q)(X)$ each diagonal entry in the single-excitation subspace is $q[8+2(1-q)]$, and both families of off-diagonal entries are multiplied by $q$. Hence
\[
 164\Tr(W\rho)=20q[8+2(1-q)]-32q(3+4)=-8q(3+5q).
\]
Applying the normalized entanglement witness $W/8$ yields
\begin{equation}\label{eq:bipartition-lower}
 \dist_1(\rho,\Sep)\ge\frac{3+5/n}{164n}\ge\frac{3}{164\max(a,b)} .
\end{equation}
Embedding the state by local isometries and extending the witness by zero gives the same bound for all $d_A,d_B\ge3$. The upper bound without PPT constraints in Proposition~\ref{prop:bose-only} establishes the claimed rate for both symmetry assumptions.

\subsection{Local measurements and operators on the symmetric subspace}\label{app:party-qubit}
We now turn to the qubit upper bound. Consider a state on $k$ copies of a $D$-dimensional system and an arbitrary reference system. Suppose the $k$-copy marginal is supported on the symmetric subspace. A covariant measurement on half the copies selects a vector $u$ such that the number of excitations relative to $u$ on the remaining copies has bounded second moment, uniformly in $k$. We then express one-copy matrix elements in terms of lowering operators. These operators commute with one another, as do their adjoints. We will not need to commute a lowering operator past an adjoint.

\subsubsection{A covariant measurement on the symmetric subspace}
Let $D_h=\dim\Sym^h\C^D$ and let $\Pi_h$ be the orthogonal projector onto this subspace. On $h=\lfloor k/2\rfloor$ copies use the covariant positive operator-valued measure (POVM) $D_h\proj{u^{\otimes h}}\,\de u$, where $\de u$ is the unitarily invariant probability measure on unit vectors. For $h=0$ simply sample $u$ from this measure. On the $m=k-h$ retained copies, let $N_u$ be the sum of the $m$ projections $I-\proj u$, one per copy. Write $\av{\cdot}$ for expectation in the normalized conditional state and $\E$ for the average over outcomes. Throughout, we omit outcomes of zero weight when normalizing conditional states. The first two factorial moments satisfy
\begin{equation}\label{eq:party-coherent}
 \E\av{N_u}=m\frac{D-1}{h+D},\qquad
 \E\av{N_u(N_u-1)}=m(m-1)\frac{(D-1)D}{(h+D)(h+D+1)} .
\end{equation}
To see this, unitary invariance and normalization give $\int\proj{u^{\otimes h}}\,\de u=\Pi_h/D_h$.
For $j\le m$ expand the product of $j$ projections $I-\proj u$ acting on distinct copies.
Each term with $s$ factors of $\proj u$, integrated against the POVM, gives
$D_h\Pi_{h+s}/D_{h+s}$ on the measured copies and the $s$ selected copies, before accounting for its sign.
The projector acts as the identity on the support of the corresponding reduced state.
Writing $(m)_j$ for the falling factorial gives
\[
 \E\av{(N_u)_j}=(m)_j\sum_{s=0}^j(-1)^s\binom js\frac{D_h}{D_{h+s}} .
\]
The cases $j=1,2$ give~\eqref{eq:party-coherent}, with the second factorial
moment zero for $m=1$. Since $m\le h+1$, these identities imply $\E\av{(N_u+1)^2}=O_D(1)$.

\lead{Measuring all copies.}
For the reduction in Section~\ref{sec:spin} we measure all $k$ copies with the same POVM and prepare $\proj u$. For $R$ supported on the symmetric subspace this measure-and-prepare channel acts as
\begin{equation}\label{eq:party-prepare}
 R\longmapsto\frac{k\Tr_{2,\ldots,k}R+(\Tr R)I}{k+D}.
\end{equation}
Indeed, integrating the tensor product of the POVM density with the prepared state gives $D_k\Pi_{k+1}/D_{k+1}$. On vectors symmetric in the first $k$ factors, the symmetrizer averages the identity and the $k$ swaps with the last factor. Substituting $D_k/D_{k+1}=(k+1)/(k+D)$ gives~\eqref{eq:party-prepare}.

\lead{Changing the reference vector.}
For unit vectors $u,u'$ satisfying $1-|\braket u{u'}|^2\le\delta$, we have
\begin{equation}\label{eq:party-axes}
 I-\proj{u'}\preceq2(I-\proj u)+2\delta I.
\end{equation}
Indeed, decompose a vector along $u$ and $u^\perp$ before projecting onto
$(u')^\perp$ and use $\norm{v+w}^2\le2\norm v^2+2\norm w^2$.

\subsubsection{Lowering operators and the reduced density matrix}
Let $\Pi$ project onto the symmetric subspace of $m$ copies. Write
$e_{ij}^{(s)}$ for $\ket i\bra j$ acting on copy $s$, and set $E_{ij}=\sum_s e_{ij}^{(s)}$.
In an orthonormal basis with the reference vector as its first element, define
\[
 X_i=\sqrt m\,e_{0i}^{(1)}\Pi\quad(i>0),\qquad N=\sum_{i>0}E_{ii}.
\]
Although the input is symmetric, $X_i$ singles out the first copy. We therefore define the operators on the full tensor power. Their matrices are real in the product basis.
Permutation averaging gives $\Pi e_{ij}^{(1)}\Pi=E_{ij}\Pi/m$. Hence
\begin{equation}\label{eq:padded}
 \Pi X_i\Pi=E_{0i}\Pi/\sqrt m,\qquad
 X_i^*X_j=E_{ij}\Pi,\qquad
 X_iX_j=\sum_{s\ne1}e_{0i}^{(1)}e_{0j}^{(s)}\Pi=X_jX_i.
\end{equation}
For the last equality use $F_{1s}\Pi=\Pi$ and
$e_{0i}^{(1)}e_{0j}^{(s)}F_{1s}=e_{0j}^{(1)}e_{0i}^{(s)}$, where $F_{1s}$ swaps copies $1$ and $s$.
For $m=1$ the sum is empty.

On a symmetric input, $E_{ij}/m$ has the same expectation as the one-copy matrix unit $e_{ij}^{(1)}$. Thus~\eqref{eq:padded} recovers coherences with the reference vector from $X_i$ and matrix elements within the excitation subspace from $X_i^*X_j$.

Since $X_i^*X_i=E_{ii}\Pi\preceq N$ and $X_i$ lowers the excitation number by
one, the restriction of $X_i$ to the $s$-excitation subspace has norm at most $\sqrt s$. The adjoint has norm at most $\sqrt{s+1}$ on that subspace. Each operator maps distinct excitation subspaces to orthogonal subspaces, so
\begin{equation}\label{eq:party-words}
 Z^*Z\preceq N+I\qquad (Z=X_i\text{ or }X_i^*).
\end{equation}

\subsection{Factorization of the cubic terms in a product-state expectation}\label{sec:cubic-factorization}
In the local expansion of a product-state expectation, the cubic terms can have either sign. To control them we will write the positive quadratic form $H_+$ below as a sum of squares. Each cubic term will then be paired with one of the linear forms being squared. We need the freedom to choose the decomposition of $H_+$ according to the available PPT constraint, and the remaining factors must be bilinear in the two parties' coordinates. The next lemma supplies both properties with bounds that remain uniform when $H_+$ is singular.

\begin{lemma}\label{lem:party-cubic}
Let $z=(x,y)$ belong to a direct sum of finite-dimensional real Euclidean spaces, allowing complex spaces viewed over $\mathbb R$. Suppose
$P=w+L_1+H+C_3+Q_4$ is a nonnegative real polynomial, decomposed into its homogeneous parts in order of increasing degree, with $|Q_4(x,y)|\le K\norm x^2\norm y^2$ for some $K\ge0$. For $c=2+K$ we have
\begin{equation}\label{eq:odd}
 H_+(z):=H(z)+c\sqrt w\,\norm z^2\ge\sqrt w\,\norm z^2,\qquad
 |C_3(z)|\lesssim_K\norm x\norm y\sqrt{H_+(z)} .
\end{equation}
For every decomposition $H_+=\sum_h|\ell_h|^2$ into squared moduli of complex-valued real-linear forms there are complex-valued real-bilinear forms $q_h$ such that
\[
 C_3(x,y)=2\Re\sum_h\overline{\ell_h(x,y)}\,q_h(x,y).
\]
The coefficients of the $q_h$ are bounded in terms of $K$ and the real dimension of the domain alone.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:line-cubic}, $Q_4\ge0$, $H+2\sqrt{wQ_4}\ge0$ and $|C_3|^2\le4Q_4(H+2\sqrt{wQ_4})$. Since $2\sqrt{Q_4}\le 2\sqrt K\norm x\norm y\le\sqrt K\norm z^2$ and $2+K-\sqrt K\ge1$, we obtain $H_+\ge\sqrt w\,\norm z^2$ and $|C_3|^2\le4K\norm x^2\norm y^2H_+$. This proves~\eqref{eq:odd}.

\emph{A multilinear factorization.} We first prove a general claim for $1\le k\le3$. If $p$ is a real homogeneous polynomial of degree $k$ on a real Euclidean space $V$ of dimension $d$ and $A_j$ are real linear maps to Euclidean spaces with
\[
 |p(v)|\le\prod_{j=1}^k\norm{A_jv},
\]
then $p(v)=F(A_1v,\ldots,A_kv)$ for a $k$-linear form $F$ whose multilinear operator norm is bounded in terms of $d$ alone. We proceed by induction on $d+k$. The case $d=0$ is immediate. For $k=1$ the bound defines a linear functional on $\ran A_1$, which we extend by zero on its orthogonal complement.

Write $T=A_k$. We may assume $T\ne0$, since otherwise $p=0$. The restriction $k\le3$ enters here. There are at most two quadratic forms associated with the other maps, so we can choose a basis $e_i$ in which the forms $\norm{A_jv}^2$, $j<k$, are diagonal. Such a basis exists because on a complement of their common kernel we can use their sum as the squared norm and diagonalize the first form.

Choose a unit vector $c$ in $\ran T$ so that $\ell(v)=\langle c,Tv\rangle$ satisfies $|\ell(e_i)|\gtrsim_d\norm{Te_i}$ for all $i$. To construct $c$, put $u_i=Te_i/\norm{Te_i}$ for each nonzero image and choose signs maximizing $\norm S$ for $S=\sum_i\epsilon_i u_i$. Reversing the sign of the $i$th term gives $\epsilon_i\langle S,u_i\rangle\ge1$. Thus $c=S/\norm S$ satisfies the desired bound with constant $1/d$.

Apply the induction hypothesis to the restriction of $p$ to $\ker\ell$, keeping the original target spaces of the $A_j$. The resulting multilinear form can be evaluated on $(A_1v,\ldots,A_kv)$ for every $v\in V$. Subtract this expression from $p$. The remainder vanishes on $\ker\ell$, so it equals $\ell q$ with $q$ homogeneous of degree $k-1$ and
$|\ell(v)q(v)|\lesssim_d\prod_j\norm{A_jv}$.
We need a bound for $q$ even near $\ker\ell$. For $v=\sum_i v_i e_i$ with $Tv\ne0$, choose $i$ maximizing $|v_i|\norm{Te_i}$ and choose $\epsilon=\pm1$ so that $\epsilon v_i\ell(e_i)\ell(v)\ge0$. At $v_t=v+\epsilon t v_i e_i$ for $t=1,2,3$ we have
\[
 |\ell(v_t)|\ge\frac{|v_i|\norm{Te_i}}d\ge\frac{\norm{Tv_t}}{d(d+3)},
 \qquad \norm{A_jv_t}\le4\norm{A_jv}\quad(j<k).
\]
The first two inequalities follow from the choice of sign and the triangle inequality. The last uses diagonality. Thus at these three points we can divide by $|\ell(v_t)|$ and cancel the factor $\norm{Tv_t}$. Since $t\mapsto q(v_t)$ has degree at most two, interpolation at $t=0$ gives $|q(v)|\lesssim_d\prod_{j<k}\norm{A_jv}$, also when $Tv=0$ by continuity. The induction hypothesis gives a factorization of $q$. Multiplication by $\ell$ completes the proof of the factorization.

\emph{Application to the cubic term.} Apply the factorization to~\eqref{eq:odd} with maps $z\mapsto x$, $z\mapsto y$ and $z\mapsto(\Re\ell_h(z),\Im\ell_h(z))_h$, absorbing the constant by rescaling. If the coefficients of the last argument in $F(x,y,\cdot)$ are $(a_h(x,y),b_h(x,y))_h$, take $q_h=(a_h+i b_h)/2$. For unit $x,y$, the coefficient vector $(a_h,b_h)_h$ has Euclidean norm at most $\norm F_{\op}$. Taking $x,y$ from orthonormal bases gives the claimed coefficient bound independently of the number of squares.
\end{proof}

\subsubsection{Upper bound for a Bose-symmetric extension of a qubit}
Lemma~\ref{lem:two-local} below gives a local estimate for several choices of PPT constraints using~\eqref{eq:padded} and Lemma~\ref{lem:party-cubic}. For a qubit, Alice has just one complex coordinate orthogonal to the reference vector. We can therefore decompose the quadratic form into squared moduli of linear forms, each involving either that coordinate or its complex conjugate, and choose whether to transpose Alice's subsystem separately for each summand.

Let Alice's local system be a qubit and consider a Bose-symmetric extension that is PPT across the Alice--Bob bipartition. Perform the covariant measurements of~\eqref{eq:party-coherent} independently on the two parties, retaining $m_A=\lceil a/2\rceil$ and $m_B=\lceil b/2\rceil$ copies. Each conditional state remains PPT across this bipartition, since the measurements are local. Averaging the conditional $A_1B_1$ marginal $\rho$ recovers the original marginal. Let $N_A,N_B$ be the excitation number operators relative to the reference vectors obtained from the two measurement outcomes. The qubit case of Lemma~\ref{lem:two-local} gives
\begin{equation}\label{eq:party-local}
 m_A m_B\dist_1(\rho,\Sep)
 \lesssim 1+\av{N_A}^2+\av{N_B}^2+\av{N_A N_B}
 \lesssim 1+\av{N_A^2+N_B^2}.
\end{equation}
Indeed, by symmetry the excitation probabilities for the individual copies are $\av{N_i}/m_i$ and their joint probability is $\av{N_A N_B}/(m_A m_B)$. The right-hand side has bounded expectation by~\eqref{eq:party-coherent}. Convexity of the trace-norm distance to the set of separable states and $m_A m_B\ge ab/4$
give the claimed $O(1/(ab))$ bound.

\subsection{Reduction from permutation invariance to Bose symmetry}\label{sec:spin}
Li, Huang, Ruan and Zeng~\cite{Li2019} proved the equivalence of symmetric and Bose-symmetric extendibility when the extended system is a qubit. We give a local reduction that preserves PPT across the Alice--Bob bipartition. On Alice's side we separate the symmetric subspace from terms containing a singlet. The latter terms give separable marginals after averaging over which qubit is retained. On Bob's side we enlarge the local dimension and use a channel that preserves the original state upon tracing out the ancillary systems.

\lead{Decomposing Alice's qubits.}
Let $X$ be the permutation-invariant extension on Alice's $a$ qubits and Bob's $b$ copies. Write $\Pi$ for the projector onto the symmetric subspace of Alice's qubits. For $a\ge2$ let $F_{ij}$ swap qubits $i,j$ and put
\[
 P^-_{ij}=\tfrac12(I-F_{ij}),\qquad L=\sum_{i<j}P^-_{ij},\qquad
 C=L^{-1/2}\ \text{on }\operatorname{ran}L,\quad C=0\ \text{on }\ker L.
\]
The kernel of $L$ consists of the vectors invariant under every pairwise swap, so
$\ker L=\operatorname{ran}\Pi$. The operator $L$ commutes with every permutation,
and $X$ commutes with every swap. It follows that
\begin{equation}\label{eq:q-spin}
 X=\Pi X\Pi+\sum_{i<j}P^-_{ij}CXC P^-_{ij}.
\end{equation}
Indeed, $CXC$ commutes with every $P^-_{ij}$, so the sum equals $CXC L=X(I-\Pi)$.
Since a pair of qubits has a one-dimensional antisymmetric subspace, each term of the sum is a tensor product of the singlet projector on qubits $i,j$ and a positive operator on the remaining qubits and Bob's systems. This operator is invariant under permutations of the remaining qubits. The operations on Alice's systems are local filters and partial traces. They preserve positivity under partial transposition across the Alice--Bob bipartition whenever it holds for $X$.

Repeat the decomposition on the remaining qubits. Each term now consists of $j$ singlet projectors and an operator $Z$ supported on the symmetric subspace of $r=a-2j$ qubits, with Bob's systems as a reference. Only the initial term $\Pi X\Pi$ has $j=0$. For $a=1$ this is the only term.

By permutation invariance, the marginal on Alice's first qubit and Bob's systems equals the average over the choice of Alice's retained qubit. We apply this average to each term separately, since the individual terms need not be permutation invariant. Put $D_0(Z)=(I_2/2)\otimes\Tr_{\rm qubits}Z$. When $r>0$, let $D_1(Z)$ retain one of the $r$ qubits and Bob's systems. Each qubit belonging to a singlet has reduced state $I_2/2$, so the contribution to the average is
\begin{equation}\label{eq:q-target}
 (1-r/a)D_0(Z)+(r/a)D_1(Z).
\end{equation}
For $r=0$ it is simply $D_0(Z)$.

\lead{Averaging a term containing a singlet.}
For $j\ge1$ and $r>0$ we have $r/a\le r/(r+2)$.
The channels
\begin{equation}\label{eq:q-fill}
 (1-\eta)D_0+\eta D_1,\qquad 0\le\eta\le r/(r+2),
\end{equation}
are measure-and-prepare channels on Alice's symmetric subspace, tensored with the identity channel on Bob's systems. Indeed, the upper endpoint is~\eqref{eq:party-prepare} with $D=2$, and the lower endpoint prepares $I_2/2$. Thus every term containing a singlet yields a separable marginal after averaging over the retained qubit. Decompose $I_2/2$ into pure states and prepare $a$ identical copies of each pure output. Together with $\Pi X\Pi$ this gives a Bose-symmetric extension of the same marginal on one qubit and all of Bob's systems, as used in Proposition~\ref{prop:bose-only}. For the PPT bound it remains to estimate the contribution of $\Pi X\Pi$.

\lead{Enlarging Bob's local system.}
Tang, Wright and Zhandry~\cite[Lemma~2.11]{TWZ} construct a random purification channel for tensor powers. For Bob's permutation-invariant input we use the formula of Girardi, Mele and Lami~\cite[arXiv version, Theorem~3, Eqs.~(6)--(8)]{GirardiMeleLami}, which also applies to correlated inputs. Locality preserves PPT across the Alice--Bob bipartition. A cut through Bob's copies would require a separate argument. Let $B'$ be a copy of $B$. For this construction write $\Pi$ for the projector onto $\Sym^b(B\otimes B')$ and set $G=\Tr_{(B')^{\otimes b}}\Pi$. The operator $G$ is invertible since the tensor power of a maximally entangled vector belongs to $\ran\Pi$ and has a full-rank reduced state on Bob's original systems. Define
\begin{equation}\label{eq:party-lift}
 \mathcal B(R)=\Pi[(G^{-1/2}R G^{-1/2})\otimes I]\Pi .
\end{equation}
This map is completely positive and trace preserving by the definition of $G$. For $R$ commuting with all permutations of the copies, $R\otimes I$ commutes with $\Pi$. Expanding $\Pi$ gives the central element $G=(b!)^{-1}\sum_{\pi\in S_b}d_B^{\#\mathrm{cycles}(\pi)} U_\pi$, where $U_\pi$ permutes the copies. In particular, $G$ commutes with $R$ and $G^{-1}\otimes I$ commutes with $\Pi$. Using $\Pi^2=\Pi$ gives
\[
 \Tr_{(B')^{\otimes b}}\mathcal B(R)
 =G^{-1}R\,\Tr_{(B')^{\otimes b}}\Pi=R.
\]
The identity holds for each matrix element with respect to a basis of Alice's reference system.

Apply the preceding upper bound for Bose-symmetric extensions with Bob's local dimension $d_B^2$ to the normalized component supported on Alice's symmetric subspace, omitting it if its trace vanishes. Tracing out the ancillary systems contracts the trace norm. The remaining terms are separable after averaging over the retained qubit, so convexity gives the same bound for the full marginal. This proves Theorem~\ref{thm:party}.\hfill$\square$

\section{A product bound for permutation-invariant extensions}\label{sec:perm-multi}

We now impose PPT on $\lfloor a/2\rfloor$ of Alice's copies. This gives an $O(1/(ab))$ bound in every local dimension. The bound is sharp when both parties can use orthogonal flag states. In Section~\ref{sec:party} we used the single complex coordinate of a qubit to control the cubic terms. Here we obtain the same control by making Alice's state invariant under partial transposition and using real coordinates on her side.

\begin{thm}\label{thm:perm-multi}
Let $X$ be a state on $A^{\otimes a}\otimes B^{\otimes b}$ invariant under independent permutations of Alice's and Bob's copies. Suppose $X$ is positive under partial transposition on every subset of Alice's copies. Its $A_1B_1$ marginal $\rho$ satisfies
\[
  \dist_1(\rho,\Sep)\le\frac{C_{d_A,d_B}}{ab}.
\]
The same bound holds if we impose only one PPT constraint, either on $\lfloor a/2\rfloor$ of Alice's copies alone or simultaneously on $\lfloor a/2\rfloor$ of Alice's copies and $\lfloor b/2\rfloor$ of Bob's copies.
\end{thm}

We first reduce the two single-constraint cases to the first assertion. If the transpose acts on $\lfloor a/2\rfloor$ copies of Alice alone and $a\ge2$, retain that many copies of Alice and all copies of Bob. The proof of Proposition~\ref{prop:reduction} shows that the reduced state is PPT on every subset of Alice's retained copies. For $a=1$ the bound without PPT constraints suffices. For the simultaneous transpose apply Proposition~\ref{prop:reduction} directly, using the trace-norm diameter bound at $(1,1)$. In each reduction the marginal stays fixed and the product of the copy counts decreases by at most a constant factor.

The proof of the first assertion has two steps. In Section~\ref{sec:wt3} we use the PPT constraints to construct conditional Bose-symmetric states with a real reference vector on Alice's side. In Section~\ref{sec:real-squares} we bound their distance to the separable states in terms of excitation probabilities. Averaging this bound and applying a local filter recovers the estimate for $\rho$.

\subsection{Invariance under partial transposition and local measurements}\label{sec:wt3}
We apply the embedding of Huber et al.~\cite[Section~III.C, Lemma~III.1]{HuberLami}, normalized by a factor $1/2$, separately to each copy of $A$. Positivity of the resulting operator uses PPT on every subset of Alice's copies in the reduced state. On each copy of Alice's system define the isometries $J_\pm u=(1,\pm i)^\T\otimes u/\sqrt2$ and apply the trace-preserving map
\[
 \cR(Z)=\tfrac12(J_+ZJ_+^*+J_- Z^\T J_-^*).
\]
Since $\bar J_+=J_-$, transposition exchanges the two terms in $\cR(Z)$ and hence fixes their sum. The map $\cR$ need not be completely positive. To see why its application to Alice's $a$ copies gives a state $Y$, expand $\cR^{\otimes a}\otimes\mathrm{id}_{B^{\otimes b}}$ on $X$. Each term is an isometric image of a partial transpose $X^{T_J}$ with $J$ a subset of Alice's copies, and all these operators are positive by hypothesis. Thus $Y$ is a convex combination of states. It inherits both permutation symmetries and is invariant under transposition on each copy of Alice's enlarged system. We can recover the original marginal $\rho$ from the one-copy marginal $\tau$ of $Y$ by selecting the range of $J_+$. Indeed, $J_+^*J_-=0$ gives
\[
J^*\tau J=\tfrac12\rho,\qquad J=J_+\otimes I_B .
\]
It therefore suffices to approximate $\tau$ by separable states. The next lemma allows us to do this after measuring part of each system, while retaining both the transpose invariance and a bound on the number of excitations.

\begin{lem}[Local measurements with a real reference vector for Alice]\label{lem:bank}
There are local quantum instruments for Alice and Bob with the following properties on input $Y$. For a party with $k$ copies of a Hilbert space $H$, the output is supported on $\Sym^n(H\otimes K)$, where $K$ is an ancillary copy of $H$ and $n=\lceil k/2\rceil$. For each joint outcome $\omega$ we use brackets for expectation in the normalized conditional state.
\begin{enumerate}
\item The conditional state is invariant under partial transposition on all of Alice's output systems together.
\item Retaining one copy of $H\otimes K$ per party, tracing out the ancillary systems and averaging over outcomes gives $\tau$.
\item Each local outcome determines a unit vector $e\in H\otimes K$ such that the excitation number operator $N_e$ on the retained copies satisfies
\begin{equation}\label{eq:bank-fourth}
 \E_\omega\av{(N_e+1)^2}\lesssim1 .
\end{equation}
For Alice the vector $e$ is real in the fixed product basis.
\end{enumerate}
\end{lem}
\begin{proof}
\lead{A covariant measurement on each enlarged system.}
First consider the reduced state of one party. Apply the channel $\mathcal B$ of~\eqref{eq:party-lift}, then measure $h=k-n$ copies of $H\otimes K$ as in~\eqref{eq:party-coherent}. Pelecanos et al.~\cite{PSTW2025} use random purification for tomography of tensor powers. Here the input may be correlated and we must preserve transpose invariance on the retained systems. For the complex unit vector $u$ obtained as the outcome, $\E_u\av{(N_u+1)^2}_u\lesssim1$. We may take finitely many outcomes by applying Carath\'eodory's theorem to the matrix entries of the POVM density and its tensor products with $N_u$ and $N_u(N_u-1)$ on the retained copies. This preserves normalization and both averaged moments.

For Bob we take $e=u$. On Alice's side the outcome $u$ may be complex. We show that a unitary on the ancillary system $K$ brings $u$ close to a real vector without changing the state on $H$.

\lead{The reduced state on $H$ is real.}
Let $\theta_u$ be the conditional state of one retained copy of $H\otimes K$ and $R_u=\Tr_K\theta_u$. By~\eqref{eq:party-lift} the state before measurement is invariant under the same unitary applied to every copy of $K$. We only need the conditional state on the retained copies of $H$. Since every copy of $K$ is traced out in this calculation, averaging the POVM element over these unitaries does not change the result. By Schur--Weyl duality the averaged effect on the measured copies has the form $\sum_{\pi\in S_h} B_\pi\otimes U_\pi^K$. On their symmetric subspace it acts as
\[
  \left(\sum_\pi B_\pi (U_\pi^H)^{-1}\right)\otimes I
\]
since simultaneous permutations of the $H$ and $K$ factors fix that subspace pointwise. We may now trace out $K$ before applying this operator. By~\eqref{eq:party-lift} this leaves the original input on the copies of $H$. The operator acts only on the discarded copies, so the resulting state remains invariant under transposition on each retained copy of $H$. Thus $R_u=R_u^\T$.

\lead{Choosing a real reference vector.}
Put $\alpha=1-\bra u\theta_u\ket u=\av{N_u}_u/n$ and $\rho_u=\Tr_K\proj u$. Since $R_u$ is real, its canonical purification $e=\operatorname{vec}\sqrt{R_u}$ is real. Write $F(\rho,\sigma)=\norm{\sqrt\rho\sqrt\sigma}_1^2$ for the squared fidelity. Uhlmann's theorem and monotonicity under partial trace~\cite[Section~3.2]{Watrous2018} give
\[
 \max_{V\ {\rm unitary\ on}\ K}|\braket{e}{(I\otimes V)u}|^2
 =F(R_u,\rho_u)\ge F(\theta_u,\proj u)=1-\alpha .
\]
In particular, for each outcome $u$ we can fix a pair $(e,V)$ with $e$ real and squared overlap at least $1-\alpha$. Maximizing over both $e$ and $V$ makes this choice independent of the input state.

Apply $V$ to each retained copy of $K$. With $u'=(I\otimes V)u$,
\eqref{eq:party-axes} gives $I-\proj e\preceq2(I-\proj{u'})+2\alpha I$.
Applying this inequality to one copy and taking its tensor square for two distinct copies gives
\[
 \av{(N_e+1)^2}_{\rm rotated}
 \lesssim\av{(N_u+1)^2}_u+n^2\alpha^2
 \lesssim\av{(N_u+1)^2}_u .
\]
The mixed term is bounded using $2n\alpha\av{N_u}_u\le n^2\alpha^2+\av{N_u}_u^2$. The last step uses $n\alpha=\av{N_u}_u$ and $\av{N_u}_u^2\le\av{N_u^2}_u$.

\lead{Restoring invariance under partial transposition.}
For each outcome $u$, average the local map $\Phi_u$ just constructed with $Z\mapsto\overline{\Phi_u(\bar Z)}$, retaining the same outcome label. Both maps are completely positive. Since $\Phi_u$ preserves Hermiticity, the second map equals $T_{\rm out}\circ\Phi_u\circ T_{\rm in}$. Denoting the average by $\Psi_u$, we have $\Psi_u\circ T_{\rm in}=T_{\rm out}\circ\Psi_u$. The moment bound is unchanged because the input marginal and $e$ are real. For either instrument, averaging over outcomes and tracing out the ancillary systems recovers the original marginal by~\eqref{eq:party-lift}, even in the presence of a reference system.

Apply the averaged instrument to Alice and the original instrument to Bob. Since $Y$ is invariant under partial transposition on all of Alice's copies, each conditional output has the corresponding invariance. Summing over the other party's outcomes reduces each averaged moment to the local calculation above.
\end{proof}

\subsection{Product-state expectations through degree three}\label{sec:real-squares}
We give a single estimate for the qubit argument in~\eqref{eq:party-local}, the conditional states of Lemma~\ref{lem:bank} and the upper bounds in Sections~\ref{sec:logical} and~\ref{sec:cut}. In each application we control the cubic terms in a product-state expectation by pairing them with the positive quadratic form of Lemma~\ref{lem:party-cubic}. The PPT hypothesis determines how we represent a variable and its conjugate by operators. With two copies invariant under a swap we assign the two variables to different copies. For Bose-symmetric extensions we use real coordinates on Alice's side when the state is invariant under partial transposition. For a qubit we can choose a partial transpose separately for each square in the quadratic form.

\begin{lem}[Local bound on the distance to separable states]\label{lem:two-local}
Let $\omega$ be a bipartite state with scale parameters $m_A,m_B\ge1$. For each party $i$, fix one of the following descriptions, even if both apply.
\begin{itemize}
\item A \emph{swap-invariant pair}. The party has two copies, and swapping them leaves the joint state unchanged. The scale $m_i$ is arbitrary.
\item A \emph{Bose-symmetric extension}. The party has $m_i$ copies, and the state is supported on the symmetric subspace of these copies.
\end{itemize}
The required PPT constraint depends on the chosen descriptions.
\begin{itemize}
\item For two swap-invariant pairs, assume that $\omega$ is PPT under simultaneous transposition of the second copy of each party.
\item If just one party has a swap-invariant pair, call that party Alice. Assume that $\omega$ is PPT under transposition of her second copy together with either all or none of Bob's copies.
\item For two Bose-symmetric extensions, assume one of the following two conditions.
\begin{itemize}
\item In the \emph{real case}, $\omega$ is invariant under partial transposition on all of Alice's copies together.
\item In the \emph{qubit case}, Alice's local dimension is two and $\omega$ is PPT across the Alice--Bob bipartition.
\end{itemize}
\end{itemize}
Choose a unit reference vector for each party, real for Alice in the real case. Let $\alpha_i$ be the probability of excitation on the first copy of party $i$, and let $\gamma$ be the probability that both first copies are excited. For the $A_1B_1$ marginal $\rho$, put $M=m_A m_B$. Then
\begin{equation}\label{eq:local-estimate}
 M\dist_1(\rho,\Sep)\lesssim D,\qquad
 D=1+m_A^2\alpha_A^2+m_B^2\alpha_B^2+M\gamma .
\end{equation}
The implicit constant depends only on the two local dimensions.
\end{lem}

\begin{proof}
We will prove $M\Tr(W\rho)\ge-C D$ for every block-positive Hermitian contraction $W$. We choose reference vectors so that the matrix elements of $\rho$ between $\ket{00}$ and single excitations vanish. We then factor the cubic terms and represent the resulting products as expectations in positive partial transposes of $\omega$. Cauchy--Schwarz will then bound the cubic contribution by the quadratic contribution and a multiple of $D$.

\lead{Choice of reference vectors.}
We replace the given reference vectors by a pair maximizing $\tau=\rho_{00,00}$ over product unit vectors. In the real case, taking the partial matrix element of $\rho$ in any vector on Bob's side gives a real symmetric matrix on Alice's side. Alice can therefore choose a real maximizing vector. In every case $\tau\ge1/(d_A d_B)$ by averaging over a product basis, and stationarity gives $\rho_{i0,00}=\rho_{0j,00}=0$ for $i,j>0$.

To justify this change, suppose Alice's reference vector changes from $u$ to $u'$. Then $\rho_A\succeq\tau\proj{u'}$. Indeed, the partial matrix element in Bob's maximizing vector has largest eigenvalue $\tau$ with eigenvector $u'$. Thus $1-|\braket u{u'}|^2\le\alpha_A/\tau$, and the
same argument applies to Bob. By~\eqref{eq:party-axes} the new excitation
probabilities are $O(\alpha_i)$ and the new joint probability is
$O(\gamma+\alpha_A\alpha_B)$. Since $2M\alpha_A\alpha_B\le m_A^2\alpha_A^2+
m_B^2\alpha_B^2$, we may henceforth use the new reference vectors and the corresponding probabilities in~\eqref{eq:local-estimate}. We take transposes in the chosen bases. In the real case Alice's orthogonal change of basis preserves invariance under partial transposition.

\lead{Bilinear factors.}
For a block-positive Hermitian contraction $W$ expand
\[
 M p_W((1,x/\sqrt{m_A}),(1,y/\sqrt{m_B}))=w+L_1+H+C_3+Q_4 .
\]
Use real $x$ in the real case and complex coordinates otherwise. Since
$|Q_4|\le\norm x^2\norm y^2$, Lemma~\ref{lem:party-cubic} gives
\[
 H_+=H+3\sqrt w(\norm x^2+\norm y^2)=\sum_h|\ell_h|^2,\qquad
 C_3=2\Re\sum_h\overline{\ell_h}q_h ,
\]
where we may choose the decomposition of $H_+$ first. Each $q_h$ has bounded coefficients and is a sum of products of one variable from each party, allowing complex conjugation of either variable. The number of summands in the decomposition of $H_+$ can be bounded in terms of the local dimensions.

For two swap-invariant pairs we decompose $H_+$ into squares of real linear forms. When Bob has a Bose-symmetric extension, write $z=\bar y$ if Alice has a swap-invariant pair and all of Bob's copies are transposed, and $z=y$ otherwise. We choose each $\ell_h$ to involve $z$ but no $\bar z$. This will ensure that the operator products below put every adjoint on the left.
The terms involving $z$ in $H_+$ have the form $z^*Bz+2\Re z^*f$, where $f$
is real-linear in Alice's coordinates. Positivity gives $B\succeq0$ and
$f\in\ran B$ for every choice of Alice's coordinates, since otherwise varying $z$ in $\ker B$ would make the form unbounded below. Complete the square by subtracting $\norm{B^{1/2}z+(B^+)^{1/2}f}^2$, using the
Moore--Penrose inverse $B^+$. The remainder is the minimum over $z$ and is therefore nonnegative. Decompose it into squares of real linear forms. This suffices outside the qubit case.

\lead{Separating a qubit coordinate from its complex conjugate.}
Here $x\in\C$ is scalar, $z=y$ and
we must also separate $x$ and $\bar x$ within each square. Write $H_+=\alpha_0|x|^2+y^*By+2\Re y^*(ux+v\bar x)$.
Set $R=(B^+)^{1/2}u$ and $S=(B^+)^{1/2}v$. Minimizing over $y$ and maximizing
over the phase of $x$ gives
\[
 \alpha_0\ge\max_{|x|=1}\norm{Rx+S\bar x}^2
       =\norm R^2+\norm S^2+2|R^*S|.
\]
We can make $R$ and $S$ orthogonal by adjoining a single coordinate. Write $R^*S=\zeta c$ with $c\ge0$, $|\zeta|=1$, and set $R'=(R,\sqrt c)$,
$S'=(S,-\zeta\sqrt c)$. Then $(R')^*S'=0$ and
\[
 H_+=\norm{(B^{1/2}y,0)+R'x+S'\bar x}^2
      +(\alpha_0-\norm{R'}^2-\norm{S'}^2)|x|^2 .
\]
Expand in an orthonormal basis containing the normalized nonzero vectors among $R',S'$. Each resulting linear form is complex linear in either $(x,y)$ or $(\bar x,y)$.

\lead{Moments in the original state.}
We use two representations of the same low-degree moments. The first relates them to the marginal $\rho$. The second, in a suitable partial transpose of $\omega$, allows us to apply Cauchy--Schwarz.
Define a functional $\mathcal M$ on monomials of degree at most two in each party's variables, counting complex conjugates in the degree. Extend the functional by linearity. On each monomial take the expectation in $\omega$ after the following local substitutions, using the identity if a party's variables are absent.
\begin{itemize}
\item For a swap-invariant pair with scale $m$ and variable $x$, set $A_{i,s}=\sqrt m(\ketbra0i)_s$, $s=1,2$. Use $A_{i,1}$ for $x_i$ and its adjoint for $\bar x_i$. Use $A_{i,1}^*A_{j,1}$ for $\bar x_i x_j$. For $x_i x_j$ use $A_{i,1}A_{j,2}$ and for $\bar x_i\bar x_j$ its adjoint.
\item For a Bose-symmetric extension use the operators in~\eqref{eq:padded}. On Bob's side use $Y_j$ for $y_j$ and $Y_j^*$ for $\bar y_j$, placing adjoints on the left. In the qubit case use the same rule for $x,\bar x$ with $X,X^*$. In the real case use $X_i$ for $x_i$ and $X_i^*X_j$ for $x_i x_j$.
\end{itemize}
Swap invariance, the commutation relations in~\eqref{eq:padded} and, in the real case, $\av{U\otimes V}=\av{U^\T\otimes V}$ ensure that the functional is independent of the order of the variables in a monomial and respects complex conjugation.

\lead{Moments in the partially transposed state.}
For each index $h$ in the decomposition of $H_+$ choose a set of subsystems $\Gamma_h$ such that $\omega^{\Gamma_h}$, the corresponding partial transpose, is positive. If either party has a swap-invariant pair, use the partial transpose in the hypothesis. In the real case use $\Gamma_h=\varnothing$. In the qubit case take $\Gamma_h=\varnothing$ when $\ell_h$ is linear in $(x,y)$ and transpose all of Alice's copies when $\ell_h$ is linear in $(\bar x,y)$.

In $\omega^{\Gamma_h}$ represent $\ell_h,q_h$ by operators $L_h,Q_h$. For a swap-invariant pair represent $x_i,\bar x_i$ by $A_{i,1},A_{i,2}$ respectively. For Bob's Bose-symmetric extension use $Y_j,Y_j^*$ for $z_j,\bar z_j$. In the real case use $X_i$ for $x_i$ on Alice's side. In the qubit case use $X,X^*$ for $x,\bar x$, first interchanging $x$ and $\bar x$ in both factors if Alice's copies are transposed.
Then
\begin{equation}\label{eq:cut-small-pairing}
 \av{L_h^*L_h}_{\omega^{\Gamma_h}}=\mathcal M(|\ell_h|^2),\qquad
 \av{L_h^*Q_h}_{\omega^{\Gamma_h}}=\mathcal M(\bar\ell_h q_h).
\end{equation}
To verify the identities, transfer the partial transpose from the state to the operators under the trace. For a swap-invariant pair, index the rows by $x_i,\bar x_i$ in the first factor before taking its adjoint, and the columns by $x_j,\bar x_j$ in the second factor. The four products become
\[
 \begin{pmatrix}
 A_{i,1}^*A_{j,1} & A_{i,1}^*A_{j,2}^*\\
 A_{i,2}A_{j,1} & A_{j,2}^*A_{i,2}
 \end{pmatrix}.
\]
The diagonal entries reproduce products of a conjugated and an unconjugated variable on the same copy, using swap invariance in the lower right entry. The off-diagonal entries reproduce the two products with both factors conjugated or both unconjugated.

For a Bose-symmetric extension with complex coordinates, any adjoint from $L_h^*$ is already on the left. Transposition on all copies of the party reverses the order of multiplication and exchanges each real matrix with its adjoint, restoring the prescribed order in the original variables. For instance, for $\ell_h=\beta\bar x+\sum_j b_j y_j$ in the qubit case, take
$L_h=\beta X+\sum_j b_jY_j$ in $\omega^{T_A}$. The term $x y_j$ in $q_h$
is represented by $X^*Y_j$, so its product with $\bar\beta X^*$ becomes
$\bar\beta X^2 Y_j$ after transposing back, as required for $\bar\beta x^2y_j$.
In the real case transpose invariance on Alice's side lets us replace a single adjoint by the original operator, and a product of two factors already has the form $X_i^*X_j$. This exhausts the possibilities because $q_h$ is bilinear.

\lead{Bounding the cubic term.}
For each operator product $U$ in $Q_h$, the expectation $\av{U^*U}_{\omega^{\Gamma_h}}$ is at most
\[
 1+m_A\alpha_A+m_B\alpha_B+M\gamma\lesssim D .
\]
Indeed, for a swap-invariant pair $A_{j,s}^*A_{j,s}\preceq m_i E_s$ with $E_s$ the excitation projector on copy $s$. For a Bose-symmetric extension the corresponding bound is $N_i+I$ by~\eqref{eq:party-words}. Take the tensor product of the bounds, transfer $\Gamma_h$ to the diagonal observables, which it fixes, and use permutation invariance of $\omega$. The coefficients of $Q_h$ and the number of terms in it are bounded in terms of the local dimensions. Hence $\av{Q_h^*Q_h}_{\omega^{\Gamma_h}}\lesssim D$ for every choice of $\Gamma_h$ above. For each $h$, set $R_h=(\omega^{\Gamma_h})^{1/2}$. The two quantities in~\eqref{eq:cut-small-pairing} are the squared Hilbert--Schmidt norm of $L_hR_h$ and its Hilbert--Schmidt inner product with $Q_hR_h$. Since the partial transpose can depend on $h$, we apply Cauchy--Schwarz to each pair separately. Summing gives
\[
 F=\mathcal M(H_+)\ge0,\qquad |\mathcal M(C_3)|\lesssim\sqrt{FD}.
\]

\lead{Comparison with the reduced state.}
In $M\Tr(W\rho)$ the diagonal entry at $\ket{00}$ contributes $\tau w$. The terms coupling $\ket{00}$ to $\ket{i0}$ or $\ket{0j}$ vanish by stationarity. We do not need $L_1$ or $\mathcal M(L_1)$ to vanish. The substitutions for a single variable and for a product $\bar x_i x_j$ reproduce the scaled matrix elements of the reduced state on one copy, directly or by~\eqref{eq:padded}. In the real case, transposing any matrix unit on Alice's side leaves its expectation unchanged, even when tensored with an arbitrary operator on Bob's side. Thus the mixed quadratic terms and all cubic terms agree exactly with their contributions to $M\Tr(W\rho)$.

In each quadratic term involving only one party, the substitution replaces the projector onto the other party's reference vector by the identity. The difference is supported on the subspace where both parties are excited, so the norm bound on $W$ limits the error to $M\gamma$ for each party. The quartic terms contribute at most $M\gamma$ in absolute value as well. Since $\mathcal M(\norm x^2+\norm y^2)=m_A\alpha_A+m_B\alpha_B\lesssim\sqrt D$, we obtain
\[
 M\Tr(W\rho)\ge\tau w+F-C(\sqrt{wD}+\sqrt{FD}+D)\ge-C'D.
\]
For the last inequality, absorb the square-root terms into $\tau w$ and $F$ using $\tau\ge1/(d_A d_B)$. The claim follows from~\eqref{eq:duality} by taking $W=(h_{\Sep}(H)I-H)/2$ for every Hermitian contraction $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:perm-multi}]
Apply Lemma~\ref{lem:two-local} in the real case to the conditional states of Lemma~\ref{lem:bank}, using the reference vectors selected by the local outcomes and $(m_A,m_B)=(\lceil a/2\rceil,\lceil b/2\rceil)$. By symmetry,
\[
 m_i^2\alpha_i^2=\av{N_i}^2\le\av{N_i^2},\qquad
 M\gamma=\av{N_A N_B}\le\tfrac12\av{N_A^2+N_B^2}.
\]
Thus~\eqref{eq:bank-fourth} gives $\E D\lesssim1$. Tracing out the ancillary systems and averaging over outcomes recovers $\tau$. By contractivity and convexity, $\dist_1(\tau,\Sep)\lesssim1/(ab)$.

Finally, let $\sigma$ be a separable approximation to $\tau$ and put $S=2J^*\sigma J$. This local filter gives a separable positive operator with $\norm{\rho-S}_1\le2\norm{\tau-\sigma}_1$. If $S\ne0$, normalizing costs at most another factor of two, since
\[
 \norm{S-S/\Tr S}_1=|\Tr S-1|\le\norm{S-\rho}_1 .
\]
If $S=0$, the bound follows from $\norm{\rho-S}_1=1$ and the trace-norm diameter of two.
\end{proof}

\section{Dimension dependence for permutation-invariant extensions}\label{sec:logical}

We prove Theorem~\ref{thm:classification}. Recall that $\chi_{ij}=1$ precisely when $(d_A-i)\times(d_B-j)$ admits PPT entanglement. The same dimension test enters the two bounds in different ways. For the lower bound, an orthogonal flag state costs one local dimension but allows us to replace a factor $a^{-2}$ by $a^{-1}$ or $b^{-2}$ by $b^{-1}$. For the upper bound, we decompose each partial trace into two maps. One gives a quadratic error bound. The other has Kraus operators of rank strictly less than the local dimension, so its contribution may already be separable. Combining the two decompositions gives the four terms in~\eqref{eq:flag-classification}.

\subsection{Lower bounds from orthogonal flag states}\label{sec:flags}
Strelchuk and Oppenheim~\cite[Eqs.~(2) and~(16)]{Strelchuk2012} use an orthogonal erasure flag for one-sided extensions and also average a swap-invariant state over unordered pairs within one group. Here the two parties choose positions independently in groups of sizes $a$ and $b$. We prove an exact trace-norm identity that also covers the case of a flag on just one side.

Fix $i,j\in\{0,1\}$ with $\chi_{ij}=1$. Choose subspaces of $A$ and $B$ of dimensions $d_A-i$ and $d_B-j$, respectively, which we call the \emph{active subspaces}. On these subspaces take a Bose-symmetric extension with $a^{1-i}$ copies of Alice's system and $b^{1-j}$ copies of Bob's, PPT across every bipartition. Write $\rho_0$ for its marginal on one copy of each subsystem.

If $i=1$, place Alice's single copy at a uniformly random position among $A_1,\ldots,A_a$. Prepare the other $a-1$ copies in a fixed pure flag state orthogonal to her active subspace. If $j=1$, do the same for Bob, independently of Alice. The extension is now invariant under independent permutations of the two parties' copies. In each summand, a partial transpose acts separately on a subset of the original systems and on some flag projectors. Hence the extension remains PPT across every bipartition.

Both retained copies lie in the active subspaces with probability $p=a^{-i}b^{-j}$. With $P$ the projection onto the tensor product of these subspaces, the new marginal $\rho$ is block diagonal, with $P\rho P=p\rho_0$. Each other block is separable because at least one party is in a fixed flag state. Denote the set of separable states on the active subspaces by $\Sep_{\rm active}$. We claim that
\[
 \dist_1(\rho,\Sep)=p\,\dist_1(\rho_0,\Sep_{\rm active}).
\]
Replacing $\rho_0$ by a nearest state in $\Sep_{\rm active}$ gives the upper bound. Conversely, for any separable state $\sigma$, write $P\sigma P=q\tau$ where $\tau\in\Sep_{\rm active}$. This is possible because $P$ is a product projection. If $q=0$, take any product state on the active subspaces. The channel
\[
 \Phi_\tau(Z)=PZP+\Tr[(I-P)Z]\,\tau
\]
sends $\sigma$ to $\tau$ and $\rho$ to $p\rho_0+(1-p)\tau$. Contractivity of the trace norm under quantum channels gives $\norm{\rho-\sigma}_1\ge p\norm{\rho_0-\tau}_1$, as desired.

Choose the initial extension by Theorem~\ref{thm:main}. The resulting distance is at least
\[
 p\,\frac{c}{(a^{1-i})^2(b^{1-j})^2}
 =c\,a^{i-2}b^{j-2}.
\]
Maximizing over the admissible pairs $(i,j)$ gives $c\,R_{d_A,d_B}(a,b)$ with the same absolute constant as in Theorem~\ref{thm:main}. By~\eqref{eq:df-distance} this proves the lower bound in Theorem~\ref{thm:classification}, even for PPT across all bipartitions.

\subsection{Decomposition of the partial trace onto one copy}
We state the decomposition used in the upper bound and defer its proof to Appendix~\ref{app:four}. The term $L$ gives conditional outputs concentrated near pure tensor powers. The conditional maps defining $L$ need only be positive on inputs satisfying the stated PPT conditions. For the completely positive remainder $R$ we use two representations. The first reduces the local dimension in each Kraus term. When this reduction does not guarantee separability, the second representation controls the approximation error.

\begin{lem}[Four-copy decomposition]\label{lem:group-general}
Let $B=\C^d$, $d\ge2$, and let $X\succeq0$ act on $B^{\otimes n}$ and an arbitrary reference system. Suppose $X$ is invariant under permutations of the $n$ copies of $B$ and positive under partial transposition on every subset of these copies. For $n$ sufficiently large in terms of $d$, the partial trace $T$ retaining one copy of $B$ and the reference has a decomposition
\[
 T=L+R
\]
on these inputs. The two maps act locally on the copies of $B$ and as the identity on the reference. They have the following properties.

\emph{The term $L$.} Each outcome $\zeta$ specifies a unit vector $u_\zeta\in B$ and a linear map $X\mapsto Y_\zeta$ with output on four copies of $B$ and the reference. Each $Y_\zeta$ is positive, invariant under permutations of the four copies, and positive under partial transposition on every subset of them. The map $L$ integrates the marginals on one copy and the reference,
\[
 L(X)=\int\Tr_{B_2B_3B_4}Y_\zeta\,\de\zeta .
\]
Write $\de\mathsf p(\zeta)=\Tr(Y_\zeta)\,\de\zeta$ for the outcome weights, omitting outcomes of zero trace. In the normalized output $Y_\zeta/\Tr Y_\zeta$, let $\alpha$ be the probability of an excitation, i.e., of observing $I-\proj{u_\zeta}$ on one copy. Let $\pi$ be the probability of excitations on two specified distinct copies. Then
\begin{equation}\label{eq:g-mom}
 \int(\alpha^2+\pi)\,\de\mathsf p\le C_d n^{-4}\Tr X .
\end{equation}

\emph{Approximation of $L$ by pure-state preparation.} Replace the retained copy at outcome $\zeta$ by $\proj{u_\zeta}$. The resulting map
\[
 \widehat L(X)=\int\proj{u_\zeta}\otimes\Tr_{B^{\otimes4}}Y_\zeta\,\de\zeta
\]
has the same trace as $L(X)$. For every positive permutation-invariant input, with any reference system, the integrated maps satisfy
\begin{equation}\label{eq:prepare-L}
 \norm{L(X)-\widehat L(X)}_1\le C_d n^{-2}\Tr X .
\end{equation}
The estimate compares the two maps after integration and holds without any PPT assumption. Positivity of the conditional outputs $Y_\zeta$ uses the PPT hypotheses. A trace-norm estimate based only on the excitation probability at each outcome would in general scale as $\sqrt{\alpha}$.

\emph{Rank bound on the Kraus operators of $R$.} Retain $m=\lfloor n/2\rfloor$ copies of $B$, measure the partition label $\lambda$ in the Schur--Weyl decomposition and trace out the multiplicity space. On each resulting $U(d)$-module $V_\lambda$, apply a completely positive map $R_\lambda$ that admits a representation by Kraus operators of rank at most $d-1$. Average the conditional outputs with their respective weights.

\emph{A second representation of $R_\lambda$.} Let $b_j=\lambda_j-\lambda_{j+1}$ be the number of columns of height $j$ in $\lambda$, with $\lambda_{d+1}=0$. In the highest-weight embedding of $V_\lambda$ into $\bigotimes_{j=1}^d\Sym^{b_j}(\wedge^j B)$, the channel $T_{\lambda,j}$ retains one copy of $B$ from a column of height $j$. There is a completely positive map $\mathcal D_\lambda$ with output trace at most $C_d/m$ on any state such that
\[
 R_\lambda=\mathcal D_\lambda+\sum_{j:\,b_j>0}\theta_{\lambda,j}T_{\lambda,j},
 \qquad 0\le\theta_{\lambda,j}\le C_d j b_j/m .
\]
The two representations need not use the same Kraus operators. If the input is supported on the symmetric subspace of the $n$ copies, $R$ vanishes.

All output positivity statements remain valid after partial transposition on a fixed subset of the reference subsystems, provided the corresponding joint partial transposes of the input are positive. Estimate~\eqref{eq:g-mom} also holds after conditioning on additional outcomes whenever the conditional inputs satisfy the hypotheses, with their total trace on the right-hand side.
\end{lem}

\subsection{One-sided extensions with an arbitrary reference system}
First suppose that reducing Bob's local dimension by one makes every PPT state separable. The rank bound in Lemma~\ref{lem:group-general} then makes $R(X)$ separable. We need only approximate $L(X)$.

\begin{thm}[Quadratic convergence for one-sided extensions]\label{thm:qudit-perm}
Fix $B=\C^d$, $d\ge2$. Assume every PPT state on $A\otimes\C^{d-1}$
is separable. Let $X$ be a state on $A\otimes B^{\otimes n}$ invariant
under permutations of the $B$ systems and PPT across every bipartition.
Then
\[
 \inf_{\sigma\in\Sep(A:B)}\norm{X_{AB_1}-\sigma}_1\le C_d/n^2 .
\]
The same conclusion holds if we require positivity only under partial transposition on
$\lfloor n/2\rfloor$ of the $B$ systems.
\end{thm}

\begin{proof}
Suppose first that $X$ is PPT across every bipartition and that $n$ is sufficiently large. Write $T=L+R$ as in Lemma~\ref{lem:group-general}. Each Kraus operator in the first representation of $R$ yields a PPT operator on $A\otimes B$ supported on a subspace of dimension at most $d-1$ on Bob's side. Each such contribution is therefore separable. Since $\widehat L(X)$ is separable and has the same trace as $L(X)$, the operator $\widehat L(X)+R(X)$ is a separable state and~\eqref{eq:prepare-L} gives the claimed bound.

For the balanced constraint, Proposition~\ref{prop:reduction} yields an extension on $\lfloor n/2\rfloor\ge n/3$ copies that is PPT across all bipartitions when $n\ge2$. This changes only the constant. For bounded $n$ the trace-norm bound of two suffices.
\end{proof}
For $d=2$ the hypothesis holds for any reference system $A$. In particular, when $B$ is a qubit the constant is independent of $\dim A$. Section~S5 of the supplement gives a second proof using~\eqref{eq:g-mom} in place of~\eqref{eq:prepare-L}.

\subsection{A product bound for conditional marginals}

Lemma~\ref{lem:two-local} requires bounds on the two local second moments and on the joint excitation probability $\gamma$. The local outcomes may be correlated. To bound $\gamma$, we condition first on Bob's outcome and on an excitation of his retained copy, then apply Alice's local estimate to the resulting unnormalized input.

\begin{lem}\label{lem:localized-product}
Consider a state $X$ on $k_A$ copies of $A$ and $k_B$ copies of $B$. For each party $i$, use one of the following constructions.
\begin{enumerate}
\item If the state is invariant under permutations of the $k_i$ copies and $k_i$ is sufficiently large for Lemma~\ref{lem:group-general}, use the conditional outputs defining $L$ in that lemma. Retain two of the four copies as a swap-invariant pair and set $m_i=k_i^2$.
\item For at most one party, if the state is supported on the symmetric subspace of the $k_i$ copies, perform the covariant measurement of Section~\ref{app:party-qubit} on $\lfloor k_i/2\rfloor$ copies and retain the remaining $m_i=\lceil k_i/2\rceil$ copies.
\end{enumerate}
Assume that $X$ is positive under partial transposition on every subset of the copies belonging to the parties that use $L$, including joint subsets when both parties use $L$. The integrated marginal on one copy of each system is within $C/(m_A m_B)$ in trace norm of a separable positive operator of the same trace.
\end{lem}
\begin{proof}
\lead{Positivity of the conditional states.}
Suppose both parties use $L$. Apply Alice's map first, treating Bob's copies as the reference. By Lemma~\ref{lem:group-general}, her map preserves positivity under partial transposition on any subset of Alice's output copies together with any subset of Bob's copies. Applying Bob's map with Alice's output as the reference therefore gives positivity under simultaneous partial transposition on the second copy of each party. If one party uses the covariant measurement, locality preserves the required PPT condition on the other party's pair. These are precisely the two cases of Lemma~\ref{lem:two-local} used here. The total output trace is at most one since $T=L+R$ and both terms have positive outputs on the stated inputs.

\lead{Local and joint excitation probabilities.}
Use the notation of Lemma~\ref{lem:two-local}, writing $\E$ for integration with the output traces as weights. For either party and an input of trace $s$, we have
\[
 \E\alpha_i^2\lesssim s/m_i^2,\qquad \E\alpha_i\lesssim s/m_i .
\]
For $L$ the second-moment bound follows from~\eqref{eq:g-mom}. For the covariant measurement use $m_i^2\alpha_i^2=\av{N_i}^2\le\av{N_i^2}$ and~\eqref{eq:party-coherent}. Cauchy--Schwarz gives the first-moment bound since the weights sum to at most $s$. For the joint output, condition on the other party's outcome, apply the second-moment bound and integrate. This gives $\E m_i^2\alpha_i^2\lesssim1$ for each $i$.

Let $\Phi_v$ be Bob's map at outcome $v$ with output system $B'$, and let $E_v$ project onto the orthogonal complement of the corresponding reference vector on one output copy. After conditioning on this excitation, Alice's unnormalized input is
\[
 X_v=\Tr_{B'}[(I\otimes E_v)(\mathrm{id}\otimes\Phi_v)(X)] .
\]
For every subset $S$ of Alice's copies on which positivity under partial transposition is required, the same expression with $X^{T_S}$ gives $X_v^{T_S}\succeq0$ by the joint PPT assumptions. Alice's permutation symmetry and any symmetric support condition are unchanged. The contribution at $v$ to $\E\gamma$ is the integral of Alice's excitation probability weighted by the output traces for input $X_v$. Applying her first-moment bound, then Bob's, gives
\[
 \E\gamma\lesssim \frac1{m_A}\int\Tr X_v\,\de v
 \lesssim \frac1{m_A m_B}.
\]

Thus $\E D\lesssim1$ in~\eqref{eq:local-estimate}. Integrate the bound of Lemma~\ref{lem:two-local} against the output traces. Equivalently, for each Hermitian contraction $H$, integrate the bound on the expectation of $H-h(H)I$. For nonzero total trace, normalize the integrated output, apply~\eqref{eq:duality} and rescale to the original trace. This gives a separable operator of that trace with the stated error. For zero trace the output vanishes. The bound scales linearly with the input trace.
\end{proof}

\subsection{Combining the two local decompositions}\label{sec:combine-local}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:classification}]
It remains to prove the upper bound. When $\chi_{11}=1$, Theorem~\ref{thm:perm-multi} already gives the required $O(1/(ab))$ bound. Suppose $\chi_{11}=0$. First assume the extension is PPT across all bipartitions and $a,b$ are large enough for Lemma~\ref{lem:group-general}. Decompose the partial trace on each party's copies. Suppressing identity maps on the other party, we obtain
\[
 T_A T_B=L_A L_B+R_A L_B+L_A R_B+R_A R_B .
\]
For each term we construct a separable positive operator of the same trace. Up to a constant depending only on the local dimensions, the trace-norm errors are bounded as follows.
\[
 \mathTable
 \begin{array}{@{\hspace{.85em}}ccc@{\hspace{.85em}}}
 \toprule
     &L_B&R_B\\\midrule
 L_A & 1/(a^2b^2)&\chi_{01}/(a^2 b)\\
 R_A & \chi_{10}/(a b^2) &0\\
 \bottomrule
 \end{array}
 \qquad(\chi_{11}=0).
\]
A zero entry means the term is already separable.

\lead{PPT properties of the four terms.} Maps on different parties commute. In terms involving $R$, first perform the corresponding Schur--Weyl measurements and apply the local Kraus operators. The other party's copies retain their permutation symmetry and all the required PPT properties. Indeed, for a completely positive map $\Phi$ from Alice's copies to $A'$ and any subset $S$ of Bob's copies,
\[
 [(\Phi\otimes\mathrm{id})(X)]^{T_{A'}T_S}
 =(\bar\Phi\otimes\mathrm{id})(X^{T_{A^{\otimes a}}T_S}),
\]
where $\bar\Phi$ has the complex conjugates of the Kraus operators of $\Phi$ in the chosen bases. Taking $A'$ as the reference system in Lemma~\ref{lem:group-general}, we see that the output remains PPT across the Alice--Bob bipartition even after applying $L$ to Bob's copies. This argument requires no PPT assumption within a Schur--Weyl sector.

\lead{The terms $L_A L_B$ and $R_A R_B$.}
For $L_A L_B$, take $m_A=a^2$ and $m_B=b^2$ in Lemma~\ref{lem:localized-product}. This gives a separable approximation with error $O(1/(a^2b^2))$. For $R_A R_B$, use the rank bounds on both sides. Each pair of Kraus operators yields a PPT operator supported on local subspaces of dimensions at most $d_A-1,d_B-1$, respectively. Since $\chi_{11}=0$, each of these operators is separable.

\lead{The mixed terms.}
Consider $R_A L_B$. If $\chi_{10}=0$, the rank bound on Alice's Kraus operators alone implies separability of the output of $R_A L_B$. For $\chi_{10}=1$, we need a factor of $1/a$ in addition to the $1/b^2$ from $L_B$. Use the second representation of $R_\lambda$ in Lemma~\ref{lem:group-general}. Condition on a Schur--Weyl sector of $m=\lfloor a/2\rfloor$ copies of $A$ and normalize the conditional input. The output of $\mathcal D_\lambda$ has trace $O(1/a)$. Since a single copy is trivially supported on its symmetric subspace, Lemma~\ref{lem:localized-product} applies with $m_A=1$ and $L_B$ on Bob's side. By homogeneity, the resulting error is $O(1/(ab^2))$.

For each $j$ with $b_j>0$, retain all $b_j$ columns of height $j$ in the highest-weight embedding and trace out the other columns. The resulting operator is supported on $\Sym^{b_j}(\wedge^j A)$ on Alice's side and remains positive under partial transposition on every subset of Bob's copies. For $j=d_A$ the exterior power is one-dimensional, so this term is already separable. For $j<d_A$ apply Lemma~\ref{lem:localized-product} with parameters $\lceil b_j/2\rceil$ and $b^2$. Averaging over the outcomes of the covariant measurement preserves the marginal on one column. Tracing out all but one copy of $A$ in this column is a local channel and cannot increase the error. The weight $\theta_{\lambda,j}$ compensates for the dependence on the number $b_j$ of columns. Indeed, the weighted error is bounded by
\[
  \frac{C\theta_{\lambda,j}}{b_j b^2}
       \lesssim\frac{j b_j}{m}\,\frac{1}{b_j b^2}
       =\frac{j}{m b^2}.
\]
Summing over $j\le d_A$ and averaging over the Schur--Weyl sectors bounds the error for this mixed term by $O(1/(ab^2))$ when $\chi_{10}=1$. Exchanging the parties gives the bound for $L_A R_B$.

The separable operators sum to a state because each has the same trace as the corresponding term. We have proved
\[
 \dppt{\all}{a,b}
 \lesssim \frac{1+a\chi_{10}+b\chi_{01}}{a^2b^2}
 \qquad(\chi_{11}=0),
\]
which is at most a constant times $R_{d_A,d_B}(a,b)$ by~\eqref{eq:flag-classification}.

\lead{Bounded numbers of copies and the balanced PPT constraint.}
If $a$ is bounded, discard all but one copy of $A$. For $\chi_{01}=1$ Theorem~\ref{thm:perm-multi} gives $O(1/b)$. For $\chi_{01}=0$ Theorem~\ref{thm:qudit-perm} gives $O(1/b^2)$. These are exactly the rates in~\eqref{eq:flag-classification} for bounded $a$. The argument for bounded $b$ is symmetric.

Finally, under the joint balanced PPT constraint, Proposition~\ref{prop:reduction} gives an extension that is PPT across every bipartition and retains at least one third of each party's copies, except at $(1,1)$ where the trace-norm diameter bound suffices. Each term in the maximum changes by at most a fixed factor. Equation~\eqref{eq:df-distance} then yields a probability measure with the asserted approximation error.
\end{proof}

\subsection{PPT constraints on the copies of one party}\label{sec:split-one}
The same decomposition determines the rate when the partial transposes act only on Alice's copies. Consider the family $\mathcal C_A$ of constraints requiring positivity under partial transposition on every subset of Alice's copies, including the full set, while leaving Bob's copies untransposed. Let $\mathcal B_A$ impose only the constraint corresponding to partial transposition on $\lfloor a/2\rfloor$ of Alice's copies.

\begin{corollary}\label{cor:asymmetric}
Suppose $\mathsf P(d_A,d_B)$ holds. For $\mathcal C\in\{\mathcal C_A,\mathcal B_A\}$,
\begin{equation}\label{eq:split-one}
 \db{\mathcal C}{a,b}\asymp\frac1{a^2b},\qquad
 \dppt{\mathcal C}{a,b}\asymp\frac{\max\{1,a\chi_{10}\}}{a^2b}.
\end{equation}
Exchanging the parties gives the corresponding result for PPT constraints on Bob's copies alone.
\end{corollary}
\begin{proof}
For $a\ge2$ the proof of Proposition~\ref{prop:reduction} shows that an extension satisfying $\mathcal B_A$ has a marginal satisfying $\mathcal C_A$ on $\lfloor a/2\rfloor$ copies of $A$ and all copies of $B$. It suffices to prove the upper bounds for $\mathcal C_A$ and large $a$, since for bounded $a$ the bound $O(1/b)$ without PPT constraints suffices.

Apply $T_A=L_A+R_A$. For $L_A$, first use the local channel~\eqref{eq:party-lift} on Bob's copies if needed to obtain Bose symmetry on his side. This preserves Alice's PPT constraints. Lemma~\ref{lem:localized-product} with $m_A=a^2$ and $m_B=\lceil b/2\rceil$ gives error $O(1/(a^2b))$. The covariant measurement preserves Bob's one-copy marginal on average, and tracing out his auxiliary systems cannot increase the error.

For a Bose-symmetric extension, only the one-row partition occurs on Alice's side, so $R_A=0$ by Lemma~\ref{lem:group-general}. Under permutation invariance, if $\chi_{10}=0$, use the first representation of $R_A$. Each Kraus operator yields, after retaining only one copy of $B$, a PPT operator supported in dimensions at most $(d_A-1)\times d_B$ and hence separable. If $\chi_{10}=1$, Theorem~\ref{thm:perm-multi} bounds the entire error by $O(1/(ab))$.

\lead{Lower bounds.}
Taking $h_A=a$ and $h_B=1$ in Proposition~\ref{prop:cut-lower} gives a Bose-symmetric extension satisfying $\mathcal C_A$ with error $\gtrsim 1/(a^2b)$. This also gives the lower bound for permutation-invariant extensions when $\chi_{10}=0$.

For $\chi_{10}=1$, Theorem~\ref{thm:party} gives a Bose-symmetric extension with $(1,b)$ copies in dimensions $(d_A-1)\times d_B$ that is PPT across the Alice--Bob bipartition and has error $\gtrsim 1/b$. Introduce a flag state on Alice's side as in Section~\ref{sec:flags}. A partial transpose on any subset of Alice's copies either transposes her single active copy or leaves it unchanged in each summand. Thus the extension satisfies $\mathcal C_A$, and the distance formula in Section~\ref{sec:flags} multiplies the error by exactly $1/a$.
\end{proof}
In dimensions where PPT implies separability, $\mathcal C_A$ is exact, as is $\mathcal B_A$ for $a\ge2$. For $a=1$, $\mathcal B_A$ imposes no constraint.

\section{Bose-symmetric extensions with a prescribed PPT constraint}\label{sec:cut}
Theorem~\ref{thm:cut} fixes a single bipartition. We show that its lower bound can be attained by an extension satisfying a whole family of PPT constraints simultaneously. Write $(s,t)$ for a partial transpose on $s$ copies of $A$ and $t$ copies of $B$ together. Recall that $h_n(j)=\max\{1,\min(j,n-j)\}$, $h_A=h_a(s)$ and $h_B=h_b(t)$. A bipartition separates a party's copies if at least one of them lies on each side.

\begin{thm}[Simultaneous lower bound for a family of bipartitions]\label{thm:cut-family}
Suppose the bipartition separates the copies of at least one party. If $\mathsf P(d_A,d_B)$ holds, then uniformly in $a,b,s,t$,
\begin{equation}\label{eq:cut}
 \db{(s,t)}{a,b}\asymp_{d_A,d_B}
   \frac{1}{a h_A\, b h_B}.
\end{equation}
The lower bound holds even if the same extension must satisfy every PPT constraint $(s',t')$ with $h_a(s')\le h_A$ and $h_b(t')\le h_B$. If $\mathsf P(d_A,d_B)$ fails, the constraint is exact.
\end{thm}

For example, take $a=b=n$ in dimensions admitting PPT entanglement. Transposing $\lfloor n^\theta\rfloor$ copies of $A$ alone gives order $n^{-(2+\theta)}$ for fixed $0\le\theta<1$. In particular, transposing a single copy gives order $n^{-2}$. Section~\ref{sec:weaker} treats the Alice--Bob bipartition, which keeps each party's copies together.

If PPT implies separability, retain one copy of $A$ and one of $B$ on opposite sides of the bipartition. The resulting marginal is PPT and hence separable. In the remaining dimensions, Proposition~\ref{prop:cut-lower} gives the simultaneous lower bound. For the upper bound we distinguish two cases. When at least one party has two or more copies on each side, we construct a kernel that leaves a pair of copies of that party's system. When $h_A=h_B=1$, covariant measurements suffice. In both cases we apply Lemma~\ref{lem:two-local} to the conditional outputs.

\subsection{A localization kernel adapted to the bipartition}\label{sec:cut-kernel}
Consider a party with $n$ copies, of which $j$ are transposed, and let $h=\min(j,n-j)\ge2$. Reducing to $h$ copies as in Proposition~\ref{prop:reduction} would lose the dependence on $n$ when $h\ll n$. Instead we use a polynomial in $u,\bar u$ whose two degrees reflect the numbers of untransposed and transposed copies. We reserve two copies of each kind so that the resulting pair satisfies the PPT conditions needed in Lemma~\ref{lem:two-local}.

\begin{lemma}\label{lem:cut-kernel}
Suppose $2\le j\le n-2$ and $h=\min(j,n-j)$. There are polynomials $g_c(u)$ homogeneous of degrees $(n-j-2,j-2)$ in $(u,\bar u)$, indexed by unit vectors $c\in\C^d$, such that for every unit vector $u$, with $\de c$ the unitarily invariant probability measure on the unit sphere,
\[
 \int |g_c(u)|^2\,\de c=1,\qquad
 \int |g_c(u)|^2(1-|\braket cu|^2)^2\,\de c
     \le \frac{C_d}{(nh)^2}.
\]
\end{lemma}
\begin{proof}
For $d=1$ the overlap monomial of the indicated bidegree suffices. Assume $d\ge2$. Since complex conjugation interchanges the two degrees, we may take $j=h$. We combine a power of the overlap, of degree $n-2h$, with a polynomial in the squared overlap. Set
\[
 p=n-2h,\quad l=1+\lfloor(h-2)/(d+1)\rfloor,\quad
 \delta=\min\{1,64h/(p+1)\},\quad w=\delta/l^2 .
\]
Since $l\asymp_d h$ and $\delta\asymp h/n$, we have $w\asymp_d (nh)^{-1}$. On unit vectors put $x=1-|\braket cu|^2$ and take
\[
 g_c(u)=Z^{-1/2}\braket cu^{\,p} F_l(1-2x/\delta)^{d+1},
\]
with $F_l$ the normalized Fej\'er polynomial of Appendix~\ref{app:analytic}. Homogenize in $(u,\bar u)$ using $\norm u^2$, which is possible since $(d+1)(l-1)\le h-2$.

Under $\de c$ the variable $x$ has density $(d-1)x^{d-2}$ on $[0,1]$. Thus the normalization constant $Z$ is the integral of $(1-x)^p F_l(1-2x/\delta)^{2(d+1)}$ against this density. On $0\le x\le w/4$, the sine formula gives $F_l\ge4/\pi^2$, and $(1-x)^p\ge\exp(-pw/2)\gtrsim_d1$ since $p w\le64h/l^2$. Integrating over this range gives $Z\gtrsim_d w^{d-1}$.

For the second moment we need an unnormalized integral of order at most $w^{d+1}$. On $[0,\delta]$ the sine formula gives $0\le F_l\le\min(1,w/x)$. Splitting at $w$ yields
\[
 \int_0^\delta x^d\min(1,w/x)^{2(d+1)}\,\de x
 \le \frac{w^{d+1}}{d+1}+w^{2(d+1)}\int_w^\infty x^{-d-2}\,\de x
 =O_d(w^{d+1}).
\]

If $\delta<1$, put $y=x/\delta\ge1$ on the remaining interval. The Chebyshev formula gives $|F_l(1-2y)|\le(4y)^l$. For $l\ge2$ use $(d+1)l\le2h$, and for $l=1$ use $F_1=1$. Since $p\delta\ge32h$ and $\log(4y)\le2y$,
\[
 (1-x)^p F_l(1-2y)^{2(d+1)}\le \mathrm{e}^{-24hy}.
\]
The integral over $[\delta,1]$ with weight $x^d$ is at most $\delta^{d+1}\int_1^\infty y^d \mathrm{e}^{-24hy}\,\de y\lesssim_d w^{d+1}$, since the exponential decay absorbs the factor $l^{2(d+1)}$ in $\delta^{d+1}/w^{d+1}$. Dividing by $Z$ gives $O_d(w^2)$ as required.
\end{proof}

\lead{Positivity under the prescribed partial transpose.}
Use the kernel for each party with $h\ge2$ and set $m=nh$ for that party. If the other party has $h=1$, keep the larger group of its copies on one side of the bipartition and trace out the rest, choosing either side in a tie. If necessary replace the entire transposed set by its complement so that none of the copies just retained are transposed. This preserves positivity and leaves $h$ unchanged on the side using the kernel. Of the $k$ copies just retained, at least half the original number, measure $\lfloor k/2\rfloor$ by the covariant POVM of Section~\ref{app:party-qubit} and keep $m=\lceil k/2\rceil$.

For each party using the kernel, partition the $n$ copies into three sets. Retain two copies $R$, discard two copies $\mathcal D$ and denote the remaining $n-4$ copies by $M$. Let $j$ denote the prescribed number of transposed copies after the possible exchange of the two sides. Choose $S\subseteq M$ with $|S|=j-2$. By homogeneity there is a vector $v_c$ on the tensor factors in $M$ such that, placing the conjugated factors on $S$,
\[
 g_c(u)=\braket{v_c}{u^{\otimes(n-j-2)}\otimes\bar u^{\otimes(j-2)}} .
\]
Apply the following linear map simultaneously to the copies of each such party. We give its formula for one party, suppressing the identity on the other systems.
\[
 \Omega_c(X)=(\bra{v_c}_M\otimes I)\Tr_{\mathcal D}(X^{T_S})(\ket{v_c}_M\otimes I).
\]
When $n=4$ and $j=2$, $M$ is empty, $v_c=1$ and $\Omega_c(X)=\Tr_{\mathcal D}X$. The two discarded copies allow us to keep the total number of transposed copies equal to $j$ regardless of which retained copies are transposed. Indeed, for any $V\subseteq R$ choose $\mathcal D_V\subseteq\mathcal D$ of size $2-|V|$. Transposition on discarded subsystems does not affect a partial trace, so
\[
 \Omega_c(X)^{T_V}=(\bra{v_c}_M\otimes I)
 \Tr_{\mathcal D}\big(X^{T_{S\cup V\cup \mathcal D_V}}\big)(\ket{v_c}_M\otimes I).
\]
The right-hand side uses exactly $j$ transposed copies for each party to which the kernel is applied. The prescribed PPT constraint and permutation invariance therefore imply positivity for every choice of the retained subsets, including the empty ones. The covariant measurement on the untransposed copies of the other party, if present, preserves these positivity properties by locality.

\lead{Recovery of the marginal.}
For a unit vector $u$, the map $\Omega_c$ sends $\proj{u^{\otimes n}}$ to $|g_c(u)|^2\proj{u^{\otimes2}}$. Projectors of the input form span the Hermitian operators on $\Sym^n(\C^d)$. Indeed, if a Hermitian operator on this subspace has zero expectation on all $u^{\otimes n}$ with $\norm u=1$, homogeneity extends this identity to all $u$. Comparing coefficients in $u$ and $\bar u$ then gives zero for every matrix element in the occupation basis.

Consequently, the joint input is a real linear combination of tensor products of such projectors, with coefficients summing to one by the trace identity. Each retained pair is supported on the symmetric subspace. By Lemma~\ref{lem:cut-kernel} and the normalization of the covariant measurement, integrating the marginal on one copy of each subsystem recovers the original marginal.

\lead{Excitation probabilities.}
Let $\widetilde\omega_c$ be the unnormalized joint output at the tuple $c$ of local outcomes. Write $\E g=\int g(c)\Tr(\widetilde\omega_c)\,\de c$, omitting zero weights. For a party using the kernel, let $\sigma$ be the normalized marginal on the two retained copies, and write $\pi$ for the probability of excitation on both. The product $\pi\Tr(\widetilde\omega_c)$ is linear in the input. For a product of projectors onto tensor powers, its integral reduces to
\[
 \int |g_c(u)|^2(1-|\braket cu|^2)^2\,\de c=O_d(m^{-2}),
\]
where $c$ now denotes the local outcome. Indeed, the integrated map on the other subsystem preserves the trace. By unitary invariance this integral is independent of $u$. Thus the identity extends to the original input even though the real coefficients may have either sign.

For a party using the kernel set $E=I-\proj c$. In a basis diagonalizing $E$, write $\ket Z=\sum_i Z_{ii}\ket{ii}$ for $Z=E,I$. Since the swap $F$ satisfies $F\sigma=\sigma$, Cauchy--Schwarz for $\sigma^{T_2}\succeq0$ gives
\[
 \alpha^2=|\bra E\sigma^{T_2}\ket I|^2
 \le\bra E\sigma^{T_2}\ket E\bra I\sigma^{T_2}\ket I=\pi .
\]
Indeed, $(\ketbra{Z}{Z^\prime})^{T_2}=(Z\otimes Z^\prime)F$ for $Z,Z^\prime\in\{E,I\}$. Hence $\E\alpha^2=O_d(m^{-2})$. For a party using the covariant measurement, use $m^2\alpha^2=\av N^2\le\av{N^2}$ and average by~\eqref{eq:party-coherent}. Integrating the kernel on the other party's copies leaves this marginal unchanged.

For each tensor product in the expansion, the integrated joint excitation probability factors into the two integrated local excitation probabilities. Each factor is independent of the corresponding input vector by unitary invariance and is $O(1/m)$ by Cauchy--Schwarz. Thus $\E\gamma=O(1/(m_A m_B))$ also holds for the original linear combination. The quantity $D$ in~\eqref{eq:local-estimate} therefore has bounded mean. A party using the kernel supplies a swap-invariant pair with scale $m=nh$. The other party, if using the covariant measurement, supplies a Bose-symmetric extension with $m\ge n/4$ and $h=1$. Lemma~\ref{lem:two-local} and convexity give the required $O(1/(a h_A b h_B))$ estimate.

\subsection{Partial transposition on a single copy of one system}\label{sec:cut-small}
It remains to consider $h_A=h_B=1$. After exchanging the parties if necessary, the bipartition separates Alice's copies. Replace the entire set of transposed subsystems by its complement if necessary so that exactly one copy of $A$ is transposed. Retain the larger of the two groups of Bob's copies, choosing either group in a tie. Its size $k$ is at least $b/2$. The resulting PPT constraint involves one copy of $A$ and either all or none of the retained copies of $B$. The marginal on one copy of each system is unchanged.

For $a=2$, Theorem~\ref{thm:unconstrained} gives $O(1/b)=O(1/(ab))$. Otherwise perform the covariant measurements of~\eqref{eq:party-coherent} on both sides, retaining $m_A=\lceil a/2\rceil\ge2$ copies of $A$ and $m_B=\lceil k/2\rceil$ copies of $B$. By permutation invariance we may take Alice's transposed copy to be the second retained copy. Each conditional state remains positive under the prescribed partial transpose on the retained copies. Indeed, on the partially transposed input use the original measurement effects on the discarded copies, transposing Bob's effect if all his copies were transposed.

Retain only Alice's first two copies, still using the parameter $m_A$. In Lemma~\ref{lem:two-local} these form a swap-invariant pair, while Bob has a Bose-symmetric extension. Before tracing out the other retained copies of $A$, permutation invariance gives $m_i^2\alpha_i^2=\av{N_i}^2\le\av{N_i^2}$ and $m_A m_B\gamma=\av{N_A N_B}$. Thus~\eqref{eq:party-coherent} bounds the two local second moments. The inequality $2N_A N_B\preceq N_A^2+N_B^2$ bounds the joint term, giving $\E D\lesssim1$. Apply~\eqref{eq:local-estimate} and average. Since the initial marginal is recovered and $m_A m_B\ge ab/8$, the error is $O(1/(ab))$. This proves Theorem~\ref{thm:cut-family}. Theorem~\ref{thm:cut} follows by~\eqref{eq:df-distance}, with an absolute lower-bound constant by Proposition~\ref{prop:cut-lower}.\hfill$\square$

\lead{The balanced cut.}
Since $\max(1,\lfloor n_i/2\rfloor)\ge n_i/3$, Theorem~\ref{thm:cut} recovers the bipartite upper bound $O((ab)^{-2})$ in Theorem~\ref{thm:main}. At $a=b=1$ the trace-norm diameter suffices. This argument uses Lemmas~\ref{lem:line-cubic} and~\ref{lem:two-local}. Section~\ref{sec:retained} will need the stronger multipartite estimate of Proposition~\ref{prop:all-cuts-upper}.

\section{Partial transposition on a bounded number of copies}\label{sec:fixed}

With $a=b=n$ and local dimensions admitting PPT entanglement, Theorem~\ref{thm:cut} gives order $n^{-2}$ for Bose-symmetric extensions when we transpose one copy of Alice's system. Does this improvement persist under permutation invariance, perhaps if we test several copies at once?

Let $\mathcal C_{\le h}$ require a common extension to be PPT on every subset of at most $h$ of Alice's copies, leaving Bob's copies untransposed.

\begin{thm}[Partial transposition on at most $h$ copies]\label{thm:fixed}
For each fixed $h\ge1$ there exist local dimensions such that, uniformly in $a,b\ge1$,
\begin{equation}\label{eq:fixed}
 \dppt{\mathcal C_{\le h}}{a,b}\asymp\frac1{\max(a,b)} .
\end{equation}
We may choose $d_A,d_B=O(h^2)$ and obtain a lower bound of $c/(h^2\max(a,b))$ with an absolute constant $c>0$. For $h=1$, dimensions $5\times4$ suffice. In dimensions $6\times5$ the same rate holds for $h=1$ even if we also require PPT across the Alice--Bob bipartition. All the lower bounds hold with Bob's copies supported on the symmetric subspace and extend to larger local dimensions by local isometries.
\end{thm}

In $5\times4$, transposing one of Alice's $n$ copies thus gives order $n^{-1}$ under permutation invariance. Transposing $\lfloor n/2\rfloor$ of them gives order $n^{-2}$ by Corollary~\ref{cor:asymmetric}. The dimensions in the general construction depend on $h$.

For fixed dimensions satisfying $\mathsf P(d_A,d_B)$, Corollary~\ref{cor:asymmetric} also settles the case $h\ge c a$ with $c>0$ fixed. Indeed, retain $m=\min(a,2h)$ copies of $A$ and all copies of $B$. The required PPT test on $\lfloor m/2\rfloor$ copies of $A$ is among the tests in $\mathcal C_{\le h}$. Since $m\asymp a$, the upper bound matches the lower bound for PPT on every subset of Alice's copies. The optimal rate for $\mathcal C_{\le h}$ remains open in general when $h\to\infty$ and $h=o(a)$.

\subsection{Construction of the permutation-invariant extension}
Proposition~\ref{prop:bose-only} gives the upper bound. For the lower bound we construct a state on $n=\max(a,b)$ copies of each subsystem and trace out the excess copies. We prove the $5\times4$ case here. Section~S3 of the supplement uses the same construction with different matrices to prove the assertions for general $h$ and for the additional Alice--Bob constraint.

\lead{A moment functional on polynomials.}
Let $y,\xi\in\C^d$ be polynomial variables with formal conjugates. Fix a real diagonal matrix $V=\diag(v_1,\ldots,v_d)$ with $I+V\succ0$. Define a complex-linear functional $\Lambda$ on monomials by grouping each coordinate with its conjugate and multiplying the following values over all $j$.
\[
 \Lambda(y_j^p\bar y_j^q)=\mathbf1_{p=q}\,p!,\qquad
 \Lambda(\xi_j^p\bar\xi_j^q)=\mathbf1_{p=q}\,p!\,v_j^p .
\]
In particular, $\Lambda(1)=1$. For any product of linear forms, Wick's formula gives $\Lambda$ as a sum over pairings of the factors, with each pair contributing its second moment. This follows by counting the $p!$ matchings for each coordinate and using multilinearity. We will choose some $v_j<0$, so $\Lambda(|\xi_j|^2)<0$ for those $j$. Our construction requires nonnegativity only on specific classes of squared moduli.

Put $w=\bar y+\xi$ and $z=(y,w)$. The two matrices of second moments are
\begin{equation}\label{eq:wick-cov}
 A=\Lambda(zz^*)=\begin{pmatrix}I&0\\0&I+V\end{pmatrix},
 \qquad B=\Lambda(zz^\T)=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\end{equation}
Section~\ref{sec:wick-one} proves that if $A\succeq0$, then $\Lambda(|f(z)|^2)\ge0$ for every holomorphic polynomial $f$ in $z$. The proof includes singular $A$, as needed in Section~S3.6. The distinction is important here. The linear form $\xi_j=w_j-\bar y_j$ involves a conjugate variable, so this conclusion does not apply to it.

\lead{The extension.}
Let Alice's space be $U\oplus E=\C^k\oplus\C^d$ and Bob's space be $\C\oplus\C^d$. For $1\le i\le k$ choose real $d\times d$ matrices $C_i,D_i$ such that $C_i^\T D_j$ is skew-symmetric for every $i,j$. With $(e_i)_{i=1}^k$ the standard basis of $U$, put
\[
 x_i=-C_i y-D_i w,\qquad
 P=\frac1k\sum_{i=1}^k\proj{e_i\oplus\delta x_i},\qquad
 Q=\proj{1\oplus\delta y},\qquad \delta^2=t/n .
\]
We choose $t>0$ independently of $n$. Applying $\Lambda$ entrywise gives the unnormalized operator
\begin{equation}\label{eq:wick-state}
 X_n=\Lambda(P^{\otimes n}\otimes Q^{\otimes n}).
\end{equation}
The tensor powers give invariance under independent permutations of the two sets of copies. Since $Q$ has rank one, Bob's copies are supported on the symmetric subspace. The average in $P$ will allow us to prove positivity after transposing a copy of Alice's system.

\lead{The entanglement witness.}
For $u\in U$ let $C(u)=\sum_i u_i C_i$ and $D(u)=\sum_i u_i D_i$. We specify a Hermitian operator $W$ by its expectation on product vectors.
\begin{align*}
 p_W(u\oplus x,b_0\oplus y)
 &=|b_0|^2\norm x^2+\norm{C(u)y}^2+\norm{D(u)\bar y}^2\\
 &\quad+2\Re\,x^*\big(\bar b_0 C(u)y+b_0D(u)\bar y\big).
\end{align*}
The right-hand side has bidegree $(1,1)$ in each local vector and its conjugate, so it determines $W$. At $b_0=1$ the expression equals $\norm{x+C(u)y+D(u)\bar y}^2$, since skew-symmetry gives $y^*C_i^\T D_j\bar y=0$. Homogeneity and continuity imply block positivity for all $b_0$. Substituting $u=e_i$, $x=\delta x_i$ and Bob's vector $1\oplus\delta y$ leaves just $-\delta D_i\xi$ inside the norm. Thus
\begin{equation}\label{eq:wick-gap}
 \Tr(W(P\otimes Q))=\delta^2 F,\qquad
 F=\frac1k\sum_i\norm{D_i\xi}^2,\qquad
 \Lambda(F)=\frac1k\sum_i\Tr(D_i V D_i^\T).
\end{equation}

\lead{Normalization and the witness expectation.}
Suppose $\Lambda(F)<0$. Write $L_A=k^{-1}\sum_i\norm{x_i}^2$, $L_B=\norm y^2$ and $G_j=(1+tL_A/n)^j(1+tL_B/n)^j$. Each discarded pair of copies contributes $(\Tr P)(\Tr Q)=G_1$ before we apply $\Lambda$. For the unnormalized marginal $X_{n,1}$ on one copy of each subsystem we obtain
\[
 \Tr X_n=\Lambda(G_n)=1+O(t),\qquad
 \Tr(WX_{n,1})=\frac tn\Lambda(F G_{n-1})
              =\frac tn\big(\Lambda(F)+O(t)\big).
\]
To see that the error terms are uniform in $n$, let $\norm{\cdot}_{\rm coeff}$ denote the sum of the absolute values of the coefficients in $y,\xi$ and their conjugates. Put $M=\max(1,\max_i|v_i|)$ and $q=tM(\norm{L_A}_{\rm coeff}+\norm{L_B}_{\rm coeff})$. On a monomial of degree $2l$ the modulus of $\Lambda$ is at most $l! M^l$. Expand the two powers in $G_j$, use $\binom{j}{m}\le n^m/m!$ for $j\le n$, and collect terms of total degree $l$ in $L_A,L_B$. This bounds the two errors by
\[
 \sum_{l\ge1}q^l,\qquad
 M\norm F_{\rm coeff}\sum_{l\ge1}(l+1)q^l ,
\]
respectively. For $q<1$ these series converge. Choose $t$ small enough that $\Tr X_n$ lies between $1/2$ and $2$ and $\Lambda(FG_{n-1})\le\Lambda(F)/2$. Once $X_n\succeq0$, testing the normalized marginal with $W/\norm W_{\op}$ in~\eqref{eq:duality} gives the desired lower bound $c/n$ at fixed local dimensions.

\subsection{Positivity of the extension and its partial transpose on one copy}\label{sec:wick-one}
The quadratic forms of $X_n$ involve holomorphic polynomials in $z$. Transposing one copy of Alice's system introduces a single antiholomorphic factor in each amplitude. We use Wick products to separate its contribution from that of the holomorphic factors.

\lead{Wick products.}
For linear forms $l_1,\ldots,l_p$, define $:l_1\cdots l_p:$ as the coefficient of $t_1\cdots t_p$ in the formal series
\[
 \exp\left(\sum_i t_i l_i-\tfrac12\sum_{i,j}t_i t_j\Lambda(l_i l_j)\right).
\]
We use two identities. First, an ordinary product expands as a sum over choices of disjoint pairs, including the empty choice. Each summand is the product of the second moments of the chosen pairs times the Wick product of the unpaired factors. Second, when $\Lambda$ acts on two Wick products multiplied together, only pairings between the two products contribute. Both identities follow by multiplying the exponential series and using $\Lambda(\exp l)=\exp(\Lambda(l^2)/2)$ for a formal linear form $l$.

\lead{Positivity before partial transposition.}
Expand a holomorphic polynomial $f(z)$ in Wick products. In $\Lambda(|f|^2)$ the second identity makes terms of different Wick degrees orthogonal. In degree $p$, the $p!$ bijections between the two sets of factors give the Gram matrix $p!A^{\otimes p}$ on symmetric tensors. Hence $\Lambda(|f|^2)\ge0$ whenever $A\succeq0$, including the singular case. Expanding the average in $P$ in~\eqref{eq:wick-state}, we see that each quadratic form of $X_n$ is an average of such values. Thus $X_n\succeq0$.

\lead{Partial transposition on one copy.}
In the expansion of $P^{\otimes n}$ fix the indices of all copies except the transposed one. On that copy the vector $e_i\oplus\delta x_i$ becomes $e_i\oplus\delta\bar x_i$. The resulting contribution to a quadratic form of the partial transpose is, up to a positive factor,
\begin{equation}\label{eq:wick-test}
 \Lambda\sum_{i=1}^k\left|f_i(z)+\sum_{e=1}^d \bar x_{i,e}\,g_e(z)\right|^2 .
\end{equation}
Here the $f_i$ and $g_e$ are holomorphic polynomials and we have absorbed $\delta$ into $g_e$. Crucially, the $g_e$ are \emph{independent of $i$}. They come from the components of the test vector in the same subspace $E$ for every $i$.

Decompose the conjugate linear forms as $\bar z=BA^{-1}z+\eta$. The residual $\eta$ satisfies $\Lambda(\eta z^*)=0$ and
\[
 \Lambda(\eta\eta^*)=A-BA^{-1}B
   =\diag\big(V(I+V)^{-1},V\big).
\]
For $\bar x_i$ and $\bar x_j$ the corresponding residuals therefore have the joint second-moment block
\begin{equation}\label{eq:wick-residual}
 K_{ij}= C_i V(I+V)^{-1} C_j^\T+D_i V D_j^\T .
\end{equation}
First expand each amplitude in~\eqref{eq:wick-test} in Wick products. Within each Wick product, decompose any remaining antiholomorphic factor into its holomorphic part and its residual. Expanding first accounts for all pairings within the amplitude. Write $h_i(z)$ for the sum of the terms without a residual. A residual survives precisely when $\bar x_{i,e}$ has no internal pairing, so the accompanying holomorphic factors are the Wick expansion of $g_e$, independent of $i$.

In the squared modulus, $\Lambda(\eta z^*)=0$ forces each residual to pair with a residual in the conjugate Wick product. Thus
\[
 \sum_i\Lambda\left|f_i+\sum_e\bar x_{i,e}g_e\right|^2
 =\sum_i\Lambda|h_i|^2+
   \sum_{e,f}H_{ef}\Lambda(g_e\overline{g_f}),
 \qquad H=\sum_i K_{ii}.
\]
The first sum is nonnegative. The second contracts the positive semidefinite Gram matrix $(\Lambda(g_e\overline{g_f}))_{ef}$ with the real symmetric matrix $H$. A sufficient condition for the partial transpose to be positive semidefinite is therefore
\begin{equation}\label{eq:wick-positive}
 H\succeq0 .
\end{equation}
Only the sum over $i$ must satisfy this condition. The individual blocks $K_{ii}$ may be indefinite.

\lead{An example in $5\times4$.}
Let $J_{ij}=\ketbra ij-\ketbra ji$ in real coordinates. For $k=2,d=3$ take
\begin{equation}\label{eq:wick-small}
 C_1=\tfrac45 J_{12},\quad C_2=\tfrac45 J_{13},\quad
 D_1=I,\quad D_2=0,\quad V=\tfrac1{100}\diag(1,-3/5,-3/5).
\end{equation}
Then $\Lambda(F)=-1/1000$, whereas
\[
 H=\diag\left(\frac{113}{49700},\frac{17}{50500},\frac{17}{50500}\right)\succ0 .
\]
Thus the normalized extension is PPT with respect to each of Alice's copies separately, and its marginal has distance $\gtrsim 1/n$ from the separable states. For instance, $t=10^{-8}$ works for every $n$ by the bounds above, since $\norm{L_A}_{\rm coeff}+\norm{L_B}_{\rm coeff}\le24$ and $\norm F_{\rm coeff}=3/2$.
This proves Theorem~\ref{thm:fixed} for $h=1$ in $5\times4$. The same extension fails the PPT test on two of Alice's copies for $n\ge3$ (supplement, Section~S3.1). For larger $h$, the construction in Section~S3 controls the additional terms in the Wick expansion by increasing both local dimensions.\hfill$\square$

\section{Finite de Finetti theorems for larger marginals}\label{sec:retained}

We now prove Theorem~\ref{thm:retained}. Under permutation invariance, the main obstruction already occurs for classical exchangeable distributions. For Bose-symmetric extensions that are PPT across every bipartition, we use the multipartite estimate of Section~\ref{sec:bose-upper} and show that the distance to full separability equals the distance to mixtures of products of tensor powers.

Throughout, $d_A,d_B\ge2$, $1\le k\le a$ and $1\le\ell\le b$. Recall the definitions of $E_{k,\ell}$ and $\Delta_{\mathcal S}^{\mathcal C}$ in~\eqref{eq:df-approx} and~\eqref{eq:retained}. Tracing out copies of a tensor power leaves a tensor power of the same state. Contractivity of the trace norm therefore gives
\begin{equation}\label{eq:retained-trace}
 \Delta_{\mathcal S}^{\mathcal C}(a,b;k,\ell)
 \ge \Delta_{\mathcal S}^{\mathcal C}(a,b;1,1)=\Delta_{\mathcal S}^{\mathcal C}(a,b).
\end{equation}
For equal extension sizes, this observation will give the matching Bose-symmetric lower bound. Section~\ref{sec:retained-lower} treats the case where the two extension sizes grow at different rates.

\subsection{Permutation invariance and sampling without replacement}

Diaconis and Freedman~\cite{Diaconis1980} compared sampling with and without replacement. We realize sampling without replacement by a diagonal state and by a pure state. The diagonal state is unchanged by every partial transpose. The pure symmetric state, as in Christandl et al.~\cite[Eq.~(9) and Theorem~II.10]{Christandl2007}, gives the same sampling statistics and supplies the Bose-symmetric example without PPT constraints. We use a population for which a single event suffices to obtain a bound uniform in the sample size.

\begin{proposition}[Arbitrary numbers of retained copies]\label{prop:retained-perm}
Suppose $k+\ell\ge3$ and put $R=(k-1)/a+(\ell-1)/b$. For any family $\mathcal C$ of PPT constraints, including the empty family,
\begin{equation}\label{eq:retained-perm}
 \frac{R}{4\mathrm{e}}\ \le\
 \Delta_{\Perm}^{\mathcal C}(a,b;k,\ell)
 \ \le\ 8\left(d_A^2\frac{k-1}{a}+d_B^2\frac{\ell-1}{b}\right).
\end{equation}
Both inequalities also hold under Bose symmetry when $\mathcal C=\none$ or $\mathcal C=\party$.
\end{proposition}

\begin{proof}
\emph{Upper bound.}
Exchange the parties if necessary so that $k\ge2$. Apply the finite de Finetti theorem with reference system $B^{\otimes b}$~\cite[Theorem~II.7$'$]{Christandl2007}. By Carath\'eodory's theorem a finite convex combination suffices, so
\[
 \left\|X_{k,b}-\sum_i p_i\sigma_i^{\otimes k}\otimes\gamma_i\right\|_1
 \le 4d_A^2 k/a,
 \qquad \gamma_i\in\mathcal D(B^{\otimes b}).
\]
Average both sides of the approximation over permutations of Bob's copies. This leaves $X_{k,b}$ invariant, makes each $\gamma_i$ permutation invariant and cannot increase the error.

If $\ell=1$, retaining the first copy of each $\gamma_i$ already gives the form required in~\eqref{eq:df-approx}. If $\ell\ge2$, apply the same theorem to each $\gamma_i$ with a trivial reference. The additional error is at most $4d_B^2\ell/b$ by convexity. Now use $r\le2(r-1)$ whenever $r\ge2$.

\emph{Lower bound.}
Consider a subsystem with $n$ copies, of which $r\ge2$ are retained. We test the event that exactly one of the $r$ outcomes is a one. Choose $N=r\lceil n/r\rceil$ so that $n\le N<2n$ and a fraction $1/r$ of the population can be marked. Take the uniform mixture of computational basis states on $N$ qubits with exactly $N/r$ ones. Discard $N-n$ copies and take an independent pure tensor power on the other subsystem. This extension is fully separable, permutation invariant and PPT across every bipartition.

Embed the qubit in the given local space and measure each retained copy with $\{\proj1,I-\proj1\}$. In a tensor power with single-copy success probability $p$, the probability of exactly one success satisfies
\[
 rp(1-p)^{r-1}\le q_r=(1-1/r)^{r-1},\qquad q_r\ge\mathrm{e}^{-1},
\]
since the maximum occurs at $p=1/r$ and $(1+1/(r-1))^{r-1}\le\mathrm{e}$. The upper bound $q_r$ therefore holds for every mixture of tensor powers on these $r$ copies.

For our extension, the outcomes are sampled without replacement. Fix the position of the success. Its probability is $1/r$, and the remaining $r-1$ draws must all come from the $N(1-1/r)$ zeros among the other $N-1$ positions. Summing over the $r$ possible positions gives probability
\[
 p_r=\prod_{j=0}^{r-2}\frac{N(1-1/r)-j}{N-1-j},
 \qquad
 \frac{p_r}{q_r}
 =\prod_{j=0}^{r-2}\left(1+\frac{r-1-j}{(r-1)(N-1-j)}\right)
 \ge 1+\frac{r}{2N}.
\]
For the last inequality, retain just the constant and linear terms in the product and use $N-1-j\le N$. Since we use the full trace norm, the two-outcome test gives a lower bound of $2(p_r-q_r)\ge r/(\mathrm{e} N)\ge r/(2\mathrm{e} n)$. We may choose either side with at least two retained copies. The larger of $(k-1)/a$ and $(\ell-1)/b$ is at least $R/2$, proving~\eqref{eq:retained-perm}.

\emph{Bose symmetry.}
Replace the uniform mixture by the normalized equal superposition of the same computational basis vectors before discarding $N-n$ copies. The superposition is symmetric and has the same measurement statistics. The joint extension is a product across the Alice--Bob bipartition, so it satisfies the PPT constraint across that bipartition.
\end{proof}

\lead{An exact two-copy example.}\phantomsection\label{par:two-copy-example}
For $r=2$, the diagonal state in the proof gives the probabilities of $00,01,10,11$ in that order as
\[
 \tfrac14(1-\delta,1+\delta,1+\delta,1-\delta),
 \qquad \delta=(N-1)^{-1},\qquad N=2\lceil n/2\rceil .
\]
The probability of different outcomes is $(1+\delta)/2$, whereas it is at most $1/2$ for a mixture of identical independent draws. This gives a trace-norm lower bound of $\delta$. The tensor square of the maximally mixed qubit attains it. Thus for even $a$, the example on Alice's side has $E_{1,1}(X)=0$ and $E_{2,1}(X)=1/(a-1)$.

\subsection{Bose symmetry and PPT constraints}

Proposition~\ref{prop:all-cuts-upper} bounds the distance to full separability. H\"ubener et al.~\cite[Corollary~5(i)]{Hubener} prove a maximization result for positive observables supported on a symmetric subspace. We apply it to each group, then use compression and minimax to compare three trace-norm distances.

\newpage
\begin{lemma}[Distance to mixtures of products of tensor powers]\label{lem:powers}
Let $P$ be the orthogonal projector onto $\Sym^k(A)\otimes\Sym^\ell(B)$, and let $S$ be the set of fully separable states on the $k+\ell$ individual systems. Put
\[
\begin{aligned}
 F &= \operatorname{conv}\{(\proj u)^{\otimes k}\otimes(\proj v)^{\otimes\ell}:
                  \norm u=\norm v=1\},\\
 M &= \operatorname{conv}\{\sigma^{\otimes k}\otimes\tau^{\otimes\ell}:
                   \sigma\in\mathcal D(A),\ \tau\in\mathcal D(B)\}.
\end{aligned}
\]
Every state $\rho=P\rho P$ satisfies
\[
 \dist_1(\rho,F)=\dist_1(\rho,M)=\dist_1(\rho,S).
\]
\end{lemma}
\begin{proof}
For a compact convex set $K$ of states write $h_K(T)=\max_{\omega\in K}\Tr(T\omega)$. We first show $h_S(T)=h_F(T)$ for $0\le T\le P$. For completeness we prove the product-vector maximization for both groups at once. Among unit product vectors $z$ maximizing $\norm{T^{1/2}z}$, choose one maximizing the sum of squared overlaps between pairs of factors in the same group. If two factors $x,y$ in one group are not parallel, choose phases so $c=\braket xy\in[0,1)$, and put $u_\pm=(x\pm y)/\sqrt{2\pm2c}$ and $p_\pm=(1\pm c)/2$. With the other factors fixed, $B(x,y)=T^{1/2}z$ is symmetric bilinear because $T^{1/2}=T^{1/2}P$. Thus
\[
 B(x,y)=p_+ B(u_+,u_+)-p_- B(u_-,u_-).
\]
The triangle inequality forces both replacements to attain the same maximum. Choose between them with probabilities $p_\pm$. Since $2\sum_\pm p_\pm\proj{u_\pm}=\proj x+\proj y$, the expected sum of the overlaps squared with any other factor is unchanged. The contribution of the chosen pair increases from $c^2$ to one, contradicting maximality. Hence the factors within each group agree up to phases.

Trace-norm duality and minimax give
\[
 \tfrac12\dist_1(\rho,K)=\max_{0\le T\le I}\{\Tr(T\rho)-h_K(T)\}.
\]
For $K=F$ we can replace $T$ by $PTP$ since both $\rho$ and every state in $F$ are supported on $P$. Therefore
\[
 \tfrac12\dist_1(\rho,F)=
 \max_{0\le T\le P}\{\Tr(T\rho)-h_S(T)\}
 \le\tfrac12\dist_1(\rho,S).
\]
The remaining inequalities follow from $F\subseteq M\subseteq S$.
\end{proof}

\begin{proposition}[Upper bound for a fixed marginal]\label{prop:retained-bose}
For fixed $k,\ell$ and $\mathcal C\in\{\bal,\all\}$,
\begin{equation}\label{eq:retained-bose}
 \Delta_{\Bose}^{\mathcal C}(a,b;k,\ell)
 \ \lesssim_{d_A,d_B,k,\ell}\
 \max\left\{\frac1{a^2b^2},\frac{\mathbf1_{k\ge2}}{a^4},
                         \frac{\mathbf1_{\ell\ge2}}{b^4}\right\}.
\end{equation}
The approximating measure may be supported on pairs of pure states.
\end{proposition}
\begin{proof}
It suffices to use the balanced PPT constraint. Consider the two pairs $(n,r)=(a,k)$ and $(b,\ell)$ separately. When $r=1$, keep all $n$ copies in one group. For $r\ge2$ we may assume $n\ge2r$. Otherwise the term $n^{-4}>(2r)^{-4}$ in~\eqref{eq:retained-bose} absorbs the trace-norm bound of two, since $r$ is fixed.

For $r\ge2$ form $r$ groups, each containing $\lfloor n/(2r)\rfloor$ copies from the transposed set and the same number from its complement. Discard the remaining copies. Each group has size at least $n/(2r)$. This choice ensures that the original partial transpose induces the balanced partial transpose for the $k+\ell$ groups.

The reduced state is Bose-symmetric within each group. Its marginal on one copy per group is $X_{k,\ell}$ up to relabelling. The bound in Proposition~\ref{prop:all-cuts-upper} involves a maximum over pairs of groups. A pair with one group from each side gives order $(ab)^{-2}$. Two groups from $A$ give order $a^{-4}$ and can occur only when $k\ge2$. Likewise, two groups from $B$ give order $b^{-4}$ when $\ell\ge2$. Since $X_{k,\ell}$ is supported on $\Sym^k(A)\otimes\Sym^\ell(B)$, Lemma~\ref{lem:powers} gives the same bound for the de Finetti error, even if $\mu$ is supported on pairs of pure states. This proves~\eqref{eq:retained-bose}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:retained}]
For $a=b=n$, Proposition~\ref{prop:retained-perm} proves the $n^{-1}$ upper bound and both matching lower bounds. For Bose-symmetric extensions with the balanced PPT constraint, Proposition~\ref{prop:retained-bose} gives the $O(n^{-4})$ upper bound. The lower bound follows from~\eqref{eq:retained-trace} and Theorem~\ref{thm:main}, even under PPT across all bipartitions.
\end{proof}

\subsection{Two retained copies of one subsystem}\label{sec:retained-lower}

Suppose $a\le b$ and retain $A_1A_2B_1$. Proposition~\ref{prop:retained-bose} gives an upper bound of order $a^{-4}$. The marginal on $A_1B_1$ alone can only give a lower bound of order $(ab)^{-2}$ when $\mathsf P(d_A,d_B)$ holds. To account for the difference when $b/a$ grows, we consider the marginal on $A_1A_2$.

\begin{proposition}[Two retained copies]\label{prop:quartic}
For every $d\ge3$ and $n\ge2$ there is a state $Y$ supported on $\Sym^n(\C^d)$, PPT across every bipartition, such that
\[
 \min_\nu\left\|Y_2-\int \sigma^{\otimes2}\,\de\nu(\sigma)\right\|_1
 \ge \frac{c}{n^4}.
\]
Here $Y_2$ is the two-copy marginal, $\nu$ ranges over probability measures on density operators and $c>0$ is an absolute constant. For $d\ge4$ we can also require $Y^{T_R}=Y$ for every subset $R$ of the copies.
\end{proposition}

\leavevmode\phantomsection\label{par:quartic-discussion}%
The order is sharp. Tensoring any such extension with $n$ copies of a fixed pure state on a second system and applying Proposition~\ref{prop:retained-bose} with $(k,\ell)=(2,1)$ gives the upper bound after tracing out that system. For $d=2$ the error is zero. Indeed, the PPT pair $Y_2$ is then separable~\cite{Horodecki1996}, and every product vector in a pure product decomposition belongs to the symmetric subspace, so its factors are proportional.

T\'oth and G\"uhne~\cite{TothGuhne} exhibited a Bose-symmetric PPT entangled pair of qutrits. For $d\ge5$, Gulati, Nechita and Park~\cite[arXiv version, Theorem~8.16 and Remark~8.17]{Gulati} constructed entangled pairs admitting a Bose-symmetric PPT extension for every prescribed $n$. The pair may depend on $n$. Proposition~\ref{prop:quartic} gives a quantitative lower bound for every $d\ge3$.

The admissible marginals $Y_2$ form the trace-one section of the cone in Britz and Laurent~\cite[Eq.~(31)]{BritzLaurent} at level $t=n-1$. Gulati, Nechita and Park~\cite[arXiv version, Theorem~8.9]{Gulati} give a positive semidefinite matrix characterization of its dual. Britz and Laurent~\cite[Theorem~4.1]{BritzLaurent} show that dual membership is equivalent to a real sum-of-squares condition. Here all $n$ copies belong to one symmetric subspace, whereas Corollary~\ref{cor:sos} treats two independently symmetric groups. Appendix~\ref{app:restrict} derives the $O_d(n^{-4})$ upper bound from this sum-of-squares condition and the hypercube bound of Blomenhofer et al.~\cite{Blomenhofer2026}.

For real maximally symmetric states, Blomenhofer and Laurent~\cite[Theorem~3.1]{BlomenhoferLaurent} obtained a trace-norm bound of order $O(n^{-2})$ for fixed local dimension and a fixed number of retained copies. They require symmetry under all permutations of the $2n$ matrix indices and approximate by mixtures of tensor powers of real pure states. Our hypothesis allows complex Bose-symmetric PPT states, and our approximating states may also be complex.

In dimension three the distinction between positivity and invariance under partial transposition is essential. If $Y$ were fixed by every partial transpose, the entries $(Y_2)_{ij,kl}$ would be invariant under the swaps $i\leftrightarrow j$ and $k\leftrightarrow l$ by Bose symmetry and $i\leftrightarrow k$ by partial transposition. These generate all permutations of the four indices. Chen et al.~\cite[Theorem~20]{ChenCS} proved that every such completely symmetric two-qutrit state is separable. The same argument as for qubits would give zero error.

\begin{proof}[Proof of Proposition~\ref{prop:quartic}]
We construct a Hermitian polynomial $p$ of bidegree $(2,2)$ on $\C^d$ that is nonnegative everywhere. We first exclude a sum of squares of quadratics on a real subspace. Rescaling the variables then excludes sums of squares of degree-$n$ forms on the sphere. Separation gives the desired state.

\emph{The quartics.}
It suffices to treat $d=3,4$. For larger $d$ embed the four-dimensional construction in the first four coordinates. Put $\eta=1/16$. In each case we specify a real-linear isometry $J\colon\R^4\to\C^d$ with $J(1,0,0,0)=e_0$. Write $F(t,x)=p(J(t,x))$ for $x\in\R^3$. We will show that
\begin{equation}\label{eq:quartic-obstruction}
 F(t,x)+\eta t^4\quad\text{is not a sum of squares of real quadratic forms.}
\end{equation}

For $d=4$ take the real inclusion and the following extension of the Choi--Lam quartic~\cite{ChoiLam1977},
\[
 p(z)=|z_0|^4+\sum_{1\le i<j\le3}|z_i z_j|^2
       -4\Re(z_1z_2\overline{z_0z_3}).
\]
The arithmetic--geometric mean inequality gives $p\ge0$. If $F(t,x)+\eta t^4$ were a sum of squares, the vanishing coefficients of $x_i^4$ would exclude $x_i^2$ from every quadratic form. The vanishing coefficients of $t^2x_i^2$ would then exclude $tx_i$ as well, leaving no way to produce $-4tx_1x_2x_3$.

For $d=3$ write
\[
 A+iA'=z_1\bar z_0,\quad B+iB'=z_1\bar z_2,\quad
 R=|z_1|^2,\quad S=|z_0z_2|,\quad H=\Im(z_2\bar z_0),\quad
 U=\Im(z_1^2\bar z_2\bar z_0).
\]
Set
\begin{equation}\label{eq:qutrit-quartic}
 p(z)=R^2+S^2+4H^2+4(A^2+B^2)-4U.
\end{equation}
Since $U=A'B+AB'$, $RH=A'B-AB'$ and $|A'B'|\le RS$,
\[
 U^2=R^2H^2+4ABA'B'\le R^2H^2+4RS|AB|.
\]
For $D_0=\sqrt{S^2+4H^2}$ this gives
\[
 (RD_0+4|AB|)^2-4U^2
 \ge (RS-4|AB|)^2+8R(D_0-S)|AB|\ge0.
\]
Thus $4|U|\le 2RD_0+8|AB|\le R^2+D_0^2+4(A^2+B^2)$, proving $p\ge0$.

Take $J(t,s,w,y)=(t,s+iw,y)$. Substituting $s=x/2$, with $x$ now a scalar, gives
\[
 F(t,x/2,w,y)+\eta t^4
 =(w^2+x^2/4)^2+x^2y^2+y^2t^2+t^2x^2-4wxyt+t^4/16 .
\]
Suppose the right-hand side is the squared norm of a vector of real quadratic forms. Denote by $a_{ij}$ the vector coefficient of the monomial $ij$ for each unordered pair of variables in $\{w,x,y,t\}$. The pure fourth powers give
\[
 \norm{a_{ww}}=1,\qquad \norm{a_{xx}}=\norm{a_{tt}}=1/4,\qquad a_{yy}=0 .
\]
Comparing $w^2y^2,x^2y^2,y^2t^2$ gives $a_{wy}=0$ and $\norm{a_{xy}}=\norm{a_{yt}}=1$. The coefficients of $w^2x^2$ and $w^2t^2$ imply
\[
 \norm{a_{wx}}^2=\tfrac12-2\ip{a_{ww}}{a_{xx}}\le1,\qquad
 \norm{a_{wt}}^2=-2\ip{a_{ww}}{a_{tt}}\le\tfrac12 .
\]
The coefficient of $wxyt$ would therefore have modulus
\[
 2\left|\ip{a_{wx}}{a_{yt}}+\ip{a_{wt}}{a_{xy}}+\ip{a_{wy}}{a_{xt}}\right|
 \le 2+\sqrt 2<4,
\]
a contradiction. This proves~\eqref{eq:quartic-obstruction} in both dimensions.

\emph{Rescaling on the sphere.}
Let $\calE_n$ be the space of restrictions to the real unit sphere in $\R^4$ of homogeneous real polynomials of degree $n$. We claim that for a sufficiently large absolute $L$ and $M=Ln$,
\begin{equation}\label{eq:quartic-nos}
  (t,x)\longmapsto F(t,Mx)+\eta\quad\text{lies outside }\Sigma(\calE_n)
  \qquad(n\ge2).
\end{equation}
Otherwise, for arbitrarily large $L$ there would be an $n\ge2$ and a vector $q$ of homogeneous polynomials of degree $n$ with $\norm{q(t,x)}^2=F(t,Mx)+\eta$ on the sphere. We show that on the scale $1/M$ this would give a sum of squares of quadratics approximating $F(1,x)+\eta$ arbitrarily well. All estimates are uniform in $n,L$ and the number of squares.

For a real unit vector $v\in\R^3$ set $G(\theta)=q(\cos\theta,v\sin\theta)$ and $\beta=\norm{G'(0)}$. The assumed identity gives $\norm{G(\theta)}\lesssim 1+M^2\sin^2\theta$. Expanding in powers of $\sin\theta$ and $\cos\theta$ shows that
\[
 U(\theta)=\frac{G(\theta)-(\cos\theta)^nG(0)-\sin\theta\,(\cos\theta)^{n-1}G'(0)}
                   {\sin^2\theta}
\]
extends to a trigonometric polynomial of degree at most $n-2$. At the nodes $\theta_j=2\pi(j+1/2)/(8n)$, $0\le j<8n$, we have $|\sin\theta_j|\ge1/(4n)$. As in Lemma~\ref{lem:sample}, Bernstein's inequality~\cite{bern} for scalar projections gives
\[
 \norm U_\infty\le\max_j\norm{U(\theta_j)}+\tfrac{\pi}{8n}\norm{U'}_\infty
 \le C(M^2+n\beta)+\tfrac\pi8\norm U_\infty .
\]
Take $\theta=\arcsin(1/M)$. Then $\norm{G(\theta)}\lesssim1$ and $(\cos\theta)^{n-1}\ge1/2$ for $L\ge2$. Solving the defining equation of $U$ for the linear term yields
\[
 \beta/M\lesssim 1+n\beta/M^2=1+(\beta/M)/L .
\]
For large $L$ we can absorb the last term. Thus $\beta\lesssim M$, $\norm U_\infty\lesssim M^2$ and $\norm{U'}_\infty\lesssim nM^2$.

Now put $x=rv$, $0\le r\le1$, and $\theta=\arcsin(r/M)$. Since $1-(\cos\theta)^n\le n/M^2$ and $\theta\le2/M$,
\[
 G(\theta)=G(0)+\frac rM G'(0)+\frac{r^2}{M^2}U(0)+O(L^{-1}).
\]
Indeed, replacing $U(\theta)$ by $U(0)$ costs at most $M^{-2}\theta\norm{U'}_\infty=O(n/M)$. The first three terms form a vector polynomial $Q(x)$ of degree at most two, since $G(0),G'(0),U(0)$ are the coefficients of $1,s,s^2$ in $q(1,sv)$. Both $Q(x)$ and $G(\theta)$ are uniformly bounded. Thus $\norm{Q(x)}^2$ approximates $F(\sqrt{1-r^2/M^2},x)+\eta$ uniformly within $O(L^{-1})$. As $L\to\infty$ the latter converges uniformly to $F(1,x)+\eta$ on the unit ball. By Lemma~\ref{lem:closed}, the limit would be a sum of squares of polynomials of degree at most two. An identity on the ball is a polynomial identity, so homogenizing it contradicts~\eqref{eq:quartic-obstruction}. This proves~\eqref{eq:quartic-nos}.

\emph{From separation to a PPT extension.}
Put $D=\diag(1,M,\ldots,M)$ on $\C^d$. For $u=(t,x)$ we have $p(DJu)=F(t,Mx)$. On the unit sphere, $1$ and $p(DJ\,\cdot)$ lie in the span of products of two elements of $\calE_n$. Indeed, multiplication by powers of $\norm u^2$ makes both homogeneous of degree $2n$. By Lemma~\ref{lem:closed} and separation there is a real linear functional $\Lambda$ on this span, nonnegative on squares from $\calE_n$, with $\Lambda(p(DJ\,\cdot)+\eta)<0$. Point evaluations span the dual, so $\Lambda(f)=\sum_j\lambda_j f(u_j)$ for finitely many real unit vectors $u_j$. Set
\[
 Z=\sum_j\lambda_j\proj{(Ju_j)^{\otimes n}} .
\]
For any subset $R$ of the copies let $\Psi_R(u)$ be $(Ju)^{\otimes n}$ with its factors in $R$ conjugated. For every vector $w$,
\[
 \bra w Z^{T_R}\ket w=\Lambda\big(|\braket{w}{\Psi_R(u)}|^2\big)\ge0,
\]
since the real and imaginary parts of the amplitude belong to $\calE_n$. This includes $R=\varnothing$, and $Z$ is supported on $\Sym^n(\C^d)$. For $d=4$ all vectors $Ju_j$ are real, so every partial transpose fixes $Z$.

\emph{Distance to mixtures of tensor squares.}
Matching coefficients gives a Hermitian operator $W$ supported on $\Sym^2(\C^d)$ with $p(z)=\bra{z^{\otimes2}}W\ket{z^{\otimes2}}$. Put $V=D^{\otimes2}W D^{\otimes2}$. For any $\sigma\succeq0$ and a standard circular complex Gaussian vector $g$, the fourth-moment identity gives
\begin{equation}\label{eq:mixed-square}
 2\Tr(V\sigma^{\otimes2})=\E p(D\sqrt\sigma\,g)\ge0.
\end{equation}
Indeed, $\E\proj{(\sqrt\sigma\,g)^{\otimes2}}=(I+S)\sigma^{\otimes2}$ for the swap $S$, and $VS=V$. This also proves~\eqref{eq:mixed-square} for $V$ extended by zero to larger dimensions, by compressing $\sigma$ to the original subspace.

Since $\norm{Ju_j}=1$, the reduction $Z_2$ satisfies
\[
 \Tr(VZ_2)+\eta\Tr Z=\Lambda(p(DJ\,\cdot)+\eta)<0 .
\]
Thus $Z\ne0$ and $Y=Z/\Tr Z$ satisfies $\Tr(VY_2)<-\eta$. For any mixture $\omega$ of tensor squares, trace-norm duality and~\eqref{eq:mixed-square} yield
\[
 \norm{Y_2-\omega}_1\ge\frac{\Tr(V(\omega-Y_2))}{\norm V_{\op}}
 \ge \frac{\eta}{L^4\norm W_{\op}}\,\frac1{n^4}.
\]
Taking the smaller of the two constants proves the proposition.
\end{proof}

\begin{corollary}[Matching bounds for unequal extension sizes]\label{cor:retained-unequal}
Assume $\mathsf P(d_A,d_B)$, with $d_A\ge3$ if $k\ge2$ and $d_B\ge3$ if $\ell\ge2$. For fixed $k,\ell$ and $\mathcal C\in\{\bal,\all\}$,
\[
 \Delta_{\Bose}^{\mathcal C}(a,b;k,\ell)
 \asymp_{d_A,d_B,k,\ell}
 \max\left\{\frac1{a^2b^2},\frac{\mathbf1_{k\ge2}}{a^4},
                         \frac{\mathbf1_{\ell\ge2}}{b^4}\right\}.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} and~\eqref{eq:retained-trace} give the first lower bound. If $k\ge2$, take the state from Proposition~\ref{prop:quartic} on $A^{\otimes a}$ and an independent pure tensor power on $B^{\otimes b}$. Every de Finetti approximation of $X_{k,\ell}$ reduces on $A_1A_2$ to a mixture of tensor squares. Contractivity therefore gives the $a^{-4}$ lower bound. Exchanging the parties gives the $b^{-4}$ term when $\ell\ge2$. Proposition~\ref{prop:retained-bose} gives the upper bound.
\end{proof}

In particular, if $a\le b$, $k\ge2$ and $d_A\ge3$, the error is of order $a^{-4}$ for fixed $k,\ell$, regardless of $d_B$. In this case the upper bound in Proposition~\ref{prop:retained-bose} and the example on Alice's copies alone suffice, even when $\mathsf P(d_A,d_B)$ fails.

\subsection{Constrained quantum de Finetti theorems}\label{sec:constrained}

For $Z=A,B$, write $Z=Z_{\rm in}\otimes Z_{\rm out}$. The normalized Choi states of channels from $Z_{\rm in}$ to $Z_{\rm out}$ form the set
\[
 \mathcal J_Z=\{x\succeq0:\Tr_{Z_{\rm out}}x=\pi_{Z_{\rm in}}\},\qquad
 \pi_{Z_{\rm in}}=\frac{I_{Z_{\rm in}}}{\dim Z_{\rm in}}.
\]
Retaining two copies per side lets us impose the channel equations~\cite{BBFS,KZ} on each product in the mixture.

\begin{corollary}[Quantum channels]\label{cor:channels}
Let $X$ be a state supported on $\Sym^n(A)\otimes\Sym^n(B)$, $n\ge2$, satisfying the balanced PPT constraint. Suppose that for $Z=A,B$ and $1\le i\le n$,
\begin{equation}\label{eq:channel-lift}
 \Tr_{Z_{i,{\rm out}}}X=\pi_{Z_{i,{\rm in}}}\otimes\Tr_{Z_i}X ,
\end{equation}
up to reordering the tensor factors. Then some probability measure $\mu$ on $\mathcal J_A\times\mathcal J_B$ satisfies
\[
 \left\|X_{1,1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1
 \le \frac{C_{d_A,d_B}}{n^4}.
\]
\end{corollary}
\begin{proof}
Write $Z=R\otimes L$ with input $R$, output $L$, $r=\dim R$ and $d=\dim Z$. For Hermitian $x$ set
\[
 D=\mathcal D_Z(x)=(r\Tr_L x-(\Tr x)I_R)\otimes I_L,\qquad
 Q_Z(x)=(\Tr x)x-\tfrac12(Dx+xD)+\frac{D^2}{d}+\tfrac14\Tr(D^2)I_Z .
\]
For a state $x$, the first two terms of $Q_Z(x)$ equal $(I_Z-D/2)x(I_Z-D/2)-DxD/4$. Since $0\preceq x\preceq I_Z$, we have $DxD\preceq D^2\preceq\Tr(D^2)I_Z$, so $Q_Z(x)\succeq0$. With $H=r\Tr_L x-I_R$, we obtain
\[
 \Tr_L Q_Z(x)=\frac{I_R+H-H(I_R+H)+H^2}{r}
        +\frac{d\Tr(D^2)}{4r}I_R
        =\left(1+\frac{d\Tr(D^2)}4\right)\frac{I_R}{r}.
\]
Thus $\Tr Q_Z(x)\ge1$ and $Q_Z(x)/\Tr Q_Z(x)\in\mathcal J_Z$.

Polarizing the homogeneous quadratic map $Q_Z$ gives a linear map $\mathcal Q_Z$ on two copies with $\mathcal Q_Z(x\otimes x)=Q_Z(x)$. The term $(\Tr x)x$ gives the average of the two partial traces. Every other term applies $\mathcal D_Z$ to at least one copy before multiplying matrices or taking traces. By~\eqref{eq:channel-lift}, applying $\mathcal D_Z$ to either copy of $Z$ in $X_{2,2}$ gives zero with the other three copies retained. Hence
\[
 \mathcal Q(X_{2,2})=X_{1,1},\qquad \mathcal Q=\mathcal Q_A\otimes\mathcal Q_B.
\]
By Proposition~\ref{prop:retained-bose} choose $Y=\int x^{\otimes2}\otimes y^{\otimes2}\,\de\nu(x,y)$ with $\norm{X_{2,2}-Y}_1\le C_{d_A,d_B}/n^4$. The induced trace norm of $\mathcal Q$ depends only on the block dimensions. Consequently
\[
 W=\mathcal Q(Y)=\int Q_A(x)\otimes Q_B(y)\,\de\nu(x,y),\qquad
 \norm{X_{1,1}-W}_1\le C'_{d_A,d_B}/n^4 ,
\]
and $W/\Tr W$ is a mixture of normalized Choi products with weights proportional to $\Tr Q_A(x)\Tr Q_B(y)$. Since $\abs{\Tr W-1}\le\norm{W-X_{1,1}}_1$, normalization at most doubles the error.
\end{proof}

\lead{Approximate quantum error correction.}
Ko{\ss}mann and Zeiss~\cite[Eq.~(249) and Theorem~7.2]{KZ} extend the Choi states of a decoder and an encoder after purifying each locally. Include each purifying system in the output of its block. Then their two trace equations are precisely~\eqref{eq:channel-lift} at the last copy of each block, and symmetry gives the other copies. Add the single PPT constraint transposing $\lfloor n/2\rfloor$ complete blocks on each side jointly. Every encoder--decoder pair remains feasible by taking tensor powers of its two local purifications. Conversely, tracing out the purifying systems in Corollary~\ref{cor:channels} preserves the channel equations and cannot increase the error. For a fidelity objective represented by $M$ on the physical Choi states, the relaxed value therefore exceeds the optimum by at most $\norm M_{\op}C_{d_A,d_B}/n^4$.

\lead{Local fixed points.}
For channels $\Phi_A,\Phi_B$ on the respective local systems, suppose $(\Phi_A\otimes{\rm id})(\rho)=({\rm id}\otimes\Phi_B)(\rho)=\rho$. The trace-norm distance to $\Sep(A:B)$ is unchanged if each local factor is required to be fixed by its channel. Indeed, the Ces\`aro averages of the powers of $\Phi_Z$ converge to a channel $P_Z$ projecting onto its fixed points~\cite[Proposition~A.1]{KZ}. Applying $P_A\otimes P_B$ to a closest separable state enforces both conditions and fixes $\rho$, so trace-norm contractivity gives one inequality. The reverse follows by inclusion.

\section{Consequences and open questions}\label{sec:discussion}

\lead{One retained copy per subsystem.}
Without PPT constraints, only the larger extension size matters (Theorem~\ref{thm:unconstrained}). With the balanced constraint, both sizes enter. For Bose-symmetric extensions the two one-sided rates multiply (Theorem~\ref{thm:main}). For permutation-invariant extensions, an orthogonal flag on $A$ replaces $a^{-2}$ by $a^{-1}$ in the lower bound, and a flag on $B$ replaces $b^{-2}$ by $b^{-1}$. The largest term allowed by the local dimensions gives the optimal order (Theorem~\ref{thm:classification}).

In $2\times4$ with $a=b=n$, varying the PPT constraint gives all four rates $n^{-1}$, $n^{-2}$, $n^{-3}$ and $n^{-4}$ under either symmetry (Table~\ref{tab:split}).

\begin{table}[htbp]
\caption{Sharp rates for the marginal on $A_1B_1$ when $a=b=n$ in dimensions admitting PPT entangled states. The first column specifies the transposed subsystems. Here $\chi_{ij}$ is defined before~\eqref{eq:flag-classification} and $f$ is as in Corollary~\ref{cor:diagonal}. The rates in the last three rows also hold if we impose PPT for every subset of the copies of $A$, of $B$, or of both, respectively.}\label{tab:split}
\centering\tbl
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccl@{}}
\toprule
Transposed copies & Bose symmetry & Permutation invariance & Reference\\
\midrule
None & $n^{-1}$ & $n^{-1}$ & Theorem~\ref{thm:unconstrained}\\
\addlinespace[.42em]
All of $B$, $\min(d_A,d_B)=2$ & $n^{-2}$ & $n^{-2}$ & Theorem~\ref{thm:party}\\
All of $B$, $\min(d_A,d_B)\ge3$ & $n^{-1}$ & $n^{-1}$ & Theorem~\ref{thm:party}\\
\addlinespace[.42em]
One copy of $A$, $d_A\ge5$, $d_B\ge4$ & $n^{-2}$ & $n^{-1}$ & Theorems~\ref{thm:cut} and~\ref{thm:fixed}\\
\addlinespace[.42em]
$\lfloor n/2\rfloor$ copies of $A$ & $n^{-3}$ & $n^{-(3-\chi_{10})}$ & Corollary~\ref{cor:asymmetric}\\
$\lfloor n/2\rfloor$ copies of $B$ & $n^{-3}$ & $n^{-(3-\chi_{01})}$ & Corollary~\ref{cor:asymmetric}\\
$\lfloor n/2\rfloor$ copies of each & $n^{-4}$ & $n^{-(4-f)}$ & Theorems~\ref{thm:main} and~\ref{thm:classification}\\
\bottomrule
\end{tabular*}
\end{table}

\lead{Larger marginals.}
For $a=b=n$, compare Corollary~\ref{cor:diagonal} with Theorem~\ref{thm:retained} in dimensions admitting PPT entanglement. With the balanced constraint, retaining one additional copy changes the permutation-invariant rate from $n^{-(4-f)}$ to $n^{-1}$. Under Bose symmetry the rate remains $n^{-4}$ for any fixed $k,\ell\ge1$.

Unequal extension sizes reveal a distinction even under Bose symmetry. For two qutrits and $a\le b$, the optimal error on $A_1B_1$ is of order $(ab)^{-2}$. On $A_1A_2B_1$ it is of order $a^{-4}$ by Corollary~\ref{cor:retained-unequal}. Increasing $b$ alone cannot improve the latter rate because the obstruction is already present in the two-copy marginal on Alice's side.

\lead{Accuracy of the separability hierarchy.}
By~\eqref{eq:gap}, Tables~\ref{tab:flags} and~\ref{tab:split} also give the largest additive error in maximizing the expectation of a Hermitian contraction over the separable states. For Bose-symmetric extensions that are PPT across all bipartitions, Corollary~\ref{cor:sos} identifies this error with the smallest uniform additive shift that guarantees a sum-of-squares certificate. In dimensions admitting PPT entanglement, the product $ab$ required for uniform accuracy $\varepsilon$ is therefore of order $\varepsilon^{-1/2}$. If $a=b=n$, the required number of copies per party under PPT across all bipartitions is of order $\varepsilon^{-1/4}$ for Bose symmetry and $\varepsilon^{-1/(4-f)}$ for permutation invariance.

\subsection*{Open questions}

\lead{Larger marginals under Bose symmetry.}
For $a\le b$ and $(k,\ell)=(2,1)$, Proposition~\ref{prop:quartic} supplies the matching $a^{-4}$ lower bound when $d_A\ge3$. When $A$ is a qubit, its two-copy marginal is already a mixture of tensor squares. For $d_B\ge4$ and $b/a\to\infty$, what is the sharp rate between the lower bound of order $(ab)^{-2}$ and the upper bound of order $a^{-4}$? More generally, how does the error depend on $k,\ell$ when they grow with $a,b$?

\lead{PPT across a prescribed bipartition under permutation invariance.}
Suppose $\mathsf P(d_A,d_B)$ holds and the bipartition separates copies of at least one subsystem. With $h_A,h_B$ as in Theorem~\ref{thm:cut}, the flag construction of Section~\ref{sec:flags} and Proposition~\ref{prop:cut-lower} applied to the remaining local subspaces give
\[
 \dppt{(s,t)}{a,b}\ \gtrsim\
 \frac{\max\{1,h_A\chi_{10},h_B\chi_{01},h_Ah_B\chi_{11}\}}
 {a h_A b h_B}.
\]
On a subsystem with a flag state, only one copy carries the original state. The partial transpose either acts on that copy or leaves it unchanged. For the other subsystems the parameters $h_i$ are unchanged. At $a=b=n$, the expression on the right is at most $n^{-2}$. Yet in $5\times4$, Theorem~\ref{thm:fixed} gives order $n^{-1}$ for a partial transpose on one copy of $A$. What are the smallest local dimensions for which this occurs?

What happens when the number of transposed copies grows sublinearly in $n$? In $3\times3$ with $a=b=n$, imposing PPT on $\lfloor\sqrt n\rfloor$ copies of $A$ gives a lower bound of order $n^{-5/2}$. Retaining $2\lfloor\sqrt n\rfloor$ copies of $A$ and all copies of $B$ gives a PPT constraint on half the retained copies of $A$. Corollary~\ref{cor:asymmetric} then yields only $O(n^{-2})$.

\lead{Growing dimensions.}
For Bose-symmetric extensions with $\mathcal C\in\{\all,\bal\}$, Proposition~\ref{prop:all-cuts-upper} gives $O((d_A+d_B)d_A^2d_B^2/(a^2b^2))$ with an absolute constant. Can one remove the factor $d_A+d_B$ arising from the sum over eigendirections in Lemma~\ref{lem:cubic}?

\lead{Leading constants.}
When the smaller dimension is two, Proposition~\ref{prop:bose-only} gives the exact distance for $a=b=n$ without PPT constraints. Even in $3\times3$, do $n^4\db{\all}{n,n}$ and $n^4\dppt{\all}{n,n}$ have limits? If so, must they coincide?

\section*{Statements and Declarations}
\phantomsection\addcontentsline{toc}{section}{Statements and declarations}
\lead{Acknowledgements and funding.}
We thank Aabhas Gulati for insightful discussions. Both authors acknowledge support from the European Research Council (ERC Grant Agreement No.~948139) and from the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy -- EXC~2004/2 -- 390534769 (ML4Q-2). The funders had no role in the research, preparation of the manuscript, or decision to submit the article for publication.

\lead{Data and code.}
The proofs are analytical and use no experimental data. The supplement gives explicit extensions for Theorem~\ref{thm:main}, completes the proof of Theorem~\ref{thm:fixed} and gives alternative proofs of Lemma~\ref{lem:cubic} and Theorem~\ref{thm:qudit-perm}.

The accompanying scripts check finite identities and examples, including the signed measures in the supplement, the Schur--Weyl multiplicities of Lemma~\ref{lem:reservoir}, the partial transposes in Section~\ref{sec:fixed} and the coefficient bounds for the qutrit quartic~\eqref{eq:qutrit-quartic}. The README describes each check and how to reproduce it.

A \href{\leanrepo}{Lean development for an earlier version} covers some statements with different proofs or weaker constants. Its scope excludes the full permutation-invariant classification, the bilinear factorization, the qubit case of Theorem~\ref{thm:party} and Sections~\ref{sec:cut}--\ref{sec:retained}.

\lead{Preparation of the manuscript.} ChatGPT was used for mathematical exploration, developing and checking proofs, and drafting and editing the manuscript.

\lead{Competing interests.} Julius A. Zeiss declares no competing interests. \emph{Mario Berta's declaration is pending.}

\appendix
\addtocontents{toc}{\protect\addvspace{5pt}}

\section{A polynomial localization kernel on the sphere}\label{app:analytic}
\begin{proof}[Proof of Lemma~\ref{lem:kernels}]
We choose the degree and the power of the kernel separately. The degree sets the angular scale, while the power controls the contribution from larger angles. Let $n=1+\lfloor l/D\rfloor$. The Fej\'er kernel normalized to have value one at $\phi=0$ is
\[
 F_n(\cos\phi)=\frac{\sin^2(n\phi/2)}{n^2\sin^2(\phi/2)}
             =\frac{1-\cos(n\phi)}{n^2(1-\cos\phi)}.
\]
This is a polynomial of degree $n-1$ in $\cos\phi$, since $1-T_n(t)$ is divisible by $1-t$ for the Chebyshev polynomial $T_n$. Put $g_l=F_n^D/\sqrt Z$, with $Z$ chosen so that $\int g_l(u\cdot c)^2\,\de c=1$ for every unit $u$. This is possible by rotation invariance, and $D(n-1)\le l$. The resulting kernel $K_l$ is proportional to $F_n^{2D}$.

The angle $\phi$ between $u$ and $c$ has density proportional to $\sin^{D-2}\phi$. As $\norm{u-c}=2\sin(\phi/2)$, the normalized fourth moment is $\beta_l=\Gamma_4/\Gamma_0$, where
\[
 \Gamma_j=\int_0^\pi F_n(\cos\phi)^{2D}\big(2\sin(\phi/2)\big)^j
                        \sin^{D-2}\phi\,\de\phi .
\]
For $0\le\phi\le1/n$, the inequality $\sin x\ge x-x^3/6$ gives $\sin\phi\ge5\phi/6$ and $F_n(\cos\phi)\ge(23/24)^2\ge9/10$. Hence
\[
 \Gamma_0\ge (2/3)^D\,\frac{n^{1-D}}{D-1}.
\]
To estimate $\Gamma_4$, split the integral at $6/n$. For $\phi\le6/n$ the fourth power of the distance is at most $(6/n)^4$. For larger angles use $F_n(\cos\phi)\le(\pi/(n\phi))^2$ and $\sin x\le x$. This gives
\[
 \Gamma_4\le(6/n)^4\Gamma_0+
      (\pi/n)^{4D}\int_{6/n}^{\infty}\phi^{2-3D}\,\de\phi,\qquad
 \beta_l\le n^{-4}\big[6^4+72(\pi^4/144)^D\big]\le\frac{1400D^4}{(l+1)^4},
\]
since $n\ge(l+1)/D$. Here the integral over the tail is $(6/n)^{3-3D}/(3D-3)$, and the bound remains valid if $6/n\ge\pi$.

Finally, both integrals in~\eqref{eq:kernel-bounds} are rotation-invariant polynomials in $u$ of degrees at most $2l$ and $2l+4$. Their restrictions to a coordinate line are even, so both are polynomials in $\norm u^2$. Subtracting their values on the unit sphere and factoring out $\norm u^2-1$ gives~\eqref{eq:kernel-poly-id} with the asserted degrees.
\end{proof}

\section{Schur--Weyl decomposition and the reduction to four copies}\label{app:four}

We prove the decomposition $T=L+R$ of Lemma~\ref{lem:group-general}. We choose $L$ so that $R=T-L$ is completely positive and has a Kraus representation with ranks at most $d-1$. Section~\ref{sec:cg-general} shows that the marginal channel itself satisfies this rank bound on sectors with sufficiently many boxes below the first row. On the other sectors we make $L$ reproduce one coefficient of the marginal channel exactly.

Section~\ref{sec:qudit-angular} constructs a family of operators on two groups of copies. Their partial transposes on the first group are positive, so contracting them with a PPT input gives positive conditional outputs. Section~\ref{sec:group-general} combines these operators with projections onto Schur--Weyl sectors to obtain $L$ and both representations of $R$.

The order of averaging matters. In~\eqref{eq:prepare-L} we compare $L$ and $\widehat L$ on each sector after averaging over outcomes. For~\eqref{eq:g-mom} we must square the conditional probability $\alpha$ \emph{before} averaging. The last part of the proof explains how keeping an extra group of copies controls this second moment.

\subsection{Single-copy marginals and bounds on the Schmidt number}\label{sec:cg-general}

We use two decompositions of the marginal channel. Grouping the columns of the Young diagram by height gives the rank bound for all columns of height at least two. Pieri's rule gives a basis of covariant maps in which we can adjust the coefficient of the remaining channel. We also show that evaluating a covariant map on one highest weight state controls its action on arbitrary inputs, including inputs entangled with a reference system.

Let $B=\C^d$, $d\ge2$. We use Schur--Weyl duality, Pieri's rule and the standard branching and dimension formulas~\cite{FH1991}. Write
\[
 B^{\otimes m}=\bigoplus_{\lambda} V_\lambda\otimes\C^{f_\lambda},
 \qquad \lambda=(m-h,\nu)=(\lambda_1,\ldots,\lambda_d),
 \qquad h=|\nu|,\quad s=\lambda_1-\lambda_2 .
\]
Here $V_\lambda$ is the $U(d)$-module of highest weight $\lambda$,
$D_\lambda=\dim V_\lambda$, and $f_\lambda$ is the dimension of the
corresponding irreducible representation of the symmetric group. We pad partitions with zeros, so $h$ counts the boxes below the first row. Fix a unit highest weight vector $v_\lambda$. Let $T_\lambda$ be the marginal channel from $V_\lambda$ to $B$. It appends the maximally mixed state $I/f_\lambda$ on the multiplicity space and traces out all but one copy of $B$. Permutation invariance makes the choice of copy immaterial. The output on $\proj{v_\lambda}$ is diagonal by invariance under diagonal unitaries. Since the occupation numbers are $\lambda_1,\ldots,\lambda_d$, we have $T_\lambda(\proj{v_\lambda})=\diag(\lambda)/m$.

\subsubsection{Decomposition by column height}
Set $b_j=\lambda_j-\lambda_{j+1}$ with $\lambda_{d+1}=0$, so $b_j$ is the number of columns of height $j$. The Cartan embedding is the equivariant isometry
\[
 V_\lambda\ \hookrightarrow\
 \bigotimes_{j=1}^d \Sym^{b_j}(\wedge^j B)
\]
sending $v_\lambda$ to the tensor product of $b_j$ copies of the normalized vector $e_1\wedge\cdots\wedge e_j$ for each $j$. This product generates a copy of $V_\lambda$ because the highest weights add to $\lambda$. For $b_j>0$, let $T_{\lambda,j}$ be the channel that retains one copy of $B$ from one factor $\wedge^j B$ and traces out all other copies. For $j=1$ write $T_{\lambda,1}=T_{\rm high}$. Averaging over the $m$ choices of the retained copy gives
\begin{equation}\label{eq:cg-general-split}
 m T_\lambda=s T_{\rm high}+\sum_{j=2}^d j b_j T_{\lambda,j},
\end{equation}
where terms with zero coefficient are omitted. Indeed, averaging the embedded operator over all permutations replaces its multiplicity factor by $I/f_\lambda$ by Schur's lemma. Each of the $b_j$ columns of height $j$ contributes $j$ identical marginals, since permutations inside an exterior power act by a sign and columns of equal height are symmetric. The coefficient of $T_{\rm high}$ is $b_1=s$.

We say that a completely positive map has Schmidt number at most $k$ if it admits a Kraus representation in which each Kraus operator has rank at most $k$. Equivalently, its Choi matrix has Schmidt number at most $k$. The bound is preserved under composition with completely positive maps, nonnegative linear combinations and Haar averages. For the last assertion, normalize the Choi matrices to trace one and use compactness of the convex hull of projectors onto unit vectors of Schmidt rank at most $k$.

For $j\ge2$, $T_{\lambda,j}$ has Schmidt number at most $d-j+1$. Indeed, contracting the other $j-1$ copies in the exterior power with distinct basis vectors gives a Kraus operator whose range is orthogonal to these vectors. Repeated indices give zero. This proves the required rank bound for every term in~\eqref{eq:cg-general-split} except possibly $T_{\rm high}$.

\subsubsection{Covariant channels from Pieri's rule}
We now describe the covariant maps with input $V_\lambda$ and output $B$. Call a row index $i$ admissible if $\mu_i=\lambda-\mathbf e_i$ is nonincreasing. For a partition this amounts to removing a box at the end of row $i$, with one additional case. When $\lambda_d=0$ we also include $i=d$, interpreting the resulting integral weight by a determinant twist, $V_{\mu_d}\simeq\det^{-1}\otimes V_{\mu_d+(1,\ldots,1)}$. Pieri's rule gives equivariant isometries $V_i:V_\lambda\to B\otimes V_{\mu_i}$, unique up to phase. Define
\[
 E_i(X)=\Tr_{V_{\mu_i}}(V_i X V_i^*),\qquad
 K_i(v)=(I\otimes\bra v)V_i .
\]
We write $E_i^\lambda$ when the input partition needs to be specified. Under the action $K\mapsto UK V_\lambda(U)^*$, the dual Pieri rule gives the multiplicity-free decomposition
\[
 \operatorname{Hom}(V_\lambda,B)\simeq\bigoplus_{i\ \mathrm{admissible}}V_{\mu_i}^*,
\]
where $V_\lambda(U)$ denotes the representation of $U\in U(d)$ on $V_\lambda$. The $i$-th summand consists of the operators $K_i(v)$. By Schur's lemma, the Choi matrix of any Hermiticity-preserving covariant map $G$ is scalar on each summand. Hence $G$ has a unique expansion $G=\sum_i z_i E_i$ with real coefficients, and $G$ is completely positive if and only if all $z_i\ge0$.

Twirling the operation $X\mapsto K_i(v)XK_i(v)^*$ over $\mathrm U(d)$ gives $\norm v^2 E_i/D_{\mu_i}$, since the average replaces $\proj v$ on the environment by $\norm v^2 I/D_{\mu_i}$. Cross terms between distinct summands vanish under the twirl. Taking the trace of the Choi matrix before and after averaging gives
\[
 \norm{K_i(v)}_{\HS}^2=D_\lambda\norm v^2/D_{\mu_i}.
\]
For $i>1$ take $v$ to be a unit highest weight vector in $V_{\mu_i}$. The first row of $K_i(v)$ vanishes because $\mu_i+\mathbf e_1$ lies strictly above $\lambda$ in the dominance order. Multiplying $K_i(v)$ by unitaries on either side preserves its rank. Twirling therefore shows that each $E_i$ with $i>1$ has Schmidt number at most $d-1$.

The branching rule for the restriction from $S_m$ to $S_{m-1}$ gives $T_\lambda=\sum_i t_i E_i$, where for each removable box
\begin{equation}\label{eq:cg-general-weights}
 t_i=\frac{f_{\lambda-\mathbf e_i}}{f_\lambda}
     =\frac{\lambda_i+d-i}{m}\frac{D_{\lambda-\mathbf e_i}}{D_\lambda}.
\end{equation}
Indeed, the summand indexed by $\lambda-\mathbf e_i$ occurs once in the restriction and has dimension $f_{\lambda-\mathbf e_i}$. The maximally mixed multiplicity state assigns it weight $t_i$, and the corresponding isometry is $V_i$. The second equality follows from the hook-length formula and the Weyl dimension formula. When $\lambda_d=0$ the additional channel $E_d$ has coefficient zero.

\begin{lem}\label{lem:cg-general}
The following estimates hold uniformly in $m,\lambda$.
\begin{enumerate}
\item If $G=\sum_i z_i E_i$ is Hermiticity preserving and covariant,
and every diagonal entry of $G(\proj{v_\lambda})$ has modulus at most $e$,
then
\[
 \sup_{F,\,\rho}\norm{(G\otimes\mathrm{id}_F)(\rho)}_1
 \le\sum_i |z_i|\le C_d e ,
\]
where $F$ is an arbitrary reference system and $\rho$ ranges over states on $V_\lambda\otimes F$.
\item If $h\ge100d^3$, then $T_\lambda$ has Schmidt number at most $d-1$.
If also $s>0$, the same holds for $T_\lambda-A T_{\rm high}$
for every real $|A|\le s/(2d^2m)$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Evaluation on a highest weight vector.}
Put $l_a=\lambda_a+d-a$ and let $F_{ab}$ be the operators representing the matrix units in the relevant highest weight representation, with $F_{ab}^*=F_{ba}$. Write $V_iv_\lambda=\sum_a e_a\otimes u_a$. Invariance under diagonal unitaries implies that $E_i(\proj{v_\lambda})$ is diagonal, with entries $\norm{u_a}^2$. For $a<b$ the raising operator $\ketbra ab\otimes I+I\otimes F_{ab}$ annihilates $V_iv_\lambda$, so $F_{ab}u_c=-\delta_{ac}u_b$.

On $\ran V_i$ the operator $\sum_{a,b}\ketbra ab\otimes F_{ba}$ acts by multiplication by $\lambda_i-i$. Indeed, twice this operator is the quadratic Casimir of the tensor product minus those of the two factors. On a module of highest weight $\alpha$, the central element $\sum_{a,b}F_{ab}F_{ba}$ acts by $\sum_a\alpha_a(\alpha_a+d+1-2a)$, as one sees by commuting the raising operators to the right on a highest weight vector. Taking the difference for $\lambda$, $\mathbf e_1$ and $\mu_i$ gives the stated scalar, also for integral weights.

Take the inner product of row $a$ of the eigenvector equation with $u_a$. The term $b=a$ gives $(\lambda_a-1)\norm{u_a}^2$ by the weight of $u_a$. For $b<a$ we have $F_{ba}u_b=-u_a$, whereas for $b>a$ we move $F_{ba}$ to the other side of the inner product and use $F_{ab}u_a=-u_b$. Consequently
\[
 (\lambda_i-i)\norm{u_a}^2
   =(\lambda_a-a)\norm{u_a}^2-\sum_{b>a}\norm{u_b}^2,
 \qquad (l_a-l_i)\norm{u_a}^2=\sum_{b>a}\norm{u_b}^2 .
\]
Thus $u_a=0$ for $a>i$. For $a<i$, removing the $a$-th term
from the tail sum starting at $a$ multiplies it by
$(l_a-l_i)/(l_a-l_i+1)$. In particular
\begin{equation}\label{eq:cg-general-triangle}
 \norm{u_1}^2=\frac{1}{l_1-l_i+1},\qquad
 \norm{u_i}^2=\prod_{a<i}\frac{l_a-l_i}{l_a-l_i+1}\ge\frac1i ,
\end{equation}
since $l_a-l_i\ge i-a$. Solving the triangular system for the diagonal entries from the last row upwards gives $|z_i|\le i(e+\sum_{j>i}|z_j|)$ for each admissible $i$. Iteration yields $\sum_i|z_i|\le((d+1)!-1)e$. Since each $E_i\otimes\mathrm{id}_F$ sends states to states, the triangle inequality proves the remaining bound in part~1.
Applying part~1 to $E_1-T_{\rm high}$ shows that $E_1=T_{\rm high}$ when $s>0$, since both send
$\proj{v_\lambda}$ to $\proj{e_1}$.

\emph{Constructing a Kraus operator with a zero row.}
If $s=0$, part 2 follows from~\eqref{eq:cg-general-split}. Suppose $s>0$. It suffices to realize the coefficient $t_1-A$ of $E_1$ by twirling a single Kraus operator of rank at most $d-1$, while using at most $t_i$ of each $E_i$ for $i>1$. Any unused multiples of these latter channels already satisfy the rank bound. We construct the operator by cancelling its second row.

Put $\psi=F_{21}v_\lambda/\sqrt{s}$, a unit vector spanning the
weight space of $\lambda-\mathbf e_1+\mathbf e_2$ since only one
simple lowering operator produces that weight. Let $w_i$ be the Hilbert--Schmidt orthogonal projection of $w=\ketbra{2}{\psi}$ onto the $i$-th summand of $\operatorname{Hom}(V_\lambda,B)$. Write
\[
 r_i=D_{\mu_i}/D_\lambda,\qquad
 q_i=\bra2 E_i(\proj\psi)\ket2,\qquad p_i=\fr{w_i}^2=r_i q_i .
\]
The last equality follows by projecting onto the orthonormal basis
$\sqrt{r_i}K_i(v)$ as $v$ runs over an orthonormal basis of $V_{\mu_i}$.
Projection onto a summand preserves the weight of $w$ under diagonal unitaries. The second row of $w_i$ is therefore a multiple of $\bra\psi$, since the corresponding weight space is one-dimensional. Its coefficient is $\Tr(w^*w_i)=p_i$. By~\eqref{eq:cg-general-weights} and the occupation number of $e_2$ in $\psi$,
\[
 m t_i=l_i r_i,\qquad \sum_i l_i p_i=m\sum_i t_i q_i=\lambda_2+1 .
\]

Let $\theta=s/(s+1)$. Applying $F_{21}$ to $V_i v_\lambda$ gives
\[
 s q_i=\norm{u_1+F_{21}u_2}^2
       =\norm{u_1}^2+(s-1)\norm{u_2}^2 .
\]
Indeed $F_{12}u_1=-u_2$, $F_{12}u_2=0$ and
$[F_{12},F_{21}]u_2=(s+1)u_2$. Hence $q_1=1/s$.
For $i>1$, \eqref{eq:cg-general-triangle} gives
$s q_i\le1/(s+2)+s-1\le s\theta$.
Weyl's formula gives $r_1=\prod_{j>1}(1-1/(l_1-l_j))\le\theta$.
Thus $0<p_1\le1/(s+1)$ and
\[
 D=\sum_{i>1} l_i p_i=\lambda_2+1-l_1p_1
    \ge\theta(\lambda_2-d+2)>0 ,
\]
where $\lambda_2\ge h/(d-1)\ge10d$. Thus the second row of
$K=w_1-(p_1/D)\sum_{i>1}l_i w_i$ vanishes, since its coefficient is $p_1-(p_1/D)D=0$.

\emph{Bounding the coefficients of the remaining channels.}
By~\eqref{eq:cg-general-split}, $t_1\ge s/m$, so $t_1-A>0$. The twirl of $X\mapsto w_i X w_i^*$ is $(p_i/D_\lambda)E_i$, and all cross terms vanish.
Twirling $X\mapsto KXK^*$ and multiplying by $D_\lambda(t_1-A)/p_1$
gives a map of Schmidt number at most $d-1$ with expansion
\[
 (t_1-A)E_1+
 \sum_{i>1}\frac{(t_1-A)p_1 l_i^2 p_i}{D^2}\,E_i .
\]
To bound each remaining coefficient by $t_i$, it suffices to show
$m(t_1-A)p_1 l_i q_i\le D^2$. This also covers $l_i=0$, when both
coefficients vanish. Put $L=l_2=\lambda_2+d-2$. Since $l_1=L+s+1$,
the bounds on $r_1,p_1,q_i$ give, for $i>1$,
\[
 m(t_1-A)p_1 l_i q_i
 \le \theta^2 L\left(1+\frac{L}{s+1}+\frac1{2d^2}\right)
 \le \theta^2(\lambda_2-d+2)^2\le D^2 .
\]
The middle inequality uses $L\le1.1\lambda_2$, $\lambda_2\ge20$ and $s\ge1$. Adding the unused nonnegative multiples of $E_i$ for $i>1$ gives $T_\lambda-A T_{\rm high}$ and proves part~2.
\end{proof}

\subsection{A covariant family of operators on two groups of copies}\label{sec:qudit-angular}

We construct the conditional outputs in Lemma~\ref{lem:group-general} using two groups of $r$ copies to select a direction $u$ and four more groups of $r$ copies to supply the output. The operator $K_U$ that selects $u$ need only be positive after partial transposition on the first group. This is where the PPT assumption on the input enters. We analyze the construction for $N=6r$ copies and, to control the normalization before projecting the last four groups, also for $N=2r$. In both cases $r$ is sufficiently large.

\subsubsection{Positivity under partial transposition and normalization in each sector}

Project each group onto $\Sym^r B$. In the normalized occupation number basis of this subspace, whose vectors have real coordinates, choose a real diagonal matrix $C$ and set
\[
  C_U=U^{\otimes r}C(U^{\otimes r})^*,\qquad
  K_U=(C_U\otimes C_U)F,\qquad
  u=Ue_1,\qquad x=1-|U_{11}|^2 ,
\]
where $F$ swaps the first two groups and $\de U$ is Haar probability measure on $\mathrm U(d)$. We trace out the first two groups against $K_U$ and, for $N=6r$, retain one copy from each of the other four groups.

The operator $K_U$ need not be positive semidefinite. Its partial transpose on the first group is positive semidefinite, since
\[
 K_U^{T_1}=\proj{\kappa_U},\qquad
 \kappa_U=(\bar U^{\otimes r}\otimes U^{\otimes r})
                   \sum_j C_{jj}\ket j\otimes\ket j .
\]
For $U=I$ the identity follows by expanding the swap. The general case follows because $F$ commutes with $U^{\otimes r}\otimes U^{\otimes r}$. Let $Z$ be the projected input and let $J$ consist of any subset of the other groups together with any specified reference subsystems. Then
\[
 \big(\Tr_{12}[(K_U\otimes I)Z]\big)^{T_J}
   =(\bra{\kappa_U}\otimes I)\,Z^{T_{\{1\}\cup J}}\,
                       (\ket{\kappa_U}\otimes I).
\]
Here $1,2$ label entire groups. Since the projections onto the symmetric subspaces are real in the product basis, the right-hand side is positive semidefinite whenever the input is PPT across the indicated bipartition. Tracing out all but one copy in each retained group gives the same conclusion for the corresponding partial transposes of the output.

To analyze the average over $U$, fix a partition $\mu$ of $N$ and put $p=N-\mu_1$. Apply the construction to $X\otimes I_{f_\mu}/f_\mu$, where $X$ is a state on $V_\mu$. Denote the trace of the averaged output by $a_\mu$. For $N=6r$, let $G_\mu$ map $X$ to the averaged single-copy marginal. Let $P_\mu$ be the average expectation of $Q_u\otimes Q_u$ on two distinct retained copies, with $Q_u=I-\proj u$ evaluated at $u=Ue_1$ \emph{before} integration.

All outputs here are unnormalized. Covariance and Schur's lemma imply that the two scalars $a_\mu,P_\mu$ are independent of $X$. An individual Schur--Weyl sector need not be PPT even when the full input is PPT. We therefore bound these scalars in absolute value.

\begin{lem}\label{lem:angular-bounds}
Given $0<\eta<1/2$, there is $c=c(d,\eta)>0$ such that for every sufficiently large $r$ one can choose the same $C$ for $N=2r$ and $N=6r$ so that, for $p\le cN$,
\begin{align}
  &a_{(N)}=1,\qquad |a_\mu|\le\eta^p,\label{eq:g-mass}\\
  &G_\mu=a_\mu E_1^\mu+O_{d,\eta}(N^{-2}\eta^p),\qquad
    |P_\mu|\lesssim_{d,\eta}N^{-4}\eta^p
    \quad(N=6r).\label{eq:g-map}
\end{align}
Here $E_1^\mu$ is the covariant channel associated with the first row in Section~\ref{sec:cg-general}. The bound on the difference of maps is in trace norm on states with an arbitrary reference system. For $p>cN$ the quantities $a_\mu,G_\mu,P_\mu$, whenever defined, are exponentially small in $N$ in the corresponding norms.
\end{lem}

In particular, once we fix $\eta$ in terms of $d$, for both choices of $N$ there is $\tau_0<1$ such that $|a_\mu|\le C_d\tau_0^p$ for every $\mu$. For $p>cN$ this follows from $p\le N$.

\subsubsection{Construction of the diagonal operator and bounds on its matrix elements}

\begin{proof}[Proof of Lemma~\ref{lem:angular-bounds}]
\emph{Concentration near the highest weight vector.}
We choose $C$ so that $\bra{e_1^{\otimes r}}C_U\ket{e_1^{\otimes r}}$ equals a polynomial $f(x)$ whose square concentrates near $x=0$. On $e_1^{\otimes N}$ the two contracted groups then give the weight $f(x)^2$, while the probability of an excitation on each retained copy is $x$. To obtain the two rates in~\eqref{eq:g-map}, we need the first two moments of $x$ under this weight.

Take $j=\lfloor\epsilon r\rfloor$ and $k=d(j-1)$ for a small fixed
$\epsilon>0$. We assume $r$ large enough that $j\ge2$ and choose
$\epsilon$ so that $k\le r$. With $T_j$ the Chebyshev polynomial, put
\[
 \widetilde F_j(x)=\frac{\sin^2(j\arcsin\sqrt x)}{j^2 x}
       =\frac{1-T_j(1-2x)}{2j^2 x},\qquad
 f(x)=c_j \widetilde F_j(x)^d=\sum_{t=0}^k f_t x^t,\qquad \int f(x)^2\,\de U=1 .
\]
Set $\widetilde F_j(0)=1$. Thus $\widetilde F_j(x)=F_j(1-2x)$ in the notation of Appendix~\ref{app:analytic}. The first column of $U$ is distributed as a normalized complex Gaussian vector. Hence $x$ has density $(d-1)x^{d-2}$ on $[0,1]$. We have
$0\le \widetilde F_j(x)\le\min(1,(j^2x)^{-1})$ and $\widetilde F_j$ is bounded below by
an absolute positive constant for $x\le1/(16j^2)$. Integrating with
the substitution $y=j^2x$ gives $c_j\asymp_d j^{d-1}$ and
$\int x^v f^2\,\de U\lesssim_d j^{-2v}$ for $v=1,2$.

To realize this polynomial as a matrix element, let $\mathcal N$ be the number operator counting excitations orthogonal to $e_1$, and set
\[
 C=\sum_{t=0}^k f_t\frac{(\mathcal N)_t}{(r)_t},
 \qquad (s)_t=s(s-1)\cdots(s-t+1),\qquad (s)_0=1 .
\]
Measuring $\mathcal N$ in the state $(U^*e_1)^{\otimes r}$ gives a binomial distribution with parameters $r,x$. Its factorial moments give $(C_U)_{00}=f(x)$, where the index $0$ denotes $e_1^{\otimes r}$. Also $\norm C_{\op}\le\sum_t|f_t|\le\exp(C_d j)$, since the Chebyshev recurrence bounds the $\ell_1$ norm of the coefficients of $T_j(1-2x)$ by $7^j$.

\emph{Matrix elements away from the highest weight vector.}
A multi-index $a=(a_2,\ldots,a_d)$ labels the occupation numbers of $e_2,\ldots,e_d$, with $r-|a|$ copies in $e_1$. Write $a!=\prod_i a_i!$, and use the same convention for $b$. We use the weight $W=1+k^2x$ to bound products of two matrix elements multiplied by up to four powers of $\sqrt x$. For $|a|,|b|\le p\le r/4$ we claim
\begin{equation}\label{eq:q-recurrence}
 D_{ab}:=\|W(C_U)_{ab}\|_{L^2(\de U)}
 \le C_d\frac{L^{|a|+|b|}}{\sqrt{a!b!}},
 \qquad L=C'_d(k/\sqrt r+\sqrt p).
\end{equation}
The moment bounds for $f$ give $D_{00}=O_d(1)$. To pass from this entry to the others, we differentiate along rotations that mix $e_1$ with $e_i$, $i>1$. Multiply $U$ on the left by $\mathrm{e}^{-it\sigma_\nu/2}$, where $\sigma_x,\sigma_y$ are Pauli matrices on the span of $e_1,e_i$ and vanish on its orthogonal complement. Write $J_\nu$ for the collective generator and $J_+=J_x+iJ_y$. The single-copy generator has eigenvalues in $\{0,\pm1/2\}$. Thus $x$ and the conjugated number operator are $4\pi$-periodic functions of $t$ with frequencies in $\{0,\pm1/2,\pm1\}$. As $C$ is a polynomial of degree $k$ in $\mathcal N$, all frequencies of $W(C_U)_{ab}$ have modulus at most $k+1$. Parseval's identity in $t$ and Haar invariance bound the $L^2(\de U)$ norm of its derivative at zero by $(k+1)D_{ab}$. Since $|x'|\le|U_{11}||U_{i1}|\le\sqrt x$, we have $|W'|\le kW/2$. Differentiating $C_U$ gives $-i[J_\nu,C_U]$, so
\[
 \|W[J_\nu,C_U]_{ab}\|_{L^2}\le(1+3k/2)D_{ab},\qquad
 \|W[J_+,C_U]_{ab}\|_{L^2}\le5kD_{ab}.
\]
The operator $J_+$ replaces one $e_i$ by $e_1$
with coefficient $\sqrt{a_i(r-|a|+1)}$. Evaluating the commutator
at $(a-\mathbf e_i,b)$ for $a_i>0$ yields
\[
 \sqrt{a_i r/2}\,D_{ab}\le 5kD_{a-\mathbf e_i,b}
     +\sqrt{b_i r}\,D_{a-\mathbf e_i,b-\mathbf e_i},
\]
where the last term is absent if $b_i=0$. We now induct on $|a|+|b|$, using Hermiticity to interchange the indices when $a=0$. Let $B_{ab}$ denote the right-hand side of~\eqref{eq:q-recurrence}. Substituting the induction bounds and using $b_i\le p$ gives
\[
 \frac{D_{ab}}{B_{ab}}\le
 \sqrt{2}\left(\frac{5k}{\sqrt r\,L}+\frac{b_i}{L^2}\right)
 \le \frac{5\sqrt{2}}{C'_d}+\frac{\sqrt{2}}{(C'_d)^2}<1
 \qquad(C'_d\ge8).
\]

\emph{Bounds in each Schur--Weyl sector.}
The tensor product of the symmetric subspaces is invariant under the collective action of $\mathrm U(d)$. Hence on the sector indexed by $\mu$ the projection onto this tensor product acts only on the multiplicity space. For each copy of $V_\mu$ in the range of the projection, evaluate the contraction on a unit highest weight vector and sum the results with weight $1/f_\mu$. Each such vector has exactly $p$ excitations orthogonal to $e_1$. There are only polynomially many occupation basis vectors with this excitation number, since each is indexed by a weak composition of $p$ into at most $6(d-1)$ parts. The same bound holds for the multiplicity after projection, since each copy of $V_\mu$ contributes an orthogonal highest weight vector.

For an occupation number basis vector indexed by $z$, let $h_i$ count excitations in retained group $i$ and put $H_z=\sum h_i$. The first two groups then contain $p-H_z$ excitations. Insert $Q_u$ on one copy in each of the first $v$ retained groups. Taking $v=0,1,2$ gives the trace, the expectation of $Q_u$ and that of $Q_u\otimes Q_u$, respectively. For $N=2r$ only $v=0$ occurs. Each projection has diagonal entry at most $(\sqrt x+\sqrt{h_i/r})^2$ since $\|Q_u-Q_{e_1}\|_{\op}=\sqrt x$. Positivity bounds each off-diagonal entry by the geometric mean of the corresponding diagonal entries. The bound for a pair of indices $z,z'$ therefore contains a factor $\prod_{i=1}^{v}(\sqrt x+\sqrt{h_i/r})$ for each index.

If the occupations of the first two groups are $(a,b)$ in $z$ and $(a',b')$ in $z'$, the swap gives the matrix element $(C_U)_{ab'}(C_U)_{ba'}$. The product of the factorial denominators in~\eqref{eq:q-recurrence} is still $\sqrt{a!b!a'!b'!}$, so we can bound the contributions of $z$ and $z'$ separately.

To account for powers of $\sqrt x$ from the retained groups, use the following estimate for arbitrary entries. The inequality $x^{\ell/2}\le k^{-\ell}W^2$ and Cauchy--Schwarz give
\begin{equation*}
 \int x^{\ell/2}|(C_U)_{ab}(C_U)_{a'b'}|\,\de U
 \le k^{-\ell}D_{ab}D_{a'b'}\qquad(0\le\ell\le4).
\end{equation*}

The normalization by $f_\mu$ compensates for the growth in~\eqref{eq:q-recurrence}. For $\mu=(N-p,\beta)$ the hook-length formula gives
\begin{equation}\label{eq:angular-hook}
 f_\mu=\binom Np f_\beta
 \prod_{i=2}^d\frac{N-p-\beta_{i-1}+i-1}{N-p+i-1}.
\end{equation}
The product is bounded below by a positive constant for $p\le N/3$
and by $(N+d)^{-d}$ in general. For $1\le p\le cN$ choose $c\le1/24$
so $p\le r/4$ and $f_\mu\gtrsim_d r^p/p!$. Divide the bound for each index by $\sqrt{f_\mu}$. If $a,b$ are the occupations of the first two groups, then $p!/(a!b!)\le p^{H_z}(2d)^{p-H_z}$ by the multinomial bound.
The integrated matrix element divided by $f_\mu$ is therefore bounded
in modulus by the product, for $z$ and $z'$, of the quantities
\[
 C_d\,\lambda^{(p-H_z)/2}(p/r)^{H_z/2}
 \prod_{i=1}^{v}(k^{-1}+\sqrt{h_i/r}),
 \qquad \lambda=C''_d(k^2/r^2+p/r),
\]
with $C''_d\ge1$ sufficiently large.

For each $h_i>0$ in the product, we combine one factor $\sqrt{p/r}$ with $k^{-1}+\sqrt{h_i/r}$ to obtain at most $C_{d,\epsilon}(1+p)/r$. For $h_i=0$ the factor is $1/k$. Since $p/r\le\lambda$, and we have used at most $v$ factors of $\sqrt{p/r}$, the remaining exponent of $\lambda$ for one index is at least $(p-v)_+/2$. For $\lambda<1$, summing over both indices and all multiplicities therefore gives an upper bound of
\[
 A_{d,\epsilon,v}(1+p)^{M_d}r^{-2v}\lambda^{(p-v)_+}.
\]
Here $M_d$ accounts for the polynomial number of basis vectors and multiplicities and for the factors $1+p$ in the preceding estimates. For $p\ge1$ and $v=0$ we may take $A_{d,\epsilon,0}=A_d$ independent of $\epsilon$. Choose $\delta=\eta/(2^{M_d}\max(1,A_d))$, first take $c$ small and then $\epsilon$ small so that $C''_d(6c+d^2\epsilon^2)\le\delta$. The $v=0$ estimate does not involve $k^{-1}$, so decreasing $\epsilon$ later leaves $A_d$ unchanged. Since $\lambda\le\delta$ and $1+p\le2^p$, for $p\ge1$ this gives $\eta^p$ for $v=0$ and $C_{d,\eta}r^{-2v}\eta^p$ for $v=1,2$ after absorbing $\delta^{-v}$.

For $p=0$ the highest weight vector is $e_1^{\otimes N}$. The trace and the joint excitation probability on two retained copies are given by $\int f^2\,\de U=1$ and $\int x^2 f^2\,\de U$, respectively.

\emph{The single-copy map.} To bound $G_\mu-a_\mu E_1^\mu$, take $v=1$ and insert $\proj{e_i}$, $i>1$, instead of $Q_u$. Its diagonal entry is at most $h_1/r$. The preceding calculation with this insertion bounds each diagonal entry after the first by $O_{d,\eta}(N^{-2}\eta^p)$ on the highest weight state. The trace $a_\mu$ determines the first entry. Since $E_1^\mu$ maps the highest weight state to $\proj{e_1}$, Lemma~\ref{lem:cg-general} gives the claimed estimate.

\emph{The case $p>cN$.} Let $M_\mu$ be the multiplicity after projection. In the sector indexed by $\mu$, the projection is the tensor product of the identity on $V_\mu$ and a projection of rank $M_\mu$ on the multiplicity space. The projected input therefore has trace $M_\mu/f_\mu$ even in the presence of a reference system. By trace-norm duality, contraction with $K_U$ increases the trace norm by at most a factor $\norm C_{\op}^2$. Hence all quantities in the lemma are bounded in absolute value or trace norm by
\[
 (M_\mu/f_\mu)\exp(O_d(\epsilon r)).
\]
For $p>cN$ we have $N-p\ge N/d$ and $\binom Np\ge(N/p)^p\ge(d/(d-1))^{cN}$. By~\eqref{eq:angular-hook}, for sufficiently small $\epsilon$ this exponential growth dominates both the polynomial multiplicity and the bound on $\norm C_{\op}^2$.
\end{proof}

\subsection{Reconstruction of the single-copy marginal channel}\label{sec:group-general}

The averaged map in Lemma~\ref{lem:angular-bounds} reproduces the single-copy marginal exactly on the fully symmetric subspace. To extend this identity to the first-row coefficient on other sectors with few boxes below the first row, we project a bounded number of copies onto chosen Schur--Weyl sectors. Ordering the partitions by the number of boxes below the first row gives a triangular system for the weights of these projections. We prove that the weights are positive and that subtracting the resulting map from the marginal channel leaves a completely positive map with the required rank bound. We then verify~\eqref{eq:prepare-L} and~\eqref{eq:g-mom}.

Write $h(\lambda)=|\lambda|-\lambda_1$. Fix $H_0=100d^3$, take $m=\lfloor n/2\rfloor$ and normalize the input to trace one. We use~\eqref{eq:g-mass}--\eqref{eq:g-map} with sufficiently small $\eta>0$ depending only on $d$, then take $n$ sufficiently large. All maps below act as the identity on the reference system.

\subsubsection{Projection onto Schur--Weyl sectors and the diagonal coefficients}

Choose $2H_0\le q\le 2H_0+5$ so that $m-q=6r$. Thus $q=O_d(1)$ and $r\asymp m$. We use the same $q$ copies for each projection and the same family of operators $K_U$ throughout. The variable $\nu$ below indexes the family of maps we construct, while $\lambda$ will index the input sector. For a partition $\nu$ of $h<H_0$ with at most $d-1$ rows set
\[
 b=q-h,\qquad \omega=(b,\nu),\qquad \lambda_\nu=(m-h,\nu).
\]
Since $b\ge\nu_1$ (with $\nu_1=0$ for the empty partition), $\omega$ is a partition of $q$. Start with the marginal on $m$ copies. Project the first $q$ copies onto the entire isotypic component indexed by $\omega$ and trace them out. Multiply the resulting operator by $f_{\lambda_\nu}/f_\omega$, then apply the construction of Section~\ref{sec:qudit-angular} to the remaining $N=6r$ copies. Denote the resulting family of maps to four copies, indexed by $U$, by $S_\nu$. The factor $f_{\lambda_\nu}/f_\omega$ makes the diagonal coefficient in the triangular system equal to one.

Symmetry under permutations of the four retained groups implies permutation invariance of the four-copy output. To take a partial transpose on any subset of the four output copies, transpose the entire first group and all groups corresponding to the chosen output copies at the input. The contraction then uses the positive operator $K_U^{T_1}$, and the remaining operations are completely positive. The same argument applies when we also transpose a fixed subset of the reference system, provided the corresponding joint partial transposes of the input are positive.

We compute the averaged map to a single copy on each sector $\lambda=(m-h',\nu')$. We may work sector by sector by linearity, even though the conditional outputs are guaranteed to be positive only for the full PPT input. For each $\mu=(N-p,\beta)$ choose a complete family of isometric intertwiners with $J^*J^\prime=\delta_{J,J^\prime}I$,
\begin{equation}\label{eq:qt-embed}
 J:V_\lambda\longrightarrow V_\omega\otimes V_\mu,
 \qquad B_J(Z)=\Tr_{V_\omega}(JZJ^*).
\end{equation}
For a normalized input in sector $\lambda$, each such intertwiner contributes
\begin{equation}\label{eq:qt-weight}
 w_{\nu,\lambda,\mu}\, G_\mu B_J,
 \qquad w_{\nu,\lambda,\mu}=\frac{f_{\lambda_\nu}f_\mu}{f_\lambda}.
\end{equation}
Indeed, write $[\lambda]$ for the symmetric group module. Schur--Weyl duality on the two blocks gives
\[
 [\lambda]\!\downarrow_{S_q\times S_N}
 \simeq\bigoplus_{\omega,\mu}
 \operatorname{Hom}_{U(d)}(V_\lambda,V_\omega\otimes V_\mu)
 \otimes[\omega]\otimes[\mu].
\]
The maximally mixed state $I/f_\lambda$ on this space has no cross terms between orthogonal intertwiners. Each intertwiner contributes a multiplicity of $f_\omega f_\mu$, and $f_\omega$ cancels the denominator in the normalization of $S_\nu$. The same weight multiplies the averaged two-copy expectation $P_\mu$. Successively removing $q$ boxes gives at most $d^q$ branching paths and implies $f_\mu\le f_\lambda$. Since $q=O_d(1)$, this bounds the number of terms independently of $m$.

The branching rule gives $\mu\subseteq\lambda$. Comparing the largest first coordinates of the weights in~\eqref{eq:qt-embed} gives $\lambda_1\le b+\mu_1$. Together these imply
\begin{equation}\label{eq:qt-range}
 0\le u'=h'-h-p=b+\mu_1-\lambda_1\le b .
\end{equation}
This is the source of triangularity. The family $S_\nu$ vanishes on all sectors with $h'<h$, and when $h'=h$ we must have $p=u'=0$. The first coordinate of the weight is then maximal in both factors. In $V_\omega$ the subspace with this property is the irreducible $U(d-1)$-module of shape $\nu$ for the action on the orthogonal complement of $e_1$, by the branching rule. In $V_{(N)}$ it is the line spanned by $e_1^{\otimes N}$. Hence $\nu'=\nu$ with multiplicity one, realized by the tensor product of the two highest weight vectors. The weight~\eqref{eq:qt-weight} is one. On the highest weight state the averaged output has trace one, and its single-copy marginal is $\proj{e_1}$. By covariance and Lemma~\ref{lem:cg-general}, the averaged map on this sector equals $E_1^\lambda$.

\emph{A bound for both choices of $N$.}
For the conditional second moment we also need the trace before projecting the last four groups onto their symmetric subspaces. We can trace out those groups first and repeat the same multiplicity calculation. To cover both cases let $M=q+N$, with $N=6r$ or $2r$, and use $\lambda=(M-h',\nu')$ and $\mu=(N-p,\beta)$. We still compute $f_{\lambda_\nu}$ at size $m$, with $M\le m\le3M$. For every allowed intertwiner,
\begin{equation}\label{eq:qt-size}
 w_{\nu,\lambda,\mu}
 =\frac{f_{\lambda_\nu}f_\mu}{f_\lambda}
 \lesssim_d (1+h')^{h+u'}M^{-u'},
 \qquad u'=h'-h-p\in[0,b].
\end{equation}
Indeed, for $h'\le M/3$ use $\beta\subseteq\nu'$ and $f_\beta\le f_{\nu'}$ in~\eqref{eq:angular-hook}. The ratio is at most a constant times $M^h\binom Mp/\binom M{h'}$. Each of the $h+u'$ successive ratios $\binom{M}{i-1}/\binom Mi$ for $p<i\le h'$ is at most $2h'/M$. For larger $h'$ use $f_\mu\le f_\lambda$ and $f_{\lambda_\nu}=O_d(M^h)$ directly. In particular these weights grow at most polynomially in $1+p$ since $h+b=q=O_d(1)$. We now return to $N=6r$.

\subsubsection{Bounds on the off-diagonal coefficients}

We bound the contributions from $h'>h$ in two ranges. Let $c$ be the constant in Lemma~\ref{lem:angular-bounds}, decreased if necessary to at most $1/4$. For $h'>cm/2$, \eqref{eq:qt-range} implies $p\ge cm/2-O_d(1)$. The bounds in that lemma give exponential decay in $m$ throughout this range, using $\eta^p$ below the original threshold. This decay dominates the factor $w_{\nu,\lambda,\mu}\le C_d m^h$. Thus the averaged two-copy expectation decays exponentially, as does each channel coefficient by Lemma~\ref{lem:cg-general}.

For $h'\le cm/2$ we have $p\le cN$ for large $m$, and the first row is admissible in both diagrams. In the image of the highest weight vector under $J$, the first factor has at most $b$ occurrences of $e_1$. The second therefore has at least $\lambda_1-b=\mu_1-u'$ such occurrences. Each of the $\mu_2$ columns of height at least two in the Cartan embedding contains at most one $e_1$. Among the $\mu_1-\mu_2\ge N-2p$ copies in columns of height one, at most $u'$ can therefore be orthogonal to $e_1$. By covariance, the output of $E_1^\mu B_J$ on the highest weight state is diagonal. It has trace one and assigns probability at most $u'/(\mu_1-\mu_2)$ to the orthogonal complement of $e_1$. Lemma~\ref{lem:cg-general} gives, uniformly over reference systems,
\begin{equation}\label{eq:qt-alignment}
 E_1^\mu B_J=E_1^\lambda+O_d(u'/m).
\end{equation}
For $u'=0$ the two channels agree. For $u'\ge1$ the weight in~\eqref{eq:qt-size} supplies at least one more factor of $m^{-1}$.

Whenever the first row is admissible, let $B_{\nu,\lambda}$ be the coefficient of $E_1^\lambda$ in the averaged single-copy marginal of $S_\nu$ on sector $\lambda$. By~\eqref{eq:g-mass}--\eqref{eq:g-map} and~\eqref{eq:qt-size}--\eqref{eq:qt-alignment}, all other coefficients are $O_{d,\eta}(m^{-2})$ and the averaged two-copy expectation is $O_{d,\eta}(m^{-4})$ in absolute value. Indeed, apply Lemma~\ref{lem:cg-general}(1) to the difference between $w_{\nu,\lambda,\mu}G_\mu B_J$ and $w_{\nu,\lambda,\mu}a_\mu E_1^\lambda$. For $h'\le cm/2$ its trace norm on the highest weight state is bounded by a constant times $w_{\nu,\lambda,\mu}\eta^p(m^{-2}+u'/m)$. The contribution from $u'/m$ is thus also of order $m^{-2}$ or smaller after weighting. In both estimates $\eta^p$ absorbs all powers of $1+h'=1+p+h+u'$ occurring here.

For $h'>h$ the first-row coefficient itself satisfies
\[
 |B_{\nu,\lambda}|\le C_d\eta+O_{d,\eta}(m^{-1}).
\]
Terms with $p\ge1$ use $\eta^p\le\eta\,2^{1-p}$, while $p=0$ forces $u'\ge1$.

Finally, the coefficient of $E_d^\lambda$ is zero whenever $\lambda_d=0$. The input highest weight vector then has zero occupation number for $e_d$, and neither the initial isotypic projection nor the projections onto the symmetric subspaces can introduce $e_d$ into the retained groups. By~\eqref{eq:cg-general-triangle}, only $E_d^\lambda$ can contribute to the last diagonal entry on this input, and its contribution per unit coefficient is strictly positive. This proves the claim.

\subsubsection{Solving the triangular system and proving complete positivity of the remainder}

Write $T_\lambda=\sum_i t_i E_i^\lambda$. For each removable box, \eqref{eq:cg-general-weights} with $l_i=\lambda_i+d-i$ gives
\[
 t_i=\frac{f_{\lambda-\mathbf e_i}}{f_\lambda}
     =\frac{l_i}{m}\prod_{j\ne i}\frac{l_i-1-l_j}{l_i-l_j}
     \ge\frac{2^{1-d}}{m}.
\]
Indeed, each factor in the product is at least $1/2$ for a removable box. When $\lambda_d=0$ the additional channel associated with the determinant twist has $t_d=0$. For $h(\lambda)<H_0$ all $l_i$ with $i>1$ are bounded, so the same formula gives $t_1=1-O_d(1/m)$.

For $\lambda=\lambda_\nu$, we want the coefficient of $E_1^\lambda$ in $L$ to equal $t_1$. Since only $S_\nu$ and the families $S_\tau$ with $|\tau|<|\nu|$ can contribute, choose the weights successively in increasing order of $|\nu|$ by
\[
 c_\nu=t_1-\sum_{|\tau|<|\nu|}c_\tau B_{\tau,\lambda_\nu}.
\]
The diagonal entries are one and the strictly triangular entries are bounded by $C_d\eta+O_{d,\eta}(m^{-1})$. Let $J_d$ be the number of partitions $\nu$ indexing the families $S_\nu$. Choose $\eta$ small and then $m$ large enough that the strictly triangular entries are at most $1/(8J_d)$ in absolute value and each target coefficient $t_1$ is at least $3/4$. Induction now gives $1/2\le c_\nu\le5/4$, since earlier coefficients bounded by two contribute at most $1/4$ in absolute value.

Use the weighted families $c_\nu S_\nu$ with outcomes $(\nu,U)$ and let $L$ be the average of their single-copy marginals. Writing $q_\lambda$ for the probabilities of the input sectors, we have
\[
 \int\pi\,\de\mathsf p=\sum_{\nu,\lambda}c_\nu q_\lambda
       \sum_{\mu,J} w_{\nu,\lambda,\mu}P_\mu=O_d(n^{-4}).
\]
The terms in this sum can have either sign. The measure $\de\mathsf p$ is nonnegative because it is computed from the full PPT input.

\emph{The two representations of the remainder.}
Write $p_i$ for the coefficients of $L$ in sector $\lambda$ and define $R_\lambda=T_\lambda-\sum_i p_i E_i^\lambda$. We verify both representations of $R_\lambda$.

If $h(\lambda)<H_0$, the recursion gives $t_1-p_1=0$. For $i>1$ the lower bound on $t_i$ and $p_i=O_d(m^{-2})$ imply $t_i-p_i\ge0$, with both coefficients zero in the additional case $i=d$, $\lambda_d=0$. The remaining channels have Schmidt number at most $d-1$. Their weighted sum has trace $O_d(m^{-1})$ on any state since $1-t_1=O_d(m^{-1})$. Thus in the second representation we may take $\mathcal D_\lambda=R_\lambda$ and all $\theta_{\lambda,j}=0$. In particular, on the fully symmetric subspace $\lambda=(m)$ the remainder vanishes because there is no other removable box.

Suppose $h(\lambda)\ge H_0$ and put
\[
 \xi=\max\big(\{0\}\cup\{|p_i|/t_i:i>1,\ t_i>0\}\big).
\]
We have $\xi=O_d(m^{-1})$, exponentially small when $h(\lambda)>cm/2$. For $s=\lambda_1-\lambda_2>0$ the exact identity
\begin{equation}\label{eq:g-finish}
 R_\lambda=(1-\xi)(T_\lambda-A E_1^\lambda)
       +\sum_{i>1}(\xi t_i-p_i)E_i^\lambda,
 \qquad A=\frac{p_1-\xi t_1}{1-\xi}
\end{equation}
has nonnegative coefficients in the sum. For $h(\lambda)\le cm/2$ we have $s\ge m/2$ and $|A|\le1/(4d^2)$ for $\eta$ sufficiently small and then $m$ sufficiently large. Indeed, summing the off-diagonal bounds gives $|p_1|\le2J_d C_d\eta+O_{d,\eta}(m^{-1})$, while $\xi=O_{d,\eta}(m^{-1})$ and $t_1\le1$. For $h(\lambda)>cm/2$ the coefficient $A$ is exponentially small. In either case $|A|\le s/(2d^2m)$, so the first map has Schmidt number at most $d-1$ by Lemma~\ref{lem:cg-general}. When $s=0$ the index $i=1$ is absent and we use $(1-\xi)T_\lambda$ in place of the first term. The same lemma applies.

For the second representation, take $\mathcal D_\lambda$ to be the sum over $i>1$ in~\eqref{eq:g-finish}. Its output trace on a state is $O_d(m^{-1})$. Expand the first term by~\eqref{eq:cg-general-split}, using $E_1^\lambda=T_{\lambda,1}$ when present. When $s>0$ its first weight is $(1-\xi)(s/m-A)$, nonnegative and $O_d(s/m)$, and each other weight is at most $j b_j/m$. This establishes both representations and the exact identity $T=L+R$ in the presence of an arbitrary reference system. In particular, the total weight of the outcomes is at most one for states satisfying the hypotheses of the lemma.

We now use covariance to compare the two averaged maps in~\eqref{eq:prepare-L} on highest weight states.

\begin{lem}[Approximation by pure-state preparation]\label{lem:prepare-sector}
For every positive permutation-invariant input, with an arbitrary reference system, the averaged map obtained by preparing the pure state associated with each outcome in place of the single-copy marginal satisfies~\eqref{eq:prepare-L}.
\end{lem}
\begin{proof}
For $N=6r$, define $\widehat G_\mu$ by replacing the retained copy with $\proj{u}$, $u=Ue_1$, before averaging. This replacement preserves the unnormalized marginal on the reference system. The maps $\widehat G_\mu$ and $G_\mu$ give outputs of equal trace. On the highest weight state, the $i$-th diagonal entry for $i>1$ of the output of $\widehat G_\mu$ is obtained by inserting $|\langle e_i,u\rangle|^2\le x$ in the trace calculation. For $1\le p\le cN$ use the weighted matrix element bound with $\ell=2$ from the proof of Lemma~\ref{lem:angular-bounds}. With $\lambda_{\rm ang}=C''_d(k^2/r^2+p/r)$ the modulus of each such entry is at most
\[
 k^{-2} A_d (1+p)^{M_d}\lambda_{\rm ang}^p\le k^{-2}\eta^p .
\]
Here we sum the absolute values before any cancellation. For $p=0$ use $\int xf^2\,\de U=O_d(j^{-2})$. Equality of the traces then bounds the difference in the first diagonal entry. Since $k\asymp_{d,\eta}N$, covariance, Lemma~\ref{lem:cg-general} and~\eqref{eq:g-map} give
\[
 \widehat G_\mu-G_\mu=O_{d,\eta}(N^{-2}\eta^p)
\]
uniformly over reference systems. For $p>cN$ the trace-norm bound for this range applies unchanged.

For each intertwiner in~\eqref{eq:qt-weight}, composition with the channel $B_J$ preserves this estimate. By~\eqref{eq:qt-size}, the weight $w_{\nu,\lambda,\mu}$ grows at most polynomially in $1+p$. Thus each weighted difference is $O_d(m^{-2})$ for our fixed $\eta$. The numbers of intertwiners and indices $\nu$ are bounded in terms of $d$, as are the coefficients $c_\nu$. Summing these contributions and averaging over the input sectors proves~\eqref{eq:prepare-L}.
\end{proof}

\subsubsection{The conditional second moment}

It remains to show that $\int\alpha^2\,\de\mathsf p=O_d(n^{-4})$. The bound on $\int\pi\,\de\mathsf p$ would suffice if each pair were supported on the symmetric subspace. We only have swap invariance, so we must also control the weight in the antisymmetric subspace.
We first give an estimate for two copies. Let $\sigma$ be a swap-invariant state
on $B\otimes B$ with $\sigma^{T_2}\succeq0$. Write $F$ for the swap,
$P_-=(I-F)/2$ and $z=\Tr(\sigma P_-)$. For any orthogonal projection $E$
on $B$, set $\alpha=\Tr[\sigma(E\otimes I)]$ and
$\pi=\Tr[\sigma(E\otimes E)]$. Then
\begin{equation}\label{eq:swap-variance}
  \alpha\le z+\sqrt{\pi},\qquad \alpha^2\le 2z^2+2\pi .
\end{equation}
Choose a common basis diagonalizing $E$. Positivity of the partial
transpose is independent of this choice. For $s\ge0$ put $D=E-sI$ and
$\ket D=\sum_i D_{ii}\ket{ii}$. Then
$(\proj{D})^{T_2}=(D\otimes D)F$. The operator $D\otimes D$
commutes with $P_-$ and is bounded below by $-sI$, since its possible
eigenvalues are $s^2$, $(1-s)^2$ and $s(s-1)$. By swap invariance,
\[
 \begin{aligned}
 0\le \bra D\sigma^{T_2}\ket D
 &=\Tr[\sigma(D\otimes D)]
   -2\Tr[\sigma(D\otimes D)P_-]\\
 &\le \pi-2s\alpha+s^2+2sz .
 \end{aligned}
\]
Taking $s=(\alpha-z)_+$ gives the first inequality, and squaring gives
the second. For each normalized four-copy output, apply~\eqref{eq:swap-variance} to the first two copies with $E=I-\proj{u}$, where $u$ is the unit vector associated with the outcome. We have already bounded the integral of $\pi$, so it remains to control $\int z^2\,\de\mathsf p$.

The next lemma shows why we retain additional copies. Without them the optimal uniform bound is of order $r^{-3}$. Retaining $r$ additional copies improves the bound to the required order $r^{-4}$. The lemma uses only permutation invariance.

\begin{lem}[Projections onto four symmetric subspaces]\label{lem:reservoir}
Let $r\ge1$, $0\le t\le r$, $N=4r+t$ and $d\ge2$. Given a permutation-invariant state of $N$ systems of dimension $d$, project four disjoint groups of $r$ systems onto their symmetric subspaces, leaving $t$ systems untouched. Write $p$ for the probability that all four projections succeed. Conditional on success, let $z$ be the probability of projecting a pair of systems from different groups onto the antisymmetric subspace. Set $z=0$ if $p=0$. Then, with absolute constants,
\begin{equation}\label{eq:g-z}
 \sup p z^2\asymp\frac1{r^3(t+1)} ,
\end{equation}
where the supremum is over the indicated states. The lower bound is attained up to an absolute factor by a fully separable state.
\end{lem}

\begin{proof}
\emph{Lower bound from a single excitation.} Consider the uniform mixture of the $N$ computational basis states containing a single $1$ and otherwise zeros. If the excitation is in a projected group, that projection succeeds with probability $1/r$ and leaves the normalized symmetric one-excitation vector. If the group contains one of the two selected systems, its single-system marginal has excitation probability $1/r$ and the other selected system is in state $\ket0$. The probability of the antisymmetric outcome is then $1/(2r)$. All other locations give zero probability for this outcome. If the excitation lies among the untouched systems, all projections succeed with certainty. Thus
\[
 p=\frac{t+4}{N},\qquad pz=\frac1{Nr},\qquad
 pz^2=\frac1{Nr^2(t+4)} .
\]

\emph{Reduction to two groups.}
Choose the two systems from groups 1 and 2. First project groups 3 and 4 and trace them out. Conditional on success, the state of the remaining $M=2r+t$ systems is permutation invariant. The original $pz^2$ is the probability of this first success times the corresponding quantity for groups 1 and 2. It therefore suffices to bound the latter. From now on $p$ denotes the success probability for these two groups. We may assume $p>0$ and $r\ge2$, since the case $r=1$ follows from $pz^2\le1$.

Let $q_\lambda$ be the probability of the Schur--Weyl sector $\lambda$, $p_\lambda$ the success probability in that sector and $z_\lambda$ the conditional probability of the antisymmetric outcome. Then $z$ is the average of $z_\lambda$ with weights $q_\lambda p_\lambda/p$. Jensen's inequality gives $pz^2\le\sum_\lambda q_\lambda p_\lambda z_\lambda^2$. It suffices to prove a uniform bound on $p_\lambda z_\lambda^2$. Fix a sector $\lambda=(M-h,\mu)$ with $p_\lambda>0$ and omit the subscript $\lambda$ from $p_\lambda,z_\lambda$ for the rest of the proof.
Write $f_{\lambda/\nu}$ for the number of standard tableaux of skew
shape $\lambda/\nu$, taken to be zero for $\nu\not\subseteq\lambda$.

By Pieri's rule, $\Sym^r B\otimes\Sym^r B$
contains one copy of each module of shape $\sigma_j=(2r-j,j)$, $0\le j\le r$, and no
other shapes. Write $p_j$ for the joint probability of success and
shape $\sigma_j$ on the $2r$ projected systems. The branching rule gives
\[
 p_j=\frac{f_{\lambda/\sigma_j}}{f_\lambda},\qquad
 p=\sum_{j=0}^r p_j,\qquad
 \sum_{j=0}^r f_{\sigma_j}p_j\le1 .
\]
Indeed, the maximally mixed state on the multiplicity space assigns weight $1/f_\lambda$ to each basis vector. Each branching path from $\sigma_j$ to $\lambda$ contributes $f_{\sigma_j}$ basis vectors before the two projections and one afterwards.

The sum of the projections onto the antisymmetric subspaces of all pairs among the $2r$ systems lies in the center of the image of the symmetric group algebra. Its eigenvalue on $\sigma_j$ is at most $(2r-1)j$. To see this, evaluate it on a highest weight vector with $j$ excitations orthogonal to $e_1$. Each pair projection is bounded above by the sum of the excitation projections on its two systems. After successful projection onto both symmetric subspaces, pairs within one group contribute zero and all $r^2$ pairs from different groups have the same probability of an antisymmetric outcome. Consequently
\begin{equation}\label{eq:reservoir-mean}
 pz\le\frac{2r-1}{r^2}\sum_{j=0}^r jp_j,\qquad
 pz^2\lesssim\frac1{r^2}\left(\frac{p_1^2}{p}+\sum_{j=2}^r j^2p_j\right).
\end{equation}
For the second bound use $(\sum_{j\ge2}jp_j)^2\le p\sum_{j\ge2}j^2p_j$.

\emph{Shapes with at least two boxes in the second row.}
For $2\le j\le r$ the hook-length formula gives
\[
 f_{\sigma_j}=\frac{2r-2j+1}{2r-j+1}\binom{2r}{j}
 \gtrsim r^2j^2 .
\]
For $j=2,3,4$ the bound follows directly. For $j\ge5$ the binomial
coefficient is at least $\binom{2r}{5}$ and the prefactor is at least
$1/(2r+1)$. Thus $\sum_{j\ge2}j^2p_j\lesssim r^{-2}$ by the branching
bound.

\emph{The shape with one box in the second row.}
This is the only term for which the dimension estimate alone does not suffice. The extra $t$ copies enter through the ratio $p_1/p$.

Suppose $p_1>0$. Then $\lambda_1\ge2r-1$, $1\le h\le t+1$ and
$\mu_1\le r+1\le2r-1$. In each of $\lambda/\sigma_0$ and
$\lambda/\sigma_1$, when defined, the first-row boxes occupy columns
disjoint from the lower boxes. Since $f_{\mu/(1)}=f_\mu$ by removing
the initial box, choosing the entries below the first row gives
\[
 p_0=\binom th\frac{f_\mu}{f_\lambda},\qquad
 p_1=\binom t{h-1}\frac{f_\mu}{f_\lambda},\qquad
 \frac{p_1}{p}\le\frac{p_1}{p_0+p_1}=\frac{h}{t+1}.
\]
Here $\binom th=0$ if $h=t+1$. The product in~\eqref{eq:angular-hook} is at least $1-h/(\lambda_1+1)\ge1/4$. Hence
\[
 p_1\le4\frac{\binom t{h-1}}{\binom Mh}
 \le\frac{4h}{M}\left(\frac{t}{M-1}\right)^{h-1}
 \le\frac{4h}{M}\,2^{1-h}.
\]
The middle bound compares the $h-1$ factors in
$\binom t{h-1}/\binom{M-1}{h-1}$, with the empty product equal to one.
Since $h^2 2^{1-h}$ is bounded, $p_1^2/p\lesssim 1/[r(t+1)]$.
Substituting both estimates in~\eqref{eq:reservoir-mean} and using
$t+1\le2r$ proves the upper bound.
\end{proof}

\subsubsection{The second moment for the four-copy output}
\emph{Proof of Lemma~\ref{lem:group-general}, conclusion.}
For each $\nu$ retain $t=r$ extra copies, which is possible since $m+r\le n$. Tracing them out at the end recovers the original output, so this does not change $z$ or the outcome weights. Project onto the isotypic component indexed by $\omega$ and contract the first two groups with $K_U$. Before projecting the four remaining groups onto their symmetric subspaces, the operator on the $5r$ untouched copies is positive semidefinite and permutation invariant. Its trace $w(U)$ includes the factor $c_\nu f_{\lambda_\nu}/f_\omega$. Positivity follows by taking the partial transpose of the original input on the entire first group. Apply Lemma~\ref{lem:reservoir} to the normalized output, omitting outcomes of zero trace. The weight of the outcome $(\nu,U)$ is $\de\mathsf p(\nu,U)=w(U)p\,\de U$, so the contribution for fixed $\nu$ to $\int z^2\,\de\mathsf p$ is at most
\begin{equation}\label{eq:g-res}
 C r^{-4}\int w(U)\,\de U .
\end{equation}
It remains to bound this integral. Since $w(U)$ is the trace \emph{before} the four projections onto the symmetric subspaces, we can trace out all $5r$ untouched copies first. This leaves the same initial projection indexed by $\omega$ followed by the contraction with $K_U$ on the two groups, using $M=q+2r$ copies in total.

For the full input, $w(U)\ge0$. Individual Schur--Weyl sectors may contribute with either sign, so we first integrate and only then take absolute values. For a normalized state in each sector $\Lambda$ of this marginal, the averaged contribution of an intertwiner is bounded in modulus by
\[
 c_\nu\frac{f_{\lambda_\nu}f_\mu}{f_\Lambda}|a_\mu|,
 \qquad |\mu|=2r .
\]
By~\eqref{eq:qt-size} the ratio grows at most polynomially in $1+2r-\mu_1$, whereas $|a_\mu|$ decays exponentially in $2r-\mu_1$ by Lemma~\ref{lem:angular-bounds}. The number of intertwiners per sector is bounded in terms of $d$. Averaging over sectors shows that the integral in~\eqref{eq:g-res} is $O_d(1)$. Summing over the bounded number of indices $\nu$ gives $\int z^2\,\de\mathsf p=O_d(n^{-4})$, which together with~\eqref{eq:swap-variance} and $\int\pi\,\de\mathsf p=O_d(n^{-4})$ proves~\eqref{eq:g-mom}. For conditional inputs apply this estimate after normalization, multiply by their traces and integrate. This completes the proof of Lemma~\ref{lem:group-general}.\hfill$\square$

\section{Comparison with bounds from polynomial optimization}\label{app:comparison}

We assume $1\le a\le b$ and fixed local dimensions. The moment and duality identities used below are independent of the rate in Theorem~\ref{thm:main}.

\subsection{Restricting a certificate to the unit spheres}\label{app:restrict}
Let $H$ be a Hermitian contraction and $h$ its maximum expectation on unit product vectors. The polynomial $p_{hI-H}(u,v)$ is nonnegative by homogeneity, including on the entire cube of real and imaginary coordinates. On this cube $\norm u^2\le2d_A$ and $\norm v^2\le2d_B$, so $\norm{hI-H}_{\op}\le2$ gives $p_{hI-H}\le8d_A d_B$. By Blomenhofer et al.~\cite[Theorem~2.10]{Blomenhofer2026}, for all sufficiently large $r$ there is a certificate
\[
 p_{hI-H}+\varepsilon=\sigma_0+\sum_j(1-x_j^2)\sigma_j,\qquad
 0\le\varepsilon\le C_{d_A,d_B}r^{-4},
\]
where the $\sigma_j$ are sums of squares and each term has total degree at most $2r$. For $x_j$ in the block $u$, let $I_u$ index the real and imaginary coordinates of $u$. Then
\[
 (1-x_j^2)\sigma_j
 =\sum_{i\in I_u\setminus\{j\}} x_i^2\sigma_j
   -(\norm u^2-1)\sigma_j ,
\]
and similarly for $v$. Take $r=a\le b$ when $a$ is sufficiently large, using the trace-norm bound of two otherwise. Since $\deg\sigma_j\le2r-2$ for $j\ge1$, $L_X$ vanishes on the multiples of the sphere equations by Lemma~\ref{lem:moment}(ii). The remaining terms are squares of polynomials of degree at most $r$. If $X$ is PPT across all bipartitions, Lemma~\ref{lem:moment}(iii) gives $0\le L_X(p_{hI-H}+\varepsilon)=h-\Tr(H\rho)+\varepsilon$. The estimate is uniform over $H$, so duality gives $O(a^{-4})$ in trace norm. Proposition~\ref{prop:reduction} gives the same order under the balanced constraint by retaining a constant fraction of each block. Total degree alone does not justify choosing $r\asymp\sqrt{ab}$ when $b/a$ grows, since the degree in $u$ alone could exceed $a$.

For fixed $k,\ell$ the same argument applies to
\[
 p(u,v)=\langle u^{\otimes k}\otimes v^{\otimes\ell},(hI-H)
            u^{\otimes k}\otimes v^{\otimes\ell}\rangle,
\]
where $H$ is a Hermitian contraction on the retained copies and $h$ is its maximum expectation on vectors $u^{\otimes k}\otimes v^{\otimes\ell}$ with $\norm u=\norm v=1$. The degree and supremum norm on the cube remain bounded. By definition, $L_X(p)=h-\Tr(HX_{k,\ell})$. Duality gives a trace-norm error of $O(a^{-4})$ for the de Finetti approximation in~\eqref{eq:df-approx} with $\mu$ supported on pairs of pure states. For $a=b$ this recovers the Bose-symmetric PPT upper bound in Theorem~\ref{thm:retained}.

\lead{Two copies of a single system.}
For a Hermitian contraction $H$ on $(\C^d)^{\otimes2}$, let $h$ be its maximum expectation on $z^{\otimes2}$ with $\norm z=1$. For sufficiently large $n$, apply the same cube argument to $p(z)=\langle z^{\otimes2},(hI-H)z^{\otimes2}\rangle$ with $r=n$. On the unit sphere, $p+\varepsilon$ is a sum of squares of real polynomials of degree at most $n$ in the real and imaginary coordinates of $z$, with $\varepsilon=O_d(n^{-4})$. Averaging over $z$ and $-z$ separates the even and odd parts of each square. For any factor $q$ of parity opposite to $n$, replace $q^2$ by $\sum_j(x_jq)^2$ on the sphere, where $x_j$ range over the real and imaginary coordinates of $z$. All factors now have the parity of $n$ and degree at most $n$. Homogenizing them to degree $n$ with powers of $\norm z^2$ gives a sum-of-squares representation of
\[
  \norm z^{2(n-2)}\bigl(p(z)+\varepsilon\norm z^4\bigr).
\]
By Britz and Laurent~\cite[Theorem~4.1]{BritzLaurent} at $t=n-1$, $(h+\varepsilon)I-H$ belongs to the dual cone. Hence $\Tr(HY_2)\le h+\varepsilon$ for the marginals in Section~\ref{sec:retained-lower}. Trace-norm duality gives the claimed upper bound, even for mixtures of tensor squares of pure states.

\subsection{Embedding the Choi--Lam quartic}\label{app:embed}
For $d_A,d_B\ge4$, use half the Choi witness~\cite{Choi1975} extended by zero (indices modulo three),
\[
 V=\tfrac12\left[\sum_{i=0}^2(2\proj{ii}+\proj{i,i+1})-\proj\Omega\right],
 \qquad \ket\Omega=\sum_{i=0}^2\ket{ii}.
\]
It is a contraction with minimum product expectation zero. Let $\varepsilon$ be the least shift such that $p_V+\varepsilon\in\Sigma_{a,b}$. Thus, on the two unit spheres, $p_V+\varepsilon$ is a sum of squares of real polynomials homogeneous of degree $a$ in the real and imaginary parts of $u$ and degree $b$ in those of $v$. Corollary~\ref{cor:sos}, applied to $-V$, gives $\db{\all}{a,b}\ge\varepsilon$.

Set $P=w^4+x^2y^2+y^2z^2+z^2x^2-4wxyz$. In the preordering $T$ of $[-1,1]^4$, certificates are sums of squares multiplied by products of distinct factors from $1-w^2,1-x^2,1-y^2,1-z^2$, including the empty product. By~\cite[Example~2.16 and Theorem~2.17]{Blomenhofer2026}, there are $c>0$ and an integer $r_0\ge1$ such that a certificate $P+\eta\in T$ of degree at most $2r$ requires $\eta\ge c r^{-4}$ for $r\ge r_0$. Since a certificate of degree at most $2r$ is also admissible at level $\max\{r,r_0\}$, we have $\eta\ge c\max\{r,r_0\}^{-4}\ge c r_0^{-4}r^{-4}$ for every integer $r\ge1$.

On the cube set $u'=(w,x,y)/\sqrt6$ and $v'=(x,w,z)/\sqrt6$. Append fourth coordinates $\pm\sqrt{1-\norm{u'}^2}$ and $\pm\sqrt{1-\norm{v'}^2}$ independently and set any remaining coordinates to zero. Substitution in~\eqref{eq:choi} gives $p_V=P/72$. Both radicands belong to $T$, each being a positive constant plus a sum of scaled cube constraints.

Average the certificate for $p_V+\varepsilon$ over the four sign choices. For each polynomial being squared, separate its four parity classes in the appended coordinates. Cross terms vanish under the average. Each surviving square is a polynomial square times either, both or neither of the radicands. Repeated cube factors can be absorbed into the squares. This gives $P+72\varepsilon\in T$ in degree at most $2(a+b)$, hence $\varepsilon\gtrsim(a+b)^{-4}$.

\subsection{An additional rescaling for unequal copy counts}\label{app:weighted}
The embedding in Appendix~\ref{app:embed} gives the fourth-order lower bound recorded in Table~\ref{tab:compare}. We now modify the first vector to make use of the difference between $a$ and $b$. With the same witness $V$, we obtain $\varepsilon\gtrsim a^{-2}b^{-2}$ when $d_A,d_B\ge4$.

Choose the largest odd integer $m\le b/a$, so $b/(3a)\le m\le b/a$. Write
\[
 q=3w^2+x^2+y^2+z^2,\quad t=q/6,\quad \theta=\arcsin\sqrt t,\quad
 f(t)=\frac{\sin(m\theta)}{\sin\theta},\quad
 g(t)=\frac{\cos(m\theta)}{\cos\theta}.
\]
Both quotients extend to polynomials in $t$ of degree at most $(m-1)/2$ by the multiple-angle formulas. Replace $u'$ by $f(t)(w,x,y)/\sqrt6$ and keep $v'$ unchanged. The new radicand belongs to $T$ since
\[
 1-\norm{u'}^2=(1-t)g(t)^2+f(t)^2(2w^2+z^2)/6
\]
and $1-t$ is a positive linear combination of the cube constraints. Each coordinate of $u'$ has degree at most $m$ and the radicand has a certificate of degree at most $2m$. The sign average now gives
\[
 f(t)^2P+72\varepsilon\in T\qquad\text{in degree at most }2(am+b)\le4b.
\]
To replace $f(t)^2$ by $m^2$, expand both sides of the identity
\[
 qP=3(w^3-xyz)^2+
 \sum_{\mathrm{cyc}(x,y,z)}
 \left[(w^2x-wyz)^2+(xy^2-wyz)^2+(xz^2-wyz)^2\right].
\]
In particular $tP$ is a sum of squares. Taking the squared modulus of $\sum_{j=0}^{m-1}\mathrm{e}^{2ij\theta}$ yields
\[
 m^2-f(t)^2=4\sum_{j=1}^{m-1}(m-j)\sin^2(j\theta).
\]
Each sine square is $t$ times a polynomial square for odd $j$, and $t(1-t)$ times a polynomial square for even $j$. Thus $(m^2-f^2)P\in T$ in degree $O(m)$. Adding this certificate and dividing by $m^2$ gives $P+72\varepsilon/m^2\in T$ in degree $O(b)$. The lower bound of~\cite[Theorem~2.17]{Blomenhofer2026} now gives $\varepsilon\gtrsim m^2b^{-4}\asymp a^{-2}b^{-2}$.

\subsection{A one-sided estimate for an arbitrary split}\label{app:jacobicomp}
Let $X$ be a Bose-symmetric extension of $\rho_{AB}$ to $A\otimes B^{\otimes n}$. We adapt the measurement argument of Navascu\'es et al.~\cite[Section~VI and Appendix~A]{Navascues2009PRA}. Assume $X$ is PPT across a cut splitting the copies of $B$. Take the complementary transpose if necessary to exclude the reference system $A$. Let $s$ copies of $B$ be transposed, $0<s<n$, and write $h=\min(s,n-s)$ and $d=d_B\ge2$.

Put $z=|\braket cu|^2$ for unit vectors $c,u\in\C^d$. For a real polynomial $Q$ of degree at most $h$ use the amplitude $\braket cu^{n-2h}Q(z)$, conjugated if $s>n/2$. Inserting powers of $\norm u^2$ makes it homogeneous of bidegree $(n-s,s)$ in $(u,\bar u)$. Hence it is a linear functional on $u^{\otimes(n-s)}\otimes\bar u^{\otimes s}$. Contract the partially transposed extension against that functional and its adjoint, prepare $\proj c$, and integrate over uniform $c$. For $Q\ne0$, normalize so the squared amplitude integrates to one for every unit $u$. The conditional operators on $A$ are positive by PPT, so this gives a separable output.

On $(\proj u)^{\otimes n}$ the resulting map on the $B$ systems, including the transpose, yields $(1-\lambda)\proj u+\lambda I/d$ by unitary covariance, with $\lambda=d\,\E(1-z)/(d-1)$. The density of $z$ is proportional to $z^{n-2h}(1-z)^{d-2}Q(z)^2$. Projectors onto tensor powers span the Hermitian operators on the symmetric subspace by polarization. Thus on $X$ the output is $(1-\lambda)\rho_{AB}+\lambda\rho_A\otimes I/d$ and its error is at most $2\lambda$.

Set $t=1-z$ and let $\tau$ be the smallest zero of $J(t)=P_{h+1}^{(d-2,n-2h)}(1-2t)$. Choose the polynomial $Q$ by $Q(1-t)=J(t)/(t-\tau)$. Then $\E(t-\tau)=0$, since $(t-\tau)Q(1-t)^2=J(t)Q(1-t)$ and $J$ is orthogonal to polynomials of degree at most $h$ for the weight $t^{d-2}(1-t)^{n-2h}$. Thus $\E(1-z)=\tau$. Writing $t_i$ for the zeros, the coefficients of $t,t^2$ in $J(t)/J(0)$ are $-S$ and $S h(n-h+d+1)/(2d)$, respectively, by the Jacobi polynomial expansion. Comparing with $\prod_i(1-t/t_i)$ gives
\[
 S=\sum_i t_i^{-1}=\frac{(h+1)(n-h+d)}{d-1},\qquad
 \sum_i t_i^{-2}=\frac{S(S+d+n-2h)}d .
\]
Hence $\min_i t_i\le S/\sum_i t_i^{-2}\le d/S=O_d((nh)^{-1})$. This estimate is uniform even when the second Jacobi parameter grows with $n$.
\par

\clearpage
\normalsize
\renewcommand{\titlemark}{Supplementary proofs and constructions}
\pdfbookmark[0]{Supplementary proofs and constructions}{part-supplement}%
\setcounter{section}{0}
\setcounter{subsection}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\makeatletter
\renewcommand*\l@section{\vspace{1.7pt}\@dottedtocline{1}{0em}{2.4em}}
\renewcommand{\addtocontents}[2]{\paperaddtocontents{stc}{#2}}
\renewcommand{\tableofcontents}{\section*{\contentsname}\@starttoc{stc}}
\makeatother
\thispagestyle{empty}
\noindent{\small\itshape Hexagon v3\hfill 15 December 2026\par}
\vspace{14pt}
{\raggedright\fontsize{20}{22.5}\selectfont\bfseries Supplementary proofs and constructions\par}
\vspace{6pt}
\noindent{\itshape Supplement to \emph{\papertitle}\par}
\vspace{10pt}
\noindent{\large\bfseries Julius A. Zeiss and Mario Berta}\par
\vspace{10pt}

\begingroup
\small
\hypersetup{linkcolor=black}
\pdfbookmark[1]{Contents}{suppcontents}
\tableofcontents
\endgroup

\medskip
\noindent
Sections~\ref{sup:interpolation} and~\ref{sup:explicit} give an explicit lower bound for Theorem~B. Section~\ref{app:wick} completes Theorem~9.1 for general $h$ and for the additional Alice--Bob constraint. Sections~\ref{app:cubic-realization} and~\ref{sup:completion} give alternative proofs of Lemma~3.5 and Theorem~7.2. Numbers without the prefix S refer to the main paper.

\subsection*{The lower bound in Theorem B}
\noindent Suppose $A\otimes B$ admits entangled states with positive partial transpose (PPT). For all $a,b\ge1$ we construct a Bose-symmetric state $X$ on $A^{\otimes a}\otimes B^{\otimes b}$, PPT across every bipartition, such that
\[
 \left\|X_{A_1B_1}-\int\sigma_A\otimes\tau_B\,\de\mu(\sigma,\tau)\right\|_1\ge\frac{10^{-36}}{208a^2b^2}
\]
for every probability measure $\mu$ on pairs of local density operators. The integral ranges over precisely the separable states $\Sep(A:B)$ as $\mu$ varies. We use the full trace norm $\norm{Y}_1=\Tr\sqrt{Y^* Y}$.

We write $X$ as a real linear combination of $O(ab)$ projectors onto vectors $u^{\otimes a}\otimes v^{\otimes b}$. This ensures Bose symmetry, that is, support on $\Sym^a(A)\otimes\Sym^b(B)$. Some coefficients must be negative, since otherwise $X_{A_1B_1}$ would be separable. The main difficulty is to keep $X$ and all its partial transposes positive semidefinite while making an entanglement witness negative on the marginal.

For a Hermitian operator $W$ write $p_W(u,v)=\langle u\otimes v,W(u\otimes v)\rangle$. We call $W$ block-positive if $p_W(u,v)\ge0$ for all $u,v$. A partial transpose in a fixed product basis conjugates the corresponding factors of each product projector. Thus every quadratic form of the partially transposed operator is a weighted sum of squared moduli. A single positive measure added to the signed weights will ensure that all these sums are nonnegative.

\section{Interpolation and positivity on squares}\label{sup:interpolation}
Our initial signed measure is nonnegative on squares of functions that are affine in each local variable separately. To use it for higher-degree polynomials, we first represent the first-order Taylor polynomial in each variable by a signed measure on a circle. We then construct a positive measure that compensates for the Taylor remainder.

\subsection{Interpolation on the unit circle}

For a finite signed measure $D$, write $D(q)=\int q\,\de D$ and denote its weighted total variation by $|D|_w=\int w\,\de|D|$. Let $\delta_u$ be the unit point mass at $u$.

\begin{lem}\label{lem:three-interpolation}
Let $n\ge1$, $0<\eta\le1/64$ and $r=\eta/n$. On the real unit circle set $w_r(u)=(u_0^2+u_1^2/r^2)^{1/2}$. For $|x|\le1$, put $E_x=\delta_{(\sqrt{1-r^2x^2},rx)}$. There is a finitely supported signed measure $D_x$ with $|D_x|_{w_r}\le61\eta$ such that every real homogeneous polynomial $q$ of degree $n$ satisfies
\[
 (E_x-D_x)(q)=q(1,0)+rx\,\partial_2 q(1,0),
\]
where $\partial_2$ differentiates in the second coordinate.
\end{lem}

\begin{proof}
Put $u(t)=(\cos t,\sin t)$, $G(t)=q(u(t))$, $\theta=\arcsin(rx)$, and take $h(t)=1$ for even $n$ and $h(t)=\cos t$ for odd $n$.
Then
\[
 U(t)=\frac{G(t)-h(t)G(0)}{\sin t}
\]
extends to a trigonometric polynomial of degree at most $n-1$, with $U(0)=G'(0)$. Indeed all monomials containing the second coordinate are divisible by $\sin t$, and $\cos^n t-h(t)$ is divisible by $\sin^2 t$ by parity.
The difference between $E_x(q)$ and the first-order expression in the lemma is
\[
 (h(\theta)-1)G(0)+\sin\theta\,\bigl(U(\theta)-U(0)\bigr).
\]

Set $M=4n$, $t_j=2\pi(j+1/2)/M$ for $0\le j<M$, and
\[
 S_p(t)=\sum_{k=0}^{p-1} \mathrm{e}^{ikt},\quad
 F_p(t)=|S_p(t)|^2/p,\quad V_n=2F_{2n}-F_n,\quad
 c_j=\frac{V_n(\theta-t_j)-V_n(-t_j)}{M}.
\]
The Fourier coefficients of $V_n$ equal one for $|k|\le n$ and vanish for $|k|\ge2n$. Hence convolution with $V_n$ reproduces $U$. Since $V_n(t-\cdot)U(\cdot)$ has trigonometric degree less than $M$, its integral against normalized arc length equals its average over the grid. Subtracting the formulas at $t=\theta$ and $t=0$ gives $U(\theta)-U(0)=\sum_j c_j U(t_j)$.

For $p\le2n$, discrete Fourier orthogonality on any translate of the grid gives averages $p$ and $\sum_{k=0}^{p-1}k^2\le p^3$ for $|S_p|^2$ and $|S'_p|^2$, respectively. Cauchy--Schwarz bounds the average of $|F'_p|$ by $2p$. The average of $|V'_n|$ is therefore at most $10n$. Integrating from $0$ to $\theta$ gives $\sum_j|c_j|\le10n|\theta|$.

We may therefore take
\[
 D_x=(h(\theta)-1)\delta_{u(0)}
      +\sin\theta\sum_j c_j
        \frac{\delta_{u(t_j)}-h(t_j)\delta_{u(0)}}{\sin t_j}.
\]
Since $|\sin t_j|\ge1/(2n)$ and $w_r(u(t))\le1+|\sin t|/r$, the weighted total variation of the signed measure in each quotient is at most $1/r+4n\le3/r$.
Using $|\theta|\le2r$ gives $|D_x|_{w_r}\le2r^2+60nr\le61\eta$.
\end{proof}

\subsection{A positive measure that bounds the error on squares}

The next lemma bounds the difference $E_z(q)^2-A_z(q)^2$ in terms of $E_z-A_z$. The same correction works for every function $q$ in the given class.

\begin{lem}\label{lem:correct}
Let $z$ range over a finite index set. For each $z$, let $E_z$ be a unit point mass and $A_z$ a finitely supported signed measure on the same space. Let $l_z$ be real weights with $\sum_z l_z=1$, and let $w\ge1$ be a weight function. Suppose that $\sum_z l_z A_z(q)^2\ge0$ for every $q$ in a given class of real-valued functions. Set
\[
 D_z=E_z-A_z,\qquad B_z=E_z+A_z,\qquad d_z=|D_z|_w,\qquad b_z=|B_z|_w ,
\]
using the weighted total variation from Lemma~\ref{lem:three-interpolation}. Define
\[
 \de\nu_z=\frac{b_z\,\de|D_z|+d_z\,\de|B_z|}{2w},
 \qquad \nu=\sum_z |l_z|\nu_z,\qquad \Lambda=\sum_z l_z E_z+\nu.
\]
Then $\Lambda(q^2)\ge0$ for all such $q$, $\nu(w^2)=\sum_z |l_z|d_z b_z$ and $1\le\Lambda(1)\le1+\nu(w^2)$.
\end{lem}
\begin{proof}
Weighted Cauchy--Schwarz gives $|D_z(q)|^2\le d_z\int (q^2/w)\,\de|D_z|$ and the analogous estimate for $B_z$. Taking the product and using the arithmetic--geometric mean inequality yields
\[
 |E_z(q^2)-A_z(q)^2|=|D_z(q)B_z(q)|\le\nu_z(q^2).
\]
The equality uses the fact that $E_z$ is a point mass, so $E_z(q^2)=E_z(q)^2$. Summing the inequalities with weights $|l_z|$ gives $\Lambda(q^2)\ge\sum_z l_z A_z(q)^2$. Integrating $w^2$ against $\nu$ yields the stated identity for $\nu(w^2)$. The bounds on $\Lambda(1)$ follow from $w\ge1$ and $\sum_z l_z=1$.
\end{proof}

\section{Explicit PPT Bose-symmetric extensions}\label{sup:explicit}
\begin{proposition}\label{prop:explicit}
Suppose that, after possibly interchanging $A$ and $B$, either $\dim A,\dim B\ge3$ or $\dim A\ge4$ and $\dim B\ge2$. For every $a,b\ge1$ there is an explicit Bose-symmetric state $X$ on $A^{\otimes a}\otimes B^{\otimes b}$, PPT across every bipartition, whose marginal $\rho=X_{A_1B_1}$ satisfies
\[
 \inf_{\sigma\in\Sep(A:B)}\norm{\rho-\sigma}_1
 \ \ge\ \frac{10^{-36}}{208\,a^2b^2}.
\]
The extension $X$ is a real linear combination of $O(ab)$ projectors of the form $\proj u^{\otimes a}\otimes\proj v^{\otimes b}$ for unit vectors $u,v$.
\end{proposition}

We first reduce the proof to finding two signed measures independent of $a,b$, one in dimension $3\times3$ and one in dimension $4\times2$. Sections~\ref{app:inputgrids} and~\ref{supp-app:lower-filter} construct them from rank-one matrices.

\subsection{Affine approximation on each local sphere}
\label{app:bernstein}

Fix $0<\eta\le1/64$ and put $r=\eta/a$, $s=\eta/b$.
Let $\xi$ and $\zeta$ be vectors of norm at most one in the orthogonal complements of the first basis vectors of $A$ and $B$, respectively. Set
\[
 F_r=\diag(r,1,\ldots,1),\qquad u_\xi=(\sqrt{1-r^2\norm{\xi}^2},r\xi).
\]
Define $F_s,v_\zeta$ analogously. We treat complex coordinates as pairs of real coordinates. The vectors $u_\xi,v_\zeta$ lie in spherical caps around the respective first basis vectors. On the full product of unit spheres, put
\[
 w_r(u)=\norm{F_r u}/r,\quad w_s(v)=\norm{F_s v}/s,\quad
 w=w_r w_s .
\]
For $\xi\ne0$, apply Lemma~\ref{lem:three-interpolation} with $n=a$ and $x=\norm{\xi}$ on the circle parametrized by $(c,t)\mapsto(c,t\xi/\norm{\xi})$. This real linear map preserves the weight and sends the evaluation point to $u_\xi$. Pushing forward the measures gives $E_\xi=\delta_{u_\xi}$ and $D_\xi$ with $|D_\xi|_{w_r}\le61\eta$. With $e_0=(1,0,\ldots,0)$ and $A_\xi=E_\xi-D_\xi$ we have
\[
 A_\xi(q)=q(e_0)+r\,\mathrm Dq(e_0)[(0,\xi)]
\]
for every real homogeneous polynomial of degree $a$. At $\xi=0$ take $D_0=0$. Repeat the construction for $\zeta$ with $b,s$ in place of $a,r$.

For $z=(\xi,\zeta)$ write $E_z=E_\xi\otimes E_\zeta$ and $A_z=A_\xi\otimes A_\zeta$. For any real polynomial $q$ homogeneous of degrees $a,b$ in the two sets of variables, $z\mapsto A_z(q)$ is \emph{biaffine}, meaning affine in each of $\xi,\zeta$ separately over the reals. We have $|E_\xi|_{w_r}\le\sqrt2$ and $|A_\xi|_{w_r}\le\sqrt2+61\eta<3$, and likewise for $\zeta$. Applying these bounds to $E_z-A_z=D_\xi\otimes E_\zeta+A_\xi\otimes D_\zeta$ and $E_z+A_z=2E_z-(E_z-A_z)$ yields
\begin{equation}\label{eq:cap-variation}
 |E_z-A_z|_w\le300\eta,\qquad |E_z+A_z|_w\le4+300\eta .
\end{equation}

\subsection{Constructing the extension from a signed measure}
We can embed either construction into larger local spaces by local isometries, interchanging the parties if necessary and extending each witness by zero on the orthogonal complement of the image. We therefore work in $3\times3$ or $4\times2$.

Let $W$ be a block-positive Hermitian contraction and put $f(x,y)=p_W((1,x),(1,y))$. Take $x,y$ real in $3\times3$ and complex in $4\times2$. In each case we seek a finitely supported signed measure $\ell=\sum_z l_z\delta_z$ on the product of the unit balls, with $z=(x,y)$, such that
\begin{equation}\label{eq:fixed-rule}
 \begin{gathered}
 \ell(1)=1,\qquad \ell(P^2)\ge0\quad\text{for every real biaffine }P,\\
 \ell(f)=-\delta\le-1/52,\qquad T=\sum_z|l_z|<3000.
 \end{gathered}
\end{equation}
The first line will ensure positivity on squares after the correction in Lemma~\ref{lem:correct}. The second gives enough margin to keep the witness expectation negative.

\paragraph{Local filtering.}
Set $\eta=10^{-9}$ and use Section~\ref{app:bernstein} to transfer the weights to the two spheres, giving $\Lambda_0=\sum_z l_z\delta_{(u_x,v_y)}$. The filtered operator $V=(F_r\otimes F_s)W(F_r\otimes F_s)$ is again a block-positive contraction. The filters recover the original coordinates up to an error of order $\eta^2$. Indeed, $F_r u_x/r-(1,x)$ and $F_s v_y/s-(1,y)$ each have norm at most $\eta^2$. The corresponding product vectors differ by at most $2\sqrt2\,\eta^2$ and each has norm at most two. Hence
\[
 \left|p_V(u_x,v_y)/(r^2s^2)-f(x,y)\right|\le12\eta^2.
\]

Thus $\Lambda_0(p_V)/(r^2s^2)\le-\delta+12\eta^2 T$. On the full spheres $w\ge1$ and $|p_V|\le r^2s^2 w^2$. This explains the choice of weight. The change in the rescaled expectation upon adding a positive measure $\nu$ is at most $\nu(w^2)$.

\paragraph{Positivity under every partial transpose.}
For each real polynomial $q$ homogeneous of degree $a$ in the real and imaginary coordinates of $u$ and degree $b$ in those of $v$, $P(z)=A_z(q)$ is biaffine. Thus $\sum_z l_z A_z(q)^2=\ell(P^2)\ge0$ by~\eqref{eq:fixed-rule}. Apply Lemma~\ref{lem:correct} with $d_z\le300\eta$ and $b_z\le4+300\eta<9$ from~\eqref{eq:cap-variation}. The resulting measure $\Lambda=\Lambda_0+\nu$ satisfies
\[
 \Lambda(q^2)\ge0,\qquad
 \nu(w^2)\le2700\eta T,\qquad 1\le Z=\Lambda(1)\le1+2700\eta T<2 .
\]
Define the trace-one operator
\[
 X=Z^{-1}\int \proj u^{\otimes a}\otimes\proj v^{\otimes b}\,\de\Lambda(u,v).
\]
The support of $X$ lies in $\Sym^a(A)\otimes\Sym^b(B)$. For any subset $S$ of the copies, let $\Psi_S(u,v)$ be the vector obtained from $u^{\otimes a}\otimes v^{\otimes b}$ by conjugating the factors indexed by $S$ in the fixed product basis. For every vector $\psi$, put $q_S(u,v)=\braket{\psi}{\Psi_S(u,v)}$. Then
\[
 Z\langle\psi,X^{T_S}\psi\rangle
 =\Lambda(|q_S|^2)
 =\Lambda((\Re q_S)^2)+\Lambda((\Im q_S)^2)\ge0,
\]
since both real polynomials have these same degrees in $u$ and $v$. Taking $S=\varnothing$ proves that $X$ is a state. The argument works for complex local vectors even when $X^{T_S}\ne X$.

\paragraph{Distance to the separable states.}
For $\rho=X_{A_1B_1}$, the estimates on the two measures give
\[
 \frac{Z\Tr(V\rho)}{r^2s^2}
 =\frac{\Lambda(p_V)}{r^2s^2}
 \le-\delta+(12\eta^2+2700\eta)T\le-\delta/2.
\]
For every separable state $\sigma$, block positivity and $\norm V_{\op}\le1$ imply
\[
 \norm{\rho-\sigma}_1\ge\Tr(V(\sigma-\rho))\ge-\Tr(V\rho)
 \ge\delta r^2s^2/4\ge\frac{10^{-36}}{208\,a^2b^2},
\]
where we used $Z<2$ and $\delta\ge1/52$. Each point in the support of $\ell$ contributes at most $(4a+2)(4b+2)$ pairs of local vectors by the circle interpolation formula. Since the support size of $\ell$ is independent of $a,b$, it remains to verify~\eqref{eq:fixed-rule} in the two cases. The small value of $\eta$ simplifies the uniform bound but leads to severe cancellation in floating-point arithmetic.

\subsection{Signed measures from rank-one matrices}\label{app:inputgrids}

Write $x,y$ in real coordinates and set $x_0=y_0=1$. Put $h(x,y)=(1,x)\otimes(1,y)$. We construct a real symmetric matrix
\[
 H=\sum_j\lambda_j g_jg_j^\T,\qquad
 g_j=u_j\otimes v_j,\qquad H\succeq0,\qquad m=H_{00,00}>0,
\]
where the $\lambda_j$ can have either sign. We seek a signed measure $\ell$ on the product of the two unit balls with $\ell(hh^\T)=H/m$. This ensures $\ell(1)=1$ and $\ell(P^2)\ge0$ for every real biaffine $P$, since $P=c^\T h$ for some $c$.

For a real vector $u=(r,z)$ with $z\ne0$, choose $s$ with $\norm z\le s\le \sqrt2\norm z$ and set
\[
 \mu_u=(r^2-s^2)\delta_0+
      \frac{s^2+rs}{2}\delta_{z/s}+
      \frac{s^2-rs}{2}\delta_{-z/s}.
\]
For $z=0$ set $\mu_u=r^2\delta_0$. The zeroth, first and second moments of $\mu_u$ are $r^2,rz,zz^\T$. Its total variation satisfies
\[
 \norm{\mu_u}_{\rm TV}=|r^2-s^2|+\max\{s^2,|rs|\}
       \le 2(r^2+s^2)\le4\norm{u}^2
\]
when $z\ne0$, and the bound holds also for $z=0$. Thus we may take
\begin{equation}\label{eq:signed-inversion}
 \ell=\frac1m\sum_j\lambda_j\,\mu_{u_j}\otimes\mu_{v_j},
 \qquad T\le\frac{16}{m}\sum_j|\lambda_j|\,\norm{g_j}^2 .
\end{equation}
For rational input vectors the smallest power $(4/3)^k$, $k\in\mathbb Z$, greater than or equal to $\norm z$ is an admissible rational choice of $s$.

Let $\widehat f$ be the polynomial obtained by homogenizing $f$ to degree two in each group, using the initial coordinates of $u,v$. The moment identity gives
\[
 \ell(f)=\frac1m\sum_j\lambda_j\,\widehat f(u_j,v_j).
\]
In particular, we can evaluate the witness on vectors with initial coordinate zero before forming the signed measure.

\subsection{Two explicit moment matrices}\label{supp-app:lower-filter}

\paragraph{Real coordinates in dimension $3\times3$.}
Use the Choi witness~\cite{supp-Choi1975} with cyclic indices and $\ket\Omega=\sum_{i=0}^2\ket{ii}$. Put $P_\pm=\sum_i\proj{i,i\pm1}$ and
\[
 W_3=2\sum_i\proj{ii}+P_+-\proj\Omega,\qquad W=W_3/2 .
\]
The eigenvalues of $W_3$ on the span of the $\ket{ii}$ are $-1,2,2$ and the remaining eigenvalues are $0,1$. For block positivity, suppose all $u_j\ne0$ and put $d_j=2|u_j|^2+|u_{j-1}|^2$, $t_j=|u_{j-1}|^2/|u_j|^2$. The arithmetic--geometric mean inequality and $\prod_jt_j=1$ give
\[
 1-\sum_j\frac{|u_j|^2}{d_j}
 =1-\sum_j\frac1{2+t_j}
 =\frac{\sum_j t_j t_{j+1}-3}{\prod_j(2+t_j)}\ge0 .
\]
Cauchy--Schwarz yields $|\sum_j u_jv_j|^2\le\sum_j d_j|v_j|^2$, and continuity covers vanishing coordinates.

Take
\[
 H=\proj{\Omega}+\tfrac14P_++4P_-+\sum_{i\ne j}\ket{ij}\bra{ji}.
\]
The block on the $\ket{ii}$ is all ones and the three remaining blocks in cyclic order are $\left(\begin{smallmatrix}1/4&1\\1&4\end{smallmatrix}\right)$. Hence $H\succeq0$. Also $m=1$ and
\[
 \ell(f)=\Tr(WH)=\tfrac12(6+3/4-9)=-9/8.
\]
To apply~\eqref{eq:signed-inversion}, retain the diagonal of $H$ and write its off-diagonal part as $\sum_{i<j} S_{ij}\otimes S_{ij}$, where
\[
 S_{ij}=\ket i\bra j+\ket j\bra i
 =\tfrac12\big((e_i+e_j)(e_i+e_j)^\T-(e_i-e_j)(e_i-e_j)^\T\big).
\]
Expanding each tensor product gives the required rank-one terms, with
$\sum_j|\lambda_j|\norm{g_j}^2=3+3(1/4+4)+3\cdot4=111/4$.
Consequently $T\le444$. All local vectors are real, so every partial transpose fixes $X$.

\paragraph{Complex coordinates in dimension $4\times2$.}
We use the Ha--Kye witness~\cite{supp-Ha2016} in the coordinates of Fawzi~\cite[Appendix~A]{supp-Fawzi2021}. Define $p_{W_{4,2}}(u,v)=u^* M(v)u$ and write $\alpha=|v_1|^2$, $\beta=|v_2|^2$, $\gamma=v_1\bar v_2$. The Hermitian tridiagonal matrix $M$ has entries
\begin{align*}
 M_{11}&=4\alpha+3\beta-4\Re\gamma, & M_{12}&=2\bar\gamma-2\alpha,\\
 M_{22}&=2\alpha, & M_{23}&=\bar\gamma,\\
 M_{33}&=2\beta, & M_{34}&=-\beta-2\bar\gamma,\\
 M_{44}&=4\alpha+2\beta. &&
\end{align*}
For $v=(1,z)$ put $t=|z|^2$, $A=4+3t-4\Re z$ and $D=4+2t$. The leading two-by-two block is positive definite with determinant $D$. Its Schur complement equals $hh^*/D$ for $h=(-t-2z,D)^\T$. Homogeneity and continuity give block positivity. Take $W=W_{4,2}/8$. In lexicographic order, the absolute row sums of $L^{-1}W_{4,2}L$ for $L=\diag(3/2,1,\ldots,1)$ are $8,6,6,3,2,4,4,5$, respectively. As $W_{4,2}$ is Hermitian, $W$ is a contraction.

\paragraph{A linear relation among zeros.}
For the Ha--Kye zeros given in~\cite[Appendix~A, Eq.~(15)]{supp-Fawzi2021}, direct multiplication gives
\[
 Z(z)=\big(2z(1-z),zA,-D,-\bar z(2+z)\big)^\T,
 \qquad M(1,z)Z(z)=0 .
\]
For a complex vector $u$ with real first coordinate write
$[u]=(u_1,\Re u_2,\Im u_2,\ldots)^\T$. Use standard bases $(e_i)_{i=0}^6$ and $(b_j)_{j=0}^2$ in these real coordinates. For $z\in\C$ and $q\in\R$ put
\[
 U(z)=[\overline{Z_1(z)} Z(z)]\otimes[(1,z)],\qquad
 R(q)=[Z(q)]\otimes[(1,q)].
\]
Multiplication by $\overline{Z_1(z)}$ makes the first coordinate real. For $q=0,1$, using $Z(q)$ itself keeps the nonzero kernel vector.

Let $\varepsilon$ take the values $\pm1$ with equal probability. Form nine real product vectors
\begin{align*}
 (g_1,g_2,g_3,g_4)&=
 \big(U(\varepsilon i/2),U(2\varepsilon i),U(1+\varepsilon i/2),U(1+2\varepsilon i)\big),\\
 (g_5,g_6,g_7,g_8,g_9)&=
 \big(R(2),R(0),R(1),e_1\otimes b_1,e_2\otimes b_2\big).
\end{align*}
Each pair of factors is a zero of $\widehat f$. For the last two pairs this follows from $M_{22}=0$ at $v_1=0$. In contrast, $g_*=e_5\otimes b_0$ gives $\widehat f(e_5,b_0)=4/8=1/2$.
To find a linear relation, average the first four vectors over complex conjugation and solve for $g_*$ in the span of the resulting nine vectors. The coefficients
\[
 (c_1,\ldots,c_9)=\left(\tfrac25,-\tfrac3{320},-\tfrac7{15},
 \tfrac{13}{960},\tfrac1{16},\tfrac3{16},-\tfrac14,-\tfrac54,-\tfrac{79}{32}\right)
\]
satisfy
\begin{equation}\label{eq:zero-relation}
 \sum_{j=1}^9 c_j\,\E g_j=g_* .
\end{equation}
Indeed, writing $E_{ij}=e_i\otimes b_j$, averaging over conjugate pairs gives
\[
 \sum_{j=1}^4 c_j\,\E g_j
 =\tfrac14(E_{00}+2E_{01}-E_{10}+3E_{50}+E_{51})+\tfrac{79}{32}E_{22}.
\]
The next three terms sum to
$\tfrac14(-E_{00}-2E_{01}+E_{10}+5E_{11}+E_{50}-E_{51})$.
Adding the final two terms proves~\eqref{eq:zero-relation}.

This relation also gives a second proof of the obstruction in Section~4.2 of the main paper. If $f$ were a sum of squares of real biaffine polynomials, homogenizing each factor would give a linear form on $u\otimes v$. Each form would vanish on every realization of every $g_j$, hence on $g_*$ by~\eqref{eq:zero-relation}. This contradicts $\widehat f(e_5,b_0)=1/2$.

\paragraph{Positivity and normalization.}
Set
\[
 H=9\sum_{j=1}^9 c_j^2\,\E(g_j g_j^\T)-g_*g_*^\T .
\]
For every real vector $w$, Cauchy--Schwarz and~\eqref{eq:zero-relation} give
\[
 (w^\T g_*)^2
 =\left(\sum_{j=1}^9 c_j\,\E(w^\T g_j)\right)^2
 \le9\sum_{j=1}^9 c_j^2\,\E\big((w^\T g_j)^2\big).
\]
Hence $H\succeq0$. The $00$ coordinates of $c_j g_j$ for $j=1,\ldots,5$ are
$1/2,-3/4,-7/12,13/12,-1/4$ and all remaining $00$ coordinates vanish. Therefore $m=43/2$. Only the negative term contributes to the witness, giving
\[
 \ell(f)=-\frac1{2m}=-\frac1{43}.
\]
For completeness, the nine squared norms $\norm{c_jg_j}^2$ are
\[
 \frac{1805}{256},\quad45,\quad\frac{227801}{5120},\quad
 \frac{123877}{960},\quad\frac{75}{8},\quad\frac9{16},\quad
 \frac{27}{4},\quad\frac{25}{16},\quad\frac{6241}{1024}.
\]
Their sum is $383887/1536<250$. By~\eqref{eq:signed-inversion},
$T\le16(9\cdot250+1)/(43/2)<1700$. This verifies~\eqref{eq:fixed-rule} in the second case and proves Proposition~\ref{prop:explicit}.

\paragraph{Checking the identities.}
The optional script \texttt{check\_CMP\_certificate\_v33.py} verifies the two decompositions, the kernel vectors, the linear relation, the normalizations and the signed measures using rational arithmetic. It runs with Python 3.9 or later and the standard library.

\section{Partial transposition on a bounded number of copies}\label{app:wick}

In Section~9 of the main paper, a permutation-invariant extension in $5\times4$ remains PPT on each of Alice's copies separately. We show why transposing two copies breaks this example, then modify the matrices to allow every subset of at most $h$ copies. For any fixed $h\ge1$ the new construction has local dimensions $O(h^2)$ and trace-norm distance at least $c/(h^2\max(a,b))$ from separability on the retained pair. We end with a $6\times5$ example for $h=1$ that also satisfies PPT across the Alice--Bob bipartition.

\lead{Notation from Sections~9.1 and~9.2.}
Take $n=\max(a,b)$ and let $U=\C^k$, $E=\C^d$. Alice's space is $U\oplus E$ and Bob's is $\C\oplus E$. Let $y,\xi$ be the formal complex vectors of Section~9.1, with diagonal second moments $I,V$ respectively and all higher moments determined by Wick's formula. Put $w=\bar y+\xi$, $z=(y,w)$ and $\delta^2=t/n$. For real $d\times d$ matrices $C_i,D_i$ with $C_i^\T D_j$ skew-symmetric, set
\[
 x_i=-C_i y-D_iw,\qquad
 P=\frac1k\sum_{i=1}^k\proj{e_i\oplus\delta x_i},\qquad Q=\proj{1\oplus\delta y}.
\]
As in~(9.3), the unnormalized extension is $X_n=\Lambda(P^{\otimes n}\otimes Q^{\otimes n})$. We use the witness $W$ from~(9.4), whose expectation on $P\otimes Q$ is $\delta^2 F$ with $F=k^{-1}\sum_i\norm{D_i\xi}^2$. The residual covariances from~(9.6) are
\[
 K_{ij}=C_i V(I+V)^{-1}C_j^\T+D_iVD_j^\T,\qquad H=\sum_i K_{ii}.
\]
For a single transposed copy, $H\succeq0$ suffices. For several copies the individual blocks $K_{ij}$ also enter.

\subsection{Failure of the two-copy PPT test}\label{sup:failure}
Write $J_{ij}=\ketbra ij-\ketbra ji$. The matrices in~(9.8) are
\[
 k=2,\qquad C_1=\tfrac45J_{12},\quad C_2=\tfrac45J_{13},\quad
 D_1=I_3,\quad D_2=0,\quad V=\tfrac1{100}\diag(1,-3/5,-3/5).
\]
For this example $X_n^{T_{A_1A_2}}$ has a negative eigenvalue for every $n\ge3$. Write $f_j$ for the basis vectors of $E$, $b_0,b_1,b_2,b_3$ for Bob's basis vectors, and $\gamma=4/5$. On $A_1 A_2 A_3 B_1$ take the unnormalized vector
\begin{align*}
 \psi={}&\ket{f_3 e_1 e_1 b_0}+\ket{e_1 f_3 e_1 b_0}+2\ket{e_1 e_1 e_1 b_3}\\
 &+\gamma(\ket{e_1 e_2}+\ket{e_2 e_1})
 \otimes(\ket{f_1 b_0}+\gamma\ket{e_1 b_2}+\gamma\ket{e_2 b_3}).
\end{align*}
Extend $\psi$ by $e_1$ on each remaining copy of Alice's system and $b_0$ on each remaining copy of Bob's system. In the expansion of~(9.3), contraction with the last parenthesis gives either $x_{1,1}+\gamma y_2=-w_1$ or $x_{2,1}+\gamma y_3=0$, up to the factor $\delta$, according to the index on $A_3$. Only the index triples $111,121,211$ on Alice's first three copies contribute. Their amplitudes are $-2\delta\bar\xi_3,-\gamma\delta\xi_1,-\gamma\delta\xi_1$, respectively. Hence
\[
 \bra\psi X_n^{T_{A_1 A_2}}\ket\psi
 =\frac{\delta^2}{2^n}(4v_3+2\gamma^2 v_1)
 =-\frac{7\delta^2}{625\cdot2^n}<0 .
\]

\subsection{A sufficient condition for positivity of the partial transpose}
Fix $1\le s\le\min(h,n)$. By permutation invariance we may transpose the copies of Alice indexed by $[s]=\{1,\ldots,s\}$. A residual at one position can pair with a residual at another position in the conjugate Wick product. We collect these terms in a matrix and bound the off-diagonal contributions by decomposing the pairings into paths and cycles. In the Wick expansion of an amplitude, let $I\subseteq[s]$ record the positions of the residuals. Write $I^c=[s]\setminus I$. For $0\le l\le s$ we collect the contributions with $l$ residuals in a matrix $G_{s,l}$ acting on
\[
 \bigoplus_{\substack{I\subseteq[s]\\|I|=l}} E^{\otimes I}\otimes U^{\otimes I^c}.
\]
In block $(I,J)$, a row is indexed by $(e_I,u_{I^c})$ and a column by $(f_J,v_{J^c})$. Here $e,f$ index basis vectors of $E$ and $u,v$ index basis vectors of $U$. Define the corresponding entry to be
\begin{equation}\label{eq:wick-graph}
 \sum_{\substack{a\in[k]^s\\a_{I^c}=u_{I^c},\ a_{J^c}=v_{J^c}}}
  \ \sum_{\pi:I\to J\ {\rm bijective}}
  \ \prod_{i\in I}(K_{a_i,a_{\pi(i)}})_{e_i,f_{\pi(i)}} .
\end{equation}
The outer sum runs over the indices of the $s$ copies in the expansion of $P^{\otimes s}$. The inner sum pairs the residuals on $I$ with those on $J$. For $l=0$ we obtain the identity, and $G_{1,1}=H$. For $s=2$, $l=1$, the single residual can occur on either copy. Ordering the summands as $E\otimes U,\ U\otimes E$ gives
\[
 G_{2,1}=\begin{pmatrix}H\otimes I_U & M\\ M^*&I_U\otimes H\end{pmatrix},
 \qquad M_{(e,u),(v,f)}=(K_{v,u})_{ef}.
\]
In the upper right block the constraints fix $a_1=v$ and $a_2=u$. Hence the individual $K_{v,u}$ enter this block even though the diagonal blocks depend only on $H=\sum_i K_{ii}$.

\begin{lem}\label{lem:wick-gram}
If $G_{s,l}\succeq0$ for all $0\le l\le s$, then $X_n$ in~(9.3) is PPT with respect to any subset of $s$ of Alice's copies whenever $n\ge s$.
\end{lem}
\begin{proof}
Fix the indices in the expansion of $P^{\otimes n}$ on Alice's untransposed copies. For the remaining indices $a\in[k]^s$, the analogue of the amplitude in~(9.5) is
\[
 \sum_{I\subseteq[s]}\sum_{e_I}
  f_{I,e_I,a_{I^c}}(z)\prod_{i\in I}\bar x_{a_i,e_i},
\]
where the coefficients $f$ are holomorphic polynomials. Expand in Wick products and decompose each unpaired antiholomorphic factor inside its Wick product as in Section~9.2. Regroup the terms by the positions of the residuals, writing $I$ again for this possibly smaller set, and by the number $p$ of remaining holomorphic factors.

The coefficient of each such term depends on $e_I$, $a_{I^c}$ and the holomorphic indices, but is independent of $a_I$. Indeed, at a position in $I$ the original factor contributes its residual without any internal pairing. All dependence on the corresponding $a_i$ remains in that residual. At every other position the coefficient may depend on $a_i$.

In the squared modulus, residuals pair only with residuals in the conjugate Wick product, and holomorphic factors pair only with conjugates of holomorphic factors. The two Wick products must therefore have the same $(l,p)$, where $l=|I|$. Summing over $a$, we obtain precisely~\eqref{eq:wick-graph} for the residual pairings. The holomorphic pairings give $p!A^{\otimes p}$ on symmetric tensors. Each $(l,p)$ thus contributes a quadratic form of $G_{s,l}\otimes(p!A^{\otimes p})$, which is nonnegative by hypothesis and~(9.2).
\end{proof}

\subsection{Choice of the local matrices}
We retain the three-dimensional matrices in~(9.8) and introduce two auxiliary factors, one for each of the two terms in~(9.6). For a positive integer $r$ set $E=\C^3\otimes\C^r\otimes\C^r$, $d=3r^2$, and put
\[
 V=V_0\otimes I_r\otimes I_r,\qquad
 V_0=\tfrac1{100}\diag(1,-3/5,-3/5).
\]
Let $(S_a)_a$ be a Hilbert--Schmidt orthonormal basis of the real symmetric $r\times r$ matrices. Writing the orthogonal projection onto this space in coordinates and contracting two indices gives
\begin{equation}\label{eq:wick-sym}
 \sum_a(S_a)_{ij}(S_a)_{kl}
     =\tfrac12(\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk}),\qquad
 \sum_a S_a S_a^\T=\tfrac{r+1}2 I_r.
\end{equation}
Index the $k=3r(r+1)/2$ basis vectors of $U$ by $(b,a)$, where $b\in\{1,2,3\}$ and $a$ labels the basis matrix $S_a$. With $R_1=\tfrac45J_{12}$ and $R_2=\tfrac45J_{13}$ set
\[
 \mathTable
 \begin{array}{@{\hspace{.85em}}ccc@{\hspace{.85em}}}
 \toprule
     & C_{(b,a)}&D_{(b,a)}\\\midrule
 b=1,2 & R_b\otimes S_a\otimes I_r&0\\
 b=3 &0&I_3\otimes I_r\otimes S_a\\
 \bottomrule
 \end{array}
\]
The only possibly nonzero products $C_i^\T D_j$ have a skew-symmetric factor $R_b^\T$ and two symmetric factors, so they are skew-symmetric. Since $\sum_i D_i^\T D_i=(r+1)I_d/2$ and $\Tr V<0$, equation~(9.4) gives $\Lambda(F)<0$. By~(9.6) and~\eqref{eq:wick-sym},
\[
 H=\frac{r+1}{2}H_0\otimes I_r\otimes I_r,\qquad
 H_0=\diag(113/49700,17/50500,17/50500).
\]
Thus $H\succ0$ for every $r$. We next show that choosing $r$ proportional to $h$ makes every $G_{s,l}$ with $s\le h$ positive semidefinite.

\subsection{Operator norm bounds for the Wick pairings}
Since $H\succ0$, we may normalize each $G_{s,l}$ by an invertible congruence. On the summand indexed by $I$, apply $H^{-1/2}$ to each factor indexed by $I$. This replaces $K_{ij}$ by $\widehat K_{ij}=H^{-1/2}K_{ij}H^{-1/2}$. At a fixed point $\pi(i)=i$, summation over $a_i$ gives $\sum_j\widehat K_{jj}=I_E$. Thus the identity bijections contribute the identity on the direct sum.

\lead{Paths and cycles.}
Draw an edge from $i$ to $\pi(i)$ for each $i\in I$. Every vertex in $[s]$ has at most one incoming and one outgoing edge. Hence each component containing an edge is a directed path or cycle. Vertices outside $I\cup J$ contribute identities on $U$. Since the sum over indices in~\eqref{eq:wick-graph} factors over connected components, the corresponding operator is a tensor product after reordering the factors. We show that for some absolute $C\ge1$ a path of $p$ edges contributes an operator of norm at most $(C/r)^p$, and a cycle of $p\ge2$ edges contributes one of norm at most $r(C/r)^p$.

Fix the first index $b$ of the pair $(b,a)$ at each vertex of one component. By~(9.6), an edge can be nonzero only if both endpoints have $b\in\{1,2\}$ or both have $b=3$. In the first case its matrix on $E$ is
\[
 \frac2{r+1}\,
 H_0^{-1/2} R_b V_0(I+V_0)^{-1} R_{b'}^\T H_0^{-1/2}
 \otimes(S_a S_{a'}^\T)\otimes I_r .
\]
In the second case replace $R_b V_0(I+V_0)^{-1} R_{b'}^\T$ by $V_0$ and exchange the two $r$-dimensional factors. The three-dimensional matrices have uniformly bounded norm. For a component with $p$ edges there are at most $2^{p+1}+1\le5^p$ choices of the first indices, including the endpoints of a path. Thus the sum over these choices costs at most an absolute factor per edge. The identity factors only permute tensor factors.

It remains to bound the contractions of the matrices $S_a S_{a'}^\T$. Expand each such product by summing over one coordinate index per edge. At the start of a path the map $\ket a\mapsto\sum_{e,j}(S_a)_{ej}\ket e\otimes\ket j$ is an isometry by orthonormality. At the end we obtain its adjoint. At each interior vertex the matrix taking the incoming index $u$ and the column index $f$ to the outgoing index $v$ and row index $e$ is, by~\eqref{eq:wick-sym},
\[
 \sum_a(S_a)_{ev}(S_a)_{fu}
   =\tfrac12(\delta_{ef}\delta_{vu}+\delta_{eu}\delta_{vf}).
\]
This is the orthogonal projection onto the symmetric subspace of two copies of $\C^r$, so its norm is one. Composing the maps along a path therefore leaves only the factor $2/(r+1)$ and an absolute constant per edge. To close a cycle, identify the last coordinate index with the first and sum over it. This partial trace over $\C^r$ costs at most a factor of $r$ in operator norm, proving both estimates.

\lead{Positivity by induction on the number of copies.}
For a set $S$ of at most $h$ copy indices, let $G_S$ be the direct sum over $l$ of the normalized matrices on $(U\oplus E)^{\otimes S}$, with $G_\varnothing=1$. At a given vertex the two possible one-vertex components are an isolated vertex, contributing $I_U$, and a loop, contributing $I_E$. Together they give $I_{U\oplus E}$.

Fix $i\in S$. Separating the connected component containing $i$ gives the recursion
\[
 G_S=I_i\otimes G_{S\setminus\{i\}}+
       \sum_{\mathcal P\ni i} W_{\mathcal P}\otimes G_{S\setminus V(\mathcal P)} .
\]
The sum runs over directed paths and cycles $\mathcal P$ containing $i$ and at least one other vertex of $S$. We write $V(\mathcal P)$ for the vertex set and $W_{\mathcal P}$ for the operator associated with the component, extended by zero outside its specified row and column summands. Reversing all edges takes the adjoint, so replacing every $W_{\mathcal P}$ by its Hermitian part preserves the sum. For $v=|V(\mathcal P)|\ge2$ both component estimates give $\norm{W_{\mathcal P}}_{\op}\le(C^2/r)^{v-1}$, since a path has $v-1$ edges and a cycle has $v$.

We prove the stronger inequality $G_S\succeq\tfrac12 I_i\otimes G_{S\setminus\{i\}}$ for every $i\in S$ by induction on $|S|$. This holds for a single vertex. For a component in the sum, remove its other $v-1$ vertices successively from $S\setminus\{i\}$. Each use of the induction hypothesis costs a factor of two, giving
\[
 0\preceq I_{V(\mathcal P)}\otimes G_{S\setminus V(\mathcal P)}
 \preceq 2^{v-1}I_i\otimes G_{S\setminus\{i\}} .
\]
There are at most $(v+1)h^{v-1}$ components on $v$ vertices containing $i$. Indeed, order the other vertices and either insert $i$ in one of $v$ positions on a path or start a cycle at $i$. Combining the count, the norm bound and the preceding operator inequality bounds the sum in the recursion from below by
\[
 -\sum_{v\ge2}(v+1)(2C^2 h/r)^{v-1}\, I_i\otimes G_{S\setminus\{i\}} .
\]
For $r=\lceil32C^2h\rceil$ the scalar series is at most $\sum_{j\ge1}(j+2)16^{-j}=46/225<1/2$. This completes the induction. Lemma~\ref{lem:wick-gram} now gives all the required PPT constraints. The local dimensions $k+d$ and $1+d$ are $O(h^2)$.

\subsection{Dependence on the number of transposed copies}
For fixed $h$ the estimate following~(9.4) gives the claimed order in $n$. To control the dependence on $h$, first note that $F=\norm{\xi}^2/(3r)$, $\Lambda(F)=-r/1500$ and $\norm F_{\rm coeff}=r$. Both $\sum_i C_i^\T C_i$ and $\sum_i D_i^\T D_i$ are diagonal with operator norm $O(r)$. Since one of $C_i,D_i$ vanishes for each $i$, expanding $w=\bar y+\xi$ gives
\[
 \norm{L_A}_{\rm coeff}
 =\frac1k\sum_i(\fr{C_i}^2+4\fr{D_i}^2)=\frac{364}{75}r,
 \qquad \norm{L_B}_{\rm coeff}=3r^2 .
\]
With $t=10^{-5}/r^2$ we have $q\le8\cdot10^{-5}$ in the trace estimate. Thus $\Tr X_n<2$ and the error in approximating $\Lambda(FG_{n-1})$ by $\Lambda(F)$ is at most $r((1-q)^{-2}-1)< r/3000$.

Finally, identify the nontrivial summand of Bob's space with $E$. Define $\mathsf C((y_i)_i)=\sum_i C_i y_i$, $\mathsf D u=\sum_{e,f}D(u)_{ef}\ket{ef}$ and $\mathsf T=(D_j^\T D_i)_{i,j}$. In the order $E\otimes\C$, $U\otimes E$, $U\otimes\C$, $E\otimes E$, the product-vector formula gives
\[
 W=\begin{pmatrix} I&\mathsf C\\ \mathsf C^*&\mathsf C^*\mathsf C+\mathsf T\end{pmatrix}
 \oplus\begin{pmatrix}0&\mathsf D^*\\ \mathsf D&0\end{pmatrix}.
\]
Indeed the $(i,j)$ block of $\mathsf T$ accounts for the conjugation of $y$ in $\norm{D(u)\bar y}^2$. By~\eqref{eq:wick-sym} and orthogonality of the $S_a$, $\norm{\mathsf C}_{\op}^2=16(r+1)/25$ and $\norm{\mathsf D}_{\op}^2=3r$. Cauchy--Schwarz gives
\[
 \left|\sum_{i,j}\ip{D_j y_i}{D_i y_j}\right|
 \le\sum_{i,j}\norm{D_j y_i}^2=\tfrac{r+1}2\sum_i\norm{y_i}^2 .
\]
The first block without $\mathsf T$ has norm $1+\norm{\mathsf C}_{\op}^2$. Thus $\norm W_{\op}\le\max\{1+16(r+1)/25+(r+1)/2,\sqrt{3r}\}\le4r$. By~(2.2), the trace-norm distance of the normalized marginal to the separable states is at least

\[
 \frac{-\Tr(W X_{n,1})}{\norm W_{\op}\Tr X_n}
 \ \ge\ \frac{t}{n}\,\frac{r}{6000\norm W_{\op}}
 \ \gtrsim\ \frac1{r^2 n}\ \gtrsim\ \frac1{h^2 n}.
\]
Tracing out the excess copies leaves the same one-copy-per-party marginal and preserves all required PPT constraints. This proves~(9.1) with the stated dependence on $h$.\hfill$\square$

\subsection{An additional PPT constraint across the Alice--Bob bipartition}\label{sup:both}
We now return to $h=1$. The argument of Section~9.2 applies with a different choice of matrices, which also allows us to transpose all of Bob's copies.
For $k=2,d=4$ take
\[
 C_1=\tfrac14 J_{12}+4J_{34},\qquad C_2=2J_{13},\qquad
 D_1=I,\quad D_2=0,\qquad
 V=\epsilon\,\diag(-1,1/5,3/10,3/10).
\]
Here $\Lambda(F)=-\epsilon/10<0$. As $\epsilon\downarrow0$, $H/\epsilon$ tends to the strictly positive diagonal matrix with entries
\[
 -1+\tfrac1{80}+\tfrac65,\quad
 \tfrac15-\tfrac1{16},\quad
 \tfrac3{10}-4+\tfrac{24}5,\quad
 \tfrac3{10}+\tfrac{24}5 .
\]
Fix a sufficiently small $\epsilon>0$. Transposing all of Bob's copies replaces $y$ by $\bar y$ in Bob's vector. Thus it suffices to check positivity on squared moduli of holomorphic polynomials in $(x_1,x_2,\bar y)$. The change of variables $x_1\mapsto x_1+\bar y$ gives $x_1+\bar y=-C_1y-\xi$ and makes the second-moment matrix block diagonal. The block for $\bar y$ is $I$, and the joint block of the other two variables is
\[
 \binom{C_1}{C_2}\binom{C_1}{C_2}^{\!\T}+\diag(V,0).
\]
The second column of $\binom{C_1}{C_2}$ has upper block $(1/4,0,0,0)^\T$ and lower block zero. Its outer product dominates the negative part of $\diag(V,0)$ for $\epsilon\le1/16$. The joint block is singular because $C_2$ has two zero rows. The positive semidefinite case of Section~9.2 therefore gives the required holomorphic positivity. The same extension satisfies PPT across the Alice--Bob bipartition and PPT on each of Alice's copies separately. We impose no condition on the simultaneous partial transpose on one of Alice's copies and all of Bob's copies.

This example also gives a lower bound for partial transposition on all but one of Alice's copies. First discard any excess copies to obtain the desired $a,b$. Transpose the extension on all of Bob's copies and transpose $W$ on Bob's subsystem. Transposing all but one of Alice's copies in the new extension gives the full transpose of the original extension partially transposed on the remaining copy. This operator is positive semidefinite. The transformed witness remains block-positive and has the same expectation on the transformed marginal. Its norm is bounded independently of $a,b$ because the local dimensions are fixed. This finishes the proof of Theorem~9.1.\hfill$\square$

\section{A proof of Lemma~3.5 by matching moments}\label{app:cubic-realization}

Suppose a real polynomial $J$ of degree at most three on $\R^N$ satisfies $J(t)\ge-M\norm t^4$, with $M\ge0$. Lemma~3.5 shows that $J(t)+(48N+1)M\norm t^4$ is a sum of squares of polynomials of degree at most two. We give an alternative proof following the moment-matching strategy of Zhao and Gan~\cite[Lemmas~10.5--10.6]{supp-Zhao2026}. A decomposition of the third moment in an eigenbasis of the covariance yields a factor linear in the dimension.

\subsection{A distribution with prescribed second and third moments}
For a positive definite real covariance $\Gamma$ in dimension $p$ and a symmetric real cubic tensor $T$, define
\[
 \wt_\Gamma(T)=\fr{T(\Gamma^{-1/2}\cdot,\cdot,\cdot)}^2,
\]
where the squared Hilbert--Schmidt norm sums the squares of all ordered entries. If $\Gamma=L^*L$, this equals $\fr{T(L^{-1}\cdot,\cdot,\cdot)}^2$ with $L^{-1}$ defined on $\ran L$, since $L\Gamma^{-1/2}$ is an isometry onto $\ran L$.

\begin{lem}\label{real}
There is a centered, finitely supported random vector $\xi$ with covariance $\Gamma$, third moment $T$, and
\begin{equation}\label{eq:full-fourth}
 \E\norm{\xi}^4\le 3(\Tr\Gamma)^2+\tfrac{63p}{4}\wt_\Gamma(T).
\end{equation}
\end{lem}
\begin{proof}
\emph{Decomposition of the cubic tensor.} Order an orthonormal eigenbasis $(e_i)$ of $\Gamma$ by $0<\lambda_1\le\cdots\le\lambda_p$. For each term $T_{ijk}z_i z_j z_k$, factor out the coordinate with the smallest index. If that index occurs more than once, divide the term equally among those occurrences. Thus $T(z,z,z)=\sum_i z_i\,z^\T B_i z$, where
\[
 (B_i)_{jk}=\frac{3T_{ijk}}{1+\delta_{ij}+\delta_{ik}}\quad(j,k\ge i)
\]
and the other entries vanish. In particular $\sum_i\fr{B_i}^2/\lambda_i\le9\wt_\Gamma(T)$. Diagonalize $B_i=\sum_s \gamma_{is}f_{is}f_{is}^\T$ in a full orthonormal basis of the span of $e_i,\ldots,e_p$.

\emph{Matching the moments.} We realize each term $\gamma_{is} z_i\ip{f_{is}}{z}^2$ by an independent summand. For each $(i,s)$ choose independent uniform signs $\epsilon,\delta$ and an independent scalar $Y$ supported on the two roots of
\[
 y^2=(b/a)y+a,\qquad a=\frac{\lambda_i}{3p},\quad b=\frac{\gamma_{is}}6.
\]
Take these triples independently for different $(i,s)$. The roots have opposite signs, so we can choose $\E Y=0$. The quadratic identity gives successive moments $a,b,a^2+b^2/a$ of orders two through four, as in~\cite[Eq.~(10.23)]{supp-Zhao2026}. Put
\[
 Z_{is}=YV,\qquad V=\epsilon e_i+(\delta+\epsilon\delta)f_{is}.
\]
Because $\delta+\epsilon\delta$ vanishes for $\epsilon=-1$ and equals $2\delta$ for $\epsilon=1$, averaging over the signs gives covariance $a(e_i e_i^\T+2 f_{is}f_{is}^\T)$ for $Z_{is}$ and
$\E\ip{Z_{is}}{z}^3=6b\,z_i\ip{f_{is}}{z}^2$. Summing $f_{is}f_{is}^\T$ over $s$ gives the projection onto $\operatorname{span}\{e_i,\ldots,e_p\}$. Thus the sum of covariances is diagonal with $j$-th entry at most $(p\lambda_j+2\sum_{i\le j}\lambda_i)/(3p)\le\lambda_j$. Add independent mean-zero random vectors along the eigenvectors, each taking two opposite values with equal probability and variance equal to the corresponding diagonal entry of the covariance deficit. These extra summands have zero third moment. Since second and third moments add for independent centered vectors, the sum $\xi$ has the required moments.

\emph{Bounding the fourth moment.} Write $Z_t$ for all independent summands and $v_t=\E\norm{Z_t}^2$. For a summand $Z_{is}$, conditioning on $\epsilon$ gives $\E\norm V^2=3$ and $\E\norm V^4=13+8\ip{e_i}{f_{is}}^2\le21$. Since $v_{is}=3a$,
\[
 \E\norm{Z_{is}}^4\le 21(a^2+b^2/a)
\le3v_{is}^2+\frac{7p\gamma_{is}^2}{4\lambda_i}.
\]
The additional summands have fourth moments $v_t^2$. In the expansion of $\E\norm{\sum_t Z_t}^4$, independence and centering eliminate every term in which some index occurs only once. The remaining cross terms involve exactly two indices. Each unordered pair contributes $2v_t v_u+4\E\ip{Z_t}{Z_u}^2\le6v_t v_u$. Hence
\[
 \E\norm{\xi}^4\le 3\Big(\sum_t v_t\Big)^2
 +\frac{7p}4\sum_i\frac{\fr{B_i}^2}{\lambda_i}.
\]
Since $\sum_t v_t=\Tr\Gamma$, the bound on $\sum_i\fr{B_i}^2/\lambda_i$ proves \eqref{eq:full-fourth}.
\end{proof}

\subsection{Application to the cubic polynomial}
\begin{proof}[Alternative proof of Lemma~3.5]
Let $\Lambda$ be a real linear functional on polynomials of degree at most four, nonnegative on squares of polynomials of degree at most two. If $\Lambda(1)=0$, Cauchy--Schwarz first gives zero for every moment of degree at most two by pairing with $1$, then for each cubic moment by pairing a linear with a quadratic monomial. In this case $\Lambda(J)=0$.

Otherwise normalize $\Lambda(1)=1$ and set $\mu=\Lambda(t)$, $x=t-\mu$, $A=\Lambda(\norm t^4)$, $B=\Lambda(\norm x^4)$ and $g=\Lambda(\norm x^2)$. The centering estimate of Section~3.3 gives $g^2\le A$ and $B\le3A$. Put $\Gamma=\Lambda(xx^\T)$ and $T=\Lambda(x^{\otimes3})$. If $v\in\ker\Gamma$, Cauchy--Schwarz gives $\Lambda((v^\T x)q)=0$ for every polynomial $q$ of degree at most two. Hence $\Gamma$ and $T$ vanish whenever any argument lies in $\ker\Gamma$. Put $p=\operatorname{rank}\Gamma\le N$.

For $p>0$ choose orthonormal coordinates on this range. The linear forms $(\Gamma^{-1/2}x)_i$ are orthonormal for the form $\Lambda(qr)$ after quotienting by its null space. Apply Bessel's inequality to $x_jx_k$ and sum over $j,k$ in the range to get
\[
 \wt_\Gamma(T)=\sum_{i,j,k}\Lambda\big((\Gamma^{-1/2}x)_i x_jx_k\big)^2
 \le\sum_{j,k}\Lambda(x_j^2x_k^2)\le B .
\]
The last inequality omits squares with at least one index outside the range. Let $\xi$ be the vector in Lemma~\ref{real}, embedded in $\R^N$, or take $\xi=0$ if $p=0$. Since the centered moments through degree three agree, the fourth moments after translation satisfy
\[
 \E\norm{\mu+\xi}^4=A-B+\E\norm\xi^4
 \le A+3g^2+\left(\tfrac{63N}4-1\right)B
 \le (1+\tfrac{189N}4)A .
\]
Thus $\Lambda(J)=\E J(\mu+\xi)\ge-(48N+1)MA$. This proves $\Lambda(J+(48N+1)M\norm t^4)\ge0$ for every such $\Lambda$. The cone of sums of squares of quadratics is closed by Lemma~3.4 applied on the unit ball. Separation and the polynomial identity principle give the asserted representation.
\end{proof}

\section{A second proof of the one-sided bound in Theorem~7.2}\label{sup:completion}

For a permutation-invariant extension of Bob's system, Theorem~7.2 gives an $O_d(n^{-2})$ error if every PPT state on $A\otimes\C^{d-1}$ is separable. The proof in the paper uses the averaged approximation by pure-state preparation in~(7.2). Here we use the conditional moment estimate~(7.1) instead. Both arguments rely on the four-copy decomposition of Lemma~7.1.

\subsection{Completing a block row}
The following lemma preserves the row and column corresponding to a chosen local vector. The error depends linearly on the weight outside that vector.

\begin{lem}[Separable completion of a prescribed block row]\label{lem:vacuum-row}
Let $Y\succeq0$ on $\C^d\otimes R$ be PPT, with $d\ge2$. Fix an orthonormal basis of $\C^d$
starting with $\ket0$. Let $Y_{ij}$ denote the corresponding blocks on $R$ and write $\alpha=\sum_{j>0}\Tr Y_{jj}$ for the
weight on the orthogonal complement of $\ket0$ in the first system. There is a separable positive operator
$\widetilde Y$ with the same zeroth block row and column as $Y$ and
with weight at most $2(d-1)\alpha$ on that complement. Consequently
$\norm{Y-\widetilde Y}_1\le(2d-1)\alpha$.
\end{lem}
\begin{proof}
Put $A=Y_{00}$, $Y_{0j}=H_j+iK_j$ with $H_j,K_j$ Hermitian.
Positivity of the principal block matrices indexed by $0,j$ in $Y$ and its partial transpose implies
that $H_j,K_j$ are supported on $\ran A$. Writing $A^+$ for the Moore--Penrose inverse, the two Schur complement inequalities are
\[
 (H_j\pm iK_j) A^+ (H_j\mp iK_j)\preceq Y_{jj}.
\]
Averaging them gives
\[
 H_j A^+ H_j + K_j A^+ K_j\preceq Y_{jj}.
\]
We split $A$ equally among the $2(d-1)$ Hermitian parts of the off-diagonal blocks. Put $t=1/[2(d-1)]$.
For each $j>0$ and each choice $(Z,e)=(H_j,1)$ or $(K_j,i)$, use the following operator on the subspace indexed by $0,j$,
\[
 \begin{pmatrix} tA&eZ\\ \bar e Z&t^{-1}ZA^+Z\end{pmatrix}
 =
 \sum_\lambda\begin{pmatrix}t&e\lambda\\\bar e\lambda&\lambda^2/t\end{pmatrix}
 \otimes A^{1/2}P_\lambda A^{1/2},
\]
using $(A^+)^{1/2}Z(A^+)^{1/2}=\sum_\lambda\lambda P_\lambda$ on
$\ran A$. Each $2\times2$ coefficient matrix is positive semidefinite. Summing the blocks over both
choices and all $j>0$ gives a separable operator $\widetilde Y$ with $\widetilde Y_{00}=2(d-1)tA=A$ and $\widetilde Y_{0j}=H_j+iK_j$. The Schur complement bound gives $\widetilde Y_{jj}\preceq t^{-1}Y_{jj}$ for $j>0$. Thus $Y-\widetilde Y$ is supported on the orthogonal complement of $\ket0$ in the first system,
where its trace norm is bounded by the sum of the two traces, at most $(1+t^{-1})\alpha$.
\end{proof}

\subsection{Application to a permutation-invariant extension}
\begin{proof}[Alternative proof of Theorem~7.2]
Let $B=\C^d$ and suppose every PPT state on $A\otimes\C^{d-1}$ is separable. Let $X$ on $A\otimes B^{\otimes n}$ be invariant under permutations of the $B$ systems and PPT across every bipartition. For $n$ sufficiently large, Lemma~7.1 gives
\[
 X_{AB_1}=L(X)+R(X),\qquad L(X)=\int \rho_\zeta\,\de\mathsf p(\zeta).
\]
Here $R(X)$ is separable, because each Kraus operator in the first representation has rank at most $d-1$ and each contribution remains PPT. Each $\rho_\zeta$ is a normalized PPT marginal with distinguished unit vector $u_\zeta\in B$. For $\alpha_\zeta=\Tr[(I_A\otimes(I_B-\proj{u_\zeta}))\rho_\zeta]$, equation~(7.1) gives
\[
 \int\alpha_\zeta^2\,\de\mathsf p(\zeta)\le C_dn^{-4},\qquad
 \int\de\mathsf p=\Tr L(X)\le1 .
\]
For a Hermitian contraction $H$ put $h(H)=\max_{\sigma\in\Sep(A:B)}\Tr(H\sigma)$. The operator $H-h(H)I$ has norm at most two and nonpositive expectation on every separable positive operator. Apply Lemma~\ref{lem:vacuum-row} with Bob's system first and $\ket0=u_\zeta$. It gives $\Tr[(H-h(H)I)\rho_\zeta]\le2(2d-1)\alpha_\zeta$. The contribution from $R(X)$ is nonpositive, so Cauchy--Schwarz yields
\[
 \Tr[(H-h(H)I)X_{AB_1}]\le 2(2d-1)\int\alpha_\zeta\,\de\mathsf p
 \le 2(2d-1)\left(\int\alpha_\zeta^2\,\de\mathsf p\right)^{1/2}
 \lesssim_d n^{-2}.
\]
Maximization over $H$ gives the trace-norm distance by~(2.2). For the single balanced PPT constraint and $n\ge2$, Proposition~2.1 gives an extension on $\lfloor n/2\rfloor\ge n/3$ copies that is PPT across all bipartitions. For bounded $n$ the trace-norm diameter of two suffices.
\end{proof}

\end{document}